\documentclass{amsart}
\usepackage[left=2cm, right=2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsfonts, amsthm, amssymb, mathtools,etoolbox}
\usepackage[final]{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true, urlcolor=blue, linkcolor=blue, citecolor=blue]{hyperref}
\usepackage{tikz,tikz-cd}
\usepackage{cleveref}
\usepackage{xcolor}
\usepackage{array}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing}
\usepackage{bookmark}
\hypersetup{pdftitle={The primitive word conjecture},pdfauthor={Ryuya Hora},
  pdfsubject={Formal languages and combinatorics on words},bookmarksopen=false}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[subsection]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{mainthm}{Theorem}

\crefname{claim}{Claim}{Claims}

\theoremstyle{definition}

\theoremstyle{remark}

\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\setlist{leftmargin=1.8em}
\title{The primitive word conjecture}
\author{Ryuya Hora}
\address{ZEN University, Tokyo, Japan}
\email{ryuya\_hora@zen.ac.jp}
\date{December 28, 2026}
\thanks{This work was supported by JSPS KAKENHI Grant Number JP26K24500.}
\thanks{This article was primarily generated by AI. The human contribution is described at the end of the main text.}

\begin{document}

\begin{abstract}
We prove the conjecture of Dömösi, Horváth and Ito that the primitive words over a finite alphabet of at least two letters do not form a context-free language. More generally, a context-free language containing no proper power of a nonempty word misses a free semigroup on two generators inside every two-block code of equal length. The key is to restrict the paths along which a grammar is read while controlling the order of its recursive components. We give a formal proof in Lean.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Which words are obtained by repeating a shorter word?
For instance, \(0101=(01)^2\), whereas \(0100\) is a \emph{primitive word}.
In general, a nonempty word is primitive if it is not a proper power,
that is, if it is not of the form \(w^r\) with \(w\ne\varepsilon\) and \(r\geq 2\).
Write \(Q_\Sigma\) for the language of primitive words on a finite alphabet
\(\Sigma\).

Dömösi, Horváth and Ito asked whether a context-free grammar can generate
exactly \(Q_\Sigma\). They stated their conjecture in Oradea in 1991
\cite{DHI91,DHI93,DHIK04}. We prove it.

\begin{mainthm}[Primitive word conjecture]\label{thm:pwc}
If \(\lvert\Sigma\rvert\geq 2\), then \(Q_\Sigma\) is not context-free.
\end{mainthm}

In fact a context-free grammar that avoids proper powers must leave out
a whole copy of the free semigroup on two letters. We can prescribe
in advance the two blocks from which the letters of this copy are built.
For a set \(K\) of words, write \(K^+\) for the set of nonempty
concatenations of members of \(K\).

\begin{mainthm}[Avoidance]\label{thm:avoid}
Let \(L\subseteq\Sigma^*\) be a context-free language containing no
proper power of a nonempty word. For any distinct words \(u,v\) of the
same length, there are distinct words \(U,V\) of the same length in
\(\{u,v\}^+\) such that
\[
                         L\cap\{U,V\}^+=\varnothing .
\]
\end{mainthm}

The order of the quantifiers matters here. We may first choose a pair
such as \(u=01\) and \(v=10\). Whatever \(L\) is, subject to the hypotheses,
we can find \(U,V\) made up of these blocks such that \(L\) misses
\emph{every} word made up of \(U,V\). Yet \(Q_\Sigma\) contains arbitrarily long words
in every such \(\{U,V\}^+\). Indeed \(U^kV\)
is primitive for every \(k\geq 2\). We prove this elementary fact in
Section~\ref{sec:blocks}.

\subsection{Previous results}
Dömösi, Horváth and Ito proved that \(Q_\Sigma\) is not deterministic
context-free \cite[Proposition~1]{DHI93}. The conjecture appears on
p.~318 of the same paper. Horváth excluded linear grammars
\cite{Horvath}, and Petersen excluded unambiguous grammars
\cite{P94,P96}. See Lischke \cite[Theorems~21, 22 and~24]{Lischke}
for a survey and Koechlin \cite[Proposition~17]{Koechlin} for another
proof of the unambiguous case. A recent manuscript of the
\texttt{ajax711} project \cite{Finite} excludes grammars with a uniform
finite bound on the number of parse trees of a word.
Theorems~\ref{thm:pwc} and~\ref{thm:avoid} allow arbitrary ambiguity.

For each fixed \(n\geq1\), the primitive words in \((ab^*)^n\)
do form a context-free language \cite{Fixed}. The grammar may depend on
\(n\). A different question is to compute the probability of obtaining
a primitive word when each letter is drawn independently from a prescribed
distribution. Amarilli, Monet, Raphaël and Salvati
\cite[Proposition~6.4]{AMRS} give an algorithm for this problem.

\subsection{The idea of the proof}
In a concatenation of equal-length blocks, fixing the block length
determines all the cuts between blocks.
Its parse trees need not respect those cuts. How can we use the same
cuts for all parses? We read the grammar on a finite directed graph.
Each variable now remembers the two vertices at the ends of its word.
This retains every parse of every word read along a given path.

We will change the graph to remove certain recursive components.
One component may split into many new ones. What we can control is
the length of a \emph{chain} of components. Section~\ref{sec:argument}
gives the minimization argument. The main difficulty is to remove a
whole family of components at once. To do this, we study the positions
of splits in parse trees along a stationary random path. This leads to
a single periodic word that works for all the components in the family.
Appendices~\ref{app:A}--\ref{app:G} give the constructions.
Appendix~\ref{app:H} explains the accompanying Lean proof, including
the differences between the two arguments.

\section{Primitive words in a two-block language}\label{sec:blocks}

\subsection{A cyclic comparison}
Let us first see why the primitive words themselves cannot satisfy
the conclusion of Theorem~\ref{thm:avoid}.

\begin{lemma}\label{lem:uv}
Let \(U\) and \(V\) be distinct words of the same length.
Then \(U^kV\) is primitive for every integer \(k\geq2\).
\end{lemma}

\begin{proof}
Put \(b=|U|=|V|\) and \(W=U^kV\). Read the positions of \(W\)
modulo \((k+1)b\). Mark position \(i\) if \(W_i\ne W_{i+b}\).
Let \(D\subseteq\{0,\ldots,b-1\}\) be the nonempty set of offsets
at which \(U\) and \(V\) differ. The marked positions are exactly
the offsets in \(D\) in the last \(U\) and in \(V\).

Put \(d=\max D-\min D\). The gaps between consecutive marks within
one block are less than \(b\). The two remaining gaps have lengths
\(b-d\) and \(kb-d\), as in Figure~\ref{fig:uv}. Since \(d<b\) and
\(k\geq2\), the latter is the unique largest gap. Any rotation
preserving \(W\) preserves the marks and hence fixes the initial point
of this gap. Only the identity rotation does so. A proper power would
admit a nonidentity rotation.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.39cm,y=0.80cm,>=Stealth]
  \foreach \x/\name in {0/V,6/U,12/U,18/U,24/V}{
    \draw (\x,0) rectangle ++(6,0.90);
    \node at (\x+3,0.45) {\(\name\)};
  }
  \foreach \x in {1,4,19,22,25,28}{
    \fill (\x,0) circle[radius=1.7pt];
    \draw[thin] (\x,-0.10) -- (\x,-0.60);
  }
  \draw[<->] (4,-0.45) -- node[fill=white,inner sep=2pt] {\(kb-d\)} (19,-0.45);
  \draw[<->] (22,-0.45) -- (25,-0.45);
  \node[below] at (23.5,-0.51) {\(b-d\)};
  \draw[decorate,decoration={brace,amplitude=4pt}] (0,1.05) -- (24,1.05)
     node[midway,above=5pt] {one turn};
\end{tikzpicture}
\caption{The marks for \(U^3V\) with \(b=6\) and \(D=\{1,4\}\).
The block \(V\) is shown twice to display the two gaps.}
\label{fig:uv}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:pwc} from Theorem~\ref{thm:avoid}]
Choose two distinct letters \(u,v\in\Sigma\).
If \(Q_\Sigma\) were context-free, Theorem~\ref{thm:avoid} would give
a pair \(U,V\) with \(UUV\notin Q_\Sigma\). This contradicts
Lemma~\ref{lem:uv}.
\end{proof}

For a one-letter alphabet the only primitive word is the letter itself.

\subsection{Refining a pair}\label{sec:refinement}
A \emph{pair} consists of two distinct words of the same positive length.
A \emph{refinement} of a pair \(u,v\) is a pair in \(\{u,v\}^+\).
The equal lengths make the substitution of \(u,v\) for two letters
injective. A refinement of a refinement is again a refinement.

It suffices in Theorem~\ref{thm:avoid} to make \(L\cap\{U,V\}^+\)
finite. Indeed, replace \(U,V\) by \(U^m,V^m\) with \(m|U|\) larger
than every length in the intersection. These two words are still
distinct. Thus if the theorem fails for \(L\) and \(u,v\), then \(L\)
contains arbitrarily long words on \emph{every} refinement of \(u,v\).
We use this assumption throughout the proof.

\section{The graph argument for Theorem~\ref{thm:avoid}}\label{sec:argument}

\subsection{Two arms of a return}\label{sub:M-1}

We argue by contradiction. Fix a language \(L\) and a pair as at
the end of Section~\ref{sec:refinement}. We may discard the empty word.
Take a productive context-free grammar in Chomsky normal form
\cite{Chomsky}, with rules \(A\to a\) and \(A\to BC\).

A context is a tree with one unfilled variable occurrence. Write it as a \emph{descent} \[
                            A\Rightarrow^* x B y .
\] The left and right emissions \(x,y\) are in the physical order of the text. Its spine is the path from \(A\) to the hole at \(B\). At every step the complete sibling contributes the word on one side. Composing two descents in chronological order concatenates the left emissions in the same order and the right emissions in reverse order. The empty descent is allowed. A return or loop has \(A=B\). We also use trees with several disjoint holes, which may be filled independently.

By Proposition~\ref{res:normal} we may assume that every nonempty
return emits at least one letter on each side. In particular, there is
a uniform bound on the number of consecutive steps emitting on just
one side. Otherwise a variable would repeat during such a descent.

\subsection{Reading a grammar on a graph}\label{sub:M-2}

Call the normalized grammar \(G_0\). Recall that \(G_0\) accepts arbitrarily long words on every refinement and that \(L(G_0)\) contains no proper power. The initial graph is a bouquet of two directed loops spelling the pair, with private internal vertices on each loop. Throughout, a \emph{reading graph} \(X\) is a finite strongly connected directed graph with a projection to the bouquet, taking edges to edges and preserving endpoints. It must have two closed walks of the same length at one vertex whose \emph{ultimate words} on \(\Sigma\) differ. We can bring these walks to a common base projecting to the bouquet vertex by adding the same access and return paths. Some vertex lies over the bouquet vertex since every sufficiently long walk passes through it in projection. Thus the ultimate words are a refinement of the original pair.

Lift \(G_0\) to \(G_X\) by recording the two graph vertices at the ends of every subtree. Use the edges themselves as letters. A terminal rule may now use any edge with that terminal projection. A binary rule can split at any common vertex of the child paths with the correct outer endpoints. Keep all productive variables, including those inaccessible from the starts, and use all lifts of the old starts. A specified path spelling an old word lifts every one of its trees, since all the cuts are fixed. In particular there are arbitrarily long accepted edge words on each refinement of the walks just chosen. An accepted edge word cannot be a proper power, since its projection would be one too. The same construction applies to any further graph mapping to \(X\). Lifting twice is equivalent to lifting along the composed map, as every intermediate endpoint is determined and a productive tree projects to a productive tree.

For example, the rule \(A\to BC\) on the path in
Figure~\ref{fig:lift} becomes
\[
                   (p,A,r)\longrightarrow (p,B,q)(q,C,r).
\]
The vertex \(q\) is determined by the cut in that particular tree. Other
trees may use other cuts on the same path.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, x=1.07cm, y=0.68cm]
  \node (a) at (0,3.6) {\((p,A,r)\)};
  \node (b) at (-2.1,1.85) {\((p,B,q)\)};
  \node (c) at (2.1,1.85) {\((q,C,r)\)};
  \draw (a) -- (b) (a) -- (c);
  \foreach \x/\name in {-4.2/p,0/q,4.2/r}{
    \fill (\x,0) circle[radius=1.65pt];
    \node[below] at (\x,0) {\(\name\)};
  }
  \draw (b) -- (-4.15,0.14) (b) -- (-0.05,0.14)
        (c) -- (0.05,0.14) (c) -- (4.15,0.14);
  \draw[->] (-4.13,0) -- node[above] {\(x\)} (-0.07,0);
  \draw[->] (0.07,0) -- node[above] {\(y\)} (4.13,0);
\end{tikzpicture}
\caption{Lifting a parse of \(xy\) to a path. Each child records the
two endpoints of its subpath.}
\label{fig:lift}
\end{figure}

A component will always mean a strongly connected component of the graph of dependencies between grammar variables, with edges from a parent to its children. We say a component is \emph{cyclic} if it contains a nonempty return and \emph{branching} if some production \(A\to B C\) has all three variables in this component. Branching implies cyclic. At every state \(D\) of a branching component there is a tree with two disjoint holes \[
                           D\Rightarrow^* u D v D w
\] by the splitting rule and internal connecting paths. A productive state has an infinite language exactly when it can reach a cyclic component, by repeating a return and, in the other direction, bounding tree heights. A component is below another when reachable by descent, strictly below if also different. Two components are comparable if one is below the other. Every new cyclic or branching component projects into an old one of the same kind, preserving reachability. A strict comparison can collapse on projection. Controlling this possibility is essential.

\subsection{Which returns can be completed?}\label{sub:M-3}

Write \(K_A\) for the complete word language at a variable and use \[
\begin{aligned}
 C_L(A)&=\{x:\text{some }T\text{ satisfies }T,xT\in K_A\},\\
 C_R(A)&=\{y:\text{some }T\text{ satisfies }T,Ty\in K_A\}.
\end{aligned}
\] For any return \(A\Rightarrow^*x A y\), the left test \(x\in C_L(A)\) is equivalent to the right test \(y\in C_R(A)\). For example, from \(T,xT\in K_A\) we get \(xT,xTy\in K_A\). The test is invariant under rotation at a point of the spine. If \(D\Rightarrow^*p E u\) and \(E\Rightarrow^*r D v\), then \(pr\in C_L(D)\) gives \(rp\in C_L(E)\) by applying the second descent to the two witnesses. Interchange \(D,E\) for the reverse implication.

A loop \(A\Rightarrow^* f A g\) is \emph{incomplete} if no further return \(A\Rightarrow^*z A q\), including the empty one, satisfies \(fz\in C_L(A)\), equivalently \(qg\in C_R(A)\). We call a loop \emph{completable} if such a further return exists. Every closed descent containing an incomplete loop on its spine is itself incomplete by rotation. This property of a particular loop persists under lifting whenever the loop lifts to a loop, since a completion would project to a completion.

A \emph{marked component} of \(G_X\) is a branching component containing a loop whose projection is incomplete \emph{in \(G_0\)}. In particular it contains an incomplete loop in \(G_X\). We shall also encounter loops incomplete in \(G_X\) for which no such assertion concerning \(G_0\) is made. Every mark projects to a mark at each intermediate stage.

\begin{lemma}\label{res:marked}

Under the above assumptions, every reading graph has a marked component in its lifted grammar.

\end{lemma}

Appendix~\ref{app:B} proves the lemma. The first step excludes arbitrarily long descents with bounded siblings on an appropriate pair. The second step uses repeatedly refined displays of actual words to put the same binary rule at many cuts. A collision at one cut would allow an actual square unless a completion fails. The use of the original grammar for this last test gives the required projection of marks.

\subsection{Three ways of restricting a reading graph}\label{sub:M-4}

Call a graph change \emph{order preserving on cycles} when every two distinct comparable cyclic components of the new grammar project into distinct old components. Define order preservation on branching components similarly. We say that a change \emph{preserves incompleteness} when every cyclic component over a component with an incomplete loop still has an incomplete loop. This last test refers at each end to its present grammar. Each property composes.

A component has \emph{finite proper lower languages} if every
variable in every component strictly below it generates a finite
language. For example, a cyclic component with no cyclic component
strictly below it has this property. In each of the following
restrictions we replace the current reading graph by a reading graph
projecting to it.

\begin{proposition}\label{res:remove}

For any reading graph the following restrictions are possible.

\begin{enumerate}[label=\textup{(\bfseries\Alph*)},leftmargin=2.5em]

\item[\textup{(L)}] Let \(D\) be a nonbranching cyclic component with finite proper
lower languages. Suppose that \(D\) lies strictly below a branching
component with an incomplete loop. There is a restriction for which
no cyclic component projects into \(D\), and at most one cyclic
component projects into any other old component.

\item[\textup{(C)}] Consider a finite list of branching components with finite proper lower languages. Suppose every loop in each is completable in the present grammar and each has a strict branching ancestor with an incomplete loop. One can simultaneously prevent any branching component from projecting into a listed component. The change is order preserving on cycles and preserves incompleteness.

\item[\textup{(I)}] A finite list of branching components with finite proper lower languages, each with an incomplete loop in the present grammar, can be removed simultaneously in the sense that no branching component will project into any of them. The change is order preserving on branching components.

\end{enumerate}

\end{proposition}

Appendix~\ref{app:C} proves (L). Appendix~\ref{app:D} proves (C)
by associating a group to the completions of returns. For (I) we first
study which positions of a stationary random path can be joined by a
descent with one prescribed arm (Appendix~\ref{app:E}). An incomplete
return limits the overlap between such descents. We use this to construct
one periodic path for the whole list (Theorem~\ref{res:signed}).
The last graph restriction is Proposition~\ref{res:restriction}.
Section~\ref{sub:G-11} puts these results together.

\subsection{Choosing a minimal graph}\label{sub:M-5}

\begin{proof}[Proof of Theorem~\ref{thm:avoid}]

Among all reading graphs obtained from the initial bouquet take one minimizing the maximum number \(h\) of components in a strictly descending chain of \emph{branching} components whose first member is marked. Set \(h=0\) when there is no mark. Among graphs attaining this minimum, minimize the total number of cyclic components. The class used for this minimum may include all finite strongly connected graphs with the required projection and two closed walks. It is nonempty. Lemma~\ref{res:marked} gives \(h>0\).

Under every change order preserving on branching components, \(h\) cannot increase. Indeed any new chain counting towards \(h\) projects to a strictly descending old chain starting with a mark. It is here that incompleteness tested in the \emph{original} grammar matters.

Call a component relevant if reachable from a mark, including the mark itself. Let \(\mathcal B\) consist of the relevant cyclic components having no strict cyclic descendants. Their proper lower languages are finite. Every member of \(\mathcal B\) branches. Indeed, a nonbranching member has a strict marked ancestor. By (L) we could remove that member with at most one cyclic successor of each other component. This would not increase \(h\) and would strictly decrease the second quantity.

Divide \(\mathcal B\) according to whether all loops are completable in the present grammar. Every member of the completable list has a strict marked ancestor. Apply (C) to that list. After this change none of the listed components has a branching lift, and order on cycles has been preserved. By (C), every branching component that now projects into any other member of \(\mathcal B\) has finite proper lower languages and an incomplete loop in the new grammar. Indeed, if such a copy had an infinite proper lower language, there would be a strictly lower cyclic component. Both would project into the same old component since its strict lower languages are finite, contradicting order preservation on cycles. Apply (I) to \emph{all} these components. Either operation can be omitted for an empty list.

The composed restriction preserves order on branching components and avoids all old members of \(\mathcal B\) as projections of branching components. Thus any new chain starting with a mark projects to an old chain starting with a mark and missing \(\mathcal B\). Starting at the lower end of that projected chain, follow dependencies to a cyclic component with no strict cyclic descendants. This is a member of \(\mathcal B\), so is strictly below the last member of the projected chain. It branches and adds one more term to that chain, as in Figure~\ref{fig:order}. This forces a strict decrease of \(h\), contrary to its minimum.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.85cm,y=1.45cm,>=Stealth]
  \node[anchor=east] at (-0.58,1) {new graph};
  \node[anchor=east] at (-0.58,0) {old graph};
  \foreach \x/\j in {0/1,1/2,3/m}{
    \node (a\x) at (\x,1) {\(D'_{\j}\)};
    \node (b\x) at (\x,0) {\(D_{\j}\)};
    \draw[dashed,->] (a\x) -- (b\x);
  }
  \node (a2) at (2,1) {\(\cdots\)};
  \node (b2) at (2,0) {\(\cdots\)};
  \foreach \x/\y in {0/1,1/2,2/3}{
    \draw[->] (a\x) -- (a\y);
    \draw[->] (b\x) -- (b\y);
  }
  \node (b4) at (4.4,0) {\(B\in\mathcal B\)};
  \draw[->] (b3) -- (b4);
\end{tikzpicture}
\caption{A chain starting with a mark projects to a strict chain.
Horizontal arrows indicate strict descent. After the two simultaneous
restrictions the projected chain can be extended by one member
of \(\mathcal B\).}
\label{fig:order}
\end{figure}

This argument does not require a bound on the number of \emph{incomparable} copies created in (C) or (I). The simultaneous quantifiers and the distinction between a mark and a current incomplete loop are used precisely to handle that possibility.

\subsection*{Acknowledgments}
The insertion argument in Appendix~\ref{app:B} draws on the
minimum-ideal construction for fixed reading rates in the
\texttt{ajax711} project \cite{Density}. We thank the contributors
to Lean and Mathlib for making the formal verification possible.

\subsection*{Use of AI tools}
Ryuya Hora chose the problem, arranged the parallel research sessions
and supervised submission. His review and understanding extend to the
statement and significance of the main theorem. No human verification
of the proof is claimed. OpenAI Codex (\texttt{gpt-6.3-astra})
generated most of the mathematical argument, the Lean formalization
and the text, including the introduction. Parallel sessions worked on
the proofs, checked the formal statements and compared the manuscript
with the Lean development.

\appendix

\section{A normal form for returns}\label{app:A}

\subsection{Removing one-sided returns}\label{sub:A-1}

\begin{proposition}\label{res:normal}
Every context-free language has a grammar for its nonempty words in
Chomsky normal form in which each nonempty return emits a nonempty
word on both sides of the hole.
\end{proposition}

\begin{proof}
If the language has no nonempty words, take one start symbol and no
productions. Otherwise start with a productive Chomsky grammar as in
Section~\ref{sub:M-1}. We give the transformation explicitly, since
it takes place before we choose the dependency graph.

For each ordered pair of original types \(B,A\) use an auxiliary \(L_{B,A}\) for the nonempty right emission of a leftmost descent from \(A\) to a hole \(B\). Record one chain step for each binary rule on this descent. First write \[
\begin{aligned}
 A&\to a &&(A\to a\text{ originally}),\\
 A&\to a L_{B,A} &&(B\to a\text{ originally}),\\
 L_{B,A}&\to D &&(A\to B D\text{ originally}),\\
 L_{B,A}&\to D L_{C,A} &&(C\to B D\text{ originally}).
\end{aligned}
\] Here \(D\) on the last two lines denotes an original type using the first two lines of the \emph{new} grammar. The leftmost path in each old tree, followed from leaf to root, gives this list of successive right siblings in physical order. It is recovered uniquely from the new tree, recursively contracting the transformed sibling trees. In particular the grammar has the same number of parses of each word at each original type.

Now inline the initial \(D\) on the last two lines by the first two lines. This is bijective with rule origins retained, since the inlined node and its production are recorded by the new rule. The result is a finite grammar with every rule of the form \(A\to a X_1\cdots X_t\), \(t\ge0\), where all the \(X_i\) are types. In the next step \(A,B,C,D\) range over \emph{all} types of this intermediate grammar.

Use \(R_{A,B}\) for the nonempty left emission of a rightmost descent from \(A\) to a hole \(B\). Such a chain consists of steps \(A\to a\alpha C\) to the last child, each emitting the terminal \(a\) followed by a possibly empty list \(\alpha\) of complete intermediate-type subtrees. Their order in the chain from root to leaf is physical order. Use the following rules. \[
\begin{aligned}
 A &\to b &&(A\to b\text{ in the intermediate grammar}),\\
 A &\to R_{A,B} b &&(B\to b\text{ in the intermediate grammar}),\\
 R_{A,B}&\to a\alpha &&(A\to a\alpha B),\\
 R_{A,B}&\to a\alpha c\beta &&(A\to a\alpha C,\ C\to c\beta B),\\
 R_{A,B}&\to a\alpha R_{C,D} c\beta &&(A\to a\alpha C,\ D\to c\beta B).
\end{aligned}
\] On the last three lines the conditions refer to intermediate rules, and the letters \(a,c\) are terminals. The three cases have one step, two steps, and at least three steps. In the last case the strictly shorter intervening nonempty chain is represented by its own \(R\). This simultaneous peeling is what permits eliminating both sorts of unary return. A rightmost chain has a unique such decomposition, and contraction expands the exact intermediate tree after recursively recovering the side trees. Thus the transformation is bijective on finite derivations at every intermediate type.

Each \(R\) rule begins in a terminal and ends in a terminal or an intermediate type, \emph{never} in \(R\). First inline the initial \(R\) in the second line by the last three lines. Now every rule at an intermediate type begins and ends in a terminal. Next inline any final intermediate type of a rule at \(R\) by these just constructed rules. All inlinings are single-level with origins retained, again preserving the bijections. Every rule in the result is a singleton terminal or begins and ends with terminals at distinct positions. Intermediate terminal positions are harmless.

Replace letters in long rules by terminal types and binarize each long rule with its own private acyclic auxiliary chain. This gives a Chomsky grammar with the same wordwise parse counts. If desired, drop parallel syntactic copies, which can only decrease ambiguity. Trim. Every directed cycle of the dependency graph visits a type from the grammar before binarization. Every descent from such a type to the next such type traverses one occurrence of a nonterminal in a double Greibach rule. Its left and right arms each contain at least the boundary terminal on that side. Thus \emph{every nonempty return context emits a positive number of letters on both arms}. In particular there is a fixed bound on the number of steps in any unilateral chain, irrespective of the lengths of its complete sibling trees.

Any path-graph lift storing endpoints, trimming, pruning, or restriction to a subalphabet still projects each return to a return with the same two arm lengths.
\end{proof}

\section{A marked component in every reading graph}\label{app:B}

We prove Lemma~\ref{res:marked}. Fix a reading graph \(X\) and its grammar \(G_X\) as above, and take the two closed walks of equal positive length with different ultimate words based over the bouquet vertex. A \emph{pair} consists of two distinct words of the same positive length. A refinement of a pair is a pair of concatenations of its words. The pair of walks is read on the edge alphabet of \(X\). We assume that on every refinement there are arbitrarily long accepted words. There are no proper powers in \(L(G_0)\), hence none in \(L(G_X)\).

We will find a branching component of \(G_X\) containing a return whose projection is incomplete in \(G_0\). The proof has two parts. First, on a suitable refinement, a descent with bounded sibling lengths must be bounded in every accepted tree. The key issue is that the descent can occur anywhere in the tree. We prove the required statement for finite graphs reading the two arms of a descent, in Sections~\ref{sub:B-1}--\ref{sub:B-7}. Second, we find many copies of one branching rule and use repeated contexts to compare two occurrences of its cut. It is in the last step of that comparison that we use completions in \(G_0\).

For fixed rates of reading the two sides, the insertion argument draws on
the minimum-ideal construction in \cite{Density}, inspired by Sin'ya \cite{Sinya}.
Remark~6.3 of \cite{Density} formulates an extension to bounded lag as a conjecture.
Here the two arms may travel at different rates. We give the finite graph
construction and the insertion argument in full.

\subsection{Insertion along a path}\label{sub:B-1}

Over a fixed finite alphabet a two-tape graph is a finite directed graph with each edge reading one letter on one of the tapes L and R. A finite word \(W\) is displayed in its usual order. The path starts at two cuts of \(W\), moves the left cut to the right on L steps and the right cut to the left on R steps, and reads the letters crossed. The cuts may meet but may not cross. Arbitrary parts of \(W\) can lie outside the initial cuts and between the final cuts.

At a visited vertex insert a closed walk with L and R readings \(u,v\). This inserts \(u\) at the left cut and \(v^{\mathrm{rev}}\) at the right cut in the word, where \(\mathrm{rev}\) denotes reversal. Multiple insertions are allowed, including at newly visited vertices. A change within an added walk that preserves its control endpoints can be made when choosing that walk. In particular, the added letters are free subject to the graph. In a circular description the word after this insertion, starting at the left cut, is \[
                         u I v^{\mathrm{rev}} O ,
\] where \(I\) was the inside arc from the left cut to the right, and \(O\) the outside arc back to the left. Every rotation of a proper power is a proper power.

\begin{theorem}[Uniform insertion]\label{res:insertion}

Given a finite family of two-tape graphs and an initial pair, there are a refinement and a number \(M\) such that, on any nonempty concatenation of the refined pair, a path of length at least \(M\) in any of the graphs permits insertions giving a proper power.

\end{theorem}

The path need only occur on the display. We impose no initial or final control conditions. All the bounds in this theorem are fixed before the particular display and path are chosen.

The idea is to make long stretches of a single background block unavoidable on both tapes. Any long path through such stretches has a repeat when we retain the two phases in that block. When one tape makes more turns than the other, there is room to copy the old deviations from the background into the longer addition. Sections~\ref{sub:B-2}--\ref{sub:B-4} establish the required freedom to change the added blocks or else produce a square directly. Equal numbers of turns require a different argument. In Sections~\ref{sub:B-5}--\ref{sub:B-7} we arrange that either whole laps of the actual display can be inserted, or the number of turns has enough divisors to allow a periodic arrangement of all the old deviations.

\subsubsection{Reduction to bounded speed}\label{sub:B-1-1}

For each graph use the finite monoid of transition relations for L-only paths. For R-only paths use the relation on a reversed word with the opposite multiplication, so this too is a homomorphism on words in physical order. Take their product over the family. Among concatenations of a fixed sufficiently large number of initial words, two distinct words have equal image. Take the same positive power of both to make the common image idempotent. Indeed the powers of any element of a finite monoid are eventually periodic and an exponent in the periodic range divisible by the period suffices. This gives another pair, which we may call \(0,1\).

During a sufficiently long unilateral run on a display of this pair, two aligned word boundaries have the same control. The intervening reading places the diagonal pair of this control in the relevant idempotent relation. Every nonempty list of whole words of the pair induces that same relation. Insert a full lap of the display on that tape, starting at this boundary in the direction of reading. The result is a square. Thus in the remaining case one can impose a fixed upper bound on unilateral runs. Record the tape and length of the current run in the finite control and suppress overflow. For a constant \(C\) the counts \(x,y\) of L and R steps of \emph{every} path in the resulting graphs satisfy \[
                         x\le C(y+1),\qquad y\le C(x+1).
                         \tag{B.1}\label{eq:B1}
\] We call this a speed bound. Every nonempty closed walk then has both counts positive, by repetition.

\subsubsection{Passing to names}\label{sub:B-1-2}

For a fixed equal-length encoding \(c\) of the new names by old words, use \(c\) on L and reverse each codeword on R. On each tape keep the current name and offset, or an empty buffer at a boundary. When a step finds that tape's buffer empty, load a name, check its first letter and retain the pending suffix. Subsequent steps on that tape check and consume the suffix until the buffer is empty. Only loads read a new name. Group each load and zero or more following steps without loads into one edge. The number of consecutive steps without loads is bounded by the total buffer capacity. This gives finite two-tape graphs on the names. They satisfy \eqref{eq:B1} with a possibly larger constant by the bounded endpoint remainders. A sufficiently long path in an encoded display gives a long path on names, using the actual initial suffixes and dropping bounded incomplete portions.

On either tape, writing \(c\) for its encoding in reading direction, the initial and final pending suffixes \(z,z'\), raw reading \(v\) and list \(u\) of loaded names satisfy \[
                              z c(u)=v z'.
\] The cut on names is just after the pending suffix. For a closed insertion \(z'=z\), so inserting \(v\) at the raw cut has exactly the effect of inserting \(c(u)\) at the cut on names. One may also expand a whole modified path at once. By \eqref{eq:B1}, dropping boundedly many steps at each end of a long original path provides any fixed margins on both tapes. We do this whenever needed, in particular to ensure that the pending suffixes lie in the display and are disjoint. For multiple insertions keep the original expansions of the old grouped edges. Expand every inserted closed walk with matching buffers. Apply the displayed identity to the entire modified path on each tape. Both final pending suffixes lie in the unchanged raw middle. Thus even several insertions at the same name cut produce exactly the encoding of the modified display, in the indicated order. The construction can be iterated through a finite list of encodings. A nonerasing encoding carries every proper power to a proper power.

We are now working on the binary names with a finite family satisfying \eqref{eq:B1}. Call edges reading \(0\) pure, and call occurrences of \(1\) markers. A pure cycle is \emph{balanced} if its two counts are equal. Our first task is to change the names again so that all pure cycles are balanced. We will use the same geometric observation at this step and later in the proof.

\subsubsection{Unequal numbers of turns}\label{sub:B-1-3}

Let \(A,B\) be two blocks of one length. Consider a word of \(N\) such blocks, with \(N\) even, and a vertex of a path with its two cuts in long stretches of \(A\). Measure distances in blocks, allowing fractional endpoints. A phase of a cut on a repeated block is its position modulo the block length, in the direction of reading. Suppose an insertable closed walk follows \(A^\infty\) on L and \((A^{\mathrm{rev}})^\infty\) on R from these phases, making \(k\) and \(h\) full turns respectively, with \(k>h>0\). Here a turn means one block. Suppose \(k\mid N\) and all old \(B\) positions are congruent modulo \(k\).

Assume that in repeated copies of this walk, apart from at most \(F\) fixed residues of the L block indices modulo \(k\), we can change any desired L blocks \(A\) to \(B\), leaving all other letters and both counts unchanged. The changes may be required to stay a fixed distance from the ends of the addition. Under these hypotheses a square can be obtained whenever \[
                            k/\gcd(k,h)>2F .
                            \tag{B.2}\label{eq:B2}
\]

Indeed insert \(2t\) copies, for \(t\) large. Both added readings are integral numbers of \(A\) turns at their current phases, so the display still consists of whole blocks. The two old arcs in unwrapped coordinates from the L cut are \([-a,0]\) and \([2tk,2tk+b]\), with \(a+b=N\). Half the new length is \(D=N/2+t(k+h)\). The opposite copies of those arcs are \[
                   [D-a,D],\qquad [2tk-D,2tk-D+b].
\] These lie arbitrarily far inside the longer addition and are disjoint for large \(t\). Translating by \(D\) preserves the block grid. The old \(B\) positions in each unwrapped arc separately have one residue modulo \(k\), using \(k\mid N\) for the arc through the origin of the old word. Thus the desired opposite \(B\) positions in the L addition have at most two residues, of the forms \[
                           u+th,\qquad v-th\pmod k
\] with \(u,v\) independent of \(t\). Each excluded residue rules out at most one class of \(t\) modulo \(k/\gcd(k,h)\) for each expression. By \eqref{eq:B2} arbitrarily large \(t\) remain. Make precisely the required opposite copies of the old \(B\) blocks. The display is a square. Exchanging tapes and reversing the display proves the same assertion when R is longer, using the corresponding reversed blocks.

\subsection{A square using a faster pure cycle}\label{sub:B-2}

A pure portion of a path will be called usable if one of its vertices lies on a simple pure cycle. Inserting copies of that cycle adds any nonnegative multiple of its count vector. A sufficiently long pure portion is usable by repetition of a control, and both counts of the cycle are positive by \eqref{eq:B1}. The following construction applies when a cycle available in one such portion is faster on L, with counts \(\alpha>\beta>0\).

Fix \(J_0\) divisible by every positive individual count and every positive absolute count difference of a simple pure cycle. Take \(J=J_0^3\). These choices can be made for the family, including reversals of all edges and exchanges of the tapes. Fix also a bound \(s_*\) for a positive integer \(s\).

\subsubsection{A sufficient configuration}\label{sub:B-2-1}

Suppose that \(W\) has length divisible by \(J\) and its \(N\) markers all have one position \(c\) modulo \(J\), with positions numbered from zero. At the current cuts \(l,r\) let the arcs \(I,O\) contain respectively \(i,o>0\) markers. Require \(s\mid N\). The gaps between markers and the margins in both directions from both cuts to the nearest markers must be sufficiently large. We specify the dependence of this bound below.

For a closed walk at the current control require that its two total counts be multiples of \(J\), and that the numbers of letters already read on the respective tapes before each marker be \[
                       c-l\pmod J\ \text{on L},\qquad
                       r-1-c\pmod J\ \text{on R}.
                       \tag{B.3}\label{eq:B3}
\] Suppose two such walks \(C_1,G\) are available.

\begin{itemize}
\tightlist
\item
  \(C_1\) reads \(s\) markers on L and none on R, with \(1\le s\le s_*\). Every pure portion between its successive markers and both end portions are usable.
\item
  \(G\) reads \(k\) markers on L and \(M>0\) on R, both divisible by \(s\). Its first and last markers are L. Both end portions are usable. Between consecutive markers on either one tape, allowing intervening markers on the other tape, there is a usable pure portion.
\item
  A specified pure portion \(E\) in \(G\) visits a vertex of a simple pure cycle of counts \(\alpha>\beta>0\). It occurs after \(k_0\ge1\) L markers and before the first R marker. Assume \(o+k_0\equiv0\pmod s\).
\end{itemize}

We claim that a square can be obtained. The required bound on gaps and margins depends only on the family, \(J\) and \(s_*\). Indeed all existence conditions for these walks use only the graph, the control, \(c,l,r\) modulo \(J\), \(s\) and \(o\) modulo \(s\). For each realizable tuple fix one witnessing pair with the required portions and cycles. In the proof use those walks. Their lengths and all their counts are now uniformly bounded.

\subsubsection{Placing the specified cycle}\label{sub:B-2-2}

Use the walk \(C_1^a G C_1^b\), to be enlarged by inserting pure cycles. Its marker counts are \(K=(a+b)s+k\) on L and \(M\) on R. Seek L and R readings respectively \[
                             X I Y O X,\qquad Y^{\mathrm{rev}},
                             \tag{B.4}\label{eq:B4}
\] where \(X\) has \(f=(K-M-N)/2\) markers and \(Y\) has \(M\). This gives the circular word \((X I Y O)^2\). Choose \(a,b\) to satisfy \[
                        as+k_0=f+i+M ,
\] or equivalently \[
                     (a-b)s=k+M+N-2o-2k_0 .
\] The right side is divisible by \(s\). The first equality guarantees that \(f\) is integral. Increase \(a,b\) together until \(f\) is as large as needed.

Label every pure portion of the walk by its row, the number of L markers already read, and its column, the number of R markers already read. Let \(x_h\) be the total L zero count in row \(h\), and \(y_j\) the total R zero count in column \(j\). In \eqref{eq:B4} the zero runs of \(Y\) correspond to the internal rows \[
                      r_0-j,\qquad 0\le j\le M,\qquad
                      r_0=f+i+M=as+k_0 .
\] The requirements on these rows are \[
                           x_{r_0-j}=y_j+e_j,
                           \tag{B.5}\label{eq:B5}
\] where \(e_0\) is the leading zero run of \(O\), \(e_M\) the trailing zero run of \(I\), and the other \(e_j\) vanish. These two additions account for the joins to \(Y\). All other rows are external. The portion \(E\) is in row \(r_0\), column 0. Every earlier row lies entirely in column 0. Each row and each column has a usable pure portion by the hypotheses on the walks.

Choose \(X\) of length divisible by \(J\) with its \(f\) markers at positions \(c-l\) modulo \(J\) and with arbitrarily large gaps and margins. This prescribes large totals in the external rows, by the assumed gaps and margins of \(I,O\). Initially every discrepancy of a row requirement is divisible by \(J\). To see this, temporarily use a nominal \(Y\) of length divisible by \(J\) with its \(M\) marker positions congruent to \(c-r\). The lengths of \(I,O\) are \(r-l,l-r\) modulo \(J\), respectively. Hence the markers in \eqref{eq:B4} have the residues \eqref{eq:B3} on each tape and the two total lengths are divisible by \(J\). All zero runs on each tape therefore agree modulo \(J\) with the corresponding initial counts, giving the assertion also for \eqref{eq:B5}.

The initial L total in every row is bounded uniformly, since each \(C_1\) contains an L marker. First pad a usable portion in each column \(j\ge1\) by a fixed large multiple of \(J\) copies of its cycle, to put \(y_j\) above all the initial L row totals. This costs a bounded amount on L since \(M\) is bounded. These additions preserve the residues and affect no row earlier than \(r_0\).

Fill each external row to its prescribed total using its usable cycle. The required increment \(D\) is nonnegative for large enough gaps and margins, and is divisible by \(J_0^3\). With cycle counts \(\alpha',\beta'\) add \(D/\alpha'\) copies. This changes one column by a multiple of \(J_0^2\), since \(\alpha'\mid J_0\).

For \(j\ge1\) fill row \(r_0-j\) to the total in \eqref{eq:B5}. The required increments are nonnegative by the preliminary column additions, and are divisible by \(J_0^2\). The resulting R increases are multiples of \(J_0\) and all affect column 0. Only row \(r_0\) remains to be matched. The difference \[
                             y_0+e_0-x_{r_0}
\] is a multiple of \(J_0\). It is nonnegative since \(x_{r_0}\) has received at most the bounded preliminary additions and \(e_0\) is a sufficiently large old margin. Add this difference divided by \(\alpha-\beta\) copies of the specified cycle at \(E\). This changes only \(x_{r_0},y_0\) and makes \eqref{eq:B5} exact there. Taking for \(Y\) the reversal of the resulting R output now gives \eqref{eq:B4}. No final congruences on \(Y\) are required.

\subsubsection{Finding the configuration}\label{sub:B-2-3}

Let \(q\) bound the control counts of the family, put \(s_*=qJ^2\), and choose \(m\) with \[
                m-1>qJ^2,\qquad s\mid m\quad(1\le s\le qJ^2).
                \tag{B.6}\label{eq:B6}
\] Consider a cell with \(m\) markers and length divisible by \(J\). All its marker positions are congruent modulo \(J\), and all their spacings are sufficiently large. Suppose a closed walk on the two periodic streams of this cell, forward on L and reversed on R, makes a positive integer number of turns on each tape. It is available in a display of whole cells with the same marker residues and spacings. In particular, when needed, insert unmodified turns to exhibit any desired part of the periodic walk with ample margins on both sides, each cut at the appropriate cell phase.

Suppose a pure portion \(E\) visiting a cycle faster on L is immediately preceded by \(m\) consecutive L markers with no R marker interspersed or between the last of these markers and \(E\). Suppose the two cuts at \(E\) are between whole packets of \(m\) markers, so the two arcs have marker counts divisible by \(m\). We claim that the preceding construction applies, provided the gaps are large enough in terms of the graph family and \(J\).

Choose a cut near the middle in path time of each of the \(m-1\) pure gaps between these L markers. By \eqref{eq:B1} both tapes then have large margins in both directions. Record the control and the two counts modulo \(J\). Two of these records agree at a distance of at most \(qJ^2\) L markers. The path between them gives \(C_1\) with some \(1\le s\le qJ^2\) and usable end portions and intervening gaps. A whole period of the phase walk from the earlier cut gives \(G\). Its first and last markers are L, and its marker counts are positive multiples of \(m\). The residues follow from the aligned streams. Before \(E\) it has \(k_0\) L markers and no R marker, so its outer arc count there is \(o+k_0\), divisible by \(m\). Between any successive markers on one tape there is a long pure portion. When zero or one opposite marker intervenes, use the long spacing on the first tape. For at least two intervening markers, use the long spacing between two consecutive ones on the other tape. The cuts used for \(C_1,G\) have long pure portions on both sides. This verifies all the conditions. The required old gap bound was uniform over \(s\le s_*\), by the finite choice of witnesses above.

For \(m\) L markers immediately \emph{following} the specified portion, reverse the order of graph edges and reverse the circular word. The corresponding cuts enclose \(O^{\mathrm{rev}}\) with outside arc \(I^{\mathrm{rev}}\). Both marker counts at the specified portion were divisible by \(m\). For readings \(u',v'\) of a closed insertion in the reversed graph the new circular word is \[
             u' O^{\mathrm{rev}} (v')^{\mathrm{rev}} I^{\mathrm{rev}}.
\] Reversing and rotating gives \((u')^{\mathrm{rev}} I v' O\), the result of inserting the reversed walk at the corresponding cut in the original graph. This preserves squareness. For a cycle faster on R exchange tapes and reverse the displayed word. Thus either neighboring packet on the faster tape suffices.

\subsection{Changing separated packets}\label{sub:B-3}

Keep the choices of \(q,J\) and allow \(m\) satisfying \eqref{eq:B6} to be enlarged. A packet is a word starting and ending in a marker with exactly \(m\) markers. We will choose two packets \(P,Q\) of the same width \(w\). A passage of a packet consumes that packet on one active tape and zeros alone on the other. Its cost is the number of those other zeros. Specify a type by the graph, the control endpoints, the active tape, the direction of reading the packet and the cost residue modulo \(J\). The number \(d\) of types is independent of \(m\). For each type record the minimum and maximum possible cost, or emptiness.

Choose even \(m\) satisfying \eqref{eq:B6} with \(m-1>2d+1\). The packets \(P,Q\) can be chosen \emph{distinct with identical records}, and with their marker spacings arbitrarily large multiples of \(J\). Indeed choose the \(m-1\) spacings independently among \(Jh\) with \(T\le h<2T\) integral. There are \(T^{m-1}\) packets. The width \(w\) is \(O(T)\) for fixed \(m,J\), and every cost is at most \(C(w+1)\) by \eqref{eq:B1}. The number of choices for the width and the entire list of records is \(O(T^{2d+1})\). Take \(T\) sufficiently large. Require also the spacings needed in Section~\ref{sub:B-2}. The packets are fixed from now until the end of Section~\ref{sub:B-4}.

\subsubsection{Rounding the costs}\label{sub:B-3-1}

Consider a list of passages of \(P\) of a single type, with costs \(c_i\) and recorded extrema \(a,b\). If \(a=b\) each cost is available on either packet. Otherwise write \(D=b-a\). We can keep fewer than \(D\) exceptional costs unchanged and assign to every other passage its minimum or maximum, with total cost unchanged, each change divisible by \(J\), and the change of every prefix sum at most \(D\) in absolute value.

Indeed while at least \(D\) indices remain, take \(D\) of them in order. Two of the \(D+1\) partial sums of the increments \(c_i-a\) agree modulo \(D\). Remove that nonempty intervening set of indices. The indices left at the end are the exceptions. On the union of all removed sets, in original order, the total increment is divisible by \(D\). Whenever the cumulative increment there is \(S'\), assign a total of \(\lfloor S'/D\rfloor\) maxima so far, the remaining assignments being minima. This number of maxima increases by zero or one at each step. The prefix errors are in \((-D,0]\) and the final error is zero. The common cost residue gives the stated divisibility.

Consider now a list of passages of \(P\) alternating between the tapes, with a pure path between consecutive passages. Assume each intervening path has length at least \(H(w+1)\) and that every simple pure cycle at any vertex along it is balanced. Take \(H\) sufficiently large in terms of the family and \(J\). We show that outside at most \(d C(w+1)\) exceptional L passages, \emph{any subset} of the L packets can be changed to \(Q\), keeping the R reading, all letters outside the chosen packets, the two total counts and the control endpoints unchanged.

Round the L costs separately for each type. The number of exceptions has the claimed bound. For each other passage its new cost is available on either packet, independently. Use the original passages at exceptions and on R. At each location between passages let \(D'\) be the cumulative change in the costs of L passages so far. This is a multiple of \(J\), bounded in magnitude by \(d C(w+1)\) and zero at both ends. At an L passage use displacement \((0,D')\) in cumulative counts immediately before and after the passage, with the respective value of \(D'\). At an R passage use \((-D',0)\) both before and after. Thus a connector from L to R requires a count change \((-D',-D')\), and one from R to L requires \((D',D')\).

These changes are possible. Each disjoint block of \(q\) steps of a connector contains a simple cycle of positive equal counts at most \(q\). Some one count occurs at least \(\lfloor H(w+1)/q\rfloor/q\) times, and it divides \(J\). For large enough \(H\) we can repeat or delete enough of these disjoint cycles to make the requested change and still have a nonempty connector. The active passage positions on each tape have been preserved, all intervening outputs are zeros, and the total displacements at the ends vanish. This proves the simultaneous replacement assertion. For a cyclic list one may choose a starting passage, treat the resulting linear list and keep its closing connector unchanged.

\subsection{Choosing a code with balanced pure cycles}\label{sub:B-4}

Place the two packets in cells \[
                  A=0^a P 0^{S-w-a},\qquad
                  B=0^a Q 0^{S-w-a},
\] where \(S\) is a sufficiently large multiple of \(J\) and \(a=\lfloor S/2\rfloor\). We first give bounds independent of \(S\). A phase graph on \(A\) records the control and the two cut positions modulo \(S\) on the forward and reversed periodic \(A\) streams. Each closed walk of positive length has two positive integer windings, the respective numbers of full cell turns. Call a phase vertex forbidden if its strongly connected component has a closed walk with unequal windings. Such a component has a simple cycle with unequal windings by cycle deletion.

Consider a simple phase cycle of windings \(k>h\), after interchanging tapes if needed. Work on its periodic repetition. When the cycle is available with the two cuts in long \(A\) stretches of an actual word of whole cells, unmodified copies can always be inserted to make the portions under consideration internal. Such insertions preserve the cell grid, since each tape makes whole turns at its cut phase. All marker positions remain congruent modulo \(J\).

\subsubsection{Separated visits on a simple cycle}\label{sub:B-4-1}

A visit to a packet on one tape is the interval in path time from the first through the last marker of that packet. By \eqref{eq:B1} it has at most \(C_1 w\) steps for a fixed constant \(C_1\). Call the visit close if a visit on the other tape meets it or if fewer than \(H(w+1)\) steps lie strictly between them. Increase \(H\) from Section~\ref{sub:B-3} as necessary. There are at most \(C_2(w+1)\) close visits per traversal with \(C_2\) independent of \(S\). At the first marker of a close visit its tape phase is fixed. The other phase is within \((2C_1+H+2)(w+1)\) positions of an opposite packet boundary. Simplicity forbids repetition of the control and phase pair.

Consider two successive nonclose visits with no intervening visit of either kind. The connector strictly between them is pure and has at least \(H(w+1)\) steps, by separation on opposite tapes and by \(S-w\) spacing on the same tape.

If both visits are on L, the connector reads \(S-w\) on L. On R it lies within one gap of length \(S-w\) between packets. On either side of the connector, this R gap includes margins of at least \(H(w+1)/(C+1)-1\) R letters, by noncloseness and \eqref{eq:B1}. For \(H\) large, the L excess on the connector exceeds \(q\). Deleting simple cycles leaves a simple path of fewer than \(q\) steps. Consequently some visited vertex lies on a simple pure cycle faster on L. Apply Section~\ref{sub:B-2} to the adjacent packet of \(m\) L markers. Its markers are consecutive in the order of marker visits since it is nonclose. Throughout the connector the cuts are between whole packets, so the marker counts of both arcs are multiples of \(m\). Thus a square can be obtained. The same reasoning applies to two successive R visits.

For consecutive nonclose visits on opposite tapes, if any simple pure cycle based at a visited connector vertex is unbalanced, apply Section~\ref{sub:B-2} to the neighboring packet on its faster tape, using the reversal there if necessary. Thus unless we already have a square, the runs of nonclose visits alternate and every simple pure cycle at their intervening vertices is balanced.

Cut the circular list of visits at close visits. In each remaining run apply Section~\ref{sub:B-3} to the L passages. When all visits are nonclose we can start with any one and use a whole traversal. The close visits themselves and the exceptions of all runs together give at most \[
                               F=C_3(w+1)^2
                               \tag{B.7}\label{eq:B7}
\] exceptions per traversal, for a common positive integral \(C_3\) independent of \(S\). The choices of exceptional visits can be repeated periodically. In the L insertion these correspond to at most \(F\) residues of cell indices modulo \(k\). Any desired packets outside them can be changed from \(P\) to \(Q\). For finite insertions, request changes sufficiently far inside so that all required runs are available in their entirety. Thus the replacement hypothesis of Section~\ref{sub:B-1} holds with this \(F\).

\subsubsection{Two winding ranges}\label{sub:B-4-2}

Choose \(S\) sufficiently large after the bound \eqref{eq:B7}. Let \(L_0\) be a common multiple of the positive individual windings of all simple cycles in the phase graphs for this \(S\). Suppose the displayed word consists of an even number of cells divisible by \(L_0\) and has all its \(B\) cells at indices congruent modulo \(L_0\). Suppose the cuts at the phase vertex are in sufficiently long \(A\) stretches. If \(k/\gcd(k,h)>2F\), the unequal-turn argument in Section~\ref{sub:B-1} applies.

Otherwise \(k-h\ge k/(2F)\). In this case we give a direct use of Section~\ref{sub:B-2}. Group visits whose time intervals intersect, with the grouping taken on the repeated cycle. A group contains at most two visits since no single visit of duration at most \(C_1 w\) can span a same-tape separation of \(S-w\). There are at most \(k+h\le2k\) groups per turn. Their combined durations are at most \(2k C_1 w\). The total L excess on a turn is \((k-h)S\), so one intervening pure gap has L excess at least \[
                            S/(4F)-C_1 w .
\] For large \(S\) this gives a visited vertex on a simple pure cycle faster on L. Both neighboring groups cannot contain an R packet. Otherwise the R length of the gap is at least \(S-w-4C_1 w\), allowing losses to the two groups, and its L length is at most \(S\). This contradicts the lower bound on the excess, for sufficiently large \(S\). Hence at least one neighboring group consists of an L packet alone. Its \(m\) markers have no R marker interspersed. The two phases in the pure gap are between whole packets. Section~\ref{sub:B-2} now gives a square. This also treats \(h>k\) by the exchange of tapes. The packet records allowed either direction of reading.

\subsubsection{All forbidden vertices}\label{sub:B-4-3}

From any forbidden vertex choose a detour to a vertex of a simple cycle of unequal windings and back in its component. Repeat the detour \(2L_0\) times if necessary. This adds a number of whole \(A\) cells on each tape divisible by \(2L_0\), preserving the divisibilities and the congruence of the \(B\) indices. We can now use the simple cycle at a visited vertex of the detour. If already at the cycle, no detour is needed. The required old margins can be fixed uniformly after \(S\) since there are finitely many vertices and chosen walks. In particular they suffice to have full packets on both arcs when using Section~\ref{sub:B-2}. All changes there and in Section~\ref{sub:B-3} are made by new insertions or inside newly inserted walks.

Choose an even multiple \(L\) of \(L_0\) so large that \(L/2-2\) cells exceed those margins. Use the encoding \[
                  0\longmapsto A^L,\qquad
                  1\longmapsto A^{L/2} B A^{L/2-1}.
                  \tag{B.8}\label{eq:B8}
\] Every concatenation has the required length and \(B\) index properties. In the buffered graph of Section~\ref{sub:B-1}, before grouping the steps, delete any vertex for which both buffers are empty or from the name \(0\) (independently on the two tapes) and the underlying control and cell phases are forbidden. At a boundary, even a neighboring name \(1\) supplies a long \(A\) margin. Thus a visit to a deleted vertex on an actual interior path already permits the square. We can discard a bounded beginning and end of the path to secure the margins at the ends of the displayed interval.

On a positive closed walk loading only zeros, both tapes advance on repetition, so all its buffers are empty or from name \(0\). Its raw walk is on the periodic \(A\) streams. The raw windings equal the respective name counts times \(L\), since the buffers return unchanged. Unequal counts would give a forbidden vertex, which has been deleted. Group the loads as in Section~\ref{sub:B-1}. We have obtained a family of finite binary two-tape graphs with a speed bound, all of whose pure cycles are balanced. Unless the desired power is already obtainable, all sufficiently long old paths give long paths in these graphs, and all further insertions on names lift as in Section~\ref{sub:B-1}.

\subsection{A finite graph for bounded offsets}\label{sub:B-5}

Work now with the balanced family just obtained. Reuse \(q,C\) for bounds on its control counts and speed. Put \(\tau=q!\). The discrepancy of a path is its R count minus its L count. Every pure path has absolute discrepancy at most \(q\), by deleting balanced cycles. Fix \(B_0\) so large that any pure path of length at least \(B_0\) can change its counts by either \((\tau,\tau)\) or \((-\tau,-\tau)\), retaining its control endpoints. As in Section~\ref{sub:B-3}, disjoint blocks of \(q\) steps contain enough disjoint cycles of one common count dividing \(\tau\).

A slot of name \(a\in\{0,1\}\) has length \(S\), a large multiple of \(2\tau\) to be chosen later. Its only marker lies at zero-based coordinate \(S/2+a\tau\). Read backwards, a slot of name \(b\) has its marker at \(S/2-1-b\tau\). On a repeated walk on slot streams, a marker is close if another marker step lies within \(3B_0+3\) steps of it. For large \(S\) this other marker must be on the opposite tape. At a nonclose marker it is possible to change the slot name, keeping all other letters unchanged and preserving endpoints and counts. Change the preceding \(B_0\) pure steps by \((\tau,\tau)\) and the following \(B_0\) pure steps by \((-\tau,-\tau)\), or vice versa. This shifts the active marker by the required amount and leaves only zeros on the passive tape. Such changes at any number of nonclose markers have disjoint intervals of application. As before, use them inside added walks away from the ends.

\subsubsection{Sections and displacements}\label{sub:B-5-1}

Cut a path into sections at L slot boundaries, each complete section consuming \(S\) on L. A section may include R steps at either boundary. Each such section and every prefix of it has absolute discrepancy bounded by an integer \(A\) independent of \(S\). Indeed the R count is at most \(C(S+1)\), so there are boundedly many markers. Use the pure discrepancy bound between them.

Index slots in the two reading directions. For a fixed integer \(k_0\), take a section starting with L cut \(iS\) and R cut \((i+k_0)S+d\). Write the next R cut \((i+1+k_0)S+d'\), so \(|d'-d|\le A\). In the range \(|d|,|d'|\le S/4\) this section reads just the markers of slots \(i\) on L and \(i+k_0\) on R. For their names \(a,b\), existence of a section between controls \(u,v\) is exactly the test that the graph can read the two strings \[
 \begin{array}{l}
      0^{S/2+a\tau}\,1\,0^{S/2-1-a\tau},\\
      0^{S/2-1-b\tau-d}\,1\,0^{S/2+b\tau+d'} .
 \end{array}
 \tag{B.9}\label{eq:B9}
\] The second formula allows initial or terminal partial slots with displacements of either sign. At adjacent cuts these partial pieces are zeros.

There is a single graph \(\mathcal T\) on the states \((u,d)\) for \(d\in\mathbb Z\), with labels \((a,b)\), giving this test for all sufficiently large \(S\) in the stated range. To see this, fix \(d,d'\) and increase \(S\) through multiples of \(2\tau\). Before the first marker and after the last marker in \eqref{eq:B9} there are pure portions of length at least \(S/4-2\tau-2\) in path time. Changing both counts of each of these portions by \(\tau\) gives precisely \eqref{eq:B9} for \(S+2\tau\). The opposite changes give the converse. Thus the test stabilizes, uniformly once \(|d|,|d'|\le S/4\) and \(S\) exceeds a fixed bound. Use the stabilized test for \(\mathcal T\). Its jumps have size at most \(A\).

Choose a fixed \(D_0\) so large that when \(|d|>D_0\) the test is independent of the two names. Also require the test unchanged on translating \(d,d'\) together by \(\tau\) whenever \(d,d+\tau\) lie in the same tail outside this band. Indeed take \(S\) arbitrarily large for fixed \(d,d'\). The gap in path time between the two marker steps is at least \(|d|-2\tau-q-3\) by the discrepancy bound on the initial pure portion. For large \(|d|\) the two markers can therefore be shifted independently by \(\tau\) in either direction. Translation of the two displacements by \(\tau\) just shifts the R marker coordinate by \(-\tau\).

Call a state with \(|d|\le D_0\) visible. Enlarge \(D_0\) so that a section containing a close L marker starts at a visible state for some alignment \(k_0\). At the marker, the difference of the two cut coordinates is within \(3B_0+2\tau+5\) of a multiple of \(S\). At the section start this difference changes by at most \(A\). This argument applies also if the close R marker is just outside the section.

\subsubsection{Replacing excursions by a finite graph}\label{sub:B-5-2}

There is a fixed finite graph \(\mathcal A\) on paired names with the same paths between visible states, in the following sense. Between prescribed visible endpoints the same paired name strings are possible in \(\mathcal T\) and \(\mathcal A\). For an \(\mathcal A\) path between visible endpoints visiting visible vertices at gaps at most \(M\), a lift to \(\mathcal T\) can be chosen within \(|d|\le D_0+A M\).

For the construction, fix visible endpoints and the first paired name. Consider paths of positive length between them with no intermediate visible vertex. After the first step all their paired labels are unrestricted. The possible lengths form a unary regular language. First, a pushdown automaton reading one unary letter per step can keep the absolute displacement on a stack, and its sign and residue modulo \(\tau\) in finite control. The bounded band can be tested by temporarily removing and restoring a bounded number of symbols. Outside a fixed band the periodic rules suffice. The jumps are bounded, and intermediate visits to the visible band are forbidden.

For completeness, this unary language is context-free by the elementary stack construction. Use a bottom symbol and arrange acceptance by empty stack after the required final test. For each pair of controls and stack symbol use a variable for readings that remove this top symbol between the two controls without reaching below it. A transition replacing the symbol by a finite string of stack symbols gives productions with the read letter or empty word, followed by variables removing those symbols in order, with all possible intermediate controls. Decomposing at the successive removals gives the converse. In a unary context-free grammar there is a constant \(p\) such that each sufficiently large accepted length \(m\) also admits lengths \(m+jr\) for all \(j\ge0\), for some \(1\le r\le p\). Take a tree of fewest nodes for the given word and repeat a variable near the bottom of a longest branch. The upper occurrence has bounded height and hence bounded yield, since one needs only one more variable occurrence than there are variables. The intervening context has positive length, since deleting a zero-length one would decrease the node count. Repeat it to get the assertion. Thus every sufficiently large accepted length remains accepted on adding \(p!\), giving eventual periodicity in each residue and hence regularity.

Use a private finite automaton for each of these length tests, requiring the specified pair on the first step and allowing any pairs thereafter. Include a separate final transition into the intended visible endpoint for every accepting step. Join these automata only at visible vertices. This gives \(\mathcal A\). Each excursion of length at most \(M\) lifts separately and stays in the asserted range by the jump bound. In particular if \(S>4(D_0+A M)\) all these lifts are genuine sections by \eqref{eq:B9}.

\subsubsection{Forcing visible visits}\label{sub:B-5-3}

In each \(\mathcal A\) consider each strongly connected component \(\mathcal B\) containing a visible vertex and a cycle. Use the finite monoid of transition relations for paired names on the subgraph \(\mathcal B\). We find a nonempty paired word \(u_{\mathcal B}\) whose relation belongs to the minimum two-sided ideal and for which \emph{every pair in its relation} can be connected along that word by a path visiting a visible vertex.

Here are the finite monoid details. A nonempty ideal minimal by inclusion is contained in every nonempty ideal, by taking products of the two ideals. Choose a nonempty word \(z\) giving an idempotent \(e\) in this ideal, using a positive power of a nonempty representative. If necessary first multiply a representative by a letter. For a finite monoid \(\mathcal M\) the corner \(e\mathcal M e\) is a group with identity \(e\). For each \(a\) in the corner, minimality gives \(e=xay\) and hence \(e=(exe)a(eye)\). Each factor of the identity in a finite monoid is invertible, since a one-sided inverse gives a bijective multiplication map.

If \(e\) is the empty relation take \(u_{\mathcal B}=z\). Otherwise every pair in \(e\) factors in \(e\) through a state \(v\) with \((v,v)\in e\). Indeed \(e=e^r\) for arbitrarily large \(r\) and an internal state repeats along a corresponding path of relations. For each such \(v\) take a path in \(\mathcal B\) from \(v\) through a visible vertex and back, with label \(a_v\). Some positive power \((z a_v z)^{j_v}\) has relation \(e\) by the corner group property. Take \(u_{\mathcal B}\) to be \(z\), all these powers in any order, then \(z\). Its relation is \(e\). For a pair factoring through \(v\), use \(z\) to reach \(v\), return to \(v\) across each power, and use the path through the visible vertex in the power for \(v\). The final \(z\) reaches the desired endpoint.

Choose distinct binary strings \(X_0,X_1\) of a common length \(n\) in slot names so that \emph{every} window of \(\lfloor n/4\rfloor\) paired names on a forward and a reverse stream of concatenations of these strings contains all the finitely many \(u_{\mathcal B}\). Both streams may start at arbitrary positions and use arbitrary concatenations. The choice is made before the slot width \(S\) is fixed.

To verify existence take independent fair bits for the two strings. A window uses at most two block identities per tape and two phases modulo \(n\), so there are \(O(n^2)\) cases. For a fixed test word of length \(s\) take disjoint candidate intervals of length \(s\) in the window. Within one interval a coincidence of random coordinates can only be between the two tapes, and for fixed offsets in the test word requires \[
                              2s t\equiv c\pmod n
\] for the candidate index \(t\), with \(c\) fixed by the phases and offsets. Hence only boundedly many candidates have any internal coincidence. Each remaining candidate shares coordinates with boundedly many others since the window length on a single tape is less than \(n\). Successively selecting a candidate and discarding all those that intersect it gives a linear number of independent trials, each with probability \(2^{-2s}\) of realizing the test word. Exponential decay of failure, the union bound, and \(\Pr(X_0=X_1)=2^{-n}\) prove existence for all sufficiently large \(n\).

\subsubsection{Returning along whole laps}\label{sub:B-5-4}

Write \(X,Y\) in Sections~\ref{sub:B-5}--\ref{sub:B-7} for the binary blocks of length \(nS\) obtained by filling the slots of \(X_0,X_1\), respectively. Suppose that in a display of these blocks the two cuts are deep in stretches of \(X\), with the L cut at a slot boundary. Consider a closed path on the forward and reverse repeated \(X\) streams from the current phases. Assume it reads the same positive number \(h\) of \(X\) turns on both tapes, starts with visible displacement, and throughout its sections has displacement bounded by \(S/4\) in absolute value for the \emph{same} alignment \(k_0\). Suppose also \(S>4(D_0+A n)\).

The path of sections in \(\mathcal T\) starts and ends at the same visible state. It yields a closed path in \(\mathcal A\) at that state, in a component \(\mathcal B\) as above. Its paired name word \(c\) has length \(nh\) and contains \(u_{\mathcal B}\). Its transition relation on \(\mathcal B\) therefore belongs to the minimum ideal and is nonempty. A power \(c^j\) induces an idempotent \(e'\) in the ideal containing the visible state diagonally.

Now follow one full lap of the actual display on both tapes in slot names, starting from the indicated positions. On R the first slot named is the one whose marker is next read, as in \eqref{eq:B9}. Require at least \(2hj\) blocks overall and at least \(hj+2\) whole \(X\) blocks on either side of each cut. Then the paired word of this lap has disjoint prefix and suffix \(c^j\) since \(c\) restores both \(X\) phases. Thus its relation belongs to \(e'\mathcal M e'\) and some positive number of such laps has relation \(e'\). There is a path in \(\mathcal B\) on these laps from the visible state to itself.

Partition the paired word of this last path into consecutive windows of length \(\lfloor n/4\rfloor\), possibly with a shorter remainder. In each full window reroute one occurrence of \(u_{\mathcal B}\) to visit a visible vertex, preserving endpoints. The gaps between visible visits are now at most \(n\) including the outer endpoints. By the construction of \(\mathcal A\) this path lifts to actual sections of \eqref{eq:B9}. The initial and final displacements agree. In particular over \(m\) sections the R lengths sum to \(\sum_{i=0}^{m-1}(S+d_{i+1}-d_i)=mS\). The R intervals are consecutive in the specified slot stream, beginning and ending at the original phase even for a negative initial displacement. Hence the readings in letters on both tapes really are whole laps of the display. Inserting the resulting closed walk gives a proper power, since inserting a full lap at its own phase on each tape preserves the periodic text.

The required depth here is finite whenever a bound on \(h\) is fixed. The exponent \(j\) can be bounded by the sizes of fixed finite monoids. We shall use this argument only for bounded \(h\).

\subsection{Choosing the slot width}\label{sub:B-6}

We next choose \(S\) to handle returns of unbounded winding. Keep the slot-name strings of length \(n\) from Section~\ref{sub:B-5} fixed as \(S\) varies.

\subsubsection{The section graph}\label{sub:B-6-1}

For each graph and slot width consider the phase graph \(\Gamma_S\) on section boundaries, with vertices \[
               (u,i,j,d),\qquad 0\le i,j<n,\quad 0\le d<S .
\] Here \(u\) is the control and the cuts have phases \(iS\) and \(jS+d\) modulo \(nS\) on the forward and reversed \(X\) streams, respectively. Each edge represents an available section with counts \(S,S+\delta\) for \(|\delta|\le A\). It advances \(i\) by one modulo \(n\) and advances the right phase by \(S+\delta\) modulo \(nS\). An edge requires existence of such a reading between the indicated controls. For any nonempty closed walk let its two positive windings be \(k,h\) in turns of \(X\). Its \(nk\) section edges have increments adding to \(nS(h-k)\), so \[
                             |h-k|\le A k/S .
                             \tag{B.10}\label{eq:B10}
\] Take \(A\ge1\). A vertex is visible when \(d\le D_0\) or \(d\ge S-D_0\), allowing the two choices of nearest alignment. There are at most \(q n^2(2D_0+1)\) visible vertices, independently of \(S\).

We use closed walks visiting each visible vertex at most once per traversal, counting the initial vertex only once. Invisible vertices may repeat. On the periodic realization a close L marker belongs to a section with a visible starting vertex by Section~\ref{sub:B-5}. Each section contains just one L marker. For large \(S\) the same-tape separation exceeds \(2(3B_0+3)\), so the close L and R markers pair bijectively even across consecutive traversals. Thus \(F=2q n^2(2D_0+1)\) bounds the total number of close marker steps per traversal.

\subsubsection{Enlarging the width of a section}\label{sub:B-6-2}

Write \[
              S=2T,\qquad d=bT+x,\qquad b\in\{0,1\},\quad 0\le x<T .
\] Use row \((u,i,j,b)\) and column \(x\). An edge of increment \(\delta\) changes the column by \(\delta\) modulo \(T\). All widths \(T\) are sufficiently large multiples of \(\tau\).

There is a fixed \(W>A+D_0+1\) with the following property. Increase \(x\) and \(T-x\) independently by nonnegative multiples of \(\tau\), leaving a coordinate unchanged if its old value is at most \(W\). This gives a column at a new width. Every edge from the old row and column remains available there, with the same target row and increment.

To prove this fix one realization. The L marker has coordinate \(T+a_i\tau\). The candidate R marker coordinates are \[
                 T-1-b_j\tau-d,\qquad 3T-1-b_{j+1}\tau-d ,
\] where \(b_j,b_{j+1}\) are the names on the reversed stream. Retain those in \([0,2T+\delta)\). For large \(T\) no other R markers are possible. Retain the order of the marker steps and their transitions, the endpoint controls on every pure piece and the discrepancy of each piece in \([-q,q]\).

The L count just before an R marker is its coordinate minus the accumulated discrepancy. Taking differences of these counts and the L marker coordinate, accounting for the marker steps, gives the pure L lengths in the form \[
             \lambda T+\mu x+\nu
              =\lambda(T-x)+(\lambda+\mu)x+\nu,\qquad
               \lambda\in\mathbb Z,\quad \mu\in\{-1,0,1\}.
\] The coefficients are from fixed finite sets. The tests for inclusion of the R markers and the comparisons of \(x+\delta\) with \(0,T\) determining the target row have this same form. The two integer coefficients of the growing coordinates cannot have opposite signs. Choose \(W>B_0+\max|\nu|+1\) as well. Every expression that changes already had absolute value greater than \(B_0\) and moves farther from zero. Thus all tests persist. Any pure L length that changes grows by a multiple of \(\tau\) from a value exceeding \(B_0\). Repeatedly add \((\tau,\tau)\) as in Section~\ref{sub:B-5}. This preserves all discrepancies and realizes the new edge.

\subsubsection{Enlarging closed walks}\label{sub:B-6-3}

Each visible vertex is specified by a member of our finite family, a row and a fixed distance from one end. For all large \(T\) this gives the same finite list. Let \(m\) be the largest number of cyclic visible specifications occurring for arbitrarily large \(T\), counting over the whole family. Beyond some threshold no width has more than \(m\). Choose \(T_0\) past that threshold with exactly \(m\), sufficiently large also for the crossing argument below. Take a simple cycle through each of these vertices.

Cut the chosen cycles at every visit to the bands \(x\le W\) and \(T_0-x\le W\). Increase \(T_0\) by \(E\), a nonnegative multiple of \(\tau\), keeping the first band fixed and translating the second by \(E\). Direct edges between band vertices still work, including edges wrapping from one band to the other. An excursion through the interior returning to its own band can move as a whole with that band.

Consider a crossing through the interior from the first band to the second. Its first and last interior columns are within \(A\) of the respective bands. In the interior each ordinary column change has absolute value at most \(A\). Hence for large \(T_0\) there are more strict record highs than pairs of a row and a residue modulo \(\tau\). Choose two with the same such pair, of column difference \(D>0\). If \(E=rD\), keep the walk through the second record, add \(r\) copies of the intervening segment translated by \(D,2D,\ldots,rD\), and translate the suffix by \(E\). The repeated row ensures the joins. Every translated interior point has moved by a multiple of \(\tau\) between \(0\) and \(E\), so the edge assertion applies. For an opposite crossing use record lows with difference \(-D\). Translate the prefix through the second record by \(E\), the extra copies by \(E-D,E-2D,\ldots,0\), and keep the suffix fixed.

Take a common positive multiple \(P\) of \(\tau\) and all the crossing differences \(D\), and put \(E=tP\). On \[
                       T=T_0+tP,\qquad t=0,1,\ldots ,
                       \tag{B.11}\label{eq:B11}
\] all these walks preserve their exact band visits. No further visible specification can become cyclic, by the choice of \(m\). Each selected walk has an affine number of sections in \(t\), always divisible by \(n\) since the L slot index returns. Its L winding is therefore \(at+c\) for integers \(a\ge0,c>0\).

\subsubsection{Simultaneous divisibility}\label{sub:B-6-4}

For each of the affine functions in this list with \(a>0\), assign more than \(2F\) distinct odd primes, none dividing \(a\), and take disjoint sets for different functions. Require \(at+c\equiv0\) modulo every prime assigned to that function. By the Chinese remainder theorem there are arbitrarily large such \(t\). Choose one large enough for all the earlier size bounds, fixing \(S=2T\).

For the choices with \(a=0\), \eqref{eq:B10} forces \(k=h\). With the alignment at the visible starting vertex held fixed, the displacement stays bounded by \(D_0+A n k<S/4\) throughout the walk for large \(t\). The whole-lap argument of Section~\ref{sub:B-5} is available. With \(a>0\) and \(k=h\), the common winding has more than \(2F\) distinct odd prime factors. With \(a>0\) and \(k\ne h\), \eqref{eq:B10} gives \[
                        \frac{\max(k,h)}{\gcd(k,h)}\ \ge\ \frac{k}{|k-h|}\ \ge\ \frac{S}{A}>2F
                        \tag{B.12}\label{eq:B12}
\] for our large choice. These conclusions are simultaneous over all the specifications.

\subsection{Inserting powers in arbitrary displays}\label{sub:B-7}

Take \(L_0\) divisible by 6 and by all the individual windings of both the simple cycles and the finitely many selected closed walks in the fixed section graphs. Consider any display made of \(N\) blocks \(X,Y\) with \(L_0\mid N\), and all \(Y\) indices congruent modulo \(L_0\). At a path visit deep in \(X\) stretches on both tapes, a closed walk in the section graph through the actual phase and control can be inserted at this visit. Its integral windings add whole \(X\) blocks even at partial block cuts. A block in an inserted arm containing no close marker of the repeated realization can be changed to \(Y\) by the independent marker shifts in Section~\ref{sub:B-5}. Indeed only the slot names where \(X_0\) and \(X_1\) differ have to change. All requested changes will be far inside the added walk.

For a simple cycle or selected walk of unequal windings satisfying \eqref{eq:B12}, at most \(F\) residues in the longer arm are excluded by close marker positions. The unequal-turn argument in Section~\ref{sub:B-1} applies with \(X,Y\) in place of \(A,B\). If there are no close visits at all, that argument applies to every unequal winding using zero excluded residues.

\subsubsection{Equal winding}\label{sub:B-7-1}

Consider a simple cycle or selected walk of equal windings \(k=h\) having either no close marker visits or more than \(2F\) distinct odd prime factors of \(k\). Insert \(t'\) copies of this walk. The new block length is \(N'=N+2t'k\). All original \(Y\) positions are still in one residue \(\rho\) modulo \(k\), including on the circle since \(k\mid N'\). In the two added arms mark the residues modulo \(k\) of blocks with a close marker in the periodic repetition of the walk. There are at most \(2F\) marked residues in total. These absolute residues are independent of \(t'\) since the added lengths are multiples of \(k\) on both sides. This includes the R arm where the physical block indices run opposite to the order of reading.

Suppose first that the prime factor condition holds. For an odd prime \(p\mid k\) take \(t'\) with \(N/k+2t'\not\equiv0\bmod p\). Then \[
                        D=N'/p=(k/p)(N/k+2t')
\] has order \(p\) modulo \(k\). The translates of every old \(Y\) by \(jD\) for \(1\le j<p\) therefore use precisely \(\rho\) plus the nonzero elements of the subgroup of order \(p\) in \(\mathbb Z/k\mathbb Z\). These sets of residues for distinct primes are disjoint. Hence at most \(2F\) primes are excluded by the marked residues. Choose an available prime and then arbitrarily large \(t'\) satisfying its congruence condition. In the case of no close marker visits we can simply use \(p=3\) and take \(t'\) divisible by 3. Then \(D=N'/3\) is integral and no residue test is needed.

For large \(t'\) all the translated positions are deep in the additions. Relative to the new length and from the first cut, the two fixed old arcs have positions tending to \(0\) and \(1/2\) respectively. Their nonzero translates tend to \(j/p\) and \(1/2+j/p\) modulo one. These positions are disjoint from the old ones and from one another because \(p\) is odd. Put a \(Y\) block at each of the translated positions of the old \(Y\) blocks, making no other changes. The allowed independent shifts give a display invariant under translation by \(D\) blocks, hence a \(p\)th power.

\subsubsection{Finding an insertion point}\label{sub:B-7-2}

A sufficiently long subpath simultaneously in deep \(X\) portions contains a simple cycle in the section graph, along a sequence of complete sections. All constants here are fixed. The speed bound gives the needed number of sections and the phase graph is finite. If this simple cycle has no visible vertex it has no close markers on repetition by the bound on the displacement at a close L marker. Use the preceding constructions directly. If there is a visible vertex on the cycle, take that actual visit and use the \emph{selected closed walk} there from Section~\ref{sub:B-6}. The constant-winding case uses the whole-lap argument of Section~\ref{sub:B-5}. The other cases have just been covered.

Finally set \[
                     U'=X^L,\qquad V'=X^{L/2}Y X^{L/2-1}
\] for a sufficiently large even multiple \(L\) of \(L_0\). Every concatenation has the required length and index properties. For clarity, fix the needed depth and subpath length above before choosing \(L\). On each tape remove the \(Y\) blocks and neighborhoods of the fixed depth around them, allowing also fixed margins at the ends of the display and of the path. Along a path of \(T'\) steps, at most \(O(1+T'/(L|X|))\) such neighborhoods on either tape are met, since \(Y\) blocks are at least \(L\) blocks apart. Each neighborhood meets the path in a portion of bounded duration independent of \(L,T'\) by \eqref{eq:B1}. If no surviving run has the required fixed length, then \[
                         T'\le C'(1+T'/(L|X|))
\] for a constant independent of \(L,T'\). Take \(L\) sufficiently large and then \(T'\) sufficiently large to contradict this. This argument works also for a path occupying only a subinterval of a display.

Composing the pair \(U',V'\) with the preceding encodings proves Theorem~\ref{res:insertion}. The initial idempotent pair was distinct, all the encodings have constant positive length and distinct images of the two names, and all insertions lift by Section~\ref{sub:B-1}. \qed

\subsection{Large subtrees on refinements}\label{sub:B-8}

Return to the reading graph \(X\) and the grammar \(G_X\). All references to a display from now on use the given pair of closed walks or a refinement of it, with the actual edges as letters. A tree on a display means a derivation of an accepted word on it, with no choice of a preferred parse.

\subsubsection{Bounded siblings}\label{sub:B-8-1}

For any fixed \(b\), there is a refinement and a bound \(H\) such that on it every descent with all siblings of length at most \(b\) has total sibling length at most \(H\). Form a finite graph with the variables as controls. For each binary production and choice of continuing child use an edge for each word of length at most \(b\) in the other child's language. Read a left sibling on L and a right sibling in reverse on R. Subdivide into single letters using private intermediate controls. Each path between variables represents a genuine descent by the productions, choosing a witnessing tree for each sibling. This remains true after inserting closed walks at private controls, since the resulting full path still groups into complete production steps.

The uniform theorem applied to these graphs gives the required refinement and bound. Indeed any longer such descent in any accepted tree would allow insertions giving an accepted proper power. The rest of the tree stays in place, including the filling at the bottom of the descent. The conclusion persists on every further refinement.

Define the rank of a terminal production tree to be zero. At a binary node with child ranks \(i,j\) use \(\max(i,j)\) when \(i\ne j\) and \(i+1\) when \(i=j\). For each fixed \(r\) there is a refinement and a bound on the sizes of \emph{all subtrees of rank at most \(r\)} in accepted trees. This is immediate at rank zero. After bounding the sizes at rank at most \(r-1\), apply the bounded-sibling conclusion for that bound. In a subtree of rank at most \(r\) follow a child of larger rank, using either child in a tie. Each discarded sibling has rank at most \(r-1\). The total discarded length is bounded and only a single terminal remains.

Here is a second consequence. Fix \(T\ge2\) and apply the bounded-sibling conclusion with \(b=T-1\). In a subtree of length \(m\ge T\) keep the vertices of length at least \(T\). If the retained tree has \(j\) leaves, these are disjoint complete subtrees of lengths in \([T,2T)\). There are \(j-1\) vertices with two retained children and at most \(2j-1\) chains of vertices with one retained child, including any initial chain. Each chain discards at most \(H\) letters. Thus \[
                           m<2T j+(2j-1)H .
                           \tag{B.13}\label{eq:B13}
\]

\subsubsection{A fixed set of rules}\label{sub:B-8-2}

Call a complete subtree admissible at \((E,t)\) if at every node where \emph{both} children have length greater than \(t\), the production belongs to \(E\). This passes to subtrees and is preserved on raising \(t\). Choose a pair among refinements, a set of binary productions \(E\) and a threshold \(t\ge1\) with the following persistence property. On \emph{every} further refinement there are arbitrarily large admissible subtrees in accepted trees. The rest of the tree need not be admissible. Initially take all productions. Minimize \(|E|\) over all choices.

The set \(E\) is nonempty. Otherwise every admissible subtree has rank at most \(t\), by induction since at each split one child has length at most \(t\) and therefore rank strictly below \(t\). This contradicts persistence on the refinement given by the rank bound. Fix any rule in \(E\), say \[
                                R\longrightarrow B C .
\] For any \(s\ge t\), starting at any further refinement, we can refine again and choose \(M_s\) so that each admissible subtree of length at least \(M_s\) in an accepted tree contains the fixed rule with \emph{both} children of length greater than \(s\). Indeed, delete this rule from \(E\) and use threshold \(s\). By minimality the smaller choice fails persistence. Take the resulting refinement and a strict upper bound on lengths for the smaller choice. Any original admissible tree failing the required conclusion would be admissible for the smaller choice.

Consequently, on every refinement we can find arbitrarily large admissible occurrences rooted at \(R\) with both children arbitrarily large. Use the preceding paragraph for growing \(s\), apply persistence and take the indicated subtrees. Their accepted displays still belong to the refinement we started with.

First secure the bound at \(s=t\). Take \(T\ge\max(2,M_t)\) and refine again for the bound \(H\) in \eqref{eq:B13}. Fix this pair \(D_0\) and these constants. Every admissible subtree of length at least \(T\) in an accepted tree on any further refinement leads to an occurrence of \(R\). In particular, by taking both children at the fixed rule this large, we see that \(R,B,C\) belong to a single branching component \(\mathcal C\). In an admissible tree rooted at \(R\), \emph{every} descendant of length at least \(T\) is in \(\mathcal C\), since it is reached from \(R\) and leads back to \(R\).

Call the cut after the \(B\) child of the fixed rule its seam. Every admissible subtree of length \(m\ge T\) contains at least \(\eta m\) disjoint occurrences of that rule with parent size below \(2T\), where \(\eta=1/(2T+2H)\). Indeed each leaf subtree in \eqref{eq:B13} is admissible and contains the rule. On the same displays every descent shedding only siblings of length below \(T\) discards at most \(H\) letters. Finally, from any current refinement, admissible subtrees rooted at \(R\) of arbitrarily high rank are available. Use the rank bound on a further refinement and then the arbitrarily large occurrences rooted at \(R\) there.

\subsection{Extracting a pair of repeated contexts}\label{sub:B-9}

We now construct successive refinements, each carrying a positive density of designated seams. We call the new collection of seams on each refinement a layer. Earlier layers are retained by copying their positions in the constituent words of subsequent refinements. The designated seams of a layer will belong to specified contexts used to make the pair. A concatenation of the pair need not be an accepted word.

\subsubsection{A long arm with a noncommuting alternative}\label{sub:B-9-1}

Let \(D\) be any current refinement of \(D_0\) with word length \(d\). Use the finite graph consisting of two closed paths of length \(d\) based at one common vertex with private internal vertices, labelled by the two words of \(D\). The type of a cut in this display is the common boundary at whole-word joins, and the word name and offset at an internal cut. Between fixed cut types any interval spelling a path can replace another such interval while retaining the display on both sides. Any closed path has length divisible by \(d\).

For each variable and pair of cut types consider all its words spelling paths between those types. In each such set having two distinct lengths choose two words of different lengths. Let \(P_D\ge1\) bound their positive length differences and also the lengths in sets having just one length. Refine \(D\) so that every sufficiently long interval excludes periods at most \(P_D\). For example, for \(D=\{U,V\}\) prepend \(U^{3P_D+3}V\) to both words. This prefix cannot have period \(p\le P_D\). Otherwise a comparison of each letter of the last \(U\) with the corresponding letter of \(V\) could be shifted left in steps of \(p\) until both letters lie in the run of \(U\)'s, proving \(U=V\). Every interval of twice the new block length contains a whole new block.

It follows that if a sufficiently long complete sibling \(z\) lies in an emitted arm \(x=u z v\) of an actual descent on this further display, some alternative \(z'\) of the same variable and the same two \(D\) cut types gives \[
                             x'=u z' v,\qquad xx'\ne x'x .
                             \tag{B.14}\label{eq:B14}
\] Otherwise both chosen replacements would give words commuting with \(x\). If their lengths are \(i<j\), then \(x^\infty\) has both periods, since either replacement commutes past arbitrarily many copies of \(x\). It therefore has period \(j-i\) by comparing positions \(a\) and \(a+j-i\) with \(a+j\). The actual \(z\), as a factor of \(x\), would have this period, which is at most \(P_D\). We have taken \(|z|\) above both the period exclusion bound and \(P_D\). Only the actual descent needs the refined display. The alternative uses the cut types of \(D\).

We may prescribe any additional fixed lower bound for the long sibling and both arm lengths. Find an accepted tree on a further refinement with an admissible subtree rooted at \(R\) of sufficiently high rank, by Section~\ref{sub:B-8}. Follow a child of the same rank while such a child exists. At the first decrease from rank \(r\) both children have rank \(r-1\). Choose the left child at the first decrease, the right child at the second, and continue alternating. After each pair of decreases record the current variable and both endpoint cut types in \(D\). Make more records than the number of possible triples while keeping the rank above the desired length bounds and \(t,T,2d\). This is possible since the initial rank can be arbitrarily high and rank \(r\) implies size at least \(r+1\). A repetition gives an actual return with both cut types preserved. Every variable on its spine belongs to \(\mathcal C\), by the size condition and the choice of the root. Each emitted arm contains a complete sibling as long as requested, by the alternating choices.

Apply \eqref{eq:B13} separately to the siblings of size at least \(T\), taking one seam from each of the disjoint leaf subtrees there. Each such sibling of length \(m\) contributes \(j\) seams with \(m+H<(2T+2H)j\). All consecutive smaller siblings immediately preceding it on the descent have total length at most \(H\). There is at most one final run of them. Choose the arm with more of the selected seams, breaking ties arbitrarily, and call it \(x\). Call the opposite arm \(Y\). Thus we have a return of one of the two forms \[
                   A\Rightarrow^* x A Y
                   \quad\text{or}\quad
                   A\Rightarrow^* Y A x .
                   \tag{B.15}\label{eq:B15}
\] Both arms are written in physical order. If there are \(J\) selected seams in \(x\), summing the bounds just obtained gives \[
                       |x|+|Y|\le 2(2T+2H)J+H .
\] Discard seams in \(x\) at distance at most \(d\) from either end. This costs at most \(2d\) seams. By requiring \(|x|\) sufficiently large at the outset, the retained seams have density at least \(\theta=1/(4(2T+2H))\). The particularly long sibling in \(x\) gives \eqref{eq:B14} without changing \(Y\) or the \(D\) cut types. The new return is a context in \(G_X\), irrespective of admissibility of the new sibling.

\subsubsection{The two blocks and their modulus}\label{sub:B-9-2}

Both \(x\) and \(x'\) start and end at one and the same \(D\) cut type. Let \(h\) be the prefix through that cut of its specified \(D\) word, or the empty word at a boundary. Then \[
                  h x=\widetilde x h,\qquad
                  h x'=\widetilde x' h
\] where the tilde words are concatenations of \(D\) words. These identities retain the actual \(D\) coordinates inside \(x\).

Take a large positive integer \(\ell\) and form \[
                       x_0=x^\ell x' x,\qquad x_1=x^{\ell+1}x'.
                       \tag{B.16}\label{eq:B16}
\] They are distinct by \eqref{eq:B14} and have a common length \(b\). They are arms of two returns at \(A\) with common opposite arm \(Y_*=Y^{\ell+2}\), by composing the returns in the appropriate order for \eqref{eq:B15}. Designate the retained seams in each unmodified copy of \(x\). Choose \(\ell\) after \(x'\) so that \((\ell+1)|x|\ge |x'|\). Then the density in either \(x_i\) is at least \[
                                  \delta=\theta/2 .
\] This is independent of \(D\) and of the length of \(x'\). Each designated seam comes with the actual \(B\) and \(C\) child trees in the specified context, wholly inside its copy of \(x\).

We need a pumping modulus for these two unrotated blocks. Decorate variables of the entire grammar \(G_X\) by both cut types of their intervals on the two-path graph for \(x_0,x_1\). There is a threshold \(T_*\) and a positive integer \(e\) such that every complete subtree of size greater than \(T_*\) on this display can be enlarged by \emph{any multiple of \(e\) blocks} retaining its two endpoint types. Indeed fix a nontrivial return at each cyclic decorated variable. The increase in length is positive and divisible by \(b\) because both endpoints have their original types. Let \(e\) be a common multiple of the resulting increments in block units. Sufficient size of a decorated tree forces a repeated variable on a branch, so a cyclic variable occurs. Insert the chosen return there as many times as required. This works even for a display read circularly, provided the subtree being enlarged lies in the linear derivation.

Use as the next pair the two words \(D_i'\) given by \[
                              h x_i^e=D_i' h,\qquad i=0,1 .
                              \tag{B.17}\label{eq:B17}
\] These are distinct concatenations of \(D\) words of common length \(eb\). They are obtained by a cyclic shift of the corresponding powers. In fact \eqref{eq:B17} telescopes to \[
         D_{i_1}'\cdots D_{i_s}' h=h x_{i_1}^e\cdots x_{i_s}^e .
\] Thus a concatenation of them, read circularly, is a display of \(x_0,x_1\) with total block count divisible by \(e\). Each designated seam of \(x_i^e\) shifts by \(|h|\) in \eqref{eq:B17} and stays inside the new word by the discarded margins. The copied positions form the new layer of density at least \(\delta\) on each word. They have the same \(D\) coordinates as the seams in the original, unmodified arm of the actual accepted tree. At the next extraction we can, and do, require the particularly long sibling in each arm to exceed every earlier threshold \(T_*\).

\subsection{Equalizing two gaps}\label{sub:B-10}

Assume for a contradiction that \(\mathcal C\) contains no return whose projection is incomplete in \(G_0\). We show that two distinct layers of Section~\ref{sub:B-9} have no common designated cut in any display on a refinement carrying them both.

\subsubsection{A consequence of completion in the original grammar}\label{sub:B-10-1}

Consider \(A,B,C\) in \(\mathcal C\) with two available contexts in \(G_X\) \[
             A\Rightarrow^*\alpha B P C\beta,\qquad
             A\Rightarrow^*\alpha B O C\beta .
             \tag{B.18}\label{eq:B18}
\] The two variables in each form are independent unexpanded occurrences. We claim that after projection to \(G_0\), \[
                        K_B P K_C\ \cap\ K_B O K_C\ne\varnothing ,
                        \tag{B.19}\label{eq:B19}
\] where the notation in \eqref{eq:B19} denotes the projected variables and words and the languages in \(G_0\).

First choose returns in \(G_X\) from \(B,C\) to \(A\). Write these as \(B\Rightarrow^* a A b\) and \(C\Rightarrow^* c A d\). Using the first context of \eqref{eq:B18} with \(C\) filled and returning via \(B\) gives a loop at \(A\). Using the same context with \(B\) filled and returning via \(C\) gives another. The two loops lie in \(\mathcal C\), since the descents close there. By assumption their projections admit completions in \(G_0\).

Project all the data to \(G_0\) and work there now, keeping the same letters. Append the first completion to the return from \(B\), absorbing its two arms into \(a,b\). Independently append the second completion to the return from \(C\), absorbing its arms into \(c,d\). The left continuation test for the first and the equivalent right continuation test for the second give \[
                         u=\alpha a\in C_L(A),\qquad
                         v=d\beta\in C_R(A).
\] The specified arms are unaffected by the respective other fillings. With \(P'=bPc,\ O'=bOc\), we have the two contexts \[
                    A\Rightarrow^*u A P' A v,\qquad
                    A\Rightarrow^*u A O' A v .
\] Choose \(D,uD\in K_A\) and \(E,Ev\in K_A\). Setting \(H=uD P' E v\) in the first context, independent use of these choices gives \[
                               H,\ uH,\ Hv,\ uHv\in K_A .
\] The word \[
                              u H P' u H v O' H v
\] belongs to both \(K_A P' K_A\) and \(K_A O' K_A\). In the first factorization use \(uH\) followed, after \(P'\), by the \(O'\) context with fillings \(Hv,H\). In the second use the \(P'\) context with fillings \(H,uH\), followed after \(O'\) by \(Hv\). Adding \(a,d\) on the outside gives \eqref{eq:B19}.

In particular \eqref{eq:B18} rules out an accepted derivation in \(G_X\) with four independent unexpanded occurrences in the cyclic order \[
                              C Z B P C Z B O ,
                              \tag{B.20}\label{eq:B20}
\] with both copies of \(Z\) literally equal. Indeed project the form to \(G_0\) and write the equality furnished by \eqref{eq:B19} as \(B_P P C_P=B_O O C_O\) with the subscripted words in their respective languages. As in Figure~\ref{fig:square}, fill the occurrences of \eqref{eq:B20} in physical order by \(C_O,B_P,C_P,B_O\). The resulting word, rotated to the first \(B\) cut, is \[
                       (B_P P C_P)\,Z\,(B_O O C_O)\,Z .
\] The result at an original start is a rotation of a nonempty square. The cyclic notation in \eqref{eq:B20} only describes the order in the original linear derivation. The substituted words need not follow any reading path of \(X\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.18cm,y=0.78cm,>=Stealth]
  \foreach \x/\upper/\lower in {0/B/B_P,1/P/P,2/C/C_P,3/Z/Z,
                                 4/B/B_O,5/O/O,6/C/C_O,7/Z/Z}{
    \node at (\x+0.5,2.1) {\(\upper\)};
    \node at (\x+0.5,0) {\(\lower\)};
  }
  \foreach \x in {0,2,4,6}{
    \draw (\x+0.1,1.66) rectangle (\x+0.9,2.54);
    \draw[->] (\x+0.5,1.57) -- (\x+0.5,0.48);
  }
  \foreach \x in {0,4}{
    \draw[decorate,decoration={brace,mirror,amplitude=4pt}]
       (\x+0.08,-0.45) -- (\x+2.92,-0.45)
       node[midway,below=5pt] {\(T\)};
  }
\end{tikzpicture}
\caption{The four independent holes in cyclic order, starting at
the first \(B\) of~\eqref{eq:B20}. The two copies of \(T\) are equal
by~\eqref{eq:B19}. The filled word reads \(TZTZ\) from this cut.}
\label{fig:square}
\end{figure}

\subsubsection{A collision gives four independent occurrences}\label{sub:B-10-2}

Fix an earlier layer with blocks \(x_0,x_1\), width \(b\), modulus \(e\), threshold \(T_*\), variable \(A\) and common opposite arm \(Y_*\) as in Section~\ref{sub:B-9}. At the extraction of a later layer let \(D\) be the then current pair. Each \(D\) word is a concatenation of earlier refined words, hence of length divisible by \(eb\). Suppose that a designated seam of the later layer coincides with one of the earlier layer.

By construction the later seam is a copy from the unmodified arm of an actual return in an accepted tree on a refinement of \(D\). In that arm its \(D\) coordinates were preserved. The earlier designated positions are fixed in the \(D\) words and the later seam was kept away from the arm ends. Thus the coincidence occurs at the corresponding actual seam in that accepted tree. This implication uses only the coordinates of the copied seam. We do not require the final word displaying the collision to be accepted.

Write this actual later return as \(A'\Rightarrow^* x A' y\) or \(A'\Rightarrow^* y A' x\), with \(x\) the arm in question. Use it before making any of the alternatives in \eqref{eq:B14}--\eqref{eq:B16}. Replace this return by \emph{ten copies} in the original accepted derivation, keeping its inner filling and exterior unchanged. The word is still accepted and still a \(D\) display, since each arm goes from a cut type to itself. Number the copies of \(x\) in physical order. In each, the actual seam has the same \(D\) coordinates and identical \(B,C\) children. In particular the seam lies in the same earlier block name at the same offset. Also \(|x|\) is divisible by \(eb\).

Use the seams in copies \(1,2,6,7\) respectively as \[
                                 s_1,\ t_1,\ s_2,\ t_2 .
\] At each \(s_i\) leave the actual \(C\) child immediately after the cut unexpanded. At each \(t_i\) leave the actual \(B\) child immediately before the cut unexpanded. These four occurrences are disjoint. The strings from the end of the chosen \(C\) to the beginning of the following \(B\) are identical, since in both cases we took adjacent copies. Denote this string by \(Z\). Write \(P\) for the gap from \(t_1\) to \(s_2\) and \(O\) for the gap from \(t_2\) around the rest of the circle to \(s_1\). This gives \eqref{eq:B20}. We have \(|P|=4|x|\) and \(|O|\ge4|x|\), since the repeated arm alone has length \(10|x|\).

In the earlier display take the two block lists from each \(t_i\) block to the following \(s\) block \emph{inclusive}. Their first blocks match each other and their last blocks match each other with identical designated cuts. Both counts are \(1\) modulo \(e\), since the offsets agree, \(|x|\) is a multiple of \(eb\) and the total number of blocks is divisible by \(e\). The gap \(P\) contains all of copies \(3,4,5\). In copy \(4\) we have a complete sibling of size greater than \(T_*\), with at least \(|x|\) letters to spare in \(P\) on either side. Thus neither endpoint block meets this sibling.

Enlarge \(P\) to the length of \(O\), if necessary, by pumping this one sibling as in Section~\ref{sub:B-9}. Only the earlier two-block cut types are required for this operation. The four holes, both copies of \(Z\) and the whole of \(O\) remain unchanged. Continue to write \(P\) for the modified gap. Its list and that of \(O\) now have a common count \(n\), with the same endpoint blocks and cut offsets as before.

\subsubsection{The matching exterior strings}\label{sub:B-10-3}

Use the designated contexts of the earlier blocks in each of the two lists. In the first block keep the designated \(B\) just before the initial cut, and in the last block the designated \(C\) just after the terminal cut. They are independent since the endpoint blocks are distinct occurrences. The string between these two holes is exactly \(P\) in one list and \(O\) in the other. Let \(\alpha_0\) be the prefix before that \(B\) in the initial block and \(\beta_0\) the suffix after that \(C\) in the terminal block. These are common to the two lists, even if the actual children in \eqref{eq:B20} had other lengths.

Compose the \(n\) block returns at \(A\) and fill the final \(A\) by a fixed word \(T_A\in K_A\) in \(G_X\). If the earlier blocks were emitted on the left, this gives \eqref{eq:B18} with \[
                    \alpha=\alpha_0,\qquad
                    \beta=\beta_0 T_A Y_*^n .
\] For emission on the right, compose the returns in reverse chronological order. This gives \eqref{eq:B18} with \[
                    \alpha=Y_*^n T_A\alpha_0,\qquad
                    \beta=\beta_0 .
\] The first part of this section now contradicts \eqref{eq:B20} in either orientation.

Every two layers therefore have disjoint designated seams. Each has density at least \(\delta>0\) on every subsequent refinement, by \eqref{eq:B16}--\eqref{eq:B17} and the fixed constants of Section~\ref{sub:B-8}. We can repeat the construction through any finite number of layers, since at each step only finitely many earlier pumping thresholds have to be exceeded. More than \(1/\delta\) disjoint layers are impossible on the cuts of a circular display. This contradiction proves that \(\mathcal C\) contains a return whose projection to \(G_0\) is incomplete. Since \(\mathcal C\) is branching it is marked, proving Lemma~\ref{res:marked}. \qed

\section{Removing nonbranching components}\label{app:C}

Throughout, the lifted grammar has a finite reading graph as in Section~\ref{sec:argument}. For each operation described below use the graph of admissible paths, then a specified strongly connected component of that graph. A path between two vertices in the selected component automatically stays in it. This observation applies on each arm of a descent constructed between two given lifted states.

\subsection{Elementary operations}\label{sub:C-1}

\begin{lemma}[Elementary restrictions]\label{res:operations}

Each of the following operations is order preserving on cycles and preserves incompleteness. Except for the permutation operation there is at most one cyclic component over each old component.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Store a deterministic function of a fixed finite suffix of the past, updated at each edge and admitting every old continuation.
\item
  Let each edge act by a permutation on a finite additional set of states.
\item
  Impose a sufficiently large upper bound on the gaps between occurrences of a prescribed nonempty marker.
\item
  Designate a set of defect edges. Require all defects to occur in clusters of span at most \(L\), separated by at least \(n\) nondefect edges, for sufficiently large \(L\) and then sufficiently large \(n\).
\end{enumerate}

\end{lemma}

Here and below an assertion for sufficiently large parameters allows all bounds required for the finite grammar and a fixed finite list of contexts.

In the first operation use only histories of actual paths. Full suffix memory is an example. In general some fixed length \(D\) suffices for every segment of length \(D\) to force the memory independently of the initial history. This presentation is strongly connected, since one may reach the beginning of any defining segment and then follow it. A general finite register need not have this property.

For memory take any two productive lifted points with returns above a common old component. Between their old labels put any fixed connecting descent. Surround it with sufficiently many repetitions of their lifted returns, forgetting decoration in the interior. Each arm of either return is nonempty. The left reading begins with the prescribed initial memory at the outer point and ends with the memory forced by the inner return. In physical order the right reading begins at the inner point and ends at the outer one by the same argument. A filling of the inner point ensures productivity throughout. This gives both connections.

For a finite permutation register consider any lifted descent between two points over one old component. Close its projection by an old reverse descent. Both arms of the resulting return act by permutations on the two endpoint labels, using the inverse action on the right in descent order. A positive power restores the two labels of the initial point. Fill the final hole there so that all intermediate points are productive. In particular the chosen descent now has a reverse path. This proves order preservation, allowing incomparable copies. To preserve incompleteness through either change take a connecting return from the old variable to itself through a prescribed incomplete loop. Insert it between the repeated returns for memory, or repeat the connecting return itself for a permutation. It lifts to a return and its projection is incomplete by Section~\ref{sec:argument}.

\subsection{Bounded gaps}\label{sub:C-2}

Fix a nonempty path \(w\) of length \(h\). For a positive integer \(L\) require every interval of \(L\) consecutive potential end positions of a marker to contain at least one end of an occurrence of \(w\). Use the finite deterministic graph that keeps the last \(h-1\) edges and the time since the most recent marker end, the latter in \(\{0,\ldots,L-1\}\). On reading an edge that ends a marker this resets to zero. Otherwise it increases by one, with overflow forbidden. Thus reading any segment containing \(w\) determines the final state independently of the incoming state whenever the reading is legal. If \(h=1\), retain the underlying graph vertex as well. Overlapping markers are counted.

For each old grammar symbol \(A\), consider old contexts \(A\Rightarrow^* p A q\) with each of \(p,q\) containing a full marker. For a word \(p\) containing a marker let \(f(p)\) be the position of the first marker end counted from one, and \(e(p)\) the number of edges strictly after the last marker end. Record the first and last \(h\) edges of both words as a finite type. Within each type choose a finite list of representatives of the minimal vectors \[
                     (f(p), e(p), f(q), e(q))
\] in coordinatewise order. Such a list exists by Dickson's lemma, or by extracting a nondecreasing subsequence in each coordinate of an alleged infinite antichain. Every realized vector dominates a minimal one. Choose also one fixed connecting context for each ordered pair of symbols in a common old component. All these finitely many chosen contexts have bounded arm lengths, say at most \(D\ge h\), independent of \(L\).

We use the following elementary fact. At a join \(xy\) where \(x,y\) each contain a marker, replacing \(x\) by a word of the same last \(h\) letters and with no larger \(e\), and \(y\) by a word of the same first \(h\) letters and with no larger \(f\), cannot spoil the gap condition at that join. Indeed the marker ends crossing the join are fixed relative to it, and the last internal end in \(x\) and first internal end in \(y\) can only come closer. Interior gaps within the replaced words are checked separately. This statement allows one side to remain unchanged.

Let \(\alpha=(A,i,j)\) and \(\beta=(B,r,s)\) be with positive returns over the same old component, where \(i,j,r,s\) are states of the marker graph. Repeat an existing two-sided loop at each state enough times to obtain \[
             \alpha\Rightarrow^* P\,\alpha\, Q,\qquad
             \beta\Rightarrow^* R\,\beta\, S
\] such that \(P,Q,R,S\) all contain markers. This holds since each arm can be read repeatedly in the finite marker graph. Forgetting marker decorations, take the short representatives \((P_1,Q_1)\) and \((R_1,S_1)\) from Section~\ref{sub:C-2} dominated by the respective loops. Let \(A\Rightarrow^* u B v\) be the fixed old connector. Use the old context \[
                 A\Rightarrow^* P P_1 u R_1 R\ B\ S S_1 v Q_1 Q .
\] It lifts to a context from \(\alpha\) to \(\beta\). In fact the joins \(P P_1\), \(R_1 R\), \(S S_1\), \(Q_1 Q\) obey the gap bounds since the original joins \(P P\), \(R R\), \(S S\), \(Q Q\) did. The central words \(P_1 u R_1\) and \(S_1 v Q_1\) have lengths at most \(3D\), hence their internal gaps satisfy the bound as soon as \(L>3D+2h\). There is at least one complete marker in each of the four short arms, so these checks overlap sufficiently. The left reading starts at \(i\) with the unchanged \(P\) and ends at \(r\) by the unchanged last \(R\) resetting the state. The right reading starts at \(s\) with \(S\) and ends at \(j\) by the last \(Q\). Any productive filling of \(\beta\) can be used. Thus all intermediate grammar triples are productive. Reflecting the roles of the two states proves mutual reachability.

If working within one strongly connected component of the marker graph, both connecting word paths are automatically in it since both endpoints are.

To see preservation of incompleteness take \(\alpha=\beta\) and require the connector for each old label of the component to traverse the prescribed incomplete loop. All representatives and these connectors can be included in the finite bound \(D\).

\subsection{Sparse clusters}\label{sub:C-3}

Let a finite directed graph have some designated defect edges. All others are neutral. A path is admissible for \((n,L)\), where \(n>L\), if its defects occur in clusters of span at most \(L\) separated by at least \(n\) consecutive neutral edges. Span includes the first and last defect. Equivalently, merge adjacent defects unless there are at least \(n\) neutral edges between them, and test the span of each resulting cluster. A finite deterministic reading graph keeps the old vertex, the number of neutral edges since the last defect capped at \(n\), and, while this number is below \(n\), the span through the last defect of the current cluster. While reading the next edge, start a new cluster or extend the old one with overflow forbidden. Any admissible reading containing \(n\) consecutive neutral edges forces its final state.

Assume to the contrary that for arbitrarily large \(L\) there are counterexamples to mutual accessibility at arbitrarily large \(n\). Select such a sequence of \(L\), and for each \(L\) such a sequence \(n\to\infty\). For each counterexample fix an ordered inaccessible pair of lifted symbols \(\alpha,\beta\) with old labels \(A,B\) in a common old component and with two-sided loops \[
              \alpha\Rightarrow^* P\,\alpha\,Q,\qquad
              \beta\Rightarrow^* R\,\beta\,S.
\] Taking subsequences first in \(n\) then in \(L\), assume \(A,B\) are fixed. Choose an old connecting context \(A\Rightarrow^*u B v\).

Each arm can be legally repeated. Repeat both loops enough times that every arm is either entirely neutral of length at least \(n\), or contains at least two clusters with a separating gap of at least \(n\) neutral edges. A repeated period with defects must have separating gaps, since otherwise the cluster spans would be unbounded.

Record the following data in physical reading order separately for all four arms. In an arm with defects write \(a,c\) for its leading and trailing neutral lengths, and \(b,d\) for the spans of the first and last cluster. At its join to itself precisely one of these holds.

\begin{itemize}
\tightlist
\item
  A separated join has \(c+a\ge n\).
\item
  A merged join has \(d+c+a+b\le L\).
\end{itemize}

Since each arm has a separating gap or is neutral of length at least \(n\), a join decision is independent of further joins beyond that arm.

For fixed \(L\), pass to a subsequence in \(n\) with the classifications of all arms and joins fixed. For each arm with defects, \(b,d\) are fixed integers and each of \(a,c\) is either a fixed integer or tends to infinity. Call these latter possibilities bounded and wide. A separated join has at least one wide end and a merged join has two bounded ends.

Now take a subsequence in \(L\) with all these classifications, including bounded or wide, fixed. On each merged arm take both \(a+b\) and \(c+d\) nondecreasing along the sequence of \(L\), possible by successively extracting nondecreasing subsequences of finitely many sequences of nonnegative integers. Denote the first term by \(L_0\). In its profiles let \(D\) bound all sums \(a+b\) at bounded beginnings and \(c+d\) at bounded ends. Choose a later \(L\) with \[
                        L> 2D+|u|+|v|.
\] Take a counterexample at any \(n\) on the retained sequence for this \(L\).

Take two further pairs of old contexts at these same labels.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  From the \(L\) sequence take a pair at \(n'\ge n\) large enough that all wide ends have at least \(n\) neutral letters. Write their arms as \(P_1,Q_1,R_1,S_1\).
\item
  From the \(L_0\) sequence take a pair at \(n''\ge n\) large enough that all wide ends likewise have at least \(n\) neutral letters. Write their arms as \(P_2,Q_2,R_2,S_2\).
\end{enumerate}

All arms are internally admissible for \((n,L)\) with unchanged cluster descriptions, since any cluster of span at most \(L\) contains no neutral gap of length \(n\). Entirely neutral arms in either pair have length at least \(n\).

Using \(P\) as example, the joins \(P P_1\) and \(P_1 P\) are legal. Indeed the bounded boundary lengths and cluster spans agree. If a wide end is supplied by \(P_1\), it provides full separation already. If a wide end in \(P\) is paired to a bounded end of \(P_1\), use legality of the old self join \(P P\). The joins \(P_1 P_2\) and \(P_2 P_1\) are also legal. For separated joins at least one end provides full separation. For merged joins the subscript-two contribution \(a+b\) or \(c+d\) is no larger than the corresponding subscript-one contribution by the subsequence choice in \(L\).

Use the old context \[
 A\Rightarrow^* P\,P_1\,P_2\,u\,R_2\,R_1\,R\
                     B\ S\,S_1\,S_2\,v\,Q_2\,Q_1\,Q .
\] At the central joins with \(u,v\), each subscript-two end either separates or contributes at most \(D\) edges from its first or last cluster to the join. Even if these defects merge through the connector their combined span is at most \(2D+|u|+|v|<L\). The same bound applies in the absence of defects in a connector. All other joins were checked above independently, since every arm includes a separating gap.

This context lifts from \(\alpha\) to \(\beta\). The initial \(P\) and \(S\) have their prescribed incoming reading states, and the final \(R\) and \(Q\) force their outgoing reading states by their resetting neutral gaps. Any productive filling of \(\beta\) gives productivity throughout. If restricted to a strongly connected component of the reading graph, all intermediate vertices are automatically in it since both endpoints of each arm are. This contradicts inaccessibility.

For preservation of incompleteness use the same argument with \(\alpha=\beta\) and the connecting return prescribed in advance through the given incomplete loop for each old label. If such a lifted return were impossible for arbitrarily large \(L\) and then arbitrarily large \(n\), the construction just given for that very connector would supply it. This proves Lemma~\ref{res:operations}. \qed

The intermediate copies with subscript one raise all diverging ends to the required separation without changing the bounded data at the current \(L\). Only after this do we compare different \(L\) to fit bounded ends around an arbitrary connector.

\subsection{Keeping two different words}\label{sub:C-4}

These operations will be used only when the new reading graph still has a pair of equal-length closed walks with different ultimate words. Here are the choices that ensure this.

In a memory change, use a common sufficiently long suffix to restore memory after either one of the two old walks at their common base. One may take the suffix to be a fixed old closed walk repeated sufficiently often. In a selected component of a permutation cover the projection is onto the old strongly connected graph. Indeed every edge from a vertex of that component extends to an old loop some power of which restores its sheet, so stays in the component. Repeat the two old walks to the same exponent restoring the sheet. For a marker first join its endpoint by a path to a vertex with two distinct equal-length projected walks and return to the beginning of the marker. Use either walk and close with the marker. Choose the gap bound large enough to permit the two resulting loops and every other fixed finite test list containing that marker. All marker ends have the same state.

For the sparse operation we will take a nonempty periodic line \(z^\infty\) of the old graph and pass first to unrestricted memory so that its orbit is a simple cycle. For instance store a full period, using the least period to distinguish phases. Use the edges outside that cycle as defects. At a phase of this cycle one can choose a closed excursion of length divisible by the period and with ultimate projection differing from the pure continuation. Access two different equal-length projected loops by common paths, return to the phase by a common path and take a suitable power of either choice. At least one differs from the pure continuation. Take \(L\) larger than the whole excursion. It and the corresponding pure turns, padded with enough further pure turns to saturate the clock, give the two walks on the graph of Section~\ref{sub:C-3}.

\subsection{Removing a component by a periodic path}\label{sub:C-5}

We record the consequence needed in Appendix~\ref{app:D}. Let \(w\) be a nonempty closed walk at \(o\). A word is \emph{on the orbit} if it is a factor of a power of \(w\). Suppose a cyclic component \(C\) has finite proper lower languages. Assume that in descents \[
                      A\Rightarrow^* x B y,\qquad A,B\in C,
                      \tag{C.2}\label{eq:C2}
\] with both arms on the orbit, \(|x|+|y|\) is bounded. The phases are arbitrary and the hole need not be fillable on the orbit. A single restriction by memory and the sparse operation removes any finite list of components satisfying this condition for the same \(w\).

First, every complete tree below such a component, including one rooted in it, has bounded length on the orbit. Follow children in \(C\) as long as possible. The last node has bounded yield by the lower-language bound, and the rest is controlled by \eqref{eq:C2}. This also bounds all descents with both arms on the orbit in the entire subsystem. Indeed, at the step exiting \(C\) the emitted sibling is a complete tree on the orbit, and all remaining steps take place in lower states. For a descent starting in a lower state one can fill its hole and use the common length bound for the lower languages. Take a common bound for the finitely many systems.

Use Section~\ref{sub:C-4}. For a fixed allowed defect span \(L\), complete trees meeting a single cluster have bounded length independently of the separation \(n\). Mark all leaves in the span of that cluster, including intervening ordinary letters, at most \(L\) leaves in the tree. The paths to them form a skeleton with at most \(L-1\) branching nodes and at most \(2L\) chains having one retained child. Siblings emitted along a chain are outside the span, so their two concatenated arms are on the orbit. Their total length is bounded by the descent bound, and all remaining leaves are marked. With \(B_L\) a common bound including pure trees, take \(n>2B_L\). No tree can meet two clusters, since a minimal such tree would have both children bounded by \(B_L\). This proves removal, as every productive cyclic label admits unbounded complete trees by repetition.

\emph{Preserving prescribed tests.} We can retain any fixed finite list of closed walks \(u\) at \(o\), each with the same suffix \(w^r\) appended, as loops at one vertex over \(o\). Include the empty walk if desired. For the unrestricted memory, sufficiently many copies of \(w\) restore the state at the chosen cut. Only an initial stretch of each of these walks, of length bounded independently of \(r\), can use defect edges. Include these stretches in the choice of \(L\) along with the two alternatives of Section~\ref{sub:C-4}. After \(n\) is fixed, take \(r\) large enough to restore all memories and saturate the separation counter. This is the assertion about the finite list.

\subsection{An inherited obstruction}\label{sub:C-6}

Let a branching component have an incomplete loop at \(A\). Start a two-hole context with that incomplete loop, so that \[
                         A\Rightarrow^* u A v A w .
\] For every \(D\in(u K_A v)^+\) we have \(D\notin C_L(A)\), since such a product is a return emission obtained by repeatedly following the second hole. For any reachable state \(B\) choose a context \(A\Rightarrow^* c B d\), and set \(b=d v u c\). Then \[
                        C_L(B)\cap(K_B b)^+=\varnothing .
                        \tag{C.3}\label{eq:C3}
\] In fact, if \(T,XT\in K_B\) with \(X\in(K_B b)^+\), then \(u c X=D u c\) for some \(D\in(u K_A v)^+\). Using a fixed \(R\in K_A\) in the second hole gives \[
                     u c T d v R w,\qquad D u c T d v R w
\] in \(K_A\), a contradiction. The separator \(b\) is composable, from the final vertex of \(B\) back to its first. The reflected obstruction also holds, by following the first hole and using the equivalent right test. This argument applies even to an auxiliary label \(B\) for which the only requirement is the inclusion \(c K_B d\subseteq K_A\) with fixed endpoints.

\subsection{A finite graph with two emissions}\label{sub:C-7}

To prove Proposition~\ref{res:remove}\textup{(L)}, take a nonbranching bottom cyclic component strictly below such a branching ancestor. On a step internal to this component the sibling is strictly lower and hence has bounded length. Form the finite graph of possible internal steps, with an edge for each sibling word, and subdivide so that each step consumes one letter on one arm. Its controls are productive. At a private subdivision control the language is that of the final child with the as yet unconsumed fixed letters on the correct side. Read the right arm backwards in taking steps but write both words in physical order. A path from \(p\) to \(q\) with words \((x,y)\) gives \(x K_q y\subseteq K_p\), and each control satisfies \eqref{eq:C3}. This graph is strongly connected. Each nonempty cycle emits positively on both arms, since it rotates to a return at an original variable. Thus on every subpath the numbers \(l,r\) of consumed letters satisfy \[
                      l\le C(r+1),\qquad r\le C(l+1)
\] for a fixed \(C\), by the bound on unilateral stretches.

Fix a nonempty periodic path \(z_0\) in the reading graph. We claim that in at least one of the two orientations some raw path cannot occur as a factor on the observed arm while the opposite arm follows \(z_0^\infty\), allowing arbitrary phases. Suppose both orientations allow all factors.

Choose a vertex \(o\) of the reading graph and use as a monoid the paths \(o\to o\), including the empty path there. When observing the left arm, track the phase on the pure right arm and record the transition relation on controls with left endpoint \(o\), including that phase. For a prescribed closed path this is the relation of all possible readings, including stretches moving only on the opposite arm. It is a finite monoid image, since a concatenation splits at a cut between the two words and empty closures at the cuts do not change the relations. The relation for the empty observed word is the identity within this image, and can include nontrivial walks on the opposite arm. Every relation is nonempty by the assumed occurrence of all factors and by cutting immediately before and after the prescribed observed letters. The same construction works for the right arm in the opposite relation monoid, so that the product of words is always in physical order.

We recall some finite monoid details. Every finite monoid has a smallest nonempty two-sided ideal, since any two nonempty ideals intersect in an ideal containing their product. The ideal has an idempotent, obtained by taking a suitable positive power. If \(e\) is such an idempotent of \(M\), the corner \(eMe\) is a group with identity \(e\). For \(a\in eMe\) we have \(e=x a y\) by minimality and hence \(e=(exe)a(eye)\). Each factor of the identity is invertible in a finite monoid. Under refinement by a further finite morphism, any chosen minimal-ideal idempotent lifts to one of the refined image. Indeed the projection of the smallest ideal is the smallest ideal, by surjectivity and by taking inverse images, and a preimage of an idempotent there can be raised to an idempotent power. All such idempotents have nonempty representatives, since they can be factored through the image of any nonempty closed path by minimality.

For the left observation a minimal-ideal idempotent relation has a reflexive vertex. It has nonempty powers of every order, so some point lies on a cycle in that relation, and idempotence gives a self-edge. This supplies a control \(p\) and a rotation \(R\) of \(z_0\) such that \emph{every} representative \(x\) of this idempotent is the left emission of a loop at \(p\) with right emission \(R^a\) for some \(a\ge0\). The second orientation gives a control \(q\) with right endpoint \(o\) and a rotation \(S\) for its left arm. All phases used here refer to cuts of the actual projected paths.

We can refine either relation to ensure the corresponding exponent on the pure arm is zero modulo any fixed integer \(d>0\). Keep the old image as a coordinate, record also the transition relation with phase modulo \(d\) turns, then lift the idempotent. Some representative has the old specified loop, and repeating it \(d\) times leaves the refined image unchanged and gives a loop with net cost divisible by \(d\) at any fixed lift of the specified phase. Thus every representative of that refined image admits such a loop.

Use the finite graph with both phase registers, following \(S\) on the left and \(R\) on the right. Let \(d\) be a common multiple of the positive numbers of \(S\)-turns on all its simple cycles, or one if none. Refine the right observation by this \(d\), then take the joint finite image \(M\) of both observations. There are two minimal-ideal idempotents \(e,f\) of \(M\), possibly equal, such that with \([x]\) denoting the image we have \[
\begin{aligned}
 [x]=e&\ \Longrightarrow\ (x,R^a)\text{ is available at }p,\\
 [y]=f&\ \Longrightarrow\ (S^b,y)\text{ is available at }q
                                \text{ with }d\mid b .
\end{aligned}
\tag{C.4}\label{eq:C4}
\]

\subsection{A contradiction on the two observations}\label{sub:C-8}

Take a descent \(p\Rightarrow^* u' q v'\) beginning with a \(p\) loop of left image \(e\). Choose \(T\in K_q\) by enclosing a filling in many \(q\) loops of right image \(f\) with positive opposite cost. Thus \(T\) begins with \(S^g\) for \(g\) larger than the vertex count of the two-phase graph. Put \(P=u'T\). The path \(P\) is closed at \(o\), and \([P]\in eMf\) by its initial and final loop emissions. This uses the image of the closed middle after removing these two emissions. It does not require images for the possibly open paths \(u'\) and \(T\).

There is a closed path \(U\) with \[
                        [P U]=e,\qquad [U P]=f .
\] Indeed set \(a=[P]\), \(z=f e\). Then \(az\) and \(za\) are units in their respective corners. Take \([U]=z(az)^{-1}=(za)^{-1}z\). By \eqref{eq:C4} choose loops \[
                   (P U,R^r)\text{ at }p,\qquad
                   (S^s,U P)\text{ at }q,\qquad d\mid s .
\] Both \(r,s\) are positive. In the first loop the long \(S^g\) prefix of \(T\) is read on the left against pure \(R\). It contains a simple phase cycle with positive windings \((k,l)\), measured in \(S,R\), respectively. Thus \(k\mid s\). In the first of \(a\) copies of the first loop, \(a\ge1\), add \(as/k\) traversals of this cycle. An integral number of turns inserted at an internal phase of a periodic stream extends that stream by those turns. The resulting \(p\) loop is \[
               (u'S^{as} T U (P U)^{a-1},R^{Da}),\qquad
                            D=r+sl/k>0 .
\]

Set \(Z_a=u' S^{as} T (U P)^a v'\). The original connecting context and \(a\) copies of the second loop give \(Z_a\in K_p\). Use the modified \(p\) loop around the original connecting context with filling \(T\), without the \(q\) loops. Since \(U(PU)^{a-1}P=(UP)^a\), this gives \[
                         Z_a,\quad Z_a R^{Da}\in K_p .
                         \tag{C.5}\label{eq:C5}
\]

Refine the left relation anew for divisibility by \(D\). Let \(E\) be the new minimal-ideal idempotent yielding these loops at \(p\). Choose a nonempty representative \(h\) with loop \((h,R^c)\), \(D\mid c\). Take \(W\in K_p\) beginning with \(h\) by using that loop and filling the hole. Put \(Y=W b\) for the separator in \eqref{eq:C3} at \(p\). In this new morphism \(E[Y]=[Y]\). By finiteness of the corner group \[
                       [Y^N h]=(E[Y]E)^N=E
\] for arbitrarily large \(N\). Hence there are loops \((Y^N h,R^{c'})\) with \(D\mid c'\) and \(c'>c\) for large \(N\) by the arm bounds. Take \(a=(c'-c)/D\). Insert the second word of \eqref{eq:C5} in the loop for \(h\), the first in the loop for \(Y^N h\). This gives \[
                      h Z_a R^{c'},\qquad Y^N h Z_a R^{c'}\in K_p ,
\] contradicting \eqref{eq:C3}. Thus one orientation lacks a factor, as claimed.

\subsection{A periodic path that removes a nonbranching component}\label{sub:C-9}

Take a nonempty closed walk \(F\) containing a missing factor at the same base vertex as \(z_0\), using strong connectivity. The missing factor is in physical order. Use a periodic path formed from three pure portions \(z_0^t\) of the same length \(T\) divisible by four per turn, with runs of repeated \(F\) between them. The three cyclic distances between the centers of those pure portions, in the direction of the \emph{opposite} arm to the missing observation, are \[
                        d_i=T+n_i |F|,\qquad i=1,2,3.
\] Take \(T\) so large that \(T/(2C)-1>2|F|\), and \(B=10 C(T+|F|+1)\). Take \(C\ge1\). Choose \(d_1>10C(B+1)\) and each following distance greater than \(10 C^2\) times the preceding one.

There cannot be a cycle with both arms on this periodic path. On a repeated cycle each time the opposite arm hits the center of one of the pure portions the observed arm is within \(B\) of a center. Otherwise while the opposite arm traverses the middle half the observed arm reads only repeated \(F\) for at least \(T/(2C)-1\) letters, by the arm bounds. This would supply the missing observation. Work on the unwrapped line of repeated periods. Use three successive hits separated by \(d_1,d_2\). The corresponding center distances in the observed reading direction lie between \(d_i/C-1-2B\) and \(C(d_i+1)+2B\). The first distance must be precisely \(d_1\) since it is positive, cannot include \(d_2\) or \(d_3\) and there are no consecutive smallest distances. In the reversed cyclic order the distance following \(d_1\) is \(d_3\), impossible for the second observed distance.

The absence of cycles of the subdivided graph with the two phase registers bounds every pure path by a constant \(D_0\). Enlarge \(D_0\) to cover paths moving only on one arm, so that even a stationary endpoint off the periodic orbit causes no problem. Use memory and sparse clusters as in Section~\ref{sub:C-4}. For fixed \(L\) and \(n>2L+(2L+1)D_0+1\), a path of that last displayed bound in letters would meet at most one defect cluster on each arm. Removing the at most \(2L\) letters on these clusters leaves at most \(2L+1\) pure stretches, each of length at most \(D_0\), impossible. Thus no cyclic component remains over the chosen linear component. The two changes give at most one cyclic component above each old one by Lemma~\ref{res:operations}. This proves Proposition~\ref{res:remove}\textup{(L)}. \qed

\section{Branching components with all returns completable}\label{app:D}

This appendix proves Proposition~\ref{res:remove}\textup{(C)}. Use the current grammar and graph throughout the construction of the algebraic data. We are given finitely many branching components \(C\) with finite languages strictly below, all their loops completable in the present grammar. Each has a branching ancestor with an incomplete loop. Thus at a chosen state \(D\) of each we have a fixed separator \(b\) from its final to its initial vertex with \[
                         C_L(D)\cap(K_D b)^+=\varnothing,
                         \tag{D.1}\label{eq:D1}
\] and the corresponding assertion in reflection, by Section~\ref{sub:C-6}. We choose the separator in the orientation being used. The reflected separator need not be the reversal of the forward one.

The main issue is to obtain a finite test on a path spelled by a complete tree. We construct finitely many group readings of the path for which at least one product must lie in a fixed finite set. The groups themselves can be infinite. For each branching lift a finite counting argument singles out one reading. We then exploit the commensurator of a cyclic subgroup to obtain a periodic obstruction and apply the graph operations of Appendix~\ref{app:C}.

\subsection{The group of completions}\label{sub:D-1}

Fix one component and \(D\in C\). Loops at \(D\) have specified spines and complete sibling words. Call a loop successful if its left emission lies in \(C_L(D)\), equivalently its right emission lies in \(C_R(D)\). Success persists under rotation at a \(D\) cut. Every loop has an extension which is successful.

Fix a two-hole context \(D\Rightarrow^* u D h D v\). Choose a second-hole loop with right emission \(v\). By extension and rotation there is a loop with right emission \(s\) such that \(v s\in C_R(D)\). Pick \(T_0,T_0 v s\in K_D\). Use as \(H\) the first-hole loop with second filling \(T_0 v s\). Its left emission is \(u\), and its right emission is \((h T_0 v s)v\). The parenthesized word is itself a right emission, by composing a loop of right emission \(s\) with the first-hole loop using second filling \(T_0\). Thus every loop beginning with \(H\) has emissions of the form \(u a,d v\), where \(a\) is the left emission of a loop and \(d\) is the right emission of a possibly different loop.

The identity and the loops beginning with \(H\) form a monoid \(\mathcal W\) with chronological multiplication. Call them admissible loops. Every member has an extension by another member to a successful loop, since we can append \(H\) before taking any successful extension. Write \(\mathcal T\) for the successful members. They form a submonoid. In detail, take two nonempty such members with emissions \(x_i,y_i\). From \(x_2=u a\in C_L(D)\) obtain \(a u\in C_L(D)\) by applying the \(a\) loop to both witnesses. Similarly \(y_1=d v\) gives \(v d\in C_R(D)\). Choose \(L,a u L\) and \(R,R v d\) in \(K_D\). For \(Z=u L h R v\) the four words \[
                            Z,\quad x_2 Z,\quad Z y_1,\quad x_2 Z y_1
                            \tag{D.2}\label{eq:D2}
\] belong to \(K_D\) by independent substitution. Applying the first loop to \(x_2 Z\) gives \(x_1 x_2 Z y_1\in K_D\) and \(Z y_1\) witnesses the desired continuation. This proves closure.

There is also a cancellation property. If \(Y,XY\in\mathcal T\), write \(x\) for the left emission of \(X\) and \((a,d)\) for the emissions of \(Y\). Apply \eqref{eq:D2} to the left emission \(xa\) of \(XY\) and the right emission \(d\) of \(Y\). It gives \(Z,xaZd\in K_D\), while the loop \(Y\) gives \(aZd\in K_D\). Thus \(x\in C_L(D)\) and \(X\in\mathcal T\). When either loop is empty the assertion is immediate.

For \(x,y\in\mathcal W\) put \[
 x\sim y\quad\Longleftrightarrow\quad
 \forall v\in\mathcal W,\quad xv\in\mathcal T\ \Longleftrightarrow\ yv\in\mathcal T.
\] This is an equivalence relation compatible with multiplication on the right. It is compatible on the left as well by rotating the left multiplier to the end. It suffices to find \emph{one} common \(u\) with \(xu,yu\in\mathcal T\). Indeed if also \(xv\in\mathcal T\), then \((yu)(xv)\) is successful. Rotate it to \((vy)(ux)\) and cancel \(ux\in\mathcal T\). This gives \(vy\) and hence \(yv\) successful. Interchange \(x,y\) for the converse. Such a common \(u\) always exists for equivalent elements by the extension property.

Every successful member is equivalent to the identity, and the converse follows by testing the empty continuation. For \(x\) choose \(u\) with \(xu\) successful. Since \(ux\) also succeeds, the class of \(u\) is a two-sided inverse to the class of \(x\). We have a surjection to the quotient group \[
                              g:\mathcal W\to G
\] with kernel precisely \(\mathcal T\). Equality of either emission gives equality of group values since all further tests give the same result. In particular, changing off-path siblings without changing the initial \(H\) does not affect \(g\). Change them one at a time, keeping the other emission fixed at each step.

\subsection{Contacts or internal subtrees}\label{sub:D-2}

If some raw path is absent as a factor of all complete words of \(C\), bounding its gaps in the reading graph already gives bounded complete lengths. Include each such missing path as a part of a common marker used below. For now suppose every finite path occurs as a factor.

A finite graph of left contacts is obtained by choosing finitely many descents between states in \(C\) and retaining their left words as edge labels. Include finitely many more descents to make the graph strongly connected on \(C\), including the prescribed loop \(H\). Subdivide the labels into individual letters using private controls, allowing empty labels. Controls keep the current vertex of the reading graph on this arm. Every path between the original controls gives a genuine projected descent. Use the same definition in reflection. If some such finite graph presents every raw path as a factor in either orientation, use that orientation in Section~\ref{sub:D-6}. This will be called case U.

In the remaining case, called P, some word \(W_0\) forces a complete subtree with label in \(C\) within each occurrence in every tree rooted in \(C\). To prove this put \(m\) equal to a bound on the word lengths of all lower states and at least one. Say that a node in \(C\) is active. If a factor has no active start, all active nodes meeting it start before it. They form a chain, since they all cover its first letter. The lowest covers at most \(2m\) of its letters, since it is terminal or all its children meeting the factor are lower. On the ascent, every sibling adding letters of the factor lies on the right, starts within the factor and so is lower. All other steps either emit nothing on the right or need not be followed once the factor is covered. Consequently the interior after a margin of \(2m\) is presented by a finite graph of right contacts, using the finitely many possible right words of length at most \(m\) per pair of active states, including empty ones. For each such word take one realization. Thus some fixed raw word forces an active start, by extending a missing word of this finite graph with sufficient margins. Similarly a fixed word forces an active end. Place these two words in order with a connecting path of positive length. If both witnessing subtrees escape the combined word, one extends past its right end, the other past its left end, giving crossing subtrees. This proves the assertion.

We will use unbordered closed markers. At any vertex \(o\) there are two distinct first-return paths \(s_0,s_1\). Otherwise the periodic repetition of a unique first return would contain every path as a factor, impossible with two closed walks having different equal-length projections and arbitrary concatenations of them. Any fixed word can be included in a closed walk \(V\) at \(o\). Then \(s_0^m s_1 V s_1^m\) is unbordered for \(m\) sufficiently large. An equal suffix and prefix must start and end at \(o\) and so consist of whole first returns. The suffix ends in \(s_1\), and the initial run of \(m\) copies of \(s_0\) can occur only initially. This proves the assertion. In particular different occurrences of the marker are disjoint.

\subsection{Gaps and simultaneous choices of fillings}\label{sub:D-3}

We treat case P. A gap is any path \(P\) for which there is a context \(D\Rightarrow^*u D P D v\). Prepend \(H\) if necessary. In such a context beginning with \(H\) write \(L,R\) for the loops through the left and right slots, filling the other one. The value \[
                               d(P)=g(L)^{-1}g(R)
\] is independent of these fillings since the left emission of \(L\) and the right emission of \(R\) stay fixed. It is unchanged upon prepending a further admissible loop. It depends only on the literal path \(P\). Indeed take two contexts with the same gap. Prepend a correcting admissible loop to the first so \(g(R_1)=1\). There is then \(T\) with \(T,T v_1\in K_D\). Use \(T\) as second filling in \(L_1\) and \(T v_1\) in \(L_2\). The right emission \(P T v_1 v_2\) of \(R_2 L_1\) equals that of \(L_2\). Hence \(g(R_2)g(L_1)=g(L_2)\), giving the assertion.

More generally take disjoint subtrees of types \(B_i\in C\) in one tree rooted in \(C\), and a descent from \(D\) to its root beginning with \(H\). Use fixed returns \(B_i\Rightarrow^* c_i D f_i\) at the indicated slots. If \(h_i\) is the value of the resulting loop to slot \(i\) and \(P_{ij}\) the \emph{original} word between slots \(i,j\) in order, then \[
                            d(f_i P_{ij} c_j)=h_i^{-1}h_j .
                            \tag{D.3}\label{eq:D3}
\] For each pair separately use the original tree with just those two returns. Other off-path changes do not alter the loop values. In particular the values of successive gaps multiply in any one actual configuration of slots, even when the intermediate slot in the longer gap retains its original word.

Call an emission admissible if it comes from an admissible loop. If \(r\) is a right emission of such a loop \(R\) and \(\ell\) a left emission of such a loop \(L\), then inserting the loops at the two slots of \(P\) gives a gap and \[
                         d(rP\ell)=g(R)^{-1}d(P)g(L).
                         \tag{D.4}\label{eq:D4}
\]

\begin{lemma}[Simultaneous fillings]\label{res:fillings}

For any finite lists of gaps \(P_i,Q_j\), one can take a single \(U\in K_D\) such that all \(U P_i\) are admissible left emissions and all \(Q_j U\) are admissible right emissions. The corresponding group values are \(d(P_i)\) and \(d(Q_j)^{-1}\).

\end{lemma}

\begin{proof}

Keep a single open \(D\) slot in a context rooted at \(D\), initially the trivial one. Maintain the assertion that \emph{every} filling of that slot gives a word satisfying every test already imposed. Descending farther into the slot always preserves this assertion.

For a new left test \(P\) choose a context \(D\Rightarrow^*a D P D b\). In the open slot first use \(H\), then the two-hole context \(D\Rightarrow^* u D h D v\) of Section~\ref{sub:D-1}. Let \(F\) be the whole prefix before the first of the new slots. It is an admissible left emission, by following the descent to that slot. The word \(aF\) is an ordinary left-loop emission, so by completion and rotation choose another such emission \(z\) and a word \(T\) with \(T,zaFT\in K_D\). Put \(zaFT\) in the first slot and leave the second one open.

To check the assertion, take \emph{any} filling of that second slot and let \(V\) be the word that would have resulted with \(T\) in the first. The actual word is \(FzaV\). Its product with \(P\) on the right is an admissible left emission. Indeed use the loop of \(F\), the loop of \(z\), then the descent to the second slot of \(a D P D b\) with first filling \(V\).

For a right test \(Q\) use \(a D Q D b\) and again insert \(H\) and a fork at the open slot. Now \(F\) is the entire suffix after the second new slot. The word \(Fb\) is a right-loop emission. Choose a right-loop emission \(z\) with \(T,TFbz\in K_D\) by completion and rotation. Put \(TFbz\) in the second slot, leaving the first open. With the same convention for \(V\), the actual word is \(VbzF\). Thus \(QVbzF\) is an admissible right emission by the loop of \(F\), the loop of \(z\) and the descent to the first slot of \(a D Q D b\) with second filling \(V\). After all tests fill the remaining slot arbitrarily, obtaining \(U\).
\end{proof}

If \(L\) has left emission \(U P_i\), follow the left slot of the \(P_i\) context by \(L\), first normalizing the outer context to start with \(H\). The result has the same left emission as its right-slot loop with filling \(U\). Thus \(g(L)=d(P_i)\). Reflect to get the right-emission identity. In particular for this common filling \(U\) and an appropriate pair of gaps, \[
                         d(P U Q)=d(P)d(Q)                         \tag{D.5}\label{eq:D5}
\] whenever \(U Q\) is such a left emission or \(P U\) such a right emission. The combined gap exists by the same insertion.

\subsection{Stable tags and supports}\label{sub:D-4}

Take a word \(W_0\) as in Section~\ref{sub:D-2}. In a finite extension of it on both sides, consider the possible tags of slots inside \(W_0\), each specifying its two cuts and its label in \(C\). Minimize their number over all finite surrounding raw extensions. Keep the entire minimizing frame \(W\), extending it as in Section~\ref{sub:D-2} to be an unbordered closed marker. The tag set \(I\) is nonempty and stable. For any one occurrence of \(W\) in any finite surrounding raw text, each \(i\in I\) can be realized there in a \(C\) tree containing the text. This follows from minimality. We do not assume independent choices at several occurrences.

At a tag \(i\) of label \(B_i\), use a fixed return \(B_i\Rightarrow^* c_i D f_i\). Write \(b_i\) for the prefix of \(W\) before the tag followed by \(c_i\), and \(a_i\) for \(f_i\) followed by the suffix after the tag. If \(W X W\) has tags \(i,j\) simultaneously in one tree, then \(a_i X b_j\) is a gap. Indeed prepend a return from \(D\) to the root of that tree and use the fixed returns at the two slots.

For precision let \(o,t\) be the initial and final vertices of \(D\) and \(p\) the base of \(W\). A gap goes from \(t\) to \(o\), and \(a_i:t\to p\), \(b_i:p\to o\). For raw \(x:p\to o\) and \(y:t\to p\) define \[
        A(x)=\{i:a_i x\text{ is a gap}\},\qquad
        B(y)=\{i:y b_i\text{ is a gap}\}.
\] By \eqref{eq:D4}, \(A(x)\subseteq A(x\ell)\) under admissible left extensions and \(B(y)\subseteq B(r y)\) under admissible right extensions. Call a support saturated if no such extension can enlarge it. We can always saturate by finitely many extensions, and a saturated support remains saturated and unchanged under any further extension. The same outer extension can simultaneously saturate any finite list of supports of the same orientation. For example when \(y W X W z\) is a gap, extend it on both sides to saturate \[
                     B(y),\ B(y W X),\ A(z),\ A(X W z).
\] The whole gap and all previously possible marked slots in that context persist, by attaching the loops at the two outer \(D\) holes. Nonempty saturated supports on both sides exist by taking arbitrary \(C\) trees containing a marker and surrounding them with two additional independent \(D\) holes, possible by branching.

\emph{Tests using the common fillings.}

Take \(A(x)\) and \(B(y)\) saturated. Choose \(U\) as in Section~\ref{sub:D-3} simultaneously for the gaps \(a_i x\) as right tests and \(y b_j\) as left tests. Consider \[
                              W x U y W.
\] For any pair of tags \(i,j\) realized there, \[
                  i\in A(x)\quad\Longleftrightarrow\quad j\in B(y).
                                                                    \tag{D.6}\label{eq:D6}
\] Indeed the gap \(a_i x U y b_j\) exists. If \(i\in A(x)\) then \(a_i x U\) is an admissible right emission. Hence \(j\in B((a_i x U)y)=B(y)\). The other implication uses the admissible left emission \(U y b_j\). On this event \eqref{eq:D5} gives \[
                     d(a_i x U y b_j)=d(a_i x)d(y b_j).           \tag{D.7}\label{eq:D7}
\]

\emph{Phases.}

Suppose \(y W z\) is a gap, with \(B(y)\) and \(A(z)\) saturated. We claim \[
            B(y)=A(z),\qquad
            d(y W z)=d(y b_i)d(a_i z)\quad(i\in B(y)).            \tag{D.8}\label{eq:D8}
\] Choose any nonempty saturated outer supports \(A(x), B(v)\). Use the test word \[
                         W x U y W z V v W .
\] Here \(U,V\) give the two successive tests above. Require also \(U y W z\) to be an admissible left emission and \(y W z V\) an admissible right emission, possible by adding these tests for the fixed full gap \(y W z\). For any actual tags \(c,i,e\), the preceding test gives \[
      c\in A(x)\iff i\in B(y),\qquad i\in A(z)\iff e\in B(v).
\] But \(c\in A(x)\) is also equivalent to \(e\in B(v)\). For example, when \(c\in A(x)\) the whole right emission \((a_c x U)(y W z V)\) prepended to \(v\) does not enlarge \(B(v)\), and the outer gap exists. The reverse implication uses \((U y W z)(V v b_e)\). Thus \(i\in B(y)\) if and only if \(i\in A(z)\). Every \(i\in I\) occurs by stability of the central marker.

When these memberships hold, the outer gap has value \[
                     d(a_c x)d(y W z)d(v b_e)
\] by \eqref{eq:D4}. By the three-slot identity \eqref{eq:D3}, its value is also the product of the consecutive gap values \[
                     d(a_c x)d(y b_i)d(a_i z)d(v b_e).
\] Cancel to obtain \eqref{eq:D8}.

More generally, if saturated \(B(y),A(z)\) intersect, they coincide, even if \(y W z\) was not known to be a gap. Take the same three-marker test, requiring only the two successive tests above. At the central marker realize any tag in the intersection. Both outer tags are active in the tests, so the resulting outer gap is \[
                           r\ y W z\ \ell
\] with admissible \(r=a_c x U\) and \(\ell=V v b_e\). Apply \eqref{eq:D8} to this enlarged gap. The supports do not change. In particular \(d(y b_i)d(a_i z)\) is independent of \(i\) in the common support by \eqref{eq:D4}.

Every tag belongs to some common support in \eqref{eq:D8}. Use a \(C\) tree containing that tag, enclose this tree between two independent \(D\) holes by branching, then saturate on both sides. Thus any two nonempty saturated supports that intersect coincide, using an opposite support through a common tag if necessary. The resulting partition of \(I\) defines the \emph{phases}.

For each phase \(S\) choose a reference tag \(i_S\). There are fixed \(e_i\in G\) with \(e_{i_S}=1\) such that, for every saturated \(B(y)=S\) or \(A(z)=S\), \[
          d(y b_i)=d(y b_{i_S}) e_i,\qquad
          d(a_i z)=e_i^{-1}d(a_{i_S} z)\qquad(i\in S).           \tag{D.9}\label{eq:D9}
\] Indeed the product of the two left sides is independent of \(i\) for any such \(y,z\) by the preceding paragraph. Fixing one \(y\) and then one \(z\) gives \eqref{eq:D9}.

\subsection{Transport between two markers}\label{sub:D-5}

For any raw connecting word \(X\), use two disjoint occurrences \(W X W\). Every pair of actual tags \(i,j\) in them lies between independent \(D\) holes, by branching around the containing \(C\) tree. Thus there is a gap \[
                              y W X W z
\] with this actual pair present, where \(B(y),B(y W X),A(X W z),A(z)\) are simultaneously saturated by Section~\ref{sub:D-4}. The phases of the two tags are necessarily \[
                     S=B(y)=A(X W z),\qquad
                     T=B(y W X)=A(z).                            \tag{D.10}\label{eq:D10}
\] Indeed use the first and last external holes with each internal tag separately to get the memberships, then \eqref{eq:D8}.

Suppose another actual pair \(i',j'\) at \(W X W\) has \(i'\in S\). Then \[
                         a_{i'} X W z
\] is a gap, by \(S=A(X W z)\). Moreover \(a_{i'} X b_{j'}\) is a gap by the second actual pair. Saturate \(B(a_{i'}X)\) by prepending a right emission \(r\) of an admissible loop \(R\). Thus \(j'\in B(r a_{i'}X)\). Apply \eqref{eq:D8} to the full gap \(r a_{i'} X W z\). This gives \[
 B(r a_{i'} X)=A(z)=T,\qquad
 d(r a_{i'} X W z)=d(r a_{i'} X b_{j'})d(a_{j'} z).
\] Hence \(j'\in T\) and the two factors \(g(R)^{-1}\) cancel. Using \eqref{eq:D9} on the two \(A\) supports gives \[
             e_{i'}d(a_{i'} X b_{j'})e_{j'}^{-1}
                  =d(a_{i_S} X W z)d(a_{i_T} z)^{-1}.             \tag{D.11}\label{eq:D11}
\] This single comparison proves both uniqueness of the target phase and independence of the transition value at every such pair, since the first pair itself can be used as \(i',j'\). Every source and every target phase occurs by stability, so the induced map of the finite partition is a permutation by surjectivity. Call the permutation \(\sigma_X\) and the value on the left of \eqref{eq:D11} \(a_X(S)\).

The permutations and readings compose exactly. On \(W X W Y W\) choose an actual tag in any prescribed initial phase, possible by stability, and choose tags at the other two actual markers in that same tree. Then \[
        \sigma_{X W Y}=\sigma_Y\circ\sigma_X,\qquad
        a_{X W Y}(S)=a_X(S)\,a_Y(\sigma_X(S)).
\] The product follows from the three-slot identity and cancellation of the middle \(e\) value. It requires no gluing of separately feasible tag choices.

\emph{Cancellation.} Let \(Q\ell\) be a gap, \(\ell\) the left emission of an admissible loop \(L\), and suppose \(d(Q\ell)=g(L)\). Then \[
                         (K_D Q)\cap C_L(D)\ne\varnothing.        \tag{D.12}\label{eq:D12}
\] Take a context \(D\Rightarrow^*a D Q\ell D z\) beginning with \(H\). Prepend an admissible loop to normalize the first-slot loop to the identity in the group. Retain the notation for the new context. By exactness of the kernel in Section~\ref{sub:D-1}, choose \(X,a X\in K_D\). Using \(X\) as first filling, the second-slot loop \(R\) has left emission \(a X Q\ell\) and \(g(R)=g(L)\). Choose \(J\) with \(L J\) and \(R J\) in the kernel, taking \(J\) nonempty if necessary by appending a nonempty kernel loop obtained by extending \(H\).

Write \(u,v\) for the emissions of \(L J\). The left emission of \(R J\) is \((a X Q) u\). The four-word construction of Section~\ref{sub:D-1} applied to the left emission of \(R J\) and the right emission of \(L J\) provides \(Z\) with \[
                 Z,\quad Z v,\quad (a X Q)u Z,\quad(a X Q)u Z v\in K_D.
\] Also \(u Z v\in K_D\) by the loop \(L J\). Thus \(a X Q\in C_L(D)\), proving \eqref{eq:D12}. No loop with left emission \(a X Q\) alone is required.

\emph{Every phase has a witness of infinite order.}

Use \(W,I,a_i,b_i,e_i\) from Section~\ref{sub:D-4}. For a phase \(S\) take any tag \(i\in S\). By the realization of that tag and a return from \(D\) choose a complete \(D\) word \[
                           T=P W R
\] whose tree has this tag in the indicated copy of \(W\). Replacing that slot by its fixed return to \(D\) gives an actual context \[
                         D\Rightarrow^* P b_i\ D\ a_i R.          \tag{D.13}\label{eq:D13}
\]

Read along the periodic word \((T b)^\infty\) from one indicated occurrence of \(W\) to the next. The phase transport is a permutation with a group multiplier at each phase. We claim that \emph{no positive power} returns \(S\) to itself with multiplier the identity. Suppose a power \(k\ge1\) did so. Between those two indicated copies of \(W\) the intervening literal word is \[
                          X=R b (T b)^{k-1} P.
\] In an actual \(C\) tree containing \(W X W\), realize tag \(i\) at the \emph{last} marker by stability. Take any available tag \(j\) at the first. Since the permutation fixes \(S\) we have \(j\in S\). The transport rule gives \[
                       d(a_j X b_i)=e_j^{-1}e_i.
\]

Saturate \(A(X b_i)\) by appending an admissible left emission \(\ell\) of a loop \(L\). The saturated support contains \(j\) and thus is exactly \(S\). By \eqref{eq:D4} and \eqref{eq:D9}, \[
  d(a_i X b_i\ell)
       =e_i^{-1} e_j d(a_j X b_i\ell)
       =e_i^{-1} e_j d(a_j X b_i)g(L)=g(L).
\] Now \eqref{eq:D12} gives \(Y a_i X b_i\in C_L(D)\) for some \(Y\in K_D\). Apply \eqref{eq:D13} to both witnessing words. This gives the continuation \[
                 (P b_i Y a_i R)b(T b)^{k-1}\in C_L(D),
\] contradicting \eqref{eq:D1}. Note that the initial and final tags were \emph{not} prescribed simultaneously. Saturation is used precisely at the uncontrolled initial tag.

In particular a positive power of the list between consecutive indicated occurrences has identity permutation on all phases, and its multiplier at \(S\) has infinite order. We also have the following finite restriction on complete words. Suppose full copies of \(W\) occur in a complete \(C\) word within bounded distances of both ends. Choose tags at these two copies. Prepend a fixed descent from \(D\) starting with \(H\) to the root of the tree. The first tag coordinate \(h_i\) in \eqref{eq:D3} is determined by a bounded left emission and the last by a bounded right emission. Here the bounds include the fixed returns from the tags to \(D\). Thus \eqref{eq:D11} between these markers has value in a fixed finite set, using the phase of the first tag. The same product is obtained by following all intervening occurrences, by composition.

\subsection{A universal finite graph of contacts}\label{sub:D-6}

In case U take the orientation in which the finite graph of Section~\ref{sub:D-2} presents all paths. Use the construction of Section~\ref{sub:D-1} in \emph{this} orientation, with \eqref{eq:D1} in that orientation. Include \(H\) and its connectors in the finite graph. Write \(o\) for the initial vertex of \(D\).

For each \(X\)-loop word \(s\) at \(o\), write \(R(s)\) for its transition relation in the finite graph restricted to controls over \(o\), including empty closures. These relations form a finite monoid whose elements are all nonempty by universality. Choose a minimal-ideal element, realize a path for it, prepend a connector from \(D\) beginning with \(H\) and append a connector back to \(D\). A positive power of the resulting loop gives a nonempty word \(r\) with idempotent relation \(e\) in the minimal ideal. We have \((D,D)\in e\), with a specified realization of \(r\) beginning with \(H\). For the relation monoid \(S\) the corner \(e S e\) is a group with identity \(e\), since for each \(c\in e S e\) there are \(p,q\in e S e\) with \(p c q=e\) by minimality.

Choose two distinct first-return paths \(s_0,s_1\) at \(o\). These exist since otherwise strong connectivity would make all paths out of \(o\) initial segments of repetitions of one fixed return, contrary to positive entropy. Use a marker \[
                M=M_- M_+,\qquad
                M_-=s_0^N s_1 r r,\qquad M_+=r r s_1^N
\] where \(N\) exceeds the number of first-return factors in \(r^4\) plus two. This marker has no proper border. At the level of first returns the initial run \(s_0^N\) cannot occur again and a short border is excluded by the final run. Any overlapping occurrence on the edge graph would start at an \(o\)-cut, so would give just such a return-symbol border.

A bridge is the word between the central cuts \(M_-|M_+\) of \emph{successive} occurrences. It begins and ends in \(r r\). Any list of bridges is possible, since any extra occurrence crossing the prescribed marker would overlap it. Each bridge has image \(f=R(\text{bridge})\) in \(e S e\). Let \(P\) be the subgroup generated by these images. In fact \(P=e S e\). For each loop word \(x\) at \(o\) read \(M_+ r x r M_-\) between two designated marker centres, allowing any further intervening occurrences. Its relation is \((R(M_+)e)(e R(x)e)(e R(M_-))\), ranging over all of \(e S e\) by left and right multiplication by fixed group elements. Each is a product of bridge images. Choose a finite list of bridges generating \(P\). We can use positive products to realize all of \(P\) by finiteness.

For a nonempty list of bridges \(z\) with \(f(z)=e\), define \(a(z)\) to be \(g\) of any \(D\) loop in \(\mathcal W\) with left emission \(z\), spelling a list by its raw word here and below. Such a loop exists. Remove the initial \(r\), leaving relation \(e\) since there were at least two copies. Use the prescribed \(r\)-contact through \(H\), then an arbitrary \(D\)-to-\(D\) path for the rest. Consequently \(a\) is well-defined, and multiplicative for concatenations of lists of image \(e\).

For any \(X\)-loop word \(s\) at \(o\) ending in \(r\), one may prefix it by a path to obtain a \(D\)-loop left emission. Indeed choose \(z\) with \(e R(z)e=(e R(s)e)^{-1}\) and use \(r z r s\), whose relation is \(e\). Similarly any word beginning in \(r\) can be extended on the right to a \(D\)-loop emission. Choose a loop \(D\Rightarrow^*x D y\) with \(x\) ending in \(M_-\), and a complete word \(T\in K_D\) beginning in \(M_+\) by filling a second such loop.

The periodic reading with word \(T y b x\) has a marker centre at every period boundary. It gives a nonempty bridge list from one such centre to the next. Some power \[
                           z_0=(T y b x)^k
\] has \(f(z_0)=e\). The value \(a(z_0)\) has infinite order. Otherwise some \(z_0^m\) lies in \(C_L(D)\) by exactness. Apply the \(x,y\) context to the two witnessing \(D\) words. This gives a continuation by \((x T y b)^{km}\) at \(D\), contradicting \eqref{eq:D1} since \(x T y\in K_D\).

Assign at each marker centre a register in \(P\), multiplying on the right by the bridge image when passing to the next centre. Suppose these markers are now at bounded distances and each register value occurs with bounded gaps. Both conditions will be enforced in Section~\ref{sub:D-7}. For every fixed \(q\in P\) define a reading which records \(a(z)\) at the end of each first return of this register from \(q\) to \(q\), \(z\) being the list of bridges of that return. Place the recording on the \emph{end edge of the full marker} whose centre is the return, identity elsewhere. This only requires a bounded memory.

On such a graph every path spelling a sufficiently long word \(T\) of a reachable grammar label \(B\) has, for at least one \(q\), its \(q\)-reading in a fixed finite subset of the group. Choose a branching contact at \(D\) with an independent \(B\) slot on its left arm, possible by branching and reachability. This gives loops \[
                       D\Rightarrow^* u T v\ D\ w,
\] with \(u,v,w\) fixed for \(B\) and all \(T\in K_B\). Prepend two copies of the prescribed \(r\)-loop and append one copy. The resulting left arm is \(r r u T v r\) with relation \(c\in e S e\). The arbitrary slot does not have to be a path of the finite contact graph. For each possible \(c\) choose a fixed \(D\) loop with left emission \(d_c\) of relation \(c^{-1}\), by a positive power of an example of \(r r u T v r\) of this relation. Thus \[
                        r r u T v r d_c                          \tag{D.14}\label{eq:D14}
\] has relation \(e\) and is the left emission of a \(\mathcal W\)-loop. Its \(g\) value is determined by \(B,c\) since its right emission is fixed.

Consider the marker centres in \(T\) whose complete markers are internal. At the first such centre the prefix of \eqref{eq:D14} has relation \(\gamma\in e S e\), since it begins and ends with \(r\). At subsequent centres these prefix relations are updated by precisely the same right multiplications as the displayed phase register. If the first register is \(p\), the prefix relation at any of these centres with register \(p'\) is \(\gamma p^{-1}p'\). Thus the fixed phase \(q=p\gamma^{-1}\) has prefix relation \(e\) whenever it occurs among these centres. The first and last occurrences of that phase are within a bounded distance of the respective ends of \(T\). Split \eqref{eq:D14} at those two centres into \(P_0 z Q_0\). Now \(R(P_0)=e\), \(f(z)=e\) and \(R(Q_0)=e\). For the last equality use \(e R(Q_0)=e\) and \(R(Q_0)=e R(Q_0)\) since \(Q_0\) starts in \(r\). Both \(P_0\) and \(Q_0\) are left emissions of \(\mathcal W\) loops. For each one remove the first of its two initial copies of \(r\), keeping relation \(e\), and realize the first copy by the prescribed \(H\) loop.

Thus the value in \eqref{eq:D14} is the product of the two exterior values with \(a(z)\) between them. The exterior words have bounded lengths, so \(a(z)\) takes only finitely many values. The \(q\)-reading of the path for \(T\) between the two corresponding marker ends is exactly \(a(z)\). The two extra path fragments here have bounded lengths as well. This proves the claim for all sufficiently long \(T\). Enlarge the finite lists for the bounded exceptions.

\subsection{Simultaneous realization of the finite tests}\label{sub:D-7}

We first specify all the required paths, then impose gap bounds. Index the components under consideration by \(i\). Components missing a factor as in Section~\ref{sub:D-2} only require the inclusion of that factor in a common marker. In every other component write \(W_i\) for its unbordered closed marker, with the distinguished cut at its centre in U and at its end in P. A bridge runs between successive distinguished cuts. Any list of bridges is possible, since a new occurrence crossing the joining marker would overlap it. Let \(F_i\) be the finite group generated by the individual bridge images, with group elements multiplied in physical order.

\begin{itemize}
\tightlist
\item
  In U use \(F_i=e S e\) of Section~\ref{sub:D-6} and the value \(a_i(z)\) for any bridge list of identity image. For each register value \(q\) we record this value on first returns to \(q\). There is a bridge list \(z_i\) of identity image with \(a_i(z_i)\) of infinite order.
\item
  In P take \(F_i\) to be the group of bridge permutations of Section~\ref{sub:D-5}. A list \(z\) has a multiplier \(a_i(z,s)\) for each starting phase \(s\), multiplying along the successive transported phases. With the register \(f\) at the preceding marker, the reading indexed by \(s\) records the multiplier for the next bridge at phase \(s f\), using right action notation. Every actual phase at the first marker in a word is thus attained by one of the readings. By Section~\ref{sub:D-5} for each \(s\) there is a list \(z_{i,s}\) of identity permutation with \(a_i(z_{i,s},s)\) of infinite order.
\end{itemize}

If case U was obtained on the reversed graph take the reversed marker and use inverse group images on bridges traversed in physical order. On lists of identity image use the inverse multiplier of the reversed list. This is multiplicative, and the witnesses still have infinite order. The register in reverse follows the original rule since the updates are invertible. The bounded-product conclusion of Section~\ref{sub:D-6} is unchanged up to inversion and bounded end fragments. In either orientation a centre is represented at the final edge of the containing marker.

Choose an unbordered closed marker \(M\) containing a designated full occurrence of every \(W_i\) as well as the missing words above. Strong connectivity gives the closed word through the desired pieces. To make it unbordered, surround it in first-return notation at its base with a sufficiently long initial run of one first return, then a different first return before the word, and a sufficiently long final run of that second return, as in Section~\ref{sub:D-2}.

Between successive \(M\) occurrences, take as simultaneous image the tuple in \(\prod_i F_i\) of the individual images between the designated \(W_i\) occurrences. This includes all additional occurrences of \(W_i\) in between. Let \(F\) be the subgroup generated by these images. Every element is realized by a list of \(M\) bridges since the group is finite. The projection to every \(F_i\) is onto. Indeed read between two copies of \(M\), inserting in the middle a chosen \(W_i\) occurrence, any list of \(W_i\) bridges returning to another such occurrence, and fixed paths on either side. The individual image between the two designated occurrences is \[
                                c_i f_i d_i,
\] where \(c_i,d_i\) are fixed and \(f_i\) ranges over all of \(F_i\). Any additional \(M\) occurrences simply split this same path into a list of simultaneous bridges. It follows that a finite collection of \(M\) bridges suffices to generate \(F\) and retain all these projections onto \(F_i\).

We specify additional finite paths \emph{before} choosing the maximum gap of \(M\). At an \(M\) end, store the register vector at the designated \(W_i\) occurrences. The base value is the identity vector. Every element of \(F\) is reachable there. For each reading above we plan two closed walks from this same base, with group products differing by an infinite-order element, before the second common marker is required.

\emph{Two closed paths for each reading.}

Fix an individual reading. In U let \(q\) be its monitored register, and let \(z=z_i\). In P put \(q=1\) in \(F_i\) and \(z=z_{i,s}\) for the tested starting phase \(s\).

Between two copies of \(M\), insert copies of \(W_i\) and \(z\) exactly as just described, using \(z^k\) with \(k\ge1\) as variable list. The individual group image of \(z\) in \(F_i\) is \(1\). At the first \(M\) end arrange the register so the \(i\)-register at the first inserted \(W_i\) is \(q\). For this take an element of \(F\) with \(i\)-coordinate \(q c_i^{-1}\), possible by surjectivity, where \(c_i\) is the image from the designated occurrence to that first insertion site. Prepend a fixed \(M\)-bridge list from the identity vector to this chosen vector. Among the integers \(k\) take two distinct values producing the same \emph{simultaneous} image between the indicated \(M\) occurrences, by finiteness. It is irrelevant how the other marker occurrences behave inside those powers. Append the same list of \(M\) bridges to restore the identity vector. We have two walks based at the common marker and register, with identical raw prefix and suffix outside the insertion.

Measured at ends of \(W_i\) occurrences, the insertion begins and ends at the monitored register \(q\) in both walks. In U the recorded product over the insertion is exactly \(a_i(z)^k\), by cutting at successive visits to \(q\). In P it is exactly \(a_i(z,s)^k\). Before the insertion the readings agree if the initial histories are the same. After the insertion they agree because the \(i\) register is the same at the last inserted \(W_i\) and the reading has its own site there. In U the unfinished interval since the last \(q\)-visit resets at precisely this site. Thus common histories and identical continuations give products \(P A^k Q\) and \(P A^{k'} Q\) for this reading. Their quotient is \(P A^{k-k'}P^{-1}\), a conjugate of a nonzero power of the corresponding infinite-order element \(A\). No absolute lower bound on other systems' marker frequencies inside \(z^k\) has been assumed.

\emph{Imposing the gap bounds.}

Impose \(M\) with sufficiently large bounded gap by Lemma~\ref{res:operations}, retaining the finitely many witnesses just chosen, the generators, and any of their concatenations. If only missing words had to be treated, this first restriction alone suffices and there is no need for further registers. Every \(W_i\) now has bounded gaps. For each individual marker store the word strictly after its last end. Append the next edge, test for the suffix \(W_i\) and clear the word when the test succeeds. No later occurrence overlaps the most recent one since \(W_i\) is unbordered. These memories are determined by bounded pasts since \(M\) occurs with bounded gaps and contains a full \(W_i\). On a successful test the bridge is given by the fixed ending after the previous distinguished cut, the intervening word and the fixed beginning through the new distinguished cut.

A permutation cover updates the \(F_i\) register on the edge finishing an occurrence of \(W_i\), using its bridge from the preceding occurrence. This implements the distinguished cuts even for a centre, since the exact intervening text is known when the new marker ends. At an \(M\) end the unfinished ordinary memories are fixed. Let \(d_i'\) be the product of bridge images from the designated occurrence in \(M\) to the last one ending in it. The sheet now has coordinate \(f_i d_i'\) if the designated value was \(f_i\). This identifies the sheet bijectively with the earlier vector used in the comparison. Choose the component of the identity vector at \(M\) ends. It contains all the planned walks.

In this graph choose a closed walk \(J\) based at the common \(M\) end and identity vector which visits every individual register value at a corresponding \(W_i\) end. Indeed the projection property allows every such value at a designated occurrence by suitable bridge lists. Take two copies of this walk if needed to include full individual markers for all these visits strictly after the initial cut. Impose the single marker \(J\) with gap sufficiently large that each of the two walks for every test above followed by \(J\) can be repeated periodically. All monitored returns in U have bounded gaps now. For a U reading keep the list since the last monitored end. At a new marker end append the completed bridge. On reaching the monitored value record the group element of the accumulated list and clear it, recording the identity elsewhere. This is bounded suffix memory on the graph with the \(J\) constraint. A full \(J\) determines all these memories and resets the \(J\) clock. A P reading just uses the register immediately before the update and the new bridge. A fixed number of extra copies of \(J\) at the end of each tested walk suffices to restore any ordinary memory, without increasing the required marker gap. At the new common base vertex just after these copies, each pair of products still has a quotient of infinite order, since the extra common suffix cancels.

At either marker restriction we may retain two equal-length walks with distinct ultimate projections. From the prescribed base point of the marker, take fixed paths to and from a vertex having the two original walks, use those alternatives, and include the marker in a common prefix and suffix. Take the marker-gap bound large enough for both periodic walks. Ordinary memory can be reset using a common suffix of repeated marker walks. On a finite permutation cover, positive powers of each closed walk restore the prescribed sheet, and one common exponent preserves equality of lengths and distinctness of projections. These arguments work at any chosen base vertex of the recurrent presentation by strong connectivity.

\subsection{One reading on each branching lift}\label{sub:D-8}

Denote the new reading graph by \(Z\) and its current grammar by \(G_Z\). We now have a finite set \(J\) of readings. Each assigns to every edge an element of a group, so that the value \(\ell_j(t)\) of a path is the product in physical order. Each has two closed walks at a common vertex for which the quotient of the products has infinite order. For every sufficiently long word of \(G_Z\) at a label projecting to a member of our original list, some reading \(j\) has its product in a fixed finite set \(F_j\). This follows by projecting the derivation and applying Section~\ref{sub:D-7}.

Consider a \emph{branching} component in \(G_Z\) over a member of the list. It has finite proper lower languages, by order preservation on cycles. Fix a label \(A\) in it. Some one reading has finite image on the \emph{entire} language \(K_A\). Here the choice of reading can depend on the lifted component.

Indeed \(K_A\) has arbitrarily long words, so at least one test exists and we can include all products of the short exceptions in its finite set. Suppose all the images are infinite. By branching and strong connectivity we can form a single derivation from \(A\) with \(|J|\) independently fillable holes labelled \(A\), one for each test. At hole \(j\) take \(N\) words of distinct \(j\)-products, where \(N>\sum_j |F_j|\). With the choices at the other holes fixed, the \(N\) products of the entire word for this test are distinct by group cancellation. Thus at most \(|F_j|N^{|J|-1}\) tuples can pass test \(j\). The sum of these bounds is less than \(N^{|J|}\), a contradiction.

If \(A\Rightarrow^*u B v\), the same reading has finite image on \(K_B\) by cancelling \(\ell_j(u)\) and \(\ell_j(v)\). There are only finitely many reachable labels and components, so we can fix for each reading one finite set \(F\) containing all the required images for that reading. The condition passes to every later lift by projection. It remains to eliminate, for one reading at a time, all current bottom components for which \[
              \ell(t)\in F \quad\text{for every word of every reachable label}.
              \tag{D.15}\label{eq:D15}
\] A branching component at the very end must project to a branching component in \(G_Z\). Thus no condition on a nonbranching component in \(G_Z\) over the original list is required.

\subsection{A periodic obstruction for one reading}\label{sub:D-9}

We may use a closed walk \(z\) at \(o\) with \(a=\ell(z)\) of infinite order. Indeed, if the two products from Section~\ref{sub:D-7} are \(U,V\) with \(UV^{-1}\) of infinite order, use the second walk if \(V\) has infinite order. Otherwise use the first followed by \(k-1\) copies of the second, where \(V^k=1\). This also shows that the witness can be moved to any prescribed vertex. Join the new base to \(o\) and back by fixed paths, with and without the chosen walk in the middle. The quotient is a conjugate of \(a\).

In the group of the reading put \[
 \begin{aligned}
 D_+ &= \{g:a^i g=g a^j\text{ for some }i,j>0\},\\
 D_- &= \{g:a^i g a^j=g\text{ for some }i,j>0\},\qquad D=D_+\cup D_- .
 \end{aligned}
\] Thus \(D\) commensurates the cyclic subgroup generated by \(a\). It is a subgroup and \(D_+\) has index at most two in it. For clarity, the relation \(b^i g=g c^j\) composes with \(c^k h=h d^m\) after taking powers \(k\) and \(j\) respectively. It can be reversed using \(g^{-1}\) and can also be used with both \(b,c\) inverted. Applying this with \(b,c,d\) equal to \(a\) or \(a^{-1}\) proves the group assertions. The two signs are disjoint, since otherwise \(1\in D_-\), contrary to the infinite order of \(a\).

\emph{A bound on two exponents.} Given finite sets of choices of \(g,h\), in \[
                           a^i g a^j=h,\qquad i,j\ge0,                 \tag{D.16}\label{eq:D16}
\] the sum \(i+j\) is bounded uniformly over all solutions with \(g\notin D_-\). In fact, for a fixed pair \(g,h\) two distinct solutions comparable in the coordinate order would give, by cancellation, a relation \(a^r g a^s=g\). Neither exponent can vanish unless both do. Thus \(g\) would be in \(D_-\). A set of pairwise incomparable pairs of nonnegative integers is finite, as increasing first coordinates force strictly decreasing second coordinates. In particular, for prescribed finite sets, every solution with \(i+j\) large has both \(g\) and \(h\) in \(D\).

\subsubsection{\texorpdfstring{If every closed walk at \(o\) has product in \(D\)}{If every closed walk at o has product in D}}\label{sub:D-9-1}

Pass to a finite permutation cover on which all walks returning to a chosen point over \(o\) have products in \(D_+\). To see this explicitly, choose for each vertex \(i\) a path from \(o\) to \(i\) with product \(b_i\), using \(b_o=1\). For an edge \(e:i\to j\) one has \(b_i\ell(e)b_j^{-1}\in D\), by appending a common return path from \(j\) to \(o\) and taking a quotient. Let this normalized product act on the right on the cosets \(D_+\backslash D\), take the component of the identity coset at \(o\), and use that lift of \(o\) as the new base. Products telescope on closed walks there. Every old loop at \(o\) lifts after a positive power. Use the pullback of the original labels for the reading.

Take \(w\) to be a lifted positive power \(z^k\). Put \(b=a^k\), again of infinite order. In a descent \(A\Rightarrow^*x B y\) of a system satisfying \eqref{eq:D15} take both arms on the orbit of \(w\). Fill the hole by a word \(t\) of \(B\). We can write \[
                   u x=w^i r,\qquad y v=s w^j,
\] with \(u,r\) going from the base to the respective ends of \(x\), and \(s,v\) returning from the respective ends of \(y\) to the base. Use partial turns of bounded length. For an empty arm at a vertex off the orbit take the same fixed connecting path twice with exponent zero. We have \[
               b^i\,\ell(rts)\, b^j=\ell(ux tyv).
\] Both products in the roles of \(g,h\) in \eqref{eq:D16} lie in fixed finite sets, by \eqref{eq:D15} applied to \(t\) and \(xty\). The inner product is a returning product, hence in \(D_+\). No such element can reverse positive powers of \(b\), since that would also reverse powers of \(a\). The bound \eqref{eq:D16} with \(b\) in place of \(a\) gives bounded arm lengths, proving the hypothesis of Section~\ref{sub:C-5}.

\subsubsection{\texorpdfstring{If some closed walk \(c\) has product outside \(D\)}{If some closed walk c has product outside D}}\label{sub:D-9-2}

First, every factor \(t\) of \(z^i c z^j\) with \(\ell(t)\in F\) has length bounded by a constant \(R\) independent of \(i,j\). Extend the factor at either end by at most \(|z|+|c|\) letters to make a power of \(z\) or a word \(z^p c z^q\). The product of the extended word is in a fixed finite set. In the first case use infinite order, in the second use \eqref{eq:D16} for \(g=\ell(c)\).

Fix a large \(m\), to be chosen below, and let \(H=z^m c z^m\). On any periodic concatenation of \(z\) and \(H\) every factor of length at most \(m|z|\) is contained in some \(z^i c z^j\). If \(m|z|\ge 2R+1\), all complete subtrees of any system satisfying \eqref{eq:D15} on such a line have length at most \(R\). Indeed, the first violation in the order from leaves to root has either one terminal or two children of lengths at most \(R\), and so satisfies the preceding factor bound.

Consequently in studying descents whose two arms lie on such a line we can truncate every sibling emission at length \(R\), discarding steps with a longer emission. This gives a finite graph of descents, with each emission subdivided into unit steps. Use all choices of a complete sibling of length at most \(R\). The intermediate states have the next hole label and a bounded remainder yet to be emitted. Each can be filled by putting that remainder on the appropriate side of a complete filling of its hole. The product of every such filling lies in a common finite set, by \eqref{eq:D15} and boundedness of the remainders. This set is independent of \(m\). A step with left and right emissions \(u,v\) takes a filling \(t\) at its end to a filling \(utv\) at its beginning. Every nontrivial cycle of this graph moves both arms, by the condition on returns. In particular a common constant \(C\ge1\) works in the arm bounds \(|x|\le C(|y|+1)\) and \(|y|\le C(|x|+1)\) on every subpath, by finiteness.

We claim that for sufficiently large \(m\) \emph{no path} in any of these graphs reads an interval containing \(H\) on its left and a factor of a power of \(z\) on its right. Use the unit subdivision and restrict the path to the three consecutive pieces of \(H\). Write the left words as \(x_1=z^m,x_2=c,x_3=z^m\), the opposite words in physical order as \(y_3 y_2 y_1\). Choose one filling \(t_3\) at the end and use \(t_{i-1}=x_i t_i y_i\) successively for \(i=3,2,1\).

On the periodic right arm let \(v_i\) be the short suffix to the next turn boundary from cut \(i\), where the cuts are numbered in descent order. Then \[
             y_i v_{i-1}=v_i z^{n_i}\qquad(1\le i\le3),\quad n_i\ge0 .
\] This is an identity of words, so it holds for empty pieces too. Put \(h_i=\ell(t_i v_i)\), in a fixed finite set. We obtain \[
                 h_0=a^m h_1 a^{n_1},\qquad
                 h_1=\ell(c) h_2 a^{n_2},\qquad
                 h_2=a^m h_3 a^{n_3}.
\] The first and third equations, by \eqref{eq:D16}, give \(h_1,h_2\in D\) for large \(m\). The middle equation gives \(\ell(c)\in D\), a contradiction.

Choose this \(m\) before choosing the periodic concatenation. Apply the construction of Section~\ref{sub:C-9} with pure word \(z\) and missing observation \(H\) on the left when the right arm reads the pure orbit. Its three different distances depend only on \(C\) and the two word lengths, so the same construction works for all the truncated graphs. It gives a common period \(w\) such that all descents with both arms on its orbit have bounded length. The truncation loses no such descent by the subtree bound just proved.

\subsubsection{Successive restrictions}\label{sub:D-9-3}

Section~\ref{sub:C-5} now removes all the indicated bottom components for this reading. If we used a permutation cover, take all their lifts before that removal. Their proper lower languages remain finite by order preservation on cycles, and \eqref{eq:D15} holds by projection. For each remaining reading retain one closed walk of infinite-order product at the chosen base, lifting a positive power if the cover is used. In the sparse restriction retain this walk and the empty walk, each padded with the same suffix, using Section~\ref{sub:C-5}. The quotient of the resulting products has infinite order, which is enough to start the next step.

We have finitely many readings. At every stage the finite-image condition for a remaining reading passes to all lifts of each component assigned to it. Thus a final branching component over a member of our original list is impossible by Section~\ref{sub:D-8}. All the changes preserve order on cycles and preserve incompleteness. This proves Proposition~\ref{res:remove}\textup{(C)}. \qed

\section{Incomplete returns, contacts and full parses}\label{app:E}

This appendix studies a component with an incomplete return on a fixed reading graph. We first show how one-sided contacts on a random path stabilize, then use the incomplete return to control the number of complete words. When the path admits a full parse, the two directions give finite lists of classes and tests at the ends of long intervals. These results will be used to analyze the splits of full parses. Throughout, words and pairs of words at fixed states are counted once each, irrespective of their number of derivations.

\subsection{Paths, contexts and the obstruction}\label{sub:E-1}

Let \(X\) be a finite strongly connected directed graph. Its edges are the letters. Give the outgoing edges at each vertex strictly positive probabilities with sum one. Write \(\pi\) for the stationary vertex distribution, \(\pi_*=\min_a\pi(a)>0\), and use the two-sided stationary edge chain \((X_i)_{i\in\mathbb Z}\). The vertex \(V_i\) at cut \(i\) is the initial vertex of the edge at site \(i\). Write \[
 X_{[i,j)}=X_i\cdots X_{j-1},\qquad
 \mathcal F_i=\sigma(V_i,X_t:t<i).
\] For a path \(x\) from \(a\) to \(b\) let \[
       p(x)=\prod_{e\text{ along }x}p(e),\qquad
       p^-(x)=\frac{\pi(a)}{\pi(b)}p(x).
\] The empty path has weight one at its specified vertex. These are the probabilities in the forward law from \(a\) and the backward law from \(b\), respectively, for the word in its original order. Both multiply exactly on composable paths. The stationary probability of \(x\) at a specified cut is \(\pi(a)p(x)\). A family of prescribed words on disjoint intervals has joint probability at most the product of their forward weights, by conditioning from left to right. Given \(V_i\), the two half-lines at \(i\) are independent. When exploring backwards and stopping at a cut determined by the revealed suffix and its initial vertex, the earlier past is fresh with the backward law there. This follows by summing over possible stopping cuts.

The stationary shift is ergodic, including when the graph is periodic. See \cite{Kallenberg} for the facts about finite Markov chains, conditional expectation, martingale convergence and the ergodic theorem used below. Every compatible finite prescription has positive probability. In particular we may impose a countable family of almost sure assertions at all integer cuts and after all compatible finite prescriptions. For assertions on pasts alone, we may take almost every past at each vertex so the assertions hold after appending \emph{any} finite path from that vertex. Indeed appending a fixed path gives the backward law at its far end conditioned on the prescribed suffix.

Consider a finite productive grammar in Chomsky normal form without empty or unit rules. Every state \(A\) has prescribed initial and terminal vertices \(l_A,r_A\) and all productions respect these. Its complete language is \(K_A\). Fix a strongly connected component \(C\) of the dependency graph and consider only its states and those reachable from them. States in \(C\) are called active. We assume that all other states, called lower states, have finite languages. Let \(b\ge1\) bound their word lengths. A \emph{context} with outer state \(D\) and inner state \(B\) is a pair of terminal words \(u,v\) such that \[
                              D\Rightarrow^*u B v .
\] The descent to the indicated hole \(B\) is the spine. Each step emits the word of one complete sibling, on the left or the right. A return has identical outer and inner states. We allow the trivial descent. A context has weight \(p(u)p(v)\) even if \(uv\) is not a path.

Put \[
 \begin{split}
      C_L(A)&=\{x:T,xT\in K_A\text{ for some }T\},\\
      C_R(A)&=\{y:T,Ty\in K_A\text{ for some }T\}.
 \end{split}
\] A return \(A\Rightarrow^*x A y\) satisfies \(x\in C_L(A)\) if and only if \(y\in C_R(A)\). In fact given \(T,xT\in K_A\) use \(xT,xTy\in K_A\) and conversely use reflection. Also if \(D\Rightarrow^*p E q\) and \(E\Rightarrow^*r D s\), then \[
                          pr\in C_L(D)\quad\Longleftrightarrow\quad rp\in C_L(E).
\] Apply the second context to the witnesses \(T,prT\), giving \(rTs,rprTs\), and interchange the states for the converse.

Our obstruction is a fixed return \[
                         F=(A\Rightarrow^* f A g),\qquad A\in C ,
\] which is \emph{incomplete}. This means that no further return \(A\Rightarrow^*z A q\) has \(fz\in C_L(A)\), or equivalently \(qg\in C_R(A)\). By the rotation identity, every closed descent containing \(F\) on its spine has left emission outside its own \(C_L\) and right emission outside its own \(C_R\). For each active \(B\) fix a return \(B\Rightarrow^* f_B B \bar f_B\) containing \(F\), using strong connectivity. A projected contact is called \emph{through \(F\)} when it has a realization containing this fixed traversal of \(F\) on its spine, with arbitrary surrounding descents.

An ordinary point \((D,i)\) is admissible when \(D\in C\) and \(V_i=l_D\). Use the notation \[
 \begin{split}
 \mathcal U_{DB}&=\{u:D\Rightarrow^*u B v\text{ for some }v\},\\
 (D,i)\to (B,j)&\quad\Longleftrightarrow\quad
           i\le j,\quad X_{[i,j)}\in\mathcal U_{DB},\\
 S_D(i,j)&=\{X_{[i,j)}\text{ is a prefix of a word in }K_D\}.
 \end{split}
\] The points in a contact and the source of a prefix test must be admissible, also for zero length. A prefix may be the whole word. Say the source \emph{extends through} \(j\) on \(S_D(i,j)\). Contacts compose. A contact followed by a prefix test implies the combined prefix test. Reflection reverses the graph and paths, interchanges left and right in every production and uses the backward probabilities. A reflected contact from \((D,d)\) to \((B,b')\) at terminal vertices has \(b'\le d\) and \(D\Rightarrow^*u B X_{[b',d)}\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.83cm,y=0.74cm]
  \foreach \h/\p/\q in {0/2/4,8/4/2}{
    \begin{scope}[xshift=\h cm]
      \draw (0,0) rectangle (6,2) (0,1) -- (6,1)
        (\p,1) -- (\p,2) (\q,0) -- (\q,1);
      \node at (0.5*\p,1.5) {\(x\)};
      \node at (0.5*\p+3,1.5) {\(Y\)};
      \node at (0.5*\q,0.5) {\(T\)};
      \node at (0.5*\q+3,0.5) {\(y\)};
      \node[above] at (0,2) {\(a\)};
      \node[above] at (\p,2) {\(c\)};
      \node[below] at (\q,0) {\(b'\)};
      \node[above] at (6,2) {\(d\)};
    \end{scope}
  }
\end{tikzpicture}
\caption{Two decompositions of the text on \([a,d)\).
The occurrences of \(T\) and \(Y\) may overlap (left) or be
separated (right). Both give \(xY=Ty\).}
\label{fig:contacts}
\end{figure}

We record the deterministic consequence used below. Suppose \([a,b')\) matches \(K_D\) and \([c,d)\) matches \(K_E\) with \(a\le c\) and \(b'\le d\). Write \(T=X_{[a,b')}\), \(Y=X_{[c,d)}\), \(x=X_{[a,c)}\), \(y=X_{[b',d)}\). There cannot be contacts \[
                    D\Rightarrow^*x E u,\qquad
                    E\Rightarrow^*v D y                            \tag{E.1}\label{eq:E1}
\] one of which is through \(F\). Figure~\ref{fig:contacts} shows that \(xY=Ty\) in the given text, even for disjoint intervals. Thus \(Tyu=xYu\in K_D\) and \(yu\in C_R(D)\), excluded by the composite closed descent. We call this the crossing obstruction. For equal states at a common end, the first contact alone through \(F\) is impossible, by taking the second one trivial. There is a reflected common-start obstruction.

Write \[
 \begin{split}
 a_n&=\sum_D\sum_{w\in K_D,\ |w|=n}p(w),\qquad U=\sum_{n\ge1}a_n,\\
 T(j)&=\sum_{n\ge j}a_n,\qquad
 T_D(j)=\sum_{w\in K_D,\ |w|\ge j}p(w).
 \end{split}
\] These sums include lower states unless otherwise indicated. Their reflected versions are comparable by constants depending only on \(\pi_*\). Define \[
 P_D(n)=\Pr(S_D(0,n)\mid V_0=l_D),\qquad P_D=\lim_{n\to\infty}P_D(n).
\] The event that every prefix extends is called prefix adherence. Write \(Q_D(n),Q_D\) in the reflected orientation, for suffix adherence. Positivity of each limit is common to all active states. For example \(D\Rightarrow^*u B v\) gives \(P_D\ge p(u)P_B\) by prefixing \(u\) to the adherent future. We write \(P>0\) or \(P=0\), and similarly for \(Q\).

Here are the main conclusions of the appendix.

\begin{itemize}
\tightlist
\item
  An incomplete return implies \(U<\infty\). If the stationary line almost surely has no exhausting full parse then \(\sum_n n a_n<\infty\).
\item
  In the full-parse case \(P\) and \(Q\) cannot both be positive. Both orientations have the stabilization property proved below. In the direction with \(Q=0\) finite words certify the required contacts.
\item
  If full parsing holds and \(C\) branches, meaning that some rule has its parent and both children in \(C\), then \(T_D(n)\asymp n^{-1/2}\) at each active state. We give the associated bounds on contexts and splits, and describe the incidence of the two class lists in full parses.
\end{itemize}

In estimates, \(c,C\) with or without subscripts denote positive constants that may depend on the fixed graph, transition law and grammar. We also use \(C\) for the component, so \(|C|\) denotes its number of states. Auxiliary parameters are fixed in the indicated order.

The longest step is Theorem~\ref{res:stabilization}. A weak limit gives the class structure, but allows a sparse exceptional set of sources at any target. To exclude all sufficiently distant exceptions we will insert chains of contacts into the incoming text. In Sections~\ref{sub:E-3}--\ref{sub:E-4} we estimate the abundance of starts and the overlap of contacts on a fresh segment. In Sections~\ref{sub:E-5}--\ref{sub:E-6} we construct long chains that frequently join an earlier source to their endpoint and estimate the cost of prescribing them. In Section~\ref{sub:E-7} a backward search finds enough opportunities to insert such a chain. Sections~\ref{sub:E-8}--\ref{sub:E-10} apply stabilization to the two orientations of the grammar. In Sections~\ref{sub:E-11}--\ref{sub:E-15} we obtain finite certificates, counting estimates and a description of how the two families of classes correspond. Section~\ref{sub:E-16} gives quantitative split estimates with a restriction on how much of the line is visible.

\subsection{Incoming contacts and their classes}\label{sub:E-2}

We work in one orientation. The next six sections are independent of incompleteness. For active \(D,B\) put \[
 \begin{split}
 \tau_{DB}(j)&=\Pr((D,0)\to(B,j)\mid V_0=l_D),\\
 R_D(N)&=\sum_{j=1}^N P_D(j),\qquad
 J_D(N)=\sum_{B\in C}\sum_{j=1}^N\tau_{DB}(j),\\
 J_N&=1+\sum_{j=1}^N\tau_{HH}(j)
 \end{split}
\] for a fixed reference state \(H\in C\). A \emph{forcing word} is a nonempty path such that every occurrence in a complete tree rooted in \(C\) contains the start of an active node of that tree. The initial cut is included and the final cut is excluded. A point \(v\) is \emph{live} on the event \(G_v\) that it receives contacts from arbitrarily early cuts. This is decided by the past at \(v\). For two points write \(M(v,w)\) when they have a common live predecessor, using contacts.

\begin{theorem}[Stabilization]\label{res:stabilization}

Suppose \(J_N\to\infty\) and at least one of the following holds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There is a forcing word.
\item
  We have \(U<\infty\) and \(J_N\ge c\sqrt N\) for some \(c>0\) and every sufficiently large \(N\).
\end{enumerate}

Almost surely \(M\) is an equivalence relation on the live points, with a finite deterministic number \(s\ge1\) of classes. The classes are known from the past at any cut and transported bijectively on appending letters. The stationary process marking one of them uniformly is ergodic. Each class has live points of every active state arbitrarily early and late. At every live target \(v=(B,j)\) there is a finite distance threshold, measurable in \(\mathcal F_j\), such that \[
 \left.\begin{array}{l}
 (D,i)\text{ is live in the class of }v,\quad S_D(i,j),\\
 j-i\text{ is at least the threshold}
 \end{array}\right\}
                   \quad\Longrightarrow\quad (D,i)\to v.         \tag{E.2}\label{eq:E2}
\]

\end{theorem}

We prove the class assertions here and \eqref{eq:E2} in Sections~\ref{sub:E-3}--\ref{sub:E-7}. The proof of the class assertions needs only \(J_N\to\infty\) and the comparison below.

\subsubsection{A comparison of sums}\label{sub:E-2-1}

Whenever there is a forcing word or \(U<\infty\), for all active \(D,B\) we have \[
        1+\sum_{j=1}^N\tau_{DB}(j)
          \asymp 1+J_D(N)\asymp 1+R_D(N)\asymp J_N.              \tag{E.3}\label{eq:E3}
\] Indeed the sums of contacts compare by prepending and appending fixed contacts. These cost a positive factor in probability and a bounded length shift, changing a sum by at most a bounded additive amount when the shift is removed. Also \(\tau_{DB}(j)\le P_D(j)\).

With a forcing word, after any successful prefix test from \(D\) we can prescribe at most \(L\) further edges, with conditional probability at least \(\delta>0\), to obtain a failure of extension or a contact to \(H\) at a strictly later cut among these \(L\) edges. To see this, simulate a nonempty bounded connector to the start of the forcing word, followed by that word. Use this simulation if it cannot extend. Otherwise choose a witnessing tree, prescribe the simulation up to some active start within the forcing word and then a fixed contact from its state to \(H\). All options have bounded lengths and uniformly positive probabilities. Thus \[
             P_D(n+L)\le(1-\delta)P_D(n)
                              +\sum_{j=n+1}^{n+L}\tau_{DH}(j).
\] Summing gives the desired reverse comparison.

Alternatively suppose \(U<\infty\). On \(S_D(0,j)\) choose the deepest active ancestor of the letter at site \(j-1\) in a witnessing tree. Its start \(i<j\) gives a contact from the source. Either \(j-i\le b\), or the letter lies in a lower right child and the complete left sibling begins at \(i\) and ends in \([j-b,j-1]\). Its word and the preceding contact use disjoint edges. For each left sibling length there are at most \(b\) possible values of \(j\). Consequently \[
            R_D(N)\le b(1+U)\sum_{B\in C}\sum_{i=0}^N\tau_{DB}(i).
\] This proves \eqref{eq:E3}.

\subsubsection{A weak limit}\label{sub:E-2-2}

Write \(\pi_D=\pi(l_D)\). For a fixed target \(v\) let \(I_v(n)\) be the indicator of \((H,-n)\to v\), taken zero if the proposed source is after \(v\). Under the hypotheses of the theorem, \[
      F_{v,N}=\frac1{J_N}\sum_{n=1}^N I_v(n)
         \ \rightharpoonup\ c_*\mathbf 1_{G_v}\quad\text{weakly in }L^2,
        \qquad c_*=\frac{\pi_H}{\Pr(G_{(H,0)})}\in(0,\infty).       \tag{E.4}\label{eq:E4}
\] For \(v=(D,0)\) and \(k<l\), \[
 \mathbb E I_v(k)=\pi_H\tau_{HD}(k),\qquad
 \mathbb E[I_v(k)I_v(l)]\le\pi_H P_H(l-k)\tau_{HD}(k).
\] Indeed the earlier source must extend through cut \(-k\). Condition at that cut, retaining the requirement \(V_{-k}=l_H\) in the earlier prefix test until the later contact probability is factored off. This proves uniform \(L^2\) boundedness by \eqref{eq:E3}. Shifting the target a fixed number of sites alters the summation endpoints by only a bounded amount.

Pass to a subsequence with simultaneous weak limits \(\phi_D\) at cut zero, for all active \(D\). Each limit is a nonnegative function of the past, vanishing off the corresponding live event by pointwise convergence there and the \(L^2\) bound. Since \(\mathbb E \phi_H=\pi_H\), liveness has positive probability at \(H\) and hence at every active state by fixed contacts. For \(y\in\mathcal U_{DB}\), \[
                            \phi_B(\xi y)\ge \phi_D(\xi)
\] on almost every past \(\xi\) ending at \(l_D\). In fact composition gives this inequality before taking limits with loss at most \(|y|/J_N\), and appending \(y\) gives a bounded pullback on \(L^2\) since its conditional suffix probability is positive.

The essential suprema on the respective admissible pasts therefore have one value \(c\), possibly infinite at first. For finite \(0\le a<c\) put \[
             \eta=\min_D\Pr(\phi_D>a\mid V_0=l_D)>0.
\] Expose the last \(k\) letters of the past at \(B\). Whenever they admit an incoming contact from some \(D\), the conditional chance of \(\phi_B>a\) is at least \(\eta\) by the backward Markov property. On \(G_{(B,0)}\) this occurs for arbitrarily large \(k\). Martingale convergence of the conditional probability to the indicator gives \(\phi_B>a\) almost surely on that event. A countable choice of \(a\) gives \(\phi_B=c\) there, and the mean at \(H\) fixes \(c=c_*\). This proves \eqref{eq:E4} by uniqueness of all weak subsequential limits.

For any fixed past event \(E\) at a source, any bounded raw-line test \(\psi\) and the translate \(E_i\) to cut \(i\) we also have \[
 \frac{1}{J_N}\sum_{n=1}^N
       \mathbb E[\psi\mathbf 1_{E_{-n}} I_v(n)]
   \ \longrightarrow\
 c_*\Pr(E\mid V_0=l_H)\mathbb E[\psi\mathbf 1_{G_v}].              \tag{E.5}\label{eq:E5}
\] For a cylinder test the source past factors off conditionally at the prescribed vertex for all large \(n\). Approximate \(\psi\) in \(L^2\) and use the uniform \(L^2\) bound of \eqref{eq:E4}. In particular the coefficient on the right is one for the liveness test at the source.

\subsubsection{The common-predecessor relation}\label{sub:E-2-3}

For fixed \(v,w\), \[
    \frac{1}{J_N}\sum_{n=1}^N
      \Pr\{M(v,w),\ I_v(n)\ne I_w(n)\}\ \longrightarrow\ 0 .      \tag{E.6}\label{eq:E6}
\] On the event that a given \(u\) witnesses the relation, a hit at \(u\) implies both hits. All three normalized hit counts restricted to this event have the same limiting expectation by \eqref{eq:E4}. Use finitely many possible witnesses first, then let the list increase and apply the uniform \(L^2\) bound to the remainder.

On \(M(v,w)\cap M(w,t)\) the two pairs of indicators agree up to vanishing normalized error by \eqref{eq:E6}. If \(M(v,t)\) fails, no live source can hit both. Apply \eqref{eq:E5} at \(w\) with \(E\) the liveness test at the source and \(\psi\) the indicator of this combined event. Its probability is zero. This gives transitivity. Reflexivity on live points and symmetry are immediate. A contact from a live point preserves liveness and class by composition.

Every live point receives contacts from arbitrarily early live points of state \(H\) almost surely. Otherwise test \eqref{eq:E5} on the event of failure within \(G_v\). The normalized live-source counts tend to zero there, and the uniform \(L^2\) bound makes their restricted expectations tend to zero as well, a contradiction. This works for every choice of \(H\) by \eqref{eq:E3}. Inductively every finite collection in the same class has arbitrarily early common live predecessors. In particular every class has representatives before every cut. The relation on points through a cut involves only that past, so old classes stay distinct and there is a bijection to the list at every later cut.

For finiteness, choose one representative of each class visible in \([-K,0]\) by a fixed enumeration of the finitely many candidates. For a fixed \(n>K\), hits from a live source \((H,-n)\) to distinct representatives are mutually exclusive, and any such hit requires \(S_H(-n,-K)\). Thus the expected sum of all these hits for \(n\le N\) divided by \(J_N\) is bounded as \(N\to\infty\) independently of \(K\), using \eqref{eq:E3} and discarding the first \(K\) terms for fixed \(K\). By \eqref{eq:E5} at each candidate with the representative selection event as test, the limit is the expected number of represented classes. Exhaustion proves finiteness. Shift ergodicity and positive liveness yield a deterministic number \(s\ge1\) of classes.

Number the classes from the past by the first representatives in some enumeration backwards from the cut. While this numbering may change along the line, the classes are transported by the preceding bijections. Choose one uniformly on each raw line, keeping the same class as the cut changes. This gives a stationary marked process. Its raw future at each cut has the ordinary Markov law from the current vertex given the marked past. Indeed the class chosen at this cut is uniform given the entire raw line, and the earlier marks are determined by this one and the past.

This process is ergodic. Any invariant event is measurable modulo null sets in the marked past through every cut, by approximation by finite tests and translation far into the past. At a live point one may therefore test from the raw past whether selecting its own class gives that event. The test propagates along contacts. If the invariant event has positive probability, this test has positive probability at some state by countability, and then at \(H\) by prescribing a fixed contact. Use this past test for \(E\) in \eqref{eq:E5} and failure of the test at a live target for \(\psi\). The left side is zero, hence the test holds almost surely at every live target and the invariant event is conull.

The marked ergodic theorem now gives arbitrarily early and late live representatives of every active state in each class. Each class has arbitrarily early live sources extending through any prescribed cut, by taking predecessors of representatives at or after that cut. These conclusions hold simultaneously for all classes since the uniform mark gives each positive mass on every typical line.

\subsection{Intervals without starts and an abundance estimate}\label{sub:E-3}

A tree \emph{extending through} prescribed intervals starts at or before the first of them, is rooted in \(C\) and agrees with the text from its start through the last interval. Any completion beyond that point is allowed. A start is the starting cut of an active node, counted without multiplicity.

\subsubsection{Empty intervals in one tree}\label{sub:E-3-1}

There are constants \(D\ge1\) and \(c>0\) such that for any \(t\) prescribed disjoint nonempty intervals of total length \(m\), \[
 \Pr(\text{one extending tree has no start in their union})
                       \le D^t e^{-cm}.                             \tag{E.7}\label{eq:E7}
\] If there is a forcing word, every block of sufficiently large fixed length has uniformly positive conditional chance of containing it, using a bounded connector from its initial vertex. Test successively in disjoint subblocks of the prescribed intervals, losing bounded length per interval. This gives \eqref{eq:E7}.

In the other case \(U<\infty\). Let \(c_j\) be the sum of \(p(u)p(v)\) over all contexts \((A,B,u,v)\) between active states with \(|v|=j\ge1\). Fix a word \(t_B\in K_B\) at each state. For fixed \(A,B,j\), the complete word \(u t_B v\) determines both arms. Hence \[
                   c_j\le \sum_{B\in C}p(t_B)^{-1} T(j+|t_B|)=o(1).
\] Let \(c_j^{(b)}\) be the part of this mass from contexts admitting a spine on which every individual right emission has length at most \(b\). Choose \(h\) so large that \(q=\sum_{k=h}^{h+b-1} c_k<1\). For \(j\ge h+b\) split one such spine per context at the first step where the accumulated right length reaches or exceeds \(h\). The outer context has right length \(k\in[h,h+b-1]\). The remaining spine still has bounded emissions. Composition recovers the original context and weights multiply, so \[
                         c_j^{(b)}\le \sum_{k=h}^{h+b-1}c_k c_{j-k}^{(b)}.
\] Choose \(0<\rho<1\) with \(q\rho^{-(h+b-1)}<1\). Bounding the first \(h+b-1\) values and using induction gives \(c_j^{(b)}\le D_0\rho^j\) for all \(j\ge1\). Filling the inner hole arbitrarily costs at most the further factor \(U\).

Suppose \(I=[l,r')\) has length greater than \(6b\) and contains no start in an extending tree. All active nodes meeting this interval begin before \(l\), so they form a chain. At each site \(y=l+2b\) and \(y=r'-2b-1\) choose the deepest active node containing the letter there. Its child containing that letter must be lower and on the right, since a left child of length at most \(b\) cannot reach \(y\). The node ends in \([y+1,y+b]\). Denote the first node by \(F'\) and the second by \(H'\). Their endpoints are strictly ordered, so \(H'\) is an ancestor of \(F'\). The descent between them has right length at least \(|I|-5b\), entirely inside \(I\). Each nonempty right emission is a lower sibling since its start is in \(I\). There are at most \(b^2\) choices for the two endpoints.

Do this for all prescribed intervals of length greater than \(6b\) in the \emph{same} tree. The chosen roots \(H'_i\) form an ordered forest under containment. In increasing order of the intervals they occur in postorder, since their right endpoints are strictly increasing. Thus there are at most \(4^t\) possible forests by parentheses encoding. Record also the two endpoint cuts and node states per witness, at a cost bounded by a constant to the power \(t\).

At \(H'_i\) replace each maximal strictly contained witness root by the fixed word of its state, obtaining a word \(W_i\). Each replaced root ends strictly before the end of \(F'_i\), hence lies within \(F'_i\) or in a left sibling on the descent to it. This preserves all the right emissions on that descent. The exponential bound just proved applies to \(W_i\) with the given right length.

These data recover the actual witness words and their positions. From the leaves upwards add to \(|W_i|\) the length differences between its immediate witness children and their replacements. The resulting original length and the known right endpoint fix the start. The positions of the children are now known, allowing reversal of the substitutions. Discard any inconsistent data. For fixed data the outermost root words prescribe disjoint intervals and therefore have simultaneous probability at most \[
                      \prod_i p(W_i)
                \prod_{\text{nonroot }j} p(t_{A_j})^{-1},
\] where \(A_j\) is the replaced root state. Sum independently over the \(W_i\) using the exponential bound. Absorb the recorded data, replacement costs, discarded intervals of length at most \(6b\) and the loss of \(5b\) letters per other interval into \(D^t\). This proves \eqref{eq:E7}.

We will use two consequences.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For some \(a,c_1>0\) the chance that a prescribed interval of length \(m\) admits an extending tree with fewer than \(am\) distinct starts in it is at most \(D'e^{-c_1m}\). Indeed delete the possible start positions, leaving at most \(am+1\) intervals of total length at least \((1-a)m\). Sum \eqref{eq:E7} over at most \(\sum_{j\le am}\binom mj\) choices. The extra exponential rate tends to zero with \(a\).
\item
  Fix \(0<\epsilon<1\). For some \(d_1>0\) and every sufficiently large \(h\), consider prescribed disjoint intervals of lengths \(m_j\ge 2h/\epsilon\). The chance that one extending tree has at least \(\epsilon m_j\) start-free length-\(h\) windows wholly in \emph{each} of them is at most \(\exp(-d_1\sum_j m_j)\). In each interval choose \(\lfloor\epsilon m_j/h\rfloor\) disjoint such windows by repeatedly taking the earliest available one. Each removes at most \(h\) possibilities. Their total length is at least \((\epsilon/2)\sum_j m_j\). The logarithmic cost per site of choosing these windows and the factor \(D\) per window is at most \(h_2(\epsilon/h)+(\epsilon/h)\log D\), where \(h_2(x)=-x\log x-(1-x)\log(1-x)\). This tends to zero as \(h\) increases, proving the assertion by \eqref{eq:E7}.
\end{enumerate}

\subsubsection{Many earlier starts}\label{sub:E-3-2}

For each fixed cut \(v\), almost surely in every class, \[
 \#\{i\in[v-N,v):(H,i)\text{ live in the class},\
                     S_H(i,v)\}\ \ge\ J_N^{1-o(1)}.                \tag{E.8}\label{eq:E8}
\] Put \(P(n)=P_H(n)\) and \(R(L)=R_H(L)\). On a block \([u,u+L)\) take any class specified from \(\mathcal F_u\) and carried forward. Let \(I_i\) indicate that some active state at \(i\) is live in that class. Call the block good if every suffix of integer length \(r\ge\lceil R(L)/4\rceil\) has at least \(ar\) such cuts, simultaneously in every class. Its unconditional failure probability is at most \(D'' e^{-c' R(L)}\). Indeed each class has a live source before the block extending through its endpoint by Section~\ref{sub:E-2}. In a witnessing tree all active starts in the block belong to this class. Apply consequence 1 to each suffix and sum the geometric bounds.

On a good block, summation by parts and monotonicity of \(P\) give \[
             \sum_{i=u}^{u+L-1} I_i P(u+L-i)
                   \ge a\big(R(L)-\lceil R(L)/4\rceil\big).
\] Indeed the partial sums in order of distance from the end dominate \(a(r-\lceil R(L)/4\rceil)_+\) through distance \(r\).

Let \(Y\) count live \(H\)-points in the chosen class inside the block extending through \(u+L\). At each \(i\) with \(I_i=1\), choose an available state from \(\mathcal F_i\) and prescribe a fixed contact from it to \(H\), of length at most \(D_1\) and probability at least \(\lambda>0\). Ignore the last \(D_1\) cuts. The conditional chance of extension after this prescription is at least \(P(u+L-i)\) by monotonicity and the Markov property at the new vertex. Each resulting \(H\)-point accounts for at most \(D_1+1\) prescriptions. Therefore \[
 \mathbb E[Y\mid\mathcal F_u]\ge
 \frac{\lambda}{D_1+1}
   \left(\mathbb E\left[\sum_{i=u}^{u+L-1}I_i P(u+L-i)
                      \,\middle|\,\mathcal F_u\right]-D_1\right).
\] Also \(\mathbb E[Y^2\mid\mathcal F_u]\le R(L)+2R(L)^2\). For \(i<j\) use the first prefix test up to \(j\), condition at \(j\) with \(V_j=l_H\), and use the second test from there to \(u+L\). Dropping the requirement on \(V_j\) in the first test gives the product upper bound as in Section~\ref{sub:E-2}.

If the conditional probability of goodness is at least \(1/2\), the two moment bounds and conditional Cauchy--Schwarz give a fixed positive chance that \(Y\ge c_2R(L)\) for some \(c_2>0\). Otherwise the conditional probability of a good block with \(Y<c_2 R(L)\) is at most \(1/2\). Thus for all sufficiently large \(L\) and some \(\delta>0\), \[
      \Pr(\text{good and }Y<c_2 R(L)\mid\mathcal F_u)\le 1-\delta.
\]

Put \(T_i'=(i!)^3\) and let \(N_i\) be least with \(R(N_i)\ge T_i'\). By subadditivity of \(R\) we have \(R(N_i-N_{i-1})\asymp T_i'\). Use the blocks \([v-N_i,v-N_{i-1})\). All sufficiently late blocks are good almost surely, by the unconditional bound and Borel--Cantelli. The expected number of \(H\)-starts in the block extending through its right endpoint but failing to extend through \(v\) is at most \[
       \pi_H\sum_{n=1}^{N_i-N_{i-1}}\big(P(n)-P(n+N_{i-1})\big)
                      \le R(N_{i-1}).
\] The ratios \(T_{i-1}'/T_i'\) are summable. Thus almost surely every sufficiently late successful count in any class supplies at least \(c_3 T_i'\) starts still extending through \(v\), by Markov's inequality and Borel--Cantelli.

Use the blocks indexed by \(i,i-1,\ldots,i-m_i+1\) with \(m_i=\lceil C_1\log i\rceil\), exposed in this order from left to right. Number the classes from the past at \(v-N_i\) and transport them while exposing. The probability that some class gives only good failures is at most \(s(1-\delta)^{m_i}\) by successive conditioning. Take \(C_1\) large enough for summability. Hence eventually every class has a success within each such group. Its surviving count is at least \(c_3T_{i-m_i+1}'=T_i'\exp(-O((\log i)^2))\). Since \(\log T_i'\sim3i\log i\) and \(R(N_{i+1})\asymp T_{i+1}'\), comparison \eqref{eq:E3} and monotonicity give \eqref{eq:E8} for every large \(N\).

\subsection{Propagating marks on a fresh segment}\label{sub:E-4}

We need a uniform estimate even after specifying a long previous history. A mark is a subset of admissible points, with several marks permitted at a point. In this section each mark propagates along contacts. A collection of marks is \emph{adapted} if, given the raw past and marks through cut \(i\), the future from that cut is a fresh Markov path from \(V_i\).

First take jointly stationary adapted marks on the line. For one mark the conditional probability at \((D,0)\) given the whole raw line is a function \(h_D\) of the past by adaptedness. Propagation implies \[
                            h_B(\xi y)\ge h_D(\xi)
               \quad (y\in\mathcal U_{DB})
\] almost surely on compatible pasts. The essential-supremum proof of \eqref{eq:E4} now gives a common \(c\) with \(h_D=c\) on the live event at each state. Along a contact between live points the mark indicators are therefore equal almost surely, by propagation and equality of conditional probabilities. The common-predecessor characterization shows that the mark covers whole classes of live points.

Moreover almost surely a mark occurring anywhere covers at least one live class. Otherwise condition on the invariant event that it occurs somewhere and never at a live point, if this has positive probability. The event is measurable in the joint past through every cut by approximating with finite tests and translating far to the left. This conditioning preserves adaptedness and stationarity. Thus the raw projection is again the stationary Markov law by irreducibility. Some point now has the mark with positive probability by countability. The common essential supremum above is then positive, contradicting the conditioning.

On a segment of \(m\) edges consider any initial vertex law and any adapted marks at cuts in \([0,m)\) with the propagation property for contacts within the segment. Consider these two arrangements, with \(s\) from Section~\ref{sub:E-2}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There are \(s\) pairwise disjoint colour marks and one additional mark \(D'\). A success is a point carrying \(D'\) and some colour.
\item
  There are \(s\) pairwise disjoint colour marks and two additional marks \(D',E'\), both contained in colour 1. A success is a point carrying both \(D'\) and \(E'\).
\end{enumerate}

The marks of a success must be at the same cut \emph{and state}. Fix \(0<\epsilon<1/(8(s+2))\). By Section~\ref{sub:E-2} choose \(\ell\) so large that in the stationary raw law every class has a live representative in \([0,\ell)\) with probability greater than \(3/4\). Set \(\gamma=1/(4\ell)\).

\begin{lemma}[A fresh segment]\label{res:fresh}

For each fixed integer \(h\ge1\), uniformly in the experiments just described, the probability of the following joint event tends to zero as \(m\to\infty\).

\begin{itemize}
\tightlist
\item
  Each mark, including each colour, is missing from at most \(\epsilon m\) length-\(h\) windows wholly inside \([0,m)\).
\item
  Fewer than \(\gamma m\) cuts carry a successful point.
\end{itemize}

\end{lemma}

\begin{proof}

Suppose the joint event has probability at least \(\beta>0\) on a sequence with \(m\to\infty\). Condition on it and center the segment on a uniform site, padding outside with fixed symbols and empty marks. A subsequential limit on all finite windows is stationary, since translation changes a bounded local test average by \(O(1/m)\). Compatibility, propagation, disjointness and inclusion persist as closed conditions on fixed windows.

The limit is adapted. For an edge \(e\) of initial vertex \(l(e)\) and a bounded local test \(B_i\) of past letters, \(V_i\) and marks through \(i\), the sum \[
           \sum_{i=0}^{m-1} B_i
            \big(\mathbf1_{\{X_i=e\}}
                        -\mathbf1_{\{V_i=l(e)\}}p(e)\big)
\] has second moment at most \(m\sup_i\|B_i\|_\infty^2\) before conditioning, by the martingale-difference property. The absolute conditional expectation of this sum divided by \(m\) is \(O(1/\sqrt{\beta m})\). Taking limits gives the next-edge transition law in the joint filtration, hence by iteration the fresh Markov future. Thus the limit's raw law is stationary Markov.

In this limit each mark has probability at most \(\epsilon\) of being absent everywhere, by looking at the first \(h\) sites. Hence with probability at least \(7/8\) all occur somewhere. On that event each disjoint colour covers exactly one live class by finite pigeonhole. In the first arrangement \(D'\) covers a class of some colour. In the second \(D',E'\) both cover the class of colour 1. By the choice of \(\ell\), with probability greater than \(1/2\) there is a success in \([0,\ell)\). Stationarity and the second condition of the joint event bound this probability by \(\ell\gamma=1/4\), a contradiction.
\end{proof}

\subsection{A law on chains of contacts}\label{sub:E-5}

We now construct a distribution on long chains whose density on the raw text has as small an exponential rate in the number of steps as needed. We generate the chains in forward order but use backward weights. Put \[
        \widehat\tau_{DB}(d)=\frac{\pi_D}{\pi_B}\tau_{DB}(d),
       \qquad
        \widehat J_D(L)=\sum_{B\in C}\sum_{d=1}^L\widehat\tau_{DB}(d).
\] These sums satisfy \eqref{eq:E3} up to fixed factors. Choose large integer cutoffs \(L_1<\cdots<L_M\). From a point of state \(D\) choose \(j\) uniformly in \(\{1,\ldots,M\}\), then choose a pair \((x,B)\) with \(x\in\mathcal U_{DB}\), \(1\le |x|\le L_j\), with conditional probability \[
                                 p^-(x)/\widehat J_D(L_j).
\] This is normalized since each such \(x\) goes from \(l_D\) to \(l_B\). Append \(x\) and continue at \(B\). Call a step under this rule a jump.

Start at any specified state, take \(k\) jumps and let \(q_{k,B}(x)\) be the joint probability that their concatenation is \(x\) and their final state is \(B\). Attach a fresh backward past from the initial vertex before the chain. Place the chain end at cut zero. The subprobability with final state \(B\) has density \[
         Z_{k,B}=\sum_{n=1}^{k L_M}
            \frac{q_{k,B}(X_{[-n,0)})}{p^-(X_{[-n,0)})}
\] relative to the backward law at \(l_B\).

\begin{lemma}[The second moment]\label{res:second-moment}

Given any \(\zeta>0\), choose \(M\) and the cutoffs independently of \(k\), with \(L_1\) arbitrarily large, so that uniformly in the states \[
                       \mathbb E^-_{l_B} Z_{k,B}^2
                                  \le C_\zeta(1+\zeta)^{2k}.       \tag{E.9}\label{eq:E9}
\] In alternative 2 of Theorem~\ref{res:stabilization} we may set \(L_{j+1}=L_j^3\).

\end{lemma}

Expand the second moment as a sum over two chains ending at the prescribed vertex. For fixed states, scales and lengths, the summand is the product of \(1/(M\widehat J_D(L_j))\) over all steps of the two chains times the backward-law probability of all their contact events. More explicitly, for a list \(\mathcal L=((D_{i-1},D_i,j_i,d_i))_{i=1}^k\) ending at \(D_k=B\), let \(H(\mathcal L)\) require the indicated contacts on the successive intervals of lengths \(d_i\), placed with the last end at zero. The terms of \(Z_{k,B}\) from this list sum to \[
        \mathbf1_{H(\mathcal L)}
                \prod_{i=1}^{k}\frac{1}{M\widehat J_{D_{i-1}}(L_{j_i})}.
\] Indeed the step words are then uniquely determined and the product of their backward probabilities cancels the density denominator. Thus the probability needed for two lists is that of the intersection of the two \(H\) events. Scan the \(2k\) step starts in decreasing order of cut, with a fixed order on ties. Keep a cursor on each chain, initially at zero. At each scan move one cursor back to the next step start of its chain. Let \(h\) be the present distance between cursors. At equality designate a fixed one of the two cursors as earlier. Even when two step starts coincide, the first scanned move exposes all letters up to that common start and the second exposes no new letters. If a cursor moves by \(d\) from state \(B'\) to the preceding state \(D\), use the following conditional bounds.

\begin{itemize}
\tightlist
\item
  Moving the earlier cursor exposes \(d\) fresh edges strictly before both cuts. When the cursor vertex is \(l_{B'}\), the conditional probability of the new contact is exactly \(\widehat\tau_{DB'}(d)\). At any other vertex the contact is impossible.
\item
  Moving the later cursor requires \(d\ge h\), since the next start is no later than either cursor. A prefix of length \(d-h\) must pass the prefix test from \(D\). The probability given any final vertex of the fresh portion is at most \(\pi_*^{-1}P_D(d-h)\), by comparison to the stationary law conditional on that vertex. Use \(P_D(0)=1\).
\end{itemize}

For fixed lists the bounds multiply by sequential conditioning. Retain the actual contacts on all intervals already exposed and use the fresh backward law before the earliest exposed cut. Thus only the later move incurs a fixed factor. No lengths were chosen by inspection of the fresh letters.

Set \[
                 T_{DB}=\frac1M\sum_{j=1}^M
                   \frac{\sum_{d=1}^{L_j}\widehat\tau_{DB}(d)}
                        {\widehat J_D(L_j)}.
\] This is row stochastic with entries uniformly bounded below by a fixed positive constant for all sufficiently large \(L_1\), by \eqref{eq:E3} and divergence. Choose a stationary probability row \(\omega\), whose entries have the same lower bound. Multiply each step's contribution by \(\omega_D/\omega_{B'}\) and by the ratio of the new to old values of \[
 \Phi(h)=\begin{cases}
      1 & h=0,\\
      \exp(-\theta j/M)& L_{j-1}<h\le L_j,\qquad L_0=0,\\
      \exp(-\theta)& h>L_M .
 \end{cases}
\] For the two chains starting at \(D_0\) with total lengths \(n_1,n_2\) the product is \((\omega_{D_0}/\omega_B)^2\Phi(|n_1-n_2|)\). Restoring the original bound therefore costs at most a fixed factor.

Summing the adjusted earlier moves over all preceding states, lengths and scales costs at most one. Indeed separation increases and \(\sum_D\omega_D T_{DB'}/\omega_{B'}=1\). For a later move let \(i\) index the old separation in \(\Phi\), taking \(i=0\) at separation zero. Such a move is impossible if \(h>L_M\) and otherwise requires \(j\ge i\). When \(d-h>L_{j-1}\) the potential ratio is at most \(\exp(-\theta(j-i)/M)\). The prefix sums in \eqref{eq:E3} bound the total of these contributions by \[
           \frac{C_4}{M}\sum_{j=\max(1,i)}^M e^{-\theta(j-i)/M}
                       \le C_4(1/M+1/\theta).
\] When \(0\le d-h\le L_{j-1}\) the potential ratio is at most \(e^\theta\), so the contribution at scale \(j\) is bounded by \[
             C_5e^\theta\frac{1+\sum_{D\in C}R_D(L_{j-1})}
                                  {M J_{L_j}} .
\] The constants here include \(\pi_*^{-1}\) and are independent of the scale choices and \(\theta\). First choose \(\theta,M\) so the first bound is at most \(\zeta/2\). Then choose successive cutoffs to bound the latter display by \(\zeta/(2M)\) at each scale, using divergence. In alternative 2, \(R_D(L)\le L\) and \(J_{L^3}\ge c L^{3/2}\) justify the cubic cutoffs. Hence all possible moves at each scan cost at most \(1+\zeta\). Dropping global list restrictions, even allowing moves of exhausted cursors, only increases the upper bound. Iterate for \(2k\) moves and restore the telescoping ratios. This proves \eqref{eq:E9}.

\subsection{Success along the chain}\label{sub:E-6}

Use \(2k\) jumps with a fresh backward past at the initial state, and write \(u_0,u_k,u_{2k}\) for their initial, middle and final points. Given any sufficiently small \(\eta>0\) we can make the choices of Section~\ref{sub:E-5} so that \[
             \mathbb E^-_{l_B} Z_{2k,B}^2\le C_\eta e^{\eta k/2}
\] for every \(k\) and \(B\). We claim that with the same choices the following conclusion holds outside probability at most \[
                              C'_\eta J_N e^{-c_6 k},               \tag{E.10}\label{eq:E10}
\] where \(c_6>0\) is independent of \(\eta\). The middle point is live, and every live source of its class among the \(N\) cuts strictly preceding \(u_0\) extending through \(u_{2k}\) hits \(u_{2k}\). The event uses only the chain and the text through its end. The independence of \(c_6\) from \(\eta\) will permit installation of this chain at a cost much smaller than the gain in \eqref{eq:E10}.

\subsubsection{A single jump}\label{sub:E-6-1}

Fix \(\epsilon,\gamma\) from Section~\ref{sub:E-4} and then take \(h\) sufficiently large for consequence 2 of \eqref{eq:E7}. Use a window size \(m\) sufficiently large compared with \(h\). In a jump from \(u=(D,i)\) of length \(d\ge m\), look at the cuts in \([i+d-m,i+d)\). Use as colours all \(s\) live classes, numbered at the start of the window and transported forward. Use as the mark \(D'\) all points reached from \(u\).

\begin{itemize}
\tightlist
\item
  In the first half of the chain, a jump succeeds if its terminal point is live. Use arrangement 1 of Section~\ref{sub:E-4}.
\item
  In the second half, assume \(u_k\) is live and fix an earlier live source \(q\) of its class. A jump succeeds if \(q\) hits its terminal point or fails to extend through it. Use arrangement 2 with \(E'\) the points reached from \(q\). Give the class of \(u\) colour 1. Both \(u\) and \(q\) are live in this class.
\end{itemize}

In either half success persists under further jumps, by composition or by failure of prefix extension. Work on the conull set of initial pasts for which the past-measurable liveness, class and transport assertions of Section~\ref{sub:E-2} continue to apply after every finite compatible continuation. This uses only the past through each cut. No condition on the infinite future is imposed. For every such history and each fixed exposed portion of a jump up to the window, the described marks are adapted under \emph{fresh Markov edges} in that window. They only use the past and propagate by composition. Say that the window is sparse if some mark is missing from more than \(\epsilon m\) of the length-\(h\) subwindows. Jumps shorter than \(m\) are never called sparse.

For a fixed cutoff \(L\) the conditional mass under the jump law of nonsparse windows with fewer than \(\gamma m\) successful cuts of Section~\ref{sub:E-4} is at most \[
            \frac{|C|\pi_*^{-1}}{\widehat J_D(L)}
                    \sum_{d=m}^L P_D(d-m)o_m(1)=o_m(1).
\] Indeed upper bound the backward path weight by \(\pi_*^{-1}\) times the forward weight, retain only the necessary prefix test for the exposed part and use Section~\ref{sub:E-4} for the fresh remaining edges. The estimate is uniform by \eqref{eq:E3}. Short jumps cost at most \(|C|\pi_*^{-1}m/\widehat J_D(L)\).

A jump word having at least \(\gamma m\) successful cuts supplies at least \(\gamma m-1\) positive-length truncations which are successful jumps. At each successful cut choose a state with both marks. The first mark gives a contact to this state. The other mark gives liveness in the first half or a hit from \(q\) in the second half. Exclude the initial cut if necessary. For a fixed truncated word and terminal state there are at most \(m\) original lengths. At each such length the total charging mass is at most \(|C|\pi_*^{-1}\) times the mass of the truncation, since the sum of backward weights over words of a given length \emph{following} a fixed path is at most \(\pi_*^{-1}\). Dividing by \(\gamma m-1\) bounds the mass of jumps with many successful cuts by a fixed constant times the mass of successful jumps. Thus for some fixed \(\delta_0>0\), \[
             \Pr(\text{success or sparse}\mid\text{history})
                           \ \ge\ \delta_0.                         \tag{E.11}\label{eq:E11}
\] This holds for sufficiently large \(m\) and sufficiently small \(m/J_{L_1}\), for each cutoff and hence for the mixture. The number \(\delta_0\) may be fixed before \(\eta\).

\subsubsection{Sparse windows}\label{sub:E-6-2}

If a forcing word exists, enlarge \(h\) beforehand so the stationary probability that a length-\(h\) window misses it is below \(\epsilon/2\). In a failed long jump each mark has a witness tree extending through the window with all active starts in that window carrying the mark. For a colour take a live source before the window extending through its end by Section~\ref{sub:E-2}. For \(D'\) use the jump's descent with any complete filling, and for \(E'\) use a tree witnessing the required extension from \(q\) since the jump failed. Every subwindow containing the forcing word therefore sees every mark. The ergodic theorem gives a probability tending to zero that more than \(\epsilon m\) subwindows miss the word under fresh edges. This holds uniformly in the initial vertex by conditioning at a cost at most \(\pi_*^{-1}\). Charging the exposed length \(d-m\) as above shows that the conditional probability of a sparse failed jump is \(o_m(1)\) uniformly. Thus in \eqref{eq:E11} we may use success alone, with \(\delta_0/2\). Choose \(m\) sufficiently large first, then \(L_1\) sufficiently large. No control of \(L_M\) in terms of \(L_1\) is needed in this case.

In the absence of a forcing word use alternative 2 and take \(L_{j+1}=L_j^3\), \(m=\lfloor L_1^{1/4}\rfloor\). Then \(m/J_{L_1}\to0\) and \(m/\log L_M\to\infty\) as \(L_1\to\infty\) for fixed \(M\). In either half the chance of no success and fewer than \(\delta_0 k/2\) sparse windows is at most \(e^{-c_7 k}\) for some \(c_7>0\) independent of \(\eta\). Indeed for the indicator \(I\) in \eqref{eq:E11}, \[
                 \mathbb E(e^{-I}\mid\text{history})
                            \le 1-(1-e^{-1})\delta_0 .
\] Iterate and apply the exponential Markov bound, using \(1-e^{-1}>1/2\). With a forcing word we have the same exponential estimate for no success, by the previous paragraph and possibly decreasing \(c_7\).

In the case without a forcing word discard the following events.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At least \(\delta_0 k/2\) jump windows in the first half are sparse.
\item
  The midpoint is live, and for some live \(q\) before \(u_0\) in the midpoint's class extending through the chain end, at least \(\delta_0 k/2\) windows of the second half are sparse.
\end{enumerate}

In either event a single mark accounts for at least \(\theta_0 k\) sparse windows with \(\theta_0=\delta_0/(2(s+2))\), following each colour by its class across the chain. The empty subwindows for this mark have no active starts in \emph{one common extending tree}. For a colour take a live source before the chain extending through its end by Section~\ref{sub:E-2}. For \(q\) take a tree witnessing its extension. For the varying jump source compose all the actual jump descents and fill the final hole. Every active start strictly within a jump's interval lies below the departing node of that jump, since the node covers the jump and an ancestor cannot start in its interior. The initial cut of the jump already carries its own mark. This gives the common tree also for the varying source.

Place the chain end at cut zero. Guess the \(2k\) jump lengths and selected windows, at a cost at most \((2L_M)^{2k}\). The selected windows are disjoint. By consequence 2 of \eqref{eq:E7} the resulting raw event has stationary probability at most \[
                        (2L_M)^{2k}\exp(-d_1\theta_0 k m).
\] This bound includes every possible \(q\) without counting its possible positions. At a prescribed final vertex the bound changes by at most a factor \(\pi_*^{-1}\). Transfer to the chain law by Cauchy--Schwarz and the second moment bound on \(Z_{2k,B}\), summing over final states. By increasing \(L_1\) we can make the resulting probability at most \(C_\eta e^{-k}\) since \(m/\log L_M\to\infty\).

\subsubsection{Combining the two halves}\label{sub:E-6-3}

The midpoint is live outside probability at most \(C'_\eta e^{-c_6 k}\) with \(c_6\le\min(c_7,1)\) independent of \(\eta\). At that midpoint consider candidates \(q\) in the \(N\) cuts strictly before \(u_0\) which are live in its class and extend through the midpoint. Their expected number is at most \(C J_N\) by \eqref{eq:E3}. In fact it suffices to test prefix extension through \(u_0\), and the initial past there had the backward law at its prescribed vertex. Apply the conditional exponential estimate from the midpoint for each candidate. A failure to reach the end while extending through it requires no success, and outside the discarded events there are fewer than \(\delta_0 k/2\) sparse windows for that candidate in the case requiring this condition. The union bound proves \eqref{eq:E10}.

\subsection{Installation and eventual coverage}\label{sub:E-7}

\subsubsection{A trial at a reverse stopping cut}\label{sub:E-7-1}

Fix a target \(v\) at cut zero. Read the raw letters backwards and suppose we encounter a contact from state \(E\) to \(v\) at a new cut, with all earlier letters unexposed. Such a search is a reverse stopping test. For each possible last chain state \(B\) fix \(z_{BE}\in\mathcal U_{BE}\). The trial law samples the \(2k\) jumps of Section~\ref{sub:E-6} and appends \(z_{BE}\). End this at the encountered \(E\)-point. Pad on the left by the backward law at the initial state of the chain to a deterministic length \(r_k=O_\eta(k+1)\), and before this block continue with the appropriate backward law. Thus the entire past before the chain has the law used in Section~\ref{sub:E-6}.

Write \(D_{E,k}\) for the density of the raw trial block relative to the unconditioned backward law at \(l_E\). It satisfies \[
                         \mathbb E^-_{l_E}D_{E,k}^2
                                    \le C_\eta''e^{\eta k}.
\] In fact the density is the sum over \(B\) of \[
       \frac{\mathbf1_{\{\text{suffix }z_{BE}\}}}{p^-(z_{BE})}
          Z_{2k,B}(\text{past ending just before }z_{BE}) .
\] An empty connector imposes no suffix condition. Given the connector, the earlier law is the backward law at \(l_B\). The second moment estimate now follows from Section~\ref{sub:E-6} and Cauchy--Schwarz over the finitely many terminal states. The density uses only the trial block.

Upon examining the preceding \(r_k\) raw edges, accept with probability \[
     \frac{D_{E,k}\mathbf1_{\{D_{E,k}\le 2C_\eta''e^{\eta k}\}}}
                     {2C_\eta''e^{\eta k}} .
\] The mean of the density is one, so the second moment bound gives acceptance probability at least \(e^{-\eta k}/(4C_\eta'')\). On acceptance sample the chain data by the conditional trial law given the block. The resulting law, including the earlier unobserved past, is exactly the trial law conditioned on \(D_{E,k}\le 2C_\eta''e^{\eta k}\). Indeed before normalization, multiplying the raw law by the acceptance probability just truncates the trial block density and divides it by a constant. Truncation retains at least half the trial probability, so the conditional law has density at most two relative to the trial law. Consequently, conditional on acceptance, \eqref{eq:E10}'s exceptional probability is at most \(2 C_\eta'J_N e^{-c_6 k}\), uniformly in the later exposed text. Outside this exception the midpoint is live and reaches \(v\), hence is in its class. Every live source of this class in the \(N\) cuts before \(u_0\) extending through \(v\) then reaches the chain end and consequently \(v\). These conclusions apply at the first accepted trial in a backward scan skipping all letters already inspected. No assumption of independence of the successive contact locations is involved.

\subsubsection{Growth of the incoming set}\label{sub:E-7-2}

Write \(A_v(N)\) for the number of live points in the target class, at distances \(1,\ldots,N\) before the target, extending through it. Take this to be zero for a dead target. Write \(H_v(N)\) for the number of distinct cuts at those distances with a contact to \(v\), allowing nonlive sources and any active state. By \eqref{eq:E3} and \eqref{eq:E8}, for every fixed \(0<\alpha<1\), \[
       \mathbb E A_v(N)\le C J_N,\qquad
       A_v(N)\ge J_N^\alpha\quad\text{eventually on }G_v
                    \text{ almost surely}.
\] Set \(n_i=\min\{N:J_N\ge e^i\}\), so that \(e^i\le J_{n_i}\le e^i+1\). For any \(0<\theta<1\) and any prescribed deterministic \(R_i<n_i\), almost surely for all sufficiently large \(i\) we have the following implication. \[
 \begin{split}
 &H_v(R_i)\ge e^{\theta i}\quad\Longrightarrow\\
 &\quad\text{every point counted by } A_v(n_i)
       \text{ at distance greater than }R_i+C' i
       \text{ reaches }v .
 \end{split}                                                       \tag{E.12}\label{eq:E12}
\] Here \(C'\) is a fixed constant for these choices.

To prove \eqref{eq:E12}, take \(k_i=\lceil b_1 i\rceil\) with \(b_1>3/c_6\) and then \(\eta\) so small that \(b_1\eta<\theta/2\). The uniformity of \(c_6\) in Section~\ref{sub:E-6} permits this order. Fix the resulting chain choices. Scan contacts to \(v\) backwards, starting a trial at each newly found cut until acceptance and skipping the examined letters. A trial may start up to distance \(R_i\) and uses \(r_{k_i}=O(i)\) further edges. If \(H_v(R_i)\ge e^{\theta i}\) but there is no acceptance, at least \(\lfloor e^{\theta i}/(r_{k_i}+1)\rfloor\) trials exist and fail. Its probability is at most \[
             (1-c_\eta e^{-\eta k_i})^{
                              \lfloor e^{\theta i}/(r_{k_i}+1)\rfloor},
\] which is summable. For each \(j\ge 1\), the event of reaching trial \(j\) is contained in the event that the first \(j-1\) trials existed and failed. Its intersection with failure at trial \(j\) costs at most \(1-c_\eta e^{-\eta k_i}\) times its probability, by the conditional bound at the trial cut. This proves the estimate by induction. At first acceptance the error bound with \(N=n_i\) is also summable. Any counted point farther than \(R_i+r_{k_i}\) then precedes the initial chain point at distance at most \(n_i\) from it. Borel--Cantelli proves \eqref{eq:E12}. This implication is about the raw text alone and hence holds after removal of the extra randomizations.

Choose an integer \(c_8>4/\alpha\). Apply \eqref{eq:E12} at indices \(c_8 i\) with \(R_{c_8 i}=n_i\) and \(\theta=\alpha/(2c_8)\). On \(G_v\) almost surely for all sufficiently large \(i\), \[
           H_v(n_i)\ge e^{\alpha i/2}
                 \quad\Longrightarrow\quad
           H_v(n_{c_8 i})\ge e^{\alpha c_8 i/2}.                   \tag{E.13}\label{eq:E13}
\] In fact \(A_v(n_{c_8 i})\ge e^{\alpha c_8 i}\) eventually, whereas \(A_v(n_i+O(i))\le e^{2i}\) eventually by the expectation bound, the increments of \(J\) being at most one, and Markov's inequality with summable error. All more distant counted points hit \(v\) under the premise. Dividing by the number of states preserves the asserted lower bound on distinct cuts.

The premise of \eqref{eq:E13} holds infinitely often almost surely on \(G_v\). Otherwise on a positive-probability subset of \(G_v\) the normalized counts \(F_{v,n_i}\) in \eqref{eq:E4} tend to zero. Their uniform \(L^2\) bound and \eqref{eq:E4} tested on this subset exclude this. Start \eqref{eq:E13} at one sufficiently late such index and iterate over successive multiples by \(c_8\). Monotonicity at intervening indices gives \(H_v(n_i)\ge e^{\alpha i/(2c_8)}\) for all large \(i\) on \(G_v\).

Finally take \(R_i=n_{i-2}\) and \(\theta=\alpha/(4c_8)\) in \eqref{eq:E12}. Its premise now holds eventually. Each increment of \(J_N\) is at most one, so \(n_{i-1}-n_{i-2}\ge e^{i-1}-e^{i-2}-1\) eventually exceeds the linear trial length. Thus every counted source at distances from \(n_{i-1}\) through \(n_i\) reaches \(v\). These intervals cover all sufficiently large distances. The least sufficient threshold in \eqref{eq:E2} is measurable from the target past by the definitions. Taking the countable intersection over targets proves Theorem~\ref{res:stabilization}.

\subsection{Total word mass and the case without full parses}\label{sub:E-8}

We now assume an incomplete return \(F\) as in Section~\ref{sub:E-1}.

\begin{proposition}[Finite mass]\label{res:mass}

One has \(U<\infty\).

\end{proposition}

\begin{proof}

Suppose instead that \(U=\infty\). The sum at every active state diverges by fixed contexts and finiteness of the lower languages. First assume there is a forcing word. Divergence of the prefix sums implies \(J_N\to\infty\) by \eqref{eq:E3}, so stabilization applies. Take an event at the start of state \(A\) of positive probability \(\lambda\) given \(l_A\), requiring liveness and stabilization threshold at most some fixed \(M\). At a terminal cut zero count \(i<0\) passing this past test and satisfying \[
                  T_i=X_{[i,0)}=f W_i g,\qquad W_i\in K_A .
\] Its mean is \(\pi_A\lambda p(f)p(g)\sum_{W\in K_A}p(W)=\infty\) by independence at each possible start. Thus the count exceeds \(s(M+|f|+1)\) with positive probability. On this event, by the finite number of classes there are two such cuts \(i<j\) in one class with \(j-i>M+|f|\). The inner point at \(i+|f|\) is live in this class by the prescribed contact \(f\), and extends through \(j\) by \(W_i\) since \(|T_j|\ge |g|\). It therefore reaches \((A,j)\). Writing \(z=X_{[i+|f|,j)}\), this is a return with left emission \(z\) and \(T_i=fzT_j\) with \(T_i,T_j\in K_A\), a contradiction.

\subsubsection{If there is no ordinary forcing word}\label{sub:E-8-1}

We prove the next implication without any assumption on the total mass \(U\). In the absence of an ordinary forcing word we show that there is a finite strongly connected graph of projected contacts in the \emph{reflected} orientation presenting every finite path of the reflected reading graph. Indeed pad any admissible word on both sides by paths of length greater than \(2b\) in the original graph. By the absence of a forcing word, the padded path occurs in a complete active tree with no active start in the occurrence. All active nodes meeting the occurrence form a chain since their starts lie before it. The lowest such node covers at most \(2b\) letters of the occurrence, since its children meeting it are lower, or it is a single letter. Ascending from there, the right siblings adding letters of the occurrence start inside it, hence are lower. Thus the right emissions from this part of the chain contain the entire unpadded word as a factor and have individual lengths at most \(b\), allowing zero.

Use the active states as vertices, with the corresponding descent steps reading their right emissions in reverse. Bounded lengths give a finite list of edges, and each is a reflected projected contact. Add finitely many actual contacts to make the graph strongly connected and include the reflected \(F\). Subdivide word edges with private vertices into single edges, retaining empty moves. Vertices carry their specified reading vertices, including subdivision vertices. Every traversal between active vertices is still a contact. The construction proves the presentation assertion.

It also proves \(Q>0\) in the original orientation. Fix an active state and paths from it to every vertex of this presentation and back. Partition all reflected paths of length \(n\) according to a chosen starting vertex of a realization in the presentation. Prepending the fixed connector for one part gives distinct words extendible at the fixed state in reflection, by using a connector back and filling. The prepended words have length at least \(n\) and the same length within that part, with weights multiplied by a fixed positive factor. Hence the total reflected weight of each part is bounded by a constant times the reflected extension probability at length \(n\). The parts have total weight at least one. This gives a uniform positive lower bound on the extension probability. In particular, for later reference, \(Q=0\) implies the existence of an ordinary forcing word.

Return to the contradiction assumption \(U=\infty\). Work in the reflected orientation and reuse \(A\Rightarrow^*f A g\) for the reflected incomplete return. For each closed reading path \(x\) at \(l_A\), let \(R(x)\) be the relation on presentation vertices over \(l_A\) given by paths reading \(x\), with empty moves allowed. These relations form a finite monoid \(S\) under composition, with identity the relation of the empty path. None is empty. In a minimal nonempty two-sided ideal take a relation and a realizing path. Add connectors to make an \(A\)-to-\(A\) path, adjoining a nonempty loop if necessary. The relation stays in the ideal, since the connectors project to closed reading paths at \(l_A\). A positive power gives an idempotent \(e=R(r)\) in the ideal with \((A,A)\in e\) and \(r\) nonempty. The monoid \(e S e\) is a group with identity \(e\). For any \(t\in e S e\), minimality gives \(e=x t y\) for some \(x,y\in S\). Sandwiching by \(e\) gives the same equation with \(x,y\) in \(e S e\), and every factor of a product giving the identity in a finite monoid is invertible.

Use a realization \(A\Rightarrow^* r A h'\) and count cuts \(i<0\) such that the preceding text ends in \(r\) and \[
                  T_i=X_{[i,0)}=f r W_i h' g,\qquad W_i\in K_A .
\] Again the mean is infinite, since reflection preserves divergence and the prescribed preceding word has positive conditional probability. Consequently there is positive probability of more than \(|e S e|\) well-separated cuts with disjoint occurrences of \(r f r\) around them. Indeed we can exceed any fixed count with positive probability and thinning to disjoint copies loses at most a fixed factor. For intervening gaps \(x_j\) between consecutive copies of \(r f r\), put \(h_j=eR(x_j)e\) and \(g_0=eR(f)e\). Some nonempty consecutive product of the elements \(h_jg_0\) equals \(e\) by pigeonhole on partial products in the finite group. The word \(z\) from just after the first \(f\) of this run to just before the \(f\) after the run has relation \(g_0^{-1}\), by removing the final \(g_0\) in that product. Since \(g_0\) contains \((A,A)\) so does its inverse, a positive power. Thus \(z\) is a projected return at \(A\), and \(T_i=fzT_j\) for the corresponding cuts. This is the same contradiction to incompleteness. It proves finite mass in all cases.
\end{proof}

\subsubsection{Full parsing}\label{sub:E-8-2}

A matching vertex is an interval with a state whose language contains its word. Its possible parents add one nonempty complete sibling at one of its ends, respecting the production. Almost surely only finitely many words of all states begin or end at any fixed cut, by \(U<\infty\). Thus the graph of possible parents on the given line is locally finite. Every infinite ascent exhausts the line in both directions, since a bounded endpoint would eventually be fixed and give infinitely many matches there.

A \emph{full parse} is such an exhausting ascent with compatible choices of finite trees and completed siblings. This gives an increasing union of trees containing every finite portion of the line in some ancestor. Existence is measurable, since by finite branching an infinite ascent above a fixed site exists if and only if there are paths of arbitrary finite heights there. Every sufficiently large ancestor lies in \(C\). The event of full parsing is shift invariant and has probability zero or one.

\begin{proposition}[Finite first moment]\label{res:first-moment}

If the probability is zero, then \[
              \sum_{j\ge1}j a_j<\infty,\qquad
              \sum_{D,B,u,v:\,D\Rightarrow^*u B v}p(u)p(v)<\infty. \tag{E.14}\label{eq:E14}
\] Here the second sum includes lower states. It follows from the first by inserting a fixed nonempty word of \(B\) at the hole. At fixed states the output word of length \(j\) and the insertion cut determine both arms, with at most \(j\) such cuts and a bounded reciprocal filler weight.

\end{proposition}

\begin{proof}

Suppose the first sum diverges. Sample a root state, a complete word \(w\) of length at most \(N\) there and a distinguished site in \(w\), with mass \(p(w)/\sum_{j\le N}j a_j\) per triple. Both boundaries recede from the site in probability since \(U<\infty\). For every fixed edge pattern the empirical frequency in the sampled word converges in probability to its stationary frequency. Indeed under the raw path law any fixed deviation has exponentially small probability in the length uniformly in the initial vertex. To check this, pass to the finite irreducible chain of windows of the pattern length. For a centered test \(f\) on this chain with transition matrix \(P_0\) solve \(g-P_0g=f\) on the mean-zero subspace. This is possible also for periodic chains by irreducibility. The sum of \(f\) on a path differs by a bounded endpoint term from a martingale with bounded increments, which gives the exponential deviation estimate. Multiplication by the word length and summation over lengths and finitely many states still gives bounded mass of deviations before normalization. The distinguished site is uniform given the word. Hence the local limit of the raw windows around that site is the stationary edge law.

Choose one tree per root state and word. For fixed \(k\) the available first \(k\) siblings on the ascent from the distinguished site are tight in length, uniformly in \(N\). In detail, for any \(j\le k\) prescribe the first \(j\) productions, directions and sibling words. Replace these disjoint sibling words by fixed shortest words of their states, retaining the distinguished leaf. This map on the sampled triples is injective for the fixed data. The sibling positions in the new word are determined outward from the marked leaf by the orientations and the replacement lengths, so the original triple can be recovered. The new word is no longer than the original and has the same endpoints. Thus the probability of these prescriptions is at most \(C^j\) times the product of the prescribed sibling weights. Summing over the finite production choices and all words with a sibling longer than \(r\) gives \(O_k(T(r+1))\) by \(U<\infty\). The probability of terminating before height \(k\) tends to zero, since bounded siblings at bounded height would put both boundaries at bounded distances.

A diagonal subsequential limit of the raw windows, ancestors and prescribed sibling data at every fixed height now gives an infinite ascent on the stationary line. The consistency conditions hold at each finite height, and one can use any matching finite sibling trees. Local finiteness as above makes this ascent exhausting, contradicting absence of full parsing. This proves \eqref{eq:E14}.
\end{proof}

\subsection{The two orientations and exterior selections}\label{sub:E-9}

Assume henceforth that a full parse exists almost surely. In either orientation \(J_N\to\infty\). Indeed the complete ancestors of a fixed site start arbitrarily early and extend through it. Thus the expected total count of prefix-extendible starts is infinite, so \eqref{eq:E3} and finiteness of the state list give the claim. In a direction with \(P>0\) the same comparison gives \(J_N\ge cN\). By Theorem~\ref{res:stabilization} we have \eqref{eq:E2} in every such direction, and in every direction having a forcing word.

Whenever \(P>0\), we can strengthen \eqref{eq:E2} to contacts through \(F\). In a uniformly marked class the event of a live point of state \(A\) at a given cut in this class, followed by \(f\) and by prefix adherence from the inner \(A\)-point, has positive probability. This follows by liveness, uniform marking and conditional independence at the prescribed vertices. By marked ergodicity there are arbitrarily early such occurrences in every class. For a live target choose an occurrence in its class so early that the inner point reaches the target by \eqref{eq:E2}. Every sufficiently early live source in that class extending through the target also reaches the initial point of the occurrence by \eqref{eq:E2} there. Composition gives the strengthened conclusion. The least sufficient distance is measurable from the target past, since all contact, class and prefix tests in the conclusion use only that past.

\emph{The two positive limits are impossible together.} Suppose \(P,Q>0\). Every actual active start of a full parse is live by arbitrarily early actual ancestors, and all such starts belong to one class by common ancestors. The analogous facts hold for the ends in reflection. In the forward class choose any live representative with prefix adherence. Each sufficiently large actual ancestor reaches it by \eqref{eq:E2} and therefore itself has prefix adherence, by composition with arbitrarily long extensions. The reflected assertion holds in the same parse. Thus there is some matching active interval with a live start having prefix adherence and a reflected-live end having suffix adherence.

By countability fix a state, length and finite bound on both the strengthened forward threshold at the start and the ordinary reflected threshold at the end, so the stated configuration has positive probability at a fixed cut with these bounds. By ergodicity it occurs infinitely often. Take two occurrences with the same pair of classes, separated by more than the threshold bound. Prefix adherence at the first start and suffix adherence at the second end now give the two contacts in \eqref{eq:E1}, one through \(F\). This is impossible.

\subsubsection{Exterior selections}\label{sub:E-9-1}

Suppose first that stabilization is available in the ordinary direction. For each active \(B\) select a starting cut \(i\) when its past ends in \(f_B\) and the point \((B,i-|f_B|)\) is live with ordinary stabilization threshold at most a sufficiently large fixed integer. This selection is measurable in \(\mathcal F_i\) and has positive probability \(\lambda_B\) given \(V_i=l_B\), by prescribing \(f_B\) after the earlier live point. The selected point \((B,i)\) is live. Every live source of its class sufficiently far before it and extending through \(i\) reaches it through \(F\), by the contact to the preceding point followed by the prescribed loop. The required distance \(M_B\) is a fixed positive integer for all selected points.

Among complete words of \(B\) ending at a given cut there are at most a fixed \(D_B\) selected starts. Colour them by class and residue of their starting cut modulo \(M_B\). Two of one colour would give the prohibited common-end contact of Section~\ref{sub:E-1}. For lengths at least \(j\), a nonzero count requires a suffix of length \(j\) extendible to a \(B\)-word. Taking expectations at a fixed end gives \[
              \pi_B\lambda_B T_B(j)\le D_B\pi(r_B) Q_B(j).
\] Sum over states and \(j\le N\). Using \eqref{eq:E3} for the reflected sums and finiteness of the lower languages gives \[
                         \sum_{j=1}^N T(j)\le C_0\bar J_N,
\] where \(\bar J_N\) denotes the reflected contact sum.

For any \(n\ge2\) take in a full parse the lowest common ancestor of sites \(0,n-1\). Its children meet at a cut \(j\), \(1\le j<n\), called the \emph{split}. There is a complete left word ending at \(j\) of length at least \(j\) and a complete right word beginning there of length at least \(n-j\). At a fixed cut these two requirements are independent given the cut vertex. Their conditional probabilities are bounded respectively by \(\pi_*^{-1}T(j)\) and \(T(n-j)\). Thus \[
               1\le\pi_*^{-1}\sum_{j=1}^{n-1}T(j)T(n-j).        \tag{E.15}\label{eq:E15}
\] Summing through \(N\) gives \(\bar J_N\ge c\sqrt N\) for \(N\ge2\). Hence the reflected direction satisfies alternative 2 of Theorem~\ref{res:stabilization}.

This proves stabilization in both directions. Indeed if \(P=Q=0\) there are forcing words in both directions by Section~\ref{sub:E-8}. Otherwise orient so \(P>0\), use the preceding argument and reflect back as needed. In particular one can use the reflected selection at an end cut of \(B\). It has positive probability \(\rho_B\) given \(r_B\), is determined by the future there, and has the reflected through-\(F\) assertion with a fixed sufficient distance. We always have an orientation with \(Q=0\). In that orientation an arbitrary live end has the ordinary reflected threshold of \eqref{eq:E2}. The stronger through-\(F\) assertion on that side is used only on the selected end event.

\subsection{Successful ascents, viability and realized pairs}\label{sub:E-10}

At a hole of active state \(A\) consider two independent exterior streams \(\xi,\eta\), with backward law at \(l_A\) on the left and forward law at \(r_A\) on the right. Denote these laws by \(\mu^-_{l_A}\) and \(\mu^+_{r_A}\). Write \(E_A\) for the event of an exhausting ascent of the hole and \[
                      g_A(\xi)=\Pr_\eta(E_A(\xi,\eta)).
\] Success \(E_A\) uses only the exteriors. A prescribed filling in \(K_A\) may be changed to any other filling with translation of the right exterior, keeping all ascents above the hole. The law with a fixed short filling at a given cut is the stationary law conditioned on that word and hence has bounded density. In particular the measurability argument of Section~\ref{sub:E-8} applies. We have \(\Pr(E_A)>0\) for every active \(A\). Indeed some actual active vertex occurs with positive probability by countability. Given a context from this state to any other, prescribe both arms at the new hole, with the original successful exterior outside. The joint probability is positive since the arm prescription has probability \(p^-(u)p(v)>0\).

Call the past at an admissible point viable if \(g_A(\xi)>0\). Almost surely a point is viable precisely when it is live. Success gives incoming contacts of arbitrarily large left length, proving one implication. Conversely viability propagates along ordinary contacts, by prescribing a witnessing right arm before a successful exterior at the source. More precisely for \(D\Rightarrow^*u A v\) one has \(g_A(\xi u)\ge p(v)g_D(\xi)\) almost surely at compatible pasts. On exposing the last \(k\) letters of a past at \(A\), whenever there is a contact along that suffix, the conditional probability of viability is at least \[
                 \min_{D\in C}\mu^-_{l_D}\{g_D>0\}>0 .
\] This uses the fresh backward law at the start of that contact. On the live event this happens for arbitrarily large \(k\). Martingale convergence proves the converse. Reflection gives the corresponding statement for terminal points.

An active matching vertex is \emph{attainable} if some full parse contains it. Its exterior then passes \(E_A\) and its ordinary start and reflected end are live in their respective orientations. Any matching finite tree at this vertex can be installed there while preserving the entire ascent. Every full parse determines an ordinary class of all its active starts and a reflected class of all its active ends, since any finite set of its vertices has arbitrarily large common actual ancestors. Write its \emph{pair} for these two classes. Every parse containing the same labelled active interval has the same pair. Attainable descendants in any finite tree chosen there inherit that pair.

At any cut draw a bipartite graph \(\mathcal B\) with the \(s_L\) ordinary classes on the left and \(s_R\) reflected classes on the right, with a single edge for each pair realized by some full parse of this line. These edges are measurable. To test one, search the countable list of matching active vertices covering site zero with the indicated classes and with a successful ascent. Conversely any parse contains such a vertex of its pair. One may select a representative parse measurably by taking the first eligible vertex in a fixed enumeration, the first extendible parent at every step, and fixed matching finite trees. The graph is transported under the two class bijections when the cut moves. Hence its number of edges is a deterministic positive integer \(d\) by ergodicity.

No class on either side is isolated almost surely. Indeed in the stationary process marking one left class uniformly, the event that it is represented in a realized pair is invariant and has probability at least \(1/s_L\). Marked ergodicity makes this probability one, and thus every left class is represented. Its degree is invariant in the marked process as well, hence constant and equal to \(d/s_L\). Reflect to obtain degree \(d/s_R\) on the right. Consequently a uniform choice of \emph{pair} given the line induces a uniform choice of class on either side. We use ergodicity only for the process with a single class marked. All of this is compatible with an arbitrary number of full parses realizing any one pair.

\subsection{Finite tags and guards}\label{sub:E-11}

Orient the system so that \(Q=0\). Almost surely at every cut the list of complete left sibling words ending there is determined by a finite suffix of the past, even against arbitrary compatible earlier extensions. Indeed for each active state the suffix adherence test fails at some finite length, and the lower languages are finite. A common failure length excludes all words of that length or longer. This explains why we can use finite certificates on the left in this orientation.

\subsubsection{Coverage of all sources}\label{sub:E-11-1}

On a typical line take \(s_L\) live points \((A_j,t_j)\), one in each ordinary class, with \(t_j\le0\). Call them tags. There is an integer \(m>\max_j |t_j|\) such that, on \emph{every} compatible text ending in \(w=X_{[-m,0)}\), every active source at or before \(-m\) which extends through zero hits some tag. There is no liveness condition on the source in this assertion. The tag states and offsets are fixed as part of the prescription.

Suppose no such \(m\) exists. For unbounded \(m\) take an offending source and a witnessing tree on a text with that suffix. Follow the active ancestors of the letter at site \(-1\). All these starts extend through zero and miss all tags, since the source has a contact to each of their starts.

The deepest such start belongs to a fixed finite set of cuts for all large \(m\). If the active ancestor is terminal this is immediate. Otherwise its child containing the letter is lower, of length at most \(b\). If this child is on the left the parent's start is within \(b\) of zero. If it is on the right the left sibling ends at a cut in \([-b,-1]\). Each of the finitely many sibling lists there is certified against arbitrary earlier extensions as just proved.

Trace the active starts backwards from the deepest one. At any fixed cut the possible preceding active starts of strictly smaller position are at finitely many cuts, by the certified lists of left siblings. Collapse steps at unchanged positions into finite-state reachability there. These steps emit no left letters. Every search of fixed finite depth in strictly decreasing positions is valid for the texts with the prescribed suffix once \(m\) is large enough, since it uses only finitely many list certificates. Thus chains reaching \(-m\) or earlier must have unbounded such depth. By finite branching an infinite limiting chain of starts exists on the original line. They go to \(-\infty\), each earlier point has a contact to the next, and each extends through zero and misses all tags. These last tests at each fixed cut involve only the substring up to zero and the known tag offsets. The points are all live by the chain itself and belong to a single class. Stabilization at the tag of this class now gives the contradiction.

At \emph{every typical occurrence} of this fixed \(w\), all its tags are live and in distinct classes. Indeed in each class there is a live point after the end of \(w\) with arbitrarily early live predecessors by Section~\ref{sub:E-2}. Such predecessors extend through the marker and therefore hit a tag. That tag is live in the same class. The \(s_L\) classes require \(s_L\) distinct tags. In particular an earlier live source extending through the marker hits the unique tag of its class.

This distinction will also be used on prescribed texts. The existence of a contact to some tag is a literal assertion about the finite text. Its identification with a given class of a live source holds in every typical realization of this finite text. A prescribed active tree or descent with a complete filling can be placed in a full parse of a typical realization by the positive success probability in Section~\ref{sub:E-10}, with fresh exteriors outside the specified tree. This does not assert simultaneous success with arbitrary additional prescriptions on those exteriors.

\subsubsection{A guard for a given terminal point}\label{sub:E-11-2}

Fix \(B\in C\). Use a typical past with a live \(B\)-point at \(-|f_B|\) followed by \(f_B\), which has positive probability by conditional independence. Take this point as the tag of its class and all other tags earlier. Apply the coverage assertion to these tags. The resulting suffix \(w_B\) ends at a live \(B\)-point at every typical occurrence. Every live source of that point's class starting at or before the beginning of \(w_B\) and extending through its end has a contact to the point \emph{through \(F\)}, by first hitting the chosen tag and then using \(f_B\). We call \(w_B\) a guard. On the original past an incoming contact to \((B,0)\) from state \(B\) longer than \(|w_B|\) exists by Section~\ref{sub:E-2}. It gives a return whose left arm ends in \(w_B\). These guards may be extended to the left along the chosen past to a common fixed positive length, retaining both assertions.

More generally, almost surely every live target \((B,0)\) has a finite suffix of the form \(w_D y\), where \(y\in\mathcal U_{DB}\) is a contact to the target. Indeed scan backwards to each newly discovered contact from a fixed \(D\), testing the immediately preceding edges for \(w_D\). Skip all inspected edges on failure. At each encountered trial the conditional success probability is \(p^-(w_D)>0\). The probability of finding and failing \(k\) such trials is at most \((1-p^-(w_D))^k\). Almost surely on the live event the search cannot terminate after finitely many failed trials, by the arbitrarily early contacts of Section~\ref{sub:E-2}. Hence there is such a suffix. At every typical occurrence the intervening \(D\)-point is live, its contact gives liveness of the target in the same class, and every earlier eligible live source in that class extending through the target reaches it through \(F\). We also call this a guard with a subsequent contact, counting the contact in its length.

For a dead point there is almost surely a finite suffix excluding all sufficiently early contacts on \emph{any} earlier extension. In fact the backward search through the complete sibling lists, closed under zero steps at each cut, has bounded depth in strictly positive steps by nonliveness. Each positive step consumes at least one letter. Only finitely many lists therefore need to be certified. In particular, for two live points of one class in a finite window we may certify their positive relation by retaining one common live predecessor, a guard and contact certifying its liveness, and the two contacts from it. These are simultaneous almost sure statements over all cuts and states.

\subsection{Bounds for complete words and contexts}\label{sub:E-12}

Assume from now on that \(C\) branches. Continue to use \(Q=0\) and the possibility of \(P>0\).

\subsubsection{A packing argument for the tails}\label{sub:E-12-1}

For a fixed active state \(A\), strong connectivity and a branching rule give a two-hole descent \[
                     A\Rightarrow^*u A v A w .
\] In the second hole insert a return whose left arm ends with the guard \(w_A\) from Section~\ref{sub:E-11}. Using \(u,v,w\) for the updated pieces we have \(v\) ending in \(w_A\).

Consider occurrences of \(u Y v Z w\) with \(Y,Z\in K_A\) and \(|Y|,|Z|\ge n\), with both exterior selections of Section~\ref{sub:E-9} at the parent. Record the seam after \(Y\) once per choice of cuts. Give each record the colour of the two parent endpoint classes and both endpoint residues modulo a fixed integer \(m\) greater than \(|w|+1\) plus the larger of the two selection thresholds. Both slot starts are live in the parent's ordinary class and both ends are live in its reflected class, by actual contacts from the parent.

Distinct parents of one colour cannot have a common end by the selected-start argument in Section~\ref{sub:E-9}. For a fixed parent, the number of possible seams is bounded by \(|w_A|+1\). Otherwise two starts of \(Z\) differ by at least \(|w_A|\). They have a common end and the earlier one extends through the later one with its guard. This gives the forbidden common-end contact through \(F\). Given the parent and the seam the two words are fixed.

Take two parents of one colour with seams closer than \(n/2\). Suppose they are distinct and denote the later-ending parent by \(uY v Z w\). For large \(n\) the earlier-ending parent starts before the guard at the start of \(Z\) and extends through that start, since it has at least \(n\) positions on each side of its own seam. Its end lies inside \(Z\) at distance more than the reflected threshold before the end of \(Z\), by the separation of the parent ends modulo \(m\). Its start therefore has a contact through \(F\) to the start of \(Z\), while \(Z\) reaches the end of the earlier parent by the latter's reflected selection. This contradicts \eqref{eq:E1}.

It follows that the expected number of such records per seam cut is \(O(1/n)\), by counting in an interval of length less than \(n/2\) and using stationarity. Any colouring satisfying the conditions gives the same bound. On the other hand the expectation at a fixed seam is exactly \[
                 \pi_A\lambda_A\rho_A p(u)p(v)p(w)T_A(n)^2.
\] Indeed each pair \(Y,Z\) fixes both parent cuts, and the two exterior tests factor off using the prescribed endpoints. This proves \(T_A(n)=O(n^{-1/2})\) for each active state, hence \(T(n)=O(n^{-1/2})\). By \eqref{eq:E15} and monotonicity, \[
               1\le C_2 T(\lfloor n/2\rfloor)\sum_{j\le n}T(j)
                     \le C_3\sqrt n\,T(\lfloor n/2\rfloor).
\] For a fixed active \(A\), choose one \(A\Rightarrow^*u B v\) for each state \(B\). Then \(T_A(n)\ge p(u)p(v)T_B(n)\) by insertion, so \(T(n)\le C T_A(n)\). We obtain \[
 \begin{split}
  T_A(n)&\asymp n^{-1/2}\quad(A\in C),\qquad T(n)\asymp n^{-1/2},\\
  W(n)&:=1+\sum_j\min(j,n)a_j
                  =1+\sum_{i=1}^nT(i)=O(\sqrt n).
 \end{split}                                                       \tag{E.16}\label{eq:E16}
\]

\subsubsection{Completing a fixed word}\label{sub:E-12-2}

For any path \(x\) one has the uniform bound \[
                           V_A(x):=\sum_{y:\,xy\in K_A}p(y)\le C_4. \tag{E.17}\label{eq:E17}
\] Set the sum to zero if \(x\) is not a compatible prefix of \(K_A\). At an active state count completions from a common start whose ends pass the reflected selection of Section~\ref{sub:E-9}. This count is bounded by the reflected common-end argument there. Conditional on \(x\) from its correct starting vertex its expectation is \(\rho_A V_A(x)\). This includes an empty completion. Reflection gives the analogous bound at a fixed suffix, with either \(p^-\) or \(p\) by comparability. Lower states are immediate.

The number \(Z\) of distinct \(A\)-words at a fixed start has an exponential tail. For each \(k\), sum over strictly increasing \(k\)-tuples of matching lengths. Sum the extension to the last word by \eqref{eq:E17}, and continue backwards. This gives \(\mathbb E\binom Zk\le C_5^k\), using \(U<\infty\) for the first word. Hence \(\mathbb E(1+\eta)^Z<\infty\) for sufficiently small \(\eta>0\). The finite state list, reflection and a union bound now give expectation \(O(\log(m+1))\) for the maximum number of matches beginning or ending at one of \(m\) prescribed cuts.

For \(D\Rightarrow^*u B v\), insert a fixed \(t_B\in K_B\). At fixed \(u\), \eqref{eq:E17} with prefix \(u t_B\) bounds the sum of \(p(v)\) uniformly. The symmetric assertion holds at fixed \(v\). At fixed \emph{length} \(|u|=i\) with \(|v|\ge j\), the total weight of all contexts is at most \(C_6 T(i+j+1)\). Indeed the state pair and the output \(u t_B v\) recover both arms given \(i\). This argument works on either arm. In particular imposing a length bound \(r\) on just one arm costs \(O(\sqrt{r+1})\) in total context weight.

\subsubsection{Contacts without a guard}\label{sub:E-12-3}

For active \(A,B\) let \[
 \mathcal H_{AB}=\{u\in\mathcal U_{AB}:\text{ no suffix of }u
           \text{ is }w_D y,\quad D\in C,\quad y\in\mathcal U_{DB}\}.
\] A left contact and any two-sided context realizing it are called unguarded when \(u\in\mathcal H_{AB}\). Every contiguous subpath of every realizing spine is unguarded. Indeed a forbidden suffix there could be followed by the rest of the spine to give one for the whole path, even if the witnessing contact for the suffix uses a different descent.

The total projected weight \(W_1=\sum_{A,B}\sum_{u\in\mathcal H_{AB}}p(u)\) is finite. At a fixed target \(B\) in the backward law at \(l_B\), scan to the first incoming contact from any active state. Choose a source state \(D\) using only the suffix exposed so far. Test its guard \(w_D\) in the preceding segment and on failure skip all inspected letters and repeat. Every encountered test has conditional success probability at least \(\min_D p^-(w_D)>0\). On success no unguarded contact can start at or before the beginning of this guard. Thus the number of cuts admitting unguarded contacts to the target has an exponential tail. Indeed each attempted test accounts for its initial cut and at most the common guard length in skipped cuts, and the number of tests is bounded in tail by a geometric law even allowing termination for lack of contacts. Account also for a possible zero length. Taking expectations and comparing \(p^-\) with \(p\) proves the assertion. By the fixed-word bound on opposite arms, the total two-sided unguarded weight \(W_2\) is finite as well.

On a spine call each positive left increment a left jump. For every fixed positive integer \(k\) we have the following bounds. \[
 \begin{array}{ll}
 \text{Unguarded projected mass at length at least }n&=O(n^{-1/2}),\\
 \text{The same with a realization having all left jumps }\le n/(2k)
        &=O_k(n^{-k/2}),\\
 \text{Unguarded context mass at total arm length at least }n&=O(n^{-1/2}).
 \end{array}                                                       \tag{E.18}\label{eq:E18}
\] For the first bound choose one realizing path per projected word and state pair. The sum of left jump lengths truncated individually at \(n\) is at least \(n\). Cutting at a marked jump separates two unguarded contacts and a production with one complete sibling. The two contact words, the production and the sibling determine the entire word and the position of the marked positive jump. Distinct positive jumps on the chosen spine have different such positions. Thus the sum of the truncated lengths weighted by word probabilities is at most \(C W_1^2 W(n)\). Divide by \(n\) and use \eqref{eq:E16}.

For the second bound choose a realizing path meeting the restriction. Over ordered choices of \(k\) distinct jumps the sum of products of their lengths is at least \((n/2)^k\). After fewer than \(k\) choices the unchosen total length is still at least \(n/2\). Sorting the selected jumps by their path order costs at most \(k!\). Cutting at them leaves \(k+1\) unguarded contacts. The weighted sum of the products is at most \(k! C^k W_1^{k+1}W(n)^k\) by the same reconstruction. This gives the second bound. For the last bound choose one realizing path per two-sided context and mark each step with its sibling length truncated at \(n\). The step position is recovered by cumulative \emph{total} arm length, strictly increasing at each step. The sum is at most \(C W_2^2 W(n)\), proving the last bound.

All three estimates require guards only in the chosen direction. They hold in reflection too if \(P=0\).

\subsection{A marker when both adherence probabilities vanish}\label{sub:E-13}

Assume \(P=Q=0\). We construct a finite word \(w\) with an ordinary and a reflected tag list in it. At every typical occurrence the two lists name the two class sets bijectively and the realized pair graph in those names is fixed. The left list has the coverage property of Section~\ref{sub:E-11} for all active sources starting at or before \(w\) and extending through it. Take the connected components of this fixed bipartite graph as the \emph{names} at the end of \(w\). The transport of names between any two occurrences will be a deterministic permutation specified by the intervening text with the two marker copies.

Choose a typical line, a central site and two finite lists of tags as in Section~\ref{sub:E-11} in their respective orientations, together with the certifying words about a fixed cut. Consider all possible lowest active vertices over the central site in full parses. On the chosen line each possible parent list at a prescribed cut is finite and fixed by some finite surrounding word, since both sibling tests have zero adherence. Choose a height larger than all lower tree heights, bounded by their finite lengths and binarity. Every upward path reaching this height from a terminal over the central site includes an active vertex. There are finitely many such paths by local finiteness. A path that cannot be extended to a full parse has bounded extension depth by finite branching and exhaustion of every infinite ascent. A larger finite search therefore excludes all of these paths. All the lists in this finite search, including negative answers, are fixed by a sufficiently large finite word.

Each surviving lowest active vertex is attainable on the chosen line. For its start and the ordinary tag of its class retain a common live predecessor certificate with the two contacts, as in Section~\ref{sub:E-11}. Repeat in reflection for its end. Enlarge the finite word to contain these data and both tag lists with their certifying words. Call the result \(w\). At every typical occurrence the finite search forces every full parse to use one of the surviving choices. Its assigned pair of tags is the same as on the chosen line. Thus the realized pair graph is contained in the original graph in these tag names. Its edge count is always \(d\) by Section~\ref{sub:E-10}, so the graph is identical. Both all-source assertions remain valid by containment of the original certifying words.

For two occurrences of \(w\) in a prescribed finite word, including consistent overlaps, the forward ordinary transport and the forward version of the reflected transport preserve this graph together. This follows by keeping each full parse and following its pair between the two occurrences. Given the fixed word the ordinary permutation uses only the unknown earlier past, while the reflected permutation uses only the unknown later future. These exteriors are independent at their prescribed vertices. Thus \emph{every} combination of the two finite conditional supports preserves the graph. For two possible ordinary permutations, pair both with the same reflected one. The induced permutation on components is then the same, since every component has a right vertex. This proves the asserted determinism for names.

At the end of an occurrence, the name of an ordinary class can be read from the past. The name of a reflected class there can be read from the future using the fixed marker and the reflected transport across its letters. All names occur by Section~\ref{sub:E-10}. Their permutations compose, since they are actual class transports in every typical realization. In particular any literal ordinary contact between specified tags of two occurrences respects the name permutation. For a word \(x\) with \(wx\) ending in \(w\) this gives the action from the first end to the second, even if the occurrences overlap. Every such \(x\) is possible between visits to the marker cylinder, since every admissible finite word has positive probability.

\subsection{Matching the two one-sided class lists}\label{sub:E-14}

For \(P>0\), \(Q=0\) we need a different construction of names. First group the ordinary classes by a rule on the past and group the reflected classes by a rule on the future. The two grouped lists will be matched by the realized pairs. We use ``group'' here for a part of a partition.

At a cut write \(\xi,\eta\) for the past and future and let \(\mathcal B(\xi,\eta)\) be the realized pair graph of Section~\ref{sub:E-10} in the two one-sided numberings. At stage zero keep each class separate. At stage \(n+1\), for a given past \(\xi\) relate two left classes if \emph{with positive conditional probability over \(\eta\)} they have neighbors in a common stage-\(n\) right group. Use the equivalence relation generated by these pairs together with the previous left partition. Simultaneously make the reflected update for the right groups. These partitions are measurable functions of the indicated one-sided streams, since the class lists are finite and the opposite stream has the law at the specified cut vertex.

At every stage the partitions are transported by the two class bijections. We show the induction step. For a compatible edge \(a\), suppose two left classes at \(\xi a\) have the indicated common-neighbor property on a positive set of futures at the new cut. Prefix these futures by \(a\). They form a set of positive probability among the futures at the old cut. On this set the same parses represent the transported pairs and the neighbors stay together on the right by the preceding stage's transport. This proves that the new left relation at \(\xi a\), pulled back to the old list, is contained in the new relation at \(\xi\). The same inclusion holds for the generating pairs from the preceding partition. These are almost sure assertions by conditional independence and positivity of every compatible edge. Since the two relation sizes have the same distribution by stationarity, the inclusion is equality almost surely. Reflection proves the simultaneous assertion on the right.

The increasing equivalence relations stabilize on the finite lists. In fact at each fixed stage the two numbers of parts are deterministic by transport and raw shift ergodicity. They are nonincreasing positive integers. Once both have reached their eventual values, all subsequent partitions coincide almost surely. We use these limiting partitions. Almost surely no right group has neighbors in two different left groups. Otherwise a positive conditional probability of this event on some pasts would give, by the finite number of class choices, a further left identification. Reflect to get the converse. As there are no isolated classes, each left group has a unique right group and conversely.

The resulting bijection, written \(H(\xi,\eta)\) from the left groups to the right groups, is measurable and commutes with transport. In particular, transporting a left group to any other cut and taking its matched right group there gives exactly the transport of its original right group. The number of individual classes in the group of a uniformly marked left class is invariant, hence constant by marked ergodicity. Every left group therefore has the same size. The reflected assertion holds too. By Section~\ref{sub:E-10} a uniform pair induces a uniform group on either side.

\subsubsection{Two pasts and a common future}\label{sub:E-14-1}

At an admissible point \((A,0)\) with viable past \(\xi\), let \(\gamma_A(\xi)\) denote its left group. Write \[
               h_A(\xi,\eta)= H(\xi,\eta)\gamma_A(\xi) .
\] For almost every viable past this is defined on almost all futures at that vertex. A tree at this point need not be given. We claim that for two independent backward pasts \(\xi,\xi'\) at \(l_A\) and a common independent forward future \(\eta\) there, \[
                         h_A(\xi,\eta)=h_A(\xi',\eta)              \tag{E.19}\label{eq:E19}
\] almost surely when both pasts are viable and \(\eta\) has prefix adherence at \(A\). The right groups are compared in the common future numbering.

To prove \eqref{eq:E19}, expose both pasts and the first \(n\) common edges of the future. By Section~\ref{sub:E-8} there is an ordinary forcing word since \(Q=0\). Simulate a bounded path from the vertex reached to the start of this word, followed by the word. This prescription has conditional probability bounded below by a fixed positive constant. On the adherence event, the conditional probability of that event given the first \(n\) edges tends to one. Hence eventually the exposed word followed by the simulation is extendible at \(A\). Otherwise the conditional adherence probability would be bounded away from one.

Whenever extendible, choose a witnessing tree by a fixed rule. Its active start in the forcing word gives a contact from \(A\) to some \(B\) at cut \(n+j\), with \(j\) in a fixed finite range. Write \(y\) for the simulated part before this cut and let \(\zeta,\zeta'\) be the pasts formed by adjoining the common exposed edges and \(y\) to the two pasts. At this new \(B\)-point both are viable when the initial ones are, by propagation. The left groups are the transports of the two original groups along the chosen contact.

For a common right exterior \(\theta\) from \(r_B\) let \[
    s_B(\zeta,\zeta')=
       \int\mathbf1_{E_B}(\zeta,\theta)
              \mathbf1_{E_B}(\zeta',\theta)\,d\mu^+_{r_B}(\theta).
\] This quantity stays away from zero in probability on the event under consideration, in the precise sense that the upper limit of the probability there that it is below \(\delta\) tends to zero as \(\delta\downarrow0\). To see this, consider each of the finitely many possible \(B,j,y\) before selection, on its compatibility event. Each of the two extended past laws is bounded in density, as a subprobability, relative to the ordinary backward law at \(l_B\), uniformly in \(n\). Indeed before the prescription of \(y\), starting the common path at a specified vertex costs at most \(\pi_*^{-1}\) relative to stationarity, and the fixed prescription costs at most a further fixed reciprocal path weight. Thus, for a past event \(H\) at \(l_B\) and the compatibility event \(M\) for this fixed choice, \[
   \Pr(M,\ \zeta\in H),\ \Pr(M,\ \zeta'\in H)
                         \le \frac{\mu^-_{l_B}(H)}{\pi_*p(y)} .
\] This is an upper bound before conditioning on \(M\) and remains an upper bound if we further intersect with the selection event. The pasts agree on their last \(n\) edges. Approximate the fixed event \(E_B\) in its two exterior laws by a finite cylinder. The cylinder agrees on the two pasts with the common \(\theta\) for all sufficiently large \(n\). Hence \[
             \mathbb E\big|g_B(\zeta)-s_B(\zeta,\zeta')\big|
                                \longrightarrow0
\] with expectation restricted to compatibility. Also the probability of \(0<g_B(\zeta)<2\delta\) is bounded uniformly by a constant times \(\mu^-_{l_B}(0<g_B<2\delta)\), tending to zero. Take the finite union over the choices and use viability at the selected point. This proves the assertion.

On the viable pasts, conditional on the data exposed at \(n\), the probability of equality in \eqref{eq:E19} is at least \(c\,s_B(\zeta,\zeta')\) whenever the simulation succeeds, with \(c>0\) fixed. Indeed prescribe \(y\), one common fixed filling of \(B\) and a residual common exterior giving both ascents. The prescribed filling need not match the unused part of the simulation. In these two parses, the two transported left groups have the same matched right group at the new point, since the end of the common filling gives the same reflected point. The right transports back through the common future are identical and invertible. This forces equality at the original cut. This lower bound concerns equality alone, without requiring adherence on the new future.

Martingale convergence makes that conditional probability tend almost surely to the actual equality indicator on the viable pasts. On the event of prefix adherence the preceding lower bounds exclude a zero limit on a set of positive probability. This proves \eqref{eq:E19}. By conditional independence of the pasts, on the stated event the right group therefore has a description from \(\eta\) alone, up to null sets.

\subsection{A product visit in the mixed case}\label{sub:E-15}

Continue with \(P>0\), \(Q=0\). Our aim is a marker \(w\) naming the left groups on all its typical occurrences and the right groups on a positive product event at the end of the marker. A word between two such visits will act by literal contacts on the individual tags.

Choose one active state \(A\). In the uniformly marked left class, a live \(A\)-point of this class and prefix adherence from that point have positive joint probability at a prescribed cut by conditional independence. Hence in every class there are arbitrarily early such points, by marked ergodicity. Choose one per class at fixed offsets \(t_j\le0\) on an event of positive probability, using countability. By Section~\ref{sub:E-11} we can keep a finite suffix certifying all-source coverage for exactly these tags on a subevent of positive probability. Indeed such a suffix exists on almost every realization, and there are only countably many possible suffixes.

Let \(m\) be the length of this certifying suffix. Enlarge it to a suffix \(w\) with no period less than \(m+\max_j|t_j|+1\), retaining a subevent of positive probability. A typical past has such long suffixes. To see this, the reading graph cannot be a deterministic cycle, since all admissible paths would then have weight one and \(U<\infty\) would preclude full parsing. In a finite irreducible chain with a branching vertex each specific periodic half-line has probability zero. In fact a vertex with two outgoing edges is visited with positive frequency almost surely, and the probability of any path with this property is zero as a singleton. Apply this to the backward law, which also has a branching vertex. There are countably many periodic half-lines. Arbitrarily long suffixes of bounded period would yield one.

Let \(o\) be the terminal vertex of \(w\). Take \(D_0\) to be the past cylinder ending in \(w\) and \(E_0\) the futures from \(o\) giving simultaneous prefix adherence at the tags, using the fixed letters of \(w\) after each tag. A \emph{visit} is the positive-probability product event \[
                              \mathcal C=D_0\times E_0
\] at \(o\). All typical occurrences of \(D_0\) give live tags in distinct ordinary classes, by Section~\ref{sub:E-11}. The ordinary group partition of the tags is determined by the past. On \(E_0\), the matched right group of each tag is determined by the future using \eqref{eq:E19} applied at its own cut, then right transport to the cut at the end of \(w\) using the known intervening letters. The prescriptions involved have positive probability and use fixed offsets. Thus on \(\mathcal C\) the partition of the tags is determined by either stream separately. Conditional on a visit the two streams are independent. The finite partition is therefore constant almost surely on this event.

Use its parts as the names of the matched groups. Their ordinary description works on all typical \(D_0\) pasts regardless of the future since \(E_0\) has positive conditional probability independent of the past. At a visit they also have the reflected description. Every name occurs in a full parse almost surely at any such marker by Section~\ref{sub:E-10}.

Call a nonempty path \(x\) a bridge if it occurs between two visit cuts with positive probability. At these two visits every earlier tag extends through the terminal cut by adherence. It starts before the certifying suffix of the later occurrence, by the period restriction on \(w\). Hence every earlier tag reaches some later tag by a literal ordinary contact, by Section~\ref{sub:E-11}. Liveness and distinctness imply that these contacts give a permutation of the individual tags, hence one of the names. The individual contacts depend only on \(wx\). They force these same permutations at all typical occurrences of \(wx\) with the two markers, whether visits or not. More generally any projected contact between tags of any two occurrences forces the corresponding name transfer at every typical occurrence of their finite text. The transport of names between arbitrary occurrences uses only the past through the later marker, by Section~\ref{sub:E-14}.

For every bridge we have \[
                        D_0 x\subseteq D_0,\qquad xE_0\subseteq E_0. \tag{E.20}\label{eq:E20}
\] The first is the suffix condition. The second follows by propagating the adherence tests backwards along the literal contacts to the later tags. These statements concern compatible paths at the fixed vertex and hold up to null sets, simultaneously for all finite words. For the cylinder marker of Section~\ref{sub:E-13} we have the same inclusions with \(E_0\) the entire compatible future space. There only the permutation of names is asserted on an arbitrary bridge. Both cases will be referred to as charts.

\subsection{Split estimates from a fixed hole}\label{sub:E-16}

We finish with an estimate of the possible splits of full parses. We give it in the ordinary direction, with an identical reflected version. Only \eqref{eq:E16}, the fixed-length context estimate of Section~\ref{sub:E-12}, and the success and viability statements of Section~\ref{sub:E-10} are needed. In particular the argument in reflection does not require deterministic guards on the reflected side.

For two sites \(0,n-1\), the proof of \eqref{eq:E15} bounds the probability of \emph{any} full parse having a split at cut \(j\) by \(C T(j)T(n-j)\) for \(1\le j<n\). By \eqref{eq:E16} this gives \(O(\sqrt{(u+1)/n})\) for the end strips of width \(u\le n/2\), and \(O_\epsilon(1/n)\) at each cut in \([\epsilon n,(1-\epsilon)n]\).

Fix an active hole of state \(A\) with right end \(e\) and the independent exteriors at its vertices. We may give it a prescribed short filling. For an exhausting ascent consider its split between this hole and site \(e+n-1\), writing \(e+j\) for the split cut. Equivalently \(j\) is the last right displacement strictly below \(n\) before a right jump reaches or exceeds \(n\). Here a right jump adds the complete right sibling in one ascent step. Thus \(0\le j<n\). A candidate at \(k\ge0\) is a context above the hole ending at \(e+k\), with all added words matching the exterior text. Include the empty context at zero. A candidate specifies the state and both arms, and the entire list at \(k\) is visible from the past through cut \(e+k\). Call it successful if its unused exteriors pass \(E_D\) at its outer state \(D\). Equivalently it gives an attainable ancestor on some ascent through the hole.

At each \(k\) the expected number of candidates is at most \(C T(k+1)\), using the fixed right length bound and \(p^-(u)p(v)\) for the exterior prescription. At a split \(j\) there is such a candidate at \(j\) and an adjacent right sibling of length at least \(n-j\). Hence \[
   \Pr(\text{some successful ascent has split displacement }j)
                         \le C T(j+1)T(n-j).                       \tag{E.21}\label{eq:E21}
\] The same end-strip and interior bounds as above follow. Among successful candidates at displacements below \(n\), the largest displacement is exactly the maximum realizable split displacement. Indeed the left child at any split is such a candidate, and a successful candidate can be made an actual ancestor, forcing a split at least as late as its end.

\begin{lemma}[Delayed tests]\label{res:delayed}

For each active \(D\) let \(G_{D,L}\subseteq E_D\) be exterior tests increasing to \(E_D\) up to null sets as \(L\to\infty\). Fix \(\epsilon,\beta>0\) and a probability tolerance \(\lambda>0\). There are \(a>0\) and a finite \(L\) such that, with loss at most \(\lambda+o(1)\) as \(n\to\infty\), the following holds simultaneously for every realizable split displacement \(j\in[\epsilon n,(1-\epsilon)n]\). At least \(a\sqrt n\) \emph{distinct} displacements in \([j-\beta n,j]\) have candidates whose unused exteriors pass the corresponding \(G_{D,L}\). Also on the event of successful ascent the maximum split displacement can be estimated to \(o_P(n)\) from the past through site \(e+n-1\) alone.

\end{lemma}

An example of \(G_{D,L}\) in our chosen orientation requires success, a guard and subsequent contact of total length at most \(L\) at the start of \(D\), and reflected stabilization threshold strictly below \(L\) at its end. These conditions increase to success by Sections~\ref{sub:E-9}--\ref{sub:E-11}, and may be imposed also when applying the reflected estimate, keeping each test on its original side.

\begin{proof}

We must handle the unseen right exterior needed for success. Fix \(\delta>0\). Flag displacement \(k\) if at least one of its candidates has \(g_D\ge\delta\) at its own start. Choose one such candidate by a rule measurable at cut \(e+k\). The probability that \emph{some} realizable split is unflagged is at most \[
    C\max_D\Pr(0<g_D<\delta)\sum_{0\le j<n}T(j+1)T(n-j)
                       \le C'\max_D\Pr(0<g_D<\delta).
\] Indeed the split's own candidate is successful and so has positive \(g_D\) almost surely. The small positive \(g_D\) event at its start uses only its unused left exterior. For a fixed context the remainder of the bound is the arm and sibling estimate in \eqref{eq:E21}. Sum over the possibilities.

Use the delayed test \[
      F_D=\left\{\Pr(E_D\mid\xi,\ \text{first }h
                  \text{ edges of the right exterior})>\delta/2\right\}
\] where \(\xi\) is the unused left exterior of the chosen candidate and \(h\ge1\) is fixed. At a flag the conditional chance of passing this test given the past through the flag is at least \(\delta/2\) by the tower property, since the conditional success probability is at least \(\delta\). At fixed \(\delta\) take \(h\) so large that the probability of \(F_D\triangle E_D\) under each state's exterior law is at most \(\nu\), for any prescribed \(\nu>0\), by martingale convergence. The expected number of errors among \emph{all} candidates at \(0\le k<n\) is at most \(C\nu\sqrt n\). This follows by fixing each context and factoring off its unused exteriors, then summing the candidate estimates. Thus the error count also covers the choices made at flags.

Starting at a displacement \(a'\) already reached, test each flagged \(k\ge a'\) while the count of passing tests from \(a'\) through \(k-h\) is below \(m\). The decision to test at \(k\) is measurable at \(e+k\). Conditionally on the past at \(e+a'\), the expected number of tested endpoints is at most \(2(m+h)/\delta\). In fact each tested endpoint contributes conditional expected success at least \(\delta/2\), while the total number of passes is at most \(m+h\), allowing for the delay. One may first work with a finite horizon. The conditional chance that \emph{any} tested endpoint is immediately followed by a complete word of length at least \(b'\) is at most \[
                               2(m+h)T(b')/\delta .
\] Explicitly let \(\mathcal F_j\) be the past through cut \(j\), \(I_k\) indicate a decision to test, \(Y_k\) a pass, and \(L_k\) the following long-word event. With \(\mathbb E_{a'}\) conditional on \(\mathcal F_{e+a'}\), the two bounds for a finite scan are \[
\begin{aligned}
   \tfrac{\delta}{2}\mathbb E_{a'}\sum_k I_k
        &\le \mathbb E_{a'}\sum_k I_kY_k\le m+h,\\
   \mathbb E_{a'}\sum_k I_k\mathbf1_{L_k}
        &\le T(b')\,\mathbb E_{a'}\sum_k I_k .
\end{aligned}
\] Both estimates use measurability of \(I_k\) at \(e+k\). The second uses the fresh edges there and does not condition on the delayed outcome.

Consider each displacement \(k<n\) with a raw candidate and every possible right jump from \(k\) by a complete sibling of length \(l\) with arrival \(a'=k+l<n\). Assign this jump weight \(\min(l,r)\), for \(1\le r<n/2\). Retain the weight if the delayed scan from \(a'\) finds such a tested endpoint followed by a long word. The expected sum of retained weights is at most \[
                         C W(n) W(r)(m+h)T(b')/\delta .
\] Indeed first enumerate deterministic \(k,l\) and sibling state-word choices. At the arrival \(e+k+l\) the candidate and proposed sibling are known, so the conditional delayed scan bound applies there. Now sum the truncated sibling weights conditional on the past at \(e+k\), at cost at most \(W(r)\). Finally sum over the starting displacements with a raw candidate, of expected number \(O(W(n))\). No arrival selected by a successful ascent has been used as a stopping time.

Suppose some flagged realizable split \(j\) has \(r<j\le n-b'\) and fewer than \(m\) passing flags in \([j-r,j]\). Follow an actual ascent from the hole to the left child of that split, taking those right jumps with arrivals in \((j-r,j]\). Their truncated weights sum to at least \(r\), since they cover the final \(r\) positions of the right displacement. They all retain their weights. Indeed the scan from each such arrival must test \(j\) and the right child of the split supplies the long word there. The intermediate jump endpoints need not have flags. Dividing the expected weight by \(r\) gives \[
 \Pr\left\{\begin{array}{l}
 \text{flagged split }r<j\le n-b',\\
 \text{fewer than }m\text{ passes in }[j-r,j]
 \end{array}\right\}
             \le \frac{C W(n) W(r)(m+h)T(b')}{r\delta}.           \tag{E.22}\label{eq:E22}
\]

Take \(r\) a small fixed fraction of \(n\) below \(\min(\epsilon,\beta)n\) and \(b'=\lfloor\epsilon n\rfloor\), rounding appropriately. Choose \(\delta\) small first to bound the unflagged probability. Put \(m=\lceil 2a\sqrt n\rceil\) and take \(a\) small, so that by \eqref{eq:E16} the upper limit in \eqref{eq:E22} is as small as desired for any fixed \(h\). Then take \(\nu\) small enough and \(h\) large enough to make the chance of more than \(m/4\) errors small by Markov's inequality. The expected number of successful candidates failing the additional exterior tests is at most \[
                       C\sqrt n\,\max_D\Pr(E_D\setminus G_{D,L}),
\] again by fixing each context and using its unused exteriors. Increasing \(L\) makes the chance that this exceeds \(m/4\) arbitrarily small. This proves the simultaneous assertion, since the passing flags counted at distinct positions give distinct candidate displacements.

For the estimator, first discard all splits near either endpoint at arbitrarily small cost by \eqref{eq:E21}, choosing the endpoint fraction small. The \(\lfloor m/2\rfloor\)-th last passing flag at a displacement no greater than \(n-h\) is observable through site \(e+n-1\). Use a default value if needed. Outside the preceding small errors, at least \(m\) passing flags lie within \(r\) before or at the maximum split, and every pass beyond the maximum is an error. For large \(n\) the maximum is below \(n-h\) on the retained event. Thus the estimator lies within \(r\) of the maximum on successful ascents except for arbitrarily small loss. Taking decreasing relative accuracies and losses by a diagonal choice gives the asserted \(o_P(n)\) estimation. This completes the proof.
\end{proof}

\section{Simultaneous signs on a periodic path}\label{app:F}

The aim of this appendix is to find a single periodic path on which a given finite family of components has only short complete words. There is an additional requirement. A long descent may read on two separate portions of the period even when there is no suitable filling of its hole on the period. We will identify a positive name on its left emission and a negative name on its right emission. These names will control what happens if the text between the emissions is changed.

Two kinds of ambiguity matter in this construction. Many trees can have the same word, and a random line can have many full parses. We count words and contexts, and our assertions about the splits of a given line will apply to all its full parses. To obtain signs simultaneously we use two counts of large siblings. A comparison between them gives superadditive quantities of opposite orientations. We first construct long blocks on which one orientation is favored for each name. We then use estimates for ascents stopped on a prescribed arm to retain the signs on a periodic path.

\subsection{Statement and conventions}\label{sub:F-1}

Let \(X\) be a finite strongly connected reading graph with the stationary edge law of the preceding appendix. Each edge has a single-letter projection. Assume that some vertex has two closed walks of the same length with different projected words. Consider a finite family of productive Chomsky grammars on the edge alphabet with endpoints in their states, without empty or unit rules. Every nontrivial return emits positively on both arms. Thus in any descent the number of consecutive steps using only one arm is uniformly bounded.

Select finitely many branching strongly connected components with incomplete returns and with finite languages strictly below them. A \emph{system} consists of one such component \(C\) together with its lower states. A descent in \(C\) has both endpoint states in \(C\). Its arms in physical left-to-right order are the words \(u,v\) in \(D\Rightarrow^*u B v\). A requirement on a descent is existential when applied to a context. Thus one counts the two words once at their given endpoint states if some descent with those words meets the requirement.

\begin{theorem}[Signed period]\label{res:signed}

There is a nonempty closed walk \(z\) in \(X\) such that all complete words of the selected systems occurring as factors of \(z^\infty\) have bounded length. For each system one of the following conclusions holds.

\begin{itemize}
\tightlist
\item
  Descents in \(C\) with both arms on the period have bounded total length, allowing arbitrary phases on the two arms.
\item
  The system admits the names, signs and witnesses described below, in one of the two directions of reading.
\end{itemize}

The second conclusion uses the grammar and graph in the stated direction, reversing both if necessary. Statements about names in every full parse hold simultaneously on a common set of lines of full measure, also after prescribing any compatible finite word. Conclusions about the finite contexts on the period and their possible grammar fillings are deterministic. Each fixed compatible tree can be tested using typical exteriors on which it occurs in an exhausting parse.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There is a marker word \(w\) with a finite set of names at the ends of its occurrences. On almost every line each name is represented by a full parse. In every full parse its names at successive occurrences are related by permutations which compose and depend only on the past through the later cut. These assertions apply also after prescribing any compatible finite words. Every fixed complete tree rooted in \(C\) can be installed in a full parse with positive conditional probability on its fresh exteriors.
\item
  There is a designated marker cut once per turn of \(z\), with identity transport from turn to turn, and a nonempty proper subset \(I\) of positive names there. The other names are negative. The action between designated cuts is forced on all typical occurrences of the corresponding finite text including the markers.
\item
  Every sufficiently long descent in \(C\) with both arms on the period has finite witnesses within its emissions. They identify a positive name on the left and a negative name on the right in every full parse containing that descent. The witnesses consist of subpaths with their sibling data, internal markers and finite evidence for the names. They can be kept on an outer part of a long descent while changing the filling at a deeper hole. Their names can be referred to designated cuts inside their respective emissions.
\item
  Either the permutations between occurrences of \(w\) are deterministic functions of the finite text with the two markers, or the following additional properties hold. There are finitely many alternative designated cuts on the same circle, also with marker \(w\) and identity transport for a turn. Their positive sets are the images of \(I\) by the corresponding fixed permutations on the circle. Each name is negative at some choice. In any completion of the descent of item 3, its witnesses give a direct projected contact forcing transfer of the specified positive name to the specified negative one on every typical occurrence of the intervening text with the markers. This works also with the alternative designated cuts, chosen separately for the two arms.
\item
  In the latter case of item 4 there are also one-arm estimates. Fix an arm, an initial phase and a length \(t\). Sum \(p(v)\) over all opposite words \(v\) and endpoint states for contexts emitting the prescribed \(t\) letters on the observed arm and admitting a realization without the corresponding witness on that arm. This sum is at most \(C_1 e^{-c_1t}\), with \(c_1>0\). The one-arm witness identifies the indicated name and sign in every full parse containing it. A witness remains valid in a longer descent retaining its finite data. The estimate allows either orientation of the observed arc, with the order prescribed by the descent or the corresponding ascent. It applies also when the inner state is allowed to be lower, for instance in an ascent from a single terminal site.
\end{enumerate}

There is a second closed walk \(z'\) at the same vertex and of the same length as \(z\), with different projected word, such that all the complete words in question have bounded lengths on arbitrary concatenations of \(z,z'\).

\end{theorem}

In a system without almost sure full parsing the preceding appendix gives finite first moment \(\sum_j j a_j<\infty\) for the complete-word masses \(a_j\). Thus \(mT(m)\to0\) for their tail \(T(m)\). The total context mass is finite as well. For each pair of states insert a fixed shortest word at the hole. Each output word of length \(j\) determines the arms up to at most \(j\) choices of the insertion cut. The reciprocal filler probability costs a fixed factor. The treatment of these systems will only be needed at the end. For now restrict to the systems with almost sure full parsing. We work in the direction in which the probability \(Q\) of infinite suffix extension is zero, while the probability \(P\) of infinite prefix extension may be positive. When working simultaneously over the systems we use the physical order on \(X\), specifying when a system is viewed in its own direction.

Use cuts just before sites, so the sites of \([i,j)\) are \(i,\ldots,j-1\). For two sites \(a<b\) of a full parse, its \emph{split} is the cut between the children of their lowest common ancestor. It belongs to \((a,b]\). For a given line an active interval with its state is \emph{attainable} if it occurs in a full parse. The pair of projected classes of this parse will be called its \emph{pair}. We use the following facts from the preceding appendix. There are a fixed finite number \(d\) of realized pairs. All full parses containing a given attainable active interval have the same pair, determined by its state and endpoints. A uniform choice of pair given the line induces a uniform choice of either projected class. The extension marked by one uniform class is ergodic. An attainable interval can be given any complete tree of its type and yield, retaining its ascent and its pair. We use measurable choices of a representative parse of a pair when required. All such choices can be made by selecting an attainable vertex and successively choosing extendible parents with their sibling trees.

Write \(a_j\) for the sum of the forward weights of the words of length \(j\), once per state in the system, \(T(m)=\sum_{j\ge m}a_j\), and \(T_A(m)\) for its restriction to state \(A\). The constants in estimates can depend on the graph, the probability law and the finite family. The following estimates of the preceding appendix will be used throughout. \[
 T(m)\le C_2m^{-1/2},\qquad
 T_A(m)\asymp m^{-1/2}\quad(A\in C),\qquad
 \sum_{j\ge1}\min(j,m)a_j=O(\sqrt m).
 \tag{F.1}\label{eq:F1}
\] Contexts with one arm of fixed length \(i\) and the other of length at least \(j\) have mass at most \(C_2 T(i+j+1)\). Here their mass is the sum of \(p(u)p(v)\) over the distinct contexts. At a fixed word on one arm the sum of the opposite word weights is uniformly bounded. These facts also follow by inserting a fixed shortest filling, using respectively the tail and the uniform completion bound. Each arm may be weighted in the reverse direction at the cost of a bounded endpoint ratio. We keep forward products throughout a factorization so this ratio need be paid only for the whole arm.

\subsection{Predicting a short list of splits}\label{sub:F-2}

A live start has, almost surely, a certificate in a finite suffix of its past. The certificate consists of a guard \(w_D\) and a left contact from the end of the guard at \(D\) to the indicated point. Every earlier live start in the same class that begins before the certificate and extends through the target has a left contact to it through the fixed incomplete return \(F\). We will call such a certificate an ordinary guard at the target, including the subsequent contact in its length. At the right end of a vertex we use the reflected stabilization threshold. Once this threshold is exceeded, a later live end in its reflected class extending back through it has a reflected contact to it. This test depends on the future and need not be determined by a finite prefix. At an active hole \(A\), let \(E_A\) be success of an exhausting ascent on its exteriors. Define \[
 G_{A,L}\subseteq E_A
\] by requiring also an ordinary guard at its start of length at most \(L\) and a reflected stabilization threshold at its end strictly below \(L\). In the two independent exterior laws at \(l_A,r_A\) these events increase to \(E_A\) up to null sets, and \(\Pr(E_A)>0\).

We recall how the obstruction \eqref{eq:E1} at \(F\) will be used. If two attainable vertices of the same pair have endpoints \(a<c\le b<e\), their intervals being \([a,b)\) and \([c,e)\), a left contact through \(F\) between the starts and a reflected contact from the later end to the earlier end are impossible. The first follows when the first interval covers the ordinary guard at \(c\) and starts before it. The second follows if the reflected threshold at \(b\) is less than \(e-b\). Both implications apply also to abutting intervals, since a prefix or suffix test may use the entire word. A contact through \(F\) between starts of words of the same state at a common end is also impossible.

\subsubsection{Agreement in a pair}\label{sub:F-2-1}

\begin{lemma}\label{res:f1}

For sites \(0,m-1\) the maximum difference of splits between full parses of any one pair, taken over all pairs, is \(o_P(m)\).

\end{lemma}

\begin{proof}

The probability that any split lies in either end strip of width \(\epsilon m\) is \(O(\sqrt\epsilon)+o(1)\), by summing \(C_2 T(j)T(m-j)\) over those cuts. We explain the estimate for interior splits, using the delayed tests of the preceding appendix. For each such split at \(j\) in a parse of pair \(Z\) and each fixed \(\beta>0\), we obtain an attainable active vertex in \(Z\) covering site zero, with end in \([j-\beta m,j]\) and reflected threshold at most a fixed \(L\). This conclusion holds simultaneously except for arbitrarily small loss, with \(L\) taken sufficiently large and then \(m\) large.

Indeed, the lowest active vertex over site zero in any full parse ranges over a finite list almost surely. Its child containing zero, if present, is lower with bounded size, and its other child starts or ends at one of finitely many cuts. The complete-word lists there are almost surely finite. Restrict to a fixed finite list of such possible vertices and words at arbitrarily small loss. For each choice prescribe its word, treat it as a hole, and apply the simultaneous delayed tests for the target site \(m-1\). For a hole ending at cut \(e\) this uses displacement horizon \(m-e\). The constant displacement of the initial point only requires shrinking the test margins by a fixed factor. At least a positive constant times \(\sqrt m\) viable candidate distances near each interior split can be required to pass the additional exterior tests \(G_{D,L}\) at the enclosing state \(D\). Each such successful candidate is attainable by an ascent through the original hole, so has its pair. We have used a union bound over the fixed list, without conditioning on a vertex being the choice of a particular parse.

The reflected distance estimate at site \(m-1\) likewise gives a vertex of the pair covering that site, with start in \([j,j+\beta m]\) and ordinary guard of length at most \(L\). Take two splits of one pair at \(j<k\) in the interior with \(k-j>3\beta m\), where \(\beta<\epsilon/4\). Use the first vertex at \(k\) and the second at \(j\). Their intervals cross with the two outer gaps larger than \(L\), giving the forbidden contacts. The losses can be made arbitrarily small and \(\beta\) arbitrarily small, proving the lemma.
\end{proof}

The same assertion holds when one endpoint is a prescribed active hole with a fixed short filling and we consider all ascents from it. At a far enough other endpoint use the boundary site of the hole facing that endpoint. All ascents have the same pair, and the short prescription costs a bounded density. We will also use that moving either of two fixed sites at distance of order \(m\) by at most \(\lambda m+O(1)\) does not change the split in \emph{any} full parse except at probability \(O(\sqrt\lambda)+o(1)\). Indeed use the interval enlarged by the permitted displacement at both ends. If its split is outside the two strips swept by the endpoints, all the smaller intervals straddle that split. The constants here are uniform when the original scaled separation stays in a compact subset of \((0,\infty)\).

\subsubsection{Contraction at the first arrivals}\label{sub:F-2-2}

\begin{lemma}\label{res:f2}

Given the raw past through the last site of a string of \(m\) sites, for each \(\alpha>0\) one can form a list of at most \(m^\alpha\) cuts containing the splits of its two end sites in \emph{all} full parses with probability tending to one. The corresponding assertion from the future starting at the first site also holds.

\end{lemma}

\begin{proof}

Use the interval \([0,m)\) and split its internal cuts into consecutive bins of sizes \(h,h+1\). We work with interior bins \([a,b]\) at distance at least \(\epsilon m\) from the endpoints, \(h\) large and \(h+1\le\epsilon m\). A left option for this bin is a parent ending at \(e\in[a,b]\), with its left child covering zero and ending at \(k<a\) and its right child on \([k,e)\). Require the production and its two child words to match, without any exterior test. Reflect the definition at the other endpoint to get a right option with parent starting at \(f\in[a,b]\) and right child covering \(m-1\) and starting strictly after \(b\). Count each option once for its production and placements. Pair the two options only for \(e\le f\), so their two word intervals are disjoint.

Every realized split \(j\) in the bin has such a pair with \(e\le j\le f\). Follow on each side the ascent to the corresponding child of the split and take the first step reaching the bin in the relevant endpoint. These parents are active since each has length at least \(\epsilon m\).

The expected number of pairs summed over the interior bins is \(O_\epsilon(1)\). Also, at arbitrarily small loss every pair has \(f-e\ge\theta h\) for some fixed \(\theta>0\) and all sufficiently large \(h\). To prove this, the left count at \(e\) has expectation bounded by \[
                   C_3\sum_{1\le k<a}T(k)a_{e-k}.
\] For \(0<\tau<\epsilon/2\) the terms with \(k<\tau m\), summed over all \(e\) and bins, cost at most \[
 C_3\sum_{k<\tau m}T(k)\,T(\lceil\epsilon m/2\rceil)
                  = O_\epsilon(\sqrt{\tau}).
\] The other terms cost \(O_\tau(1/\sqrt{m(e-a+1)})\) at \(e\). Reflect to obtain the analogous expression with \(b-f+1\). In particular either one-sided sum over a bin is bounded by a constant depending on \(\epsilon\) alone, by taking \(\tau=\epsilon/3\). The product of the two bounds applies to disjoint options by the disjoint-word estimate. Thus pairs using the small-\(k\) part or its reflection cost \(O_\epsilon(\sqrt\tau)\) in total. The remaining terms cost \(O_\tau(h/m)\) per bin. Restricting to \(f-e<\theta h\) bounds the sum of \((b-f+1)^{-1/2}\) over \(f\) at each \(e\) by \(O(\sqrt{\theta h+1})\). The restricted total is therefore \(O_\epsilon(\sqrt\tau)+O_\tau(\sqrt{\theta+1/h})\), as claimed.

For each specified pair condition only on its two words, productions and positions. Contract the two parent words to fixed short fillings \(t_A,t_B\) of their states, keeping the cuts \(e,f\) fixed and translating the earlier and later streams. The contracted law is the ordinary stationary law conditioned on the two short words at those locations. In fact the central piece retains its conditional Markov law as a bridge between the two inner vertices, and the two outer streams have their original fresh laws. Writing \(\mathsf P\) for the vertex transition matrix, the probability of the contracted prescription is \[
       \pi(l_A)p(t_A)(\mathsf P^{f-e})_{r_A,l_B}\,p(t_B).
\] This is bounded below uniformly for compatible choices. All positive entries among the powers of a finite irreducible transition matrix have a common positive lower bound, by convergence in each cyclic class and the finitely many smaller powers. Thus the contracted law has bounded density, also with respect to the law with the left short word prescribed alone.

A split \(j\) using the pair remains a split between the two holes after contraction. At \(f-e\ge\theta h\) the probability of any such split within \(\delta h\) of either inner end is \(O(\sqrt{\delta/\theta})+o(1)\) under the contracted law, by applying the endpoint bound at sites \(e-1,f\). These costs can be summed with the probabilities of the specified options by the expected pair bound. For a split outside these margins take a grid site \(t\) in the bin with \[
                      j<t<f-\delta h/3,
\] using a mesh at most \(\delta h/5\). Then \(j\) is also a split between the left hole and \(t\). All parses through this hole have the same pair. By Lemma~\ref{res:f1} their splits to \(t\) agree to \(o_P(h)\), since \(t-e\ge\delta h\). The maximum split from this fixed left hole to \(t\) is estimable to \(o_P(h)\) from the raw past through \(t\) by the delayed tests. This past in the contracted line is known from the \emph{left} option and the original past through \(t\). The contraction of the right option has no effect on it. These statements hold at the bounded number of relevant grid sites. The errors are uniform as \(h\) grows with the stated margins, by stationarity, the finite list of hole types and the bounded density. They can again be summed over pairs. No choice among witnessing parses has been conditioned on.

To make the list, at each grid site use every left option with \(e\le t-\delta h\) if there are at most \(K\) such options, and make no prediction there otherwise. An overflow at any such site with a right option at \(f\ge t\) costs \(O_\epsilon(1/K)\) since it produces at least \(K\) counted pairs. Subdivide each bin into \(b_1\ge2\) bins of nearly equal sizes. Project each estimate to the nearest cut of the current bin before listing the predicted sub-bin and its neighbors inside the bin. Projection does not increase the error relative to a split in this bin. Given any desired small loss per level, choose \(\theta,\delta,K\) in that order, obtaining a uniform bound \(D_1\) on the number of possible next digits per bin, independent of \(b_1\). For every fixed \(b_1\) and sufficiently large \(h\), an estimation error at most \(h/(3b_1)\) suffices. The chance of missing any realized split in the interior bins of this level is at most the desired loss.

Iterate nearly equal subdivisions down to singletons with \(\ell=\lceil\log_{b_1}m\rceil\) levels, keeping bin sizes at a level within one of each other. Give all choices for the bounded number of levels with width above \(\epsilon m\) or below the fixed cutoff for \(h\). Discard all splits within \(3\epsilon m\) of either endpoint once, at cost \(O(\sqrt\epsilon)+o(1)\). By Markov's inequality, a proportion at most \(\gamma\) of additional failed levels suffices except with probability at most the per-level loss divided by \(\gamma\). List all cuts with unrestricted next digits at up to \(\gamma\ell\) additional levels. There are at most \[
                  b_1^{O(1)}2^\ell D_1^\ell b_1^{\gamma\ell}
\] such cuts. Take \(\gamma<\alpha/3\), the per-level loss sufficiently small, and \(b_1\) sufficiently large after \(D_1\) is fixed. The count is at most \(m^\alpha\) for large \(m\). The total loss is arbitrarily small, so a diagonal choice proves the assertion. Reflection gives the future list.
\end{proof}

\subsubsection{Two independent slots}\label{sub:F-2-3}

We give a packing observation used several times below. Fix a branching descent with two unfilled active slots, \[
                          D\Rightarrow^* u B v A w_0 ,
                          \tag{F.2}\label{eq:F2}
\] whose right slot starts with an ordinary guard immediately preceding it, contained in \(v\). The guard here can be simply a suffix \(w_A\) of \(v\). Such descents exist for any active outer state and any specified active slots, by branching, strong connectivity and insertion at the second slot of a return at \(A\) whose left arm ends in \(w_A\). Fix the paths in this descent. Its separating cut differs from the end of \(B\) by a fixed amount. Call the end of \(B\) the seam. Require the parent exterior to pass \(G_{D,L}\) at a sufficiently large fixed \(L\).

\begin{lemma}\label{res:f3}

If each slot has length at least \(s\), then in any interval of seam positions of length \(s/2\) there are only boundedly many records of \eqref{eq:F2}, for all sufficiently large \(s\). A record specifies the two slot intervals, with each choice counted once. The bound is independent of \(s\) and applies almost surely on the stationary line.

\end{lemma}

\begin{proof}

Fix the pair of the parent, and both parent endpoint residues modulo an integer larger than twice \(L\) plus twice the combined fixed word lengths and guard margins. All slots in a record are attainable in the parent pair. Two distinct parents in this class cannot have the same end, since the later start's ordinary guard would give a through-\(F\) contact between starts of state \(D\). For a given parent, two right-slot starts have bounded separation by the internal guard and their common right-slot end. Thus the number of records for that parent is bounded, since a right-slot start fixes the seam and the other positions.

If two distinct parents have seams at distance at most \(s/2\), take the one ending earlier. Its left end precedes the internal guard of the other right slot and it extends through that slot's start. Its end lies inside that right slot and is more than \(L\) before the slot's end by the choice of residues. The ordinary guard at that slot and the reflected threshold at the earlier parent end now give the forbidden opposing contacts. This proves the bound after summing over the finite classes and residues.
\end{proof}

For a path \(x\) let \(V_A(x)=\sum_{y:\,xy\in K_A}p(y)\), taken to be zero if \(x\) does not start at \(l_A\). The preceding appendix gives a uniform bound on \(V_A\). Let \(X^{(k)}\) have the forward law of a \(k\)-edge path from \(l_A\).

\begin{lemma}\label{res:f4}

For each active \(A\), \[
 \sum_{k=N}^{2N-1}\mathbb E\!\left[
       V_A(X^{(k)})\log^+\frac{1}{V_A(X^{(k)})}\right]
                       =o(\sqrt N\log N),                         \tag{F.3}\label{eq:F3}
\] with a zero summand at zero weight. The reflected estimate uses the backward law and left completions.

\end{lemma}

\begin{proof}

Set \(m=4N\). Use \eqref{eq:F2} with \(A\) the tested slot. Put its start at \(m-k\) for \(N\le k<2N\), let its word extend at least to cut \(m\), and let \(B\) cover site zero. Write \(x=X_{[m-k,m)}\). Restrict to records with \(V_A(x)\le N^{-\beta}\), for fixed \(0<\beta<1\). The expected number at this seam is exactly \[
 \pi(l_D)p(u)p(v)p(w_0)\Pr(G_{D,L})\,T_B(m-k-|v|)
       \mathbb E\!\left[V_A(X^{(k)})
                       \mathbf1_{\{V_A(X^{(k)})\le N^{-\beta}\}}\right].
\] This follows by summing separately over both slot words and using the independent unused exterior laws. The tail factor is comparable to \(N^{-1/2}\) by \eqref{eq:F1}.

The split between sites \(0,m-1\) in the displayed tree determines \(k\) by a fixed shift of the seam. For the list of Lemma~\ref{res:f2} of size at most \(m^{\beta/2}\), at each listed split the conditional expected number of restricted records given the raw past through site \(m-1\) is at most \(N^{-\beta}\) times the number of \(B\)-words ending at the corresponding seam. Indeed drop the remaining requirements except the completion of \(x\). The maximum such \(B\)-count over \(m\) cuts has expectation \(O(\log m)\) by the common-end estimate in the preceding appendix. The total expectation on the list is \(o(1)\). Outside the list use the bounded multiplicity of Lemma~\ref{res:f3} over this range, since both slot lengths are at least \(N\) for large \(N\). Every record is attainable, so a missed record requires failure of the list. Its total expected count is therefore \(o(1)\) as well.

Consequently the sum of the expected prefix weights below \(N^{-\beta}\) is \(o(\sqrt N)\). Below \(N^{-2}\) use the maximum of \(v\log(1/v)\) on that range. Between \(N^{-2}\) and \(N^{-\beta}\) the logarithmic factor is at most \(2\log N\). Above \(N^{-\beta}\) it is at most \(\beta\log N\), and the sum of the expected weights is \(O(\sqrt N)\) since \(\mathbb E V_A(X^{(k)})=T_A(k)\). Let \(\beta\) tend to zero. For the reflected statement put the tested state in the \emph{left} slot and use the future list. Keep the ordinary guard at the right slot and the same exterior tests, so exactly the same packing proof applies. The word weights in the reverse calculation are the backward products with a single initial stationary factor. This proves \eqref{eq:F3} in both directions.
\end{proof}

\subsection{Sampling attainable intervals}\label{sub:F-3}

We will compare two ascents from a fixed hole with one common exterior. The next estimates prepare the comparison by choosing a large interval through a fixed site and then studying neighboring intervals of the same pair.

\subsubsection{Counting intervals in short ranges}\label{sub:F-3-1}

Fix \(L\) sufficiently large, exceeding every lower word length and at least two. Mark every attainable active interval through site zero whose exteriors pass \(G_{A,L}\) at its state \(A\). With a fixed state, pair and the two endpoint residues modulo an integer greater than \(L\), these intervals are weakly nested. A strict crossing would give the two opposing contacts. We permit a common start or end.

\begin{lemma}\label{res:f5}

Consider marks with one endpoint at distance in \([N,2N)\) from site zero and partition those distances into bins of width at most \(r\) integer positions, \(1\le r\le N\). If \(Z_i\) counts the marks in bin \(i\), then \[
                       \sum_i\mathbb E Z_i^2\le C_L\sqrt{Nr}.     \tag{F.4}\label{eq:F4}
\] If instead the opposite endpoint is restricted to distance at most \(B_0N\) and binned at width at most \(r\), with the first endpoint still in the indicated range, the analogous sum is at most \(C_L(1+B_0)\sqrt{Nr}\). In the second estimate one may subdivide the bins further by the first endpoint.

\end{lemma}

\begin{proof}

When \(N=1\), the first endpoint has a single possible cut. The number of complete matches there has an exponential tail by Section~\ref{sub:F-12} of the preceding appendix, in the appropriate orientation. Its unbinned second moment suffices for both estimates. Henceforth take \(N\ge 2\).

We first count a mark \(I\) inside a larger attainable interval \(I'\) of its pair, allowing equality. Translate \(I\) to \([0,t)\) and consider the children of the lowest ancestor covering \(I\) in any tree of \(I'\). They are \[
                      U_1=[-i,s),\qquad U_2=[s,t+j),
                      \quad 0<s<t,\quad i,j\ge0 .
\] We claim that the possible words and states of \(U_2\), with the position of \(t\) indicated in them, belong to a family of records of finite total word mass, with tail \(O_L(m^{-1/2})\) for lengths at least \(m\). This bound is independent of the word of \(I\).

For \(j<L\) there are at most \(L\) offsets in the complete word. Otherwise follow the tree of \(U_2\) down to the last vertex covering \([t,t+L)\). All vertices on this path are active. The context from \(U_2\) to this last vertex must be left-unguarded, meaning that its left word has no suffix giving an ordinary guard followed by a contact to the inner state. In fact any such suffix activates the start of a vertex whose start lies between \(s\) and \(t\) and whose end is at least \(t+L\). The interval \(I\) covers the guard and extends through that start, even in case of equality at \(t\). That vertex supplies the opposite contact by the end test at \(I\). This is forbidden. At the last vertex the split is strictly inside \([t,t+L)\). Thus a record is described by the unguarded context, two complete words and boundedly many positions of \(t\) relative to their separating cut. All three masses are finite with tails \(O(m^{-1/2})\) by \eqref{eq:F1} and the unguarded-context estimate of the preceding appendix. At least one of the three lengths is at least a third of their total, proving the claim.

For \(U_1\) keep only its complete word and state. Once these and the record of \(U_2\) are known, the number of possible placements of the start of \(I\) is bounded. There are boundedly many placements within \(L\) of the start of \(U_1\). All others have the requisite guard and contact in \(U_1\) itself. Place the fixed words of \(U_1,U_2\) in a single typical extension. All these starts are live there, since their certificates are literal. For a fixed state, residue of the starting position and ordinary class, two of them would give a through-\(F\) contact at a common end. This bounds their number even if the exterior tests of the various candidate intervals held originally on different lines.

When \(|I|\ge N\), one of the two children has size at least \(N/2\). Their total cost with both endpoints of \(I\) indicated is therefore \(O_L(N^{-1/2})\) for a prescribed location of either endpoint. If \(I,I'\) differ at that endpoint by at most \(r\), the context from \(I'\) down to the parent of the two children costs \(O(\sqrt{r+1})\) by the fixed-length context estimate. The two children and the surrounding arms use disjoint letters. These data and the fixed endpoint of \(I\) determine all the placements, so dropping the other requirements gives a valid upper bound.

In the first estimate there are at most \(N\) positions for the indicated endpoint of \(I\). In the second there are at most \(B_0 N+1\). Within each state, pair and residue choice the intervals in one bin are weakly nested, hence the preceding bound counts their ordered pairs up to a factor two. Apply Cauchy--Schwarz over the fixed number of such choices. Subdivision can only decrease the sum of squares. This proves \eqref{eq:F4} and its variant.
\end{proof}

\subsubsection{Information in an endpoint}\label{sub:F-3-2}

First select by left distance. Write \(X^-\) for the raw past at cut zero and \(X^+\) for its future, including the vertex at the cut in both. Let \(M\) count all marks whose left endpoint is \(-k\) with \(N\le k<2N\). For each fixed large \(L\), \[
         c_4\sqrt N\le\mathbb E M\le C_4\sqrt N,\qquad
         \mathbb E M^2\le C_L N.                                  \tag{F.5}\label{eq:F5}
\] The contribution of state \(A\) at \(-k\) to the expectation is \(\pi(l_A)T_A(k+1)\Pr(G_{A,L})\). In particular the constants in the first two bounds can be chosen uniformly in all sufficiently large \(L\). The second moment is \eqref{eq:F4} with one bin.

Give one unit of mass to each mark on the line, times the stationary probability measure on the line, and normalize by \(\mathbb E M\). Denote this probability by \(\mu\). The selected mark has left distance \(K\), state \(A\) and pair \(Z\) in a fixed measurable numbering. Under this probability the marginal density of the line is \(M/\mathbb E M\), and conditional on the line the marks are equiprobable.

\begin{lemma}\label{res:f6}

For every sufficiently large fixed \(L\), \[
                        I_\mu(K;X^+,Z\mid X^-)=o(\log N).          \tag{F.6}\label{eq:F6}
\] There is a reflected assertion with selection by the right endpoint, keeping the same marks.

\end{lemma}

\begin{proof}

Let \(\mathcal M\) specify the selected mark, that is, the two endpoints and state. Its conditional entropy given the line is \(\mathbb E_\mu\log M\ge\log\mathbb E M\) by convexity of \(x\log x\) in the original probability. The expected number under \(\mu\) of marks at the chosen start is bounded by a constant, uniformly in \(N\). Indeed count ordered pairs at that start on the original line, retaining only the word requirements. First sum over the shorter word covering zero, then over longer possibilities by the uniform prefix completion bound. Sum over the starts, states and two orders, and divide by \(\mathbb E M\). The resulting bound follows from \eqref{eq:F1} and \eqref{eq:F5}. By Jensen's inequality, specifying the mark at the chosen start given the line has bounded mean entropy. Since \(Z\) takes at most \(d\) values, \[
                 H_\mu(K\mid X^-,X^+,Z)\ge\tfrac12\log N-O_L(1).
\]

To bound \(H_\mu(K\mid X^-)\) from above, use conditional coding weights \[
 v_k=\sum_{A\in C}V_A(X_{[-k,0)}),\qquad
 B=\sum_{k=N}^{2N-1}v_k .
\] The expected negative logarithm of the probability \(v_K/B\) bounds the entropy from above by nonnegativity of relative entropy. We have \[
 \mathbb E_\mu\log^+(1/v_K)
 \le \frac{1}{\mathbb E M}
      \sum_{A\in C}\pi(l_A)\sum_{k=N}^{2N-1}
      \mathbb E[V_A(X^{(k)})\log^+(1/V_A(X^{(k)}))]
      =o(\log N).
\] Indeed drop the exterior tests and sum over all completions of each prefix. On the original line \(\mathbb E B=O(\sqrt N)\) by \eqref{eq:F1}, hence \(\mathbb E_\mu\log^+(B/\sqrt N)=O_L(1)\) by \eqref{eq:F5}, Cauchy--Schwarz and \((\log^+x)^2\le C_5x\). Thus \(H_\mu(K\mid X^-)\le\tfrac12\log N+o(\log N)\), proving \eqref{eq:F6}. Reflection uses the second estimate of Lemma~\ref{res:f4} and the same count at a common end. To keep the distinguished site fixed under reversal, in the reflected coordinates take the cut just before that site, so a right endpoint at cut \(t\) has reflected distance \(t-1\). All estimates of Lemma~\ref{res:f5} allow this unit shift.
\end{proof}

We will use the following consequence of \eqref{eq:F4} for selection by left distance. Let \(r\to\infty\), \(r=o(N)\), and fix \(b_2\ge1\) and \(B_0>1\). Partition the left distances into bins of width \(2^{b_2}r\) with counts \(Z_i\). Subdivide each by the right endpoint distance up to \(B_0N\) into bins of width \(u=\lceil\theta r\rceil\), with counts \(Z_{ij}\). For the left bin \(i(K)\) of the selected mark, Cauchy--Schwarz gives \[
\begin{split}
 \Pr_\mu\{\max_j Z_{i(K)j}>a'\sqrt r\}
 &\le
 \frac{1}{\mathbb E M}
  \left(\mathbb E\sum_i Z_i^2\right)^{1/2}
  \left(\frac{\mathbb E\sum_{i,j} Z_{ij}^2}{(a')^2r}\right)^{1/2}\\
 &\le \frac{C_{L,b_2,B_0}}{a'}(\theta+1/r)^{1/4}.
\end{split}\tag{F.7}\label{eq:F7}
\] Indeed a bin \(i\) with such a \(j\) contributes mass \(Z_i/\mathbb E M\) before taking the raw expectation. Any random interval of right distances of width \(2\theta r\) within the tested range is covered by at most four adjacent right bins. Also the selected mark has right distance above \(B_0N/2\) with probability \(O(B_0^{-1/2})\), by \eqref{eq:F1} and \eqref{eq:F5}.

\subsection{Ascents stopped on one arm}\label{sub:F-4}

For an active hole choose either arm. Consider contexts from an active outer state to that hole for which some ascent from the hole stops at the first step reaching \(m\) emitted letters on that arm. Count each such context once, with weight \(p(u)p(v)\), summing also over the finite list of endpoint states. Denote the resulting measure by \(\nu_m\). A condition on the realizing path may be imposed before counting, in which case it suffices to exhibit one stopping realization satisfying it. Write \(k<m\) for the observed length just before the last step of the ascent. The last step adds a sibling on the observed side and no letters on the other side.

Call a vertex inside a tree \emph{activated from the left} if the removed prefix from the start of the tree to this vertex's start contains an ordinary guard at the latter point. In particular a source of its class starting before the tree and extending through the point reaches it through \(F\). This notion also applies to vertices on the path of a context using the removed prefix of its left emission.

\begin{lemma}\label{res:f7}

The masses \(\|\nu_m\|\) are bounded. The part with opposite length \(>B_1m\) is \(O(B_1^{-1/2})\) for \(B_1\ge1\). Except for mass \(O(\sqrt\epsilon)+o(1)\), every stopping realization has \(\epsilon m\le k\le(1-\epsilon)m\). In this central range, for a large fixed \(L'\) and then large \(m\), all but \(O_\epsilon(1/\sqrt{L'})\) mass have the following property for every such realization. The right child of the outermost production has a descendant activated from the left within that child, with each endpoint within \(L'\) of the corresponding endpoint of the child. When this child contains the hole, the descendant is on the path to the hole.

\end{lemma}

\begin{proof}

Indeed the pre-jump context at length \(k\) costs \(O(T(k+1))\) and the last sibling costs \(O(T(m-k))\). The convolution \[
                 \sum_{0\le k<m} T(k+1)T(m-k)=O(1)                \tag{F.8}\label{eq:F8}
\] gives the total and the two endpoint losses. Replacing the first factor by \(T(k+\lfloor B_1m\rfloor+1)\) gives the opposite length estimate.

Suppose first that the right child is the last sibling, of size at least \(\epsilon m\). Follow the larger child inside it until the total removed length first reaches \(L'\). Consider the path just before this crossing. If there was no activation, this initial context is left-unguarded. If its total length is at least \(L'/2\), its mass is \(O(1/\sqrt{L'})\) by the unguarded estimate, and the remaining complete filling has length at least \(\epsilon m-L'\). Otherwise the crossing sibling has size at least \(L'/2\) and the retained larger child has size at least \((\epsilon m-L')/2\). Charge the finite unguarded mass and these two word tails. Either way the cost of the right child is \(O_\epsilon(1/\sqrt{mL'})\). All retained vertices before the crossing are active for large \(m\). The pre-jump context summed over \(k<m\) costs \(O(\sqrt m)\), proving the assertion in this case.

If the right child contains the hole, follow its prescribed path to the hole, again stopping just before first removing \(L'\) letters in total. The crossing exists for large \(m\) since \(k\ge\epsilon m\). In the absence of activation, either the initial unguarded context has size at least \(L'/2\), or the next sibling has that size and we charge also the finite mass of the initial unguarded contexts. In either case the cost is \(O(1/\sqrt{L'})\) times the remaining context mass, which is \(O(\sqrt m)\) on summing over remaining observed lengths at most \(m\). The independent last sibling costs \(O_\epsilon(1/\sqrt m)\). This gives the required estimate. In these upper bounds, cutting one failing realization per context and summing over all the resulting factors suffices since each list of factors reconstructs the two words and states.
\end{proof}

For later use we give a uniform comparison with the ordinary line law. Insert a fixed short filling \(t_A\) at each inner state \(A\), beginning at cut zero. Attach the two emissions and then the fresh outer exteriors of the prescribed vertices. Keep only success of the outer state. This gives a finite measure on lines by weighting each context as in \(\nu_m\) and using the success event as an indicator.

\begin{lemma}\label{res:f8}

Every sequence of line events of ordinary stationary probability \(o(1)\) has mass \(o(1)\) in this experiment as \(m\to\infty\). This remains true for any restriction to a subfamily of the stopped contexts.

\end{lemma}

\begin{proof}

By Lemma~\ref{res:f7} trim to central \(k\) and an activated descendant in the right child with margins at most a fixed \(L'\), at arbitrarily small cost. Further require the outer parent to pass \(G_{D,L_1}\) at a fixed \(L_1>L'\). This costs arbitrarily little by \eqref{eq:F8} and the fresh outer exteriors. We claim a bounded number of remaining contexts on each typical line with the hole and the two states fixed. All their outer intervals are attainable. Work within one pair. Take two such parents \(D_1,D_2\) with \(D_2\) ending more than \(2L_1\) after \(D_1\), and use the activated descendant of the right child of \(D_2\).

For a left stop, \(D_1\) starts at or before \(-m\), the right child of \(D_2\) begins at \(-k_2\) with \(k_2\) central, and \(D_1\) ends at or beyond the end of the filler. For a right stop, \(D_1\) starts no later than the beginning of the filler, the right child of \(D_2\) starts \(k_2\) after the end of the filler, and \(D_1\) ends at least \(m\) after it. In both cases \(D_1\) covers the guard and extends through the activated point, and its end lies inside the descendant more than \(L_1\) before the latter's end. The two opposing contacts are impossible. Thus the parent ends have bounded spread. At each fixed end the possible starts have bounded spread by the ordinary guard at the later start of any two such words of the same state. For fixed endpoints, filler and line there is only one context of these states. This proves the claim by finiteness of the pairs.

For a fixed context the stationary probability of its specified text around the filler is \(\pi(l_D)p(u)p(t_A)p(v)\). Thus the density of its contribution is bounded by a fixed constant where the prescribed text and exterior tests hold. The bounded multiplicity just proved gives a uniform density bound for the trimmed experiment. The trimming losses were arbitrary, proving the lemma.
\end{proof}

\subsection{Synchronizing splits with a common exterior}\label{sub:F-5}

For an ascent from an active hole, let \(J_A(m)\) be the last left displacement strictly below \(m\) before first reaching it. The initial displacement is zero. Thus \(J_A(m)\) gives the split between the hole and the \(m\)th site to its left, measured outward from the start of the hole. Different ascents are allowed. Define the reflected quantity on the right.

\begin{proposition}[Prediction from a common exterior]\label{res:f9}

There are common scales \(r\to\infty\) for the finite list of systems with the following property. Start two experiments at the same type \(A\) with a common fresh left exterior and independent fresh right exteriors. For every fixed \(t>0\), on success of both experiments, \[
                J_A^{(1)}(\lfloor tr\rfloor)-
                J_A^{(2)}(\lfloor tr\rfloor)=o_P(r).               \tag{F.9}\label{eq:F9}
\] The assertion holds uniformly over the two ascents. The same scales work with a shared right exterior and the reflected distances.

\end{proposition}

\subsubsection{Neighboring marks near a jump}\label{sub:F-5-1}

Use the measure \(\mu\) of Section~\ref{sub:F-3} with selection by left distance. Let \(r\to\infty\), \(r=o(N)\), fix \(t>0\) and put \(m=\lfloor tr\rfloor\). Write \(I\) for the chosen interval of type \(A\). On its exterior, take any successful ascent and let \(j=J_A(m)\). We give estimates with arbitrarily small prescribed probability loss, plus \(o(1)\). Mark counts below use the pair of \(I\). We require the indicated distances to remain in \([N,2N)\). The probability under \(\mu\) of \(K>2N-1-m\) is \(O((m+1)/N)=o(1)\) by \eqref{eq:F1} and \eqref{eq:F5}.

Fix \(0<\epsilon<t/10\). One may first take \(\epsilon'>0\) small enough, then \(a>0\) small enough and \(L\) sufficiently large, so that \[
 \epsilon'r\le j\le m-\epsilon'r,\qquad
 \#\{\text{marks with left distance }K+i,\space
                \max(0,j-\epsilon r)\le i\le j\}\ge a\sqrt r.       \tag{F.10}\label{eq:F10}
\] Indeed at a fixed selected type and left distance the unused exteriors have their fresh law conditioned on \(G_{A,L}\), independently of the selected word. Its density cost is bounded uniformly for large \(L\). Treat \(I\) as a hole with a fixed short filling. Use the split endpoint estimates and the delayed tests in the leftward direction, shrinking the preceding window if needed. These give distinct successful ancestor distances with the two exterior tests \(G_{D,L}\). The tests can be made as accurate as desired by increasing \(L\) after \(a\) has been fixed. Restoring the long filling of \(I\) leaves these ancestors attainable with the same tests on their exteriors. They cover zero and are in its pair.

We need to control marks in the gap following \(j\) although the reflected threshold is only measurable. Consider the random left bin of width \(2^{b_2}r\) containing \(K\) in the partition of \eqref{eq:F7}. For fixed \(0<\epsilon''\le\epsilon\) and any \(a'>0\), we claim that at arbitrarily small further loss there are fewer than \(a'\sqrt r\) marks of this bin at left distances \[
                    K+i,\qquad j+\epsilon'' r<i<m-\epsilon'' r.
                    \tag{F.11}\label{eq:F11}
\] Here \(L\) may be held fixed. Let \(q\) be the right displacement of the pre-jump vertex from the end of \(I\). This displacement is unchanged by the jump across \(m\). For any fixed \(\theta>0\), except at arbitrarily small loss, every mark of the pair in \eqref{eq:F11} has right displacement \(d'\) from the same end satisfying \[
                           q-\theta r\le d'\le q+\theta r.          \tag{F.12}\label{eq:F12}
\] Negative displacements are allowed.

To see this, use Lemma~\ref{res:f7} on all stopped contexts at the hole \(I\). For each fixed context its placement in the two fresh streams costs \(p^-(u)p(v)\), bounded by a constant times its mass. Any further outer exterior requirement can be charged independently at that placement. The conditioning on \(G_{A,L}\) can be dropped in these upper bounds at bounded cost. Thus we may require \(q\le B_1r\) at loss \(O_t(B_1^{-1/2})\). Also for all the jumps in question the post-jump vertex has reflected threshold below \(\theta r/2\) except at loss \(o(1)\). In fact a successful exterior with threshold exceeding this bound has probability tending to zero for each outer state, and the total stopped mass is bounded. In the pre-jump vertex, the right child of the last production, there is an activated descendant along the path to the hole with both margins at most a large fixed \(L'\) by Lemma~\ref{res:f7}. These estimates are simultaneous over the jumps. Even when there are several realizations of one context, existence of a failure is counted by one failing realization.

If \(d'>q+\theta r\), the post-jump vertex starts strictly before the competing mark by at least \(\epsilon''r\) and contains its guard and start. It ends before the competing mark. The guard there gives a contact through \(F\), and the reflected threshold of the post-jump vertex gives the opposing contact. If \(d'<q-\theta r\), the competing mark starts before the pre-jump vertex and covers the ordinary guard of the activated descendant inside it. Indeed that descendant contains the hole and the competing mark covers site zero in the hole. The descendant ends later by at least \(\theta r-L'\) and extends back through the competing mark's end. The opposing contact now uses the end test of the competing mark. Both cases are impossible, proving \eqref{eq:F12}.

First take \(B_0,B_1\) large to control the right endpoint of \(I\) by Section~\ref{sub:F-3-2} and \(q\) as above. Since \(r=o(N)\), all the relevant right distances in \eqref{eq:F12} lie in \([0,B_0N]\) for large \(N\), apart from these losses. Choose \(\theta\) sufficiently small in \eqref{eq:F7}, replacing \(a'\) there by \(a'/4\), and use the covering by four bins. This proves the assertion about \eqref{eq:F11}, for all choices of ascent at once.

For selection by right distance, \eqref{eq:F10} holds with the corresponding right distances by the same delayed tests and unchanged exterior conditions. For \eqref{eq:F11} the right child of the last production is now the jumping sibling. By Lemma~\ref{res:f7} it has a descendant activated on the left within bounded margins of both ends of that sibling. A competing mark would extend into that descendant from the left, covering the guard and starting before it. Its end is more than \(L\) before the descendant's end. The competing mark's reflected test and the descendant's ordinary guard again contradict the obstruction. Here the count in the gap is zero at the stated accuracy. This is why both sampling directions work with a guard only on the ordinary left.

\subsubsection{Comparing conditional distributions}\label{sub:F-5-2}

Take \(N=2^\nu\) and \(r=2^k\) with \(\nu/4<k<3\nu/4\). Fix integers \(b_2,c_2\ge1\). Divide \([N,2N)\) into bins of length \(2^{b_2}r\) and each bin into sub-bins of length \(2^{-c_2}r\). Let \(B\) be the bin of the chosen distance \(K\), and \(D\) its index of sub-bin within \(B\). Define the probability vector \[
                    q_i=\Pr_\mu(D=i\mid X^-,X^+,Z,B).
\] It gives the fractions of the marks of the chosen pair in that bin lying in the respective sub-bins. Include all the states in these fractions, with one count per mark. By the chain rule for conditional information and \eqref{eq:F6}, \[
 \sum_{\nu/4<k<3\nu/4} I_\mu(D;X^+,Z\mid X^-,B)
       \le (b_2+c_2) I_\mu(K;X^+,Z\mid X^-)=o(\nu).
\] Indeed reveal the binary digits of \(K-N\) in order, starting with the most significant. Each summand consists of the contributions of \(b_2+c_2\) successive digits and each digit occurs in at most that many summands. By averaging and diagonal selection there is a common sequence of \(\nu,k\) on which the information in each such block tends to zero, for all fixed \(L,b_2,c_2\), all systems and both sampling directions. To obtain it one can sum any fixed finite initial list of the nonnegative expressions, choose a minimizing \(k\) and then increase the list sufficiently slowly.

Pinsker's inequality gives \[
               \mathbb E_\mu\|q-\mathbb E_\mu(q\mid X^-,B)\|_2^2
                            \longrightarrow 0 .
\] Take two independent conditional copies given \(X^-,K\) and the state \(A\) of the chosen mark. Each marginal has law \(\mu\), and the centers in this last estimate are identical because \(B\) is fixed by \(K\). Hence their vectors differ by \(o_P(1)\). The pair \(Z\) is chosen separately in the two copies. Conditioning on \(K,A\) here is only a way to couple the experiments. Each vector still uses the original fractions. We do not assert any information bound under this extra conditioning.

The total number of marks in \(B\) under \(\mu\) has mean at most \(C_L\sqrt{N\,2^{b_2}r}/\mathbb E M\) by \eqref{eq:F4}. Also \(\Pr_\mu(K=k_0)\le C_6/N\) at every allowed \(k_0\) by \eqref{eq:F1} and \eqref{eq:F5}. The chance that \(K\) is within \(m+1\) of the upper boundary of \(B\) is therefore \(O((t+1)2^{-b_2})\). For a prescribed loss, fix \(\epsilon\) first, then \(\epsilon',a,L\) for \eqref{eq:F10} in both copies, increasing \(L\) to make each \(\Pr(E_A\setminus G_{A,L})\) small as well. Take \(b_2\) large to avoid the bin boundary. With \(L,b_2\) fixed, bound both bin totals by \(C'\sqrt r\) at small cost by taking \(C'\) sufficiently large. For \eqref{eq:F11} take \(\epsilon''<\min(\epsilon,\epsilon'/4)\) and \(a'<a^2/(2C')\), then take \(2^{-c_2}<\epsilon''/4\). The cutoffs \(B_0,B_1\), the aperture \(\theta\) in \eqref{eq:F12} and the activation margin \(L'\) can now be chosen without changing the mark cutoff \(L\). All parameters are fixed before passing to the limit along the chosen scale sequence.

Suppose \(j_2-j_1>5\epsilon r\) for the two split distances. The sub-bins intersecting \(K+[j_2-\epsilon r,j_2]\) are inside the gap \eqref{eq:F11} for the first copy. In the second copy their total fraction is at least \(a/C'\) by \eqref{eq:F10}. In the first it is at most \(a'/a\), by \eqref{eq:F10} and \eqref{eq:F11}. The number of sub-bins is fixed, so this contradicts convergence of the two vectors except with probability tending to zero. Interchange the copies as well. This proves the desired comparison in the selected experiment up to arbitrarily small losses.

\subsubsection{Returning to fresh exteriors}\label{sub:F-5-3}

For clarity, at \(K=k_0,A\) write \(X^-=\xi x\) with \(|x|=k_0\). The unnormalized joint mass of the selected interval with word \(xy\) and exterior streams \(\xi,\eta\) is \[
 \pi(l_A)d\mu^-_{l_A}(\xi)\,p(x)p(y)
       \mathbf1_{\{xy\in K_A,\,|y|>0\}}
       \mathbf1_{G_{A,L}(\xi,\eta)}\,d\mu^+_{r_A}(\eta),
\] where \(\mu^\pm\) are the fresh backward and forward laws. Consequently in the two-copy experiment of Section~\ref{sub:F-5-2}, conditional on \(k_0,A\) and after integrating out the letters of \(x\), the density on the three unused streams \(\xi,\eta_1,\eta_2\) relative to the independent fresh laws is \[
       \frac{\mathbf1_{G_{A,L}(\xi,\eta_1)}
             \mathbf1_{G_{A,L}(\xi,\eta_2)}}
            {\Pr(G_{A,L})\,g_{A,L}(\xi)},\qquad
       g_{A,L}(\xi)=\Pr_\eta(G_{A,L}(\xi,\eta)).
\] Set the density to zero when the denominator vanishes. This follows since the marginal density of \(\xi\) at a selected mark is \(g_{A,L}(\xi)/\Pr(G_{A,L})\), independent of \(x\), and each future beyond the selected interval has the corresponding conditional success law. The density dominates the fresh law restricted to both tests. The probability of each state under \(\mu\) is bounded below uniformly for sufficiently large \(L\) by \eqref{eq:F1} and \eqref{eq:F5}. The split distances depend only on the unused streams and the choices of ascents. Therefore the probability of the discrepancy on fresh joint success is bounded by a fixed constant times the preceding arbitrarily small losses, plus \(2\Pr(E_A\setminus G_{A,L})\). The latter can also be made arbitrarily small. All comparisons applied simultaneously to the possible ascents, or one may use Lemma~\ref{res:f1} at the common short filling within each experiment.

This proves Proposition~\ref{res:f9}. The scale selection in Section~\ref{sub:F-5-2} is independent of \(t\). The same result allows changes of the horizon by \(o(r)\) at a fixed \(t>0\), since a change in the last displacement forces a split at the larger horizon within \(o(r)\) of its extreme end. The split bound gives probability \(o(1)\) for this event. \qed

\subsection{Reading the split array in a class}\label{sub:F-6}

Write \(n\) for a scaling sequence given by Proposition~\ref{res:f9}. A scaled test interval has endpoints at sites \(\lfloor na\rfloor,\lfloor nb\rfloor\) with \(a<b\) fixed, allowing bounded changes of these sites. Its split coordinate is the cut of its split divided by \(n\).

\begin{lemma}\label{res:f10}

In each ordinary class, all full parses agree in any fixed finite list of split coordinates up to \(o_P(1)\). For intervals in the past of a cut these coordinates are estimable to this accuracy from that past and its ordinary class numbering. Dually they are estimable from the future and the reflected class numbering for intervals in the future. Both conclusions extend to the matched groups in the mixed case \(P>0\), and to the connected components at the marker when \(P=0\).

\end{lemma}

\begin{proof}

Start at a live point \((A,i)\) with past \(\xi\). Use the mean of the split distance to a specified far site on the left, divided by \(n\), over successful fresh futures at this point. Choose an ascent measurably on success. Proposition~\ref{res:f9} and boundedness show that the variance over successful futures tends to zero in mean with the past weighted by \(g_A(\xi)^2\), where \(g_A(\xi)=\Pr_\eta(E_A(\xi,\eta))\). Restricting to \(g_A>\delta\) and then letting \(\delta\downarrow0\) gives the conclusion with weight \(g_A\), and Lemma~\ref{res:f1} allows all choices of ascent on a given successful exterior. This yields an estimator of the split cut from the past, with the usual correction from distances to positions.

At two live points connected by a fixed left contact with fixed cut displacement, their past estimators for the same far site agree up to \(o_P(1)\). Indeed prescribe the finite opposite emission of the contact on the fresh right side of the later point and use a successful exterior at the earlier point. This gives an ascent from the later point through the earlier one. Their actual split cuts with the far site agree, and both estimates hold under the prescribed finite words at bounded probability cost. Given the indicated past the prescription and success have probability a fixed positive factor times \(g\) at the earlier point. Division on \(\{g>\delta\}\) and then \(\delta\downarrow0\) gives agreement on the unweighted past event with the live source and the contact. For any two live points of a common class take a common live predecessor with its two contacts. The countable list of finite witnesses can be truncated at arbitrarily small loss. The same argument thus applies to random finite offsets and contact data of a fixed law.

At the rightmost site of a test interval use the possible lowest active ancestors as in Lemma~\ref{res:f1}. After truncation each has a prescribed word and bounded offsets. At every such attained vertex the past estimate at its start agrees with the split under the actual ascent. The class at that point is the class of the parse. For the estimator from the past through the rightmost site, choose a representative live point of that class at or before the cut, using only this past, for instance a nearest one with fixed tie breaking. Its distance has a fixed distribution by stationarity when chosen by that rule. The estimator comparison just proved gives the same answer up to \(o_P(1)\). All estimates are simultaneous for the finite lists of classes and tests. Bijections of the classes given by past transport allow the estimates at earlier endpoints to be read from any later past in its own numbering. This proves the ordinary assertion. The reflected one follows with the endpoint roles reversed. By moving the cut to the end or beginning of a test interval, agreement applies also to intervals on either side of an originally specified cut.

At the cylinder marker of a system with \(P=0\), agreement extends across the edges of its finite incidence graph, hence throughout each connected component. In the mixed case use the successive coarsenings giving the matched groups in the preceding appendix. We detail why the agreement persists at each step. At a fixed cut take two left classes with neighbors in the same current right group. The corresponding past estimates agree up to \(o_P(1)\) on this event by the conclusion for the right group at the preceding stage. Their difference depends only on the past. Hence the same convergence holds on the set of pasts at which the connecting event has positive conditional probability. Indeed its conditional probability is a fixed function independent of \(n\). First restrict it to be at least \(\delta\) and then let \(\delta\) decrease. Transitivity on the finite lists now gives the estimates and agreement for each new left group. Use the transported partitions to move the cut as needed, and make the reflected update in the same way. The increasing equivalence relations reach their pointwise limits after almost surely finitely many stages, so first taking a fixed stage with arbitrarily small failure probability suffices. The future estimate here uses each right group in its own numbering. At an arbitrary occurrence of the mixed marker we have not identified the corresponding left label from that future. The product visit of Section~\ref{sub:E-15} supplies that identification when needed. This proves the lemma.
\end{proof}

In what follows a \emph{name} at a marker is a connected component of the incidence graph when \(P=0\), and a matched group in the mixed case. Under the uniform choice of pair the name is conditionally uniform given the raw line at a marker. Indeed the projection is a uniform ordinary class. The number of classes in its transported group is constant by ergodicity of the uniformly marked class. For a cylinder marker this number can be read at any earlier occurrence, since the transports preserve incidence and identify the same group on the marked line. The same argument holds in either physical orientation. In particular one can mark a physical left class uniformly to obtain this name distribution even in systems read from right to left.

\subsection{Two counts of siblings}\label{sub:F-7}

We continue in a system's own reading direction. For a uniformly marked pair choose a representative full parse. Use \(s_n(a,b)\) for its split coordinate at rational \(a<b\), with sites \(\lfloor na\rfloor,\lfloor nb\rfloor\), dividing the split cut by \(n\). Set \(s_n(a,b)=a\) when the two sites coincide, which for each fixed \(a<b\) happens only finitely often. By compactness take a subsequence with joint distributional limits \(s(a,b)\) for all rational pairs. We can take limits jointly for the finite family and all the pair representatives, with a uniform mark as needed. At any fixed location \(s(a,b)\) has no atom, and almost surely \(a<s(a,b)<b\). Indeed the endpoint strips are controlled by Lemma~\ref{res:f1}'s estimate, and in the interior each possible cut costs \(O(1/n)\) by \eqref{eq:F1}. For \(a<b<c\) we have \[
 s(a,c)=
 \begin{cases}
 s(a,b),&s(a,c)<b,\\
 s(b,c),&s(a,c)>b .
 \end{cases}                                                       \tag{F.13}\label{eq:F13}
\] This follows from the exact tree identity before passage to the limit. By Lemma~\ref{res:f10} the limit does not depend on the representative within each class or group.

For \(\delta>0\), let \(L^{(n)}_\delta(a,b)\) be \(\sqrt\delta\) times the number of right siblings of length greater than \(\delta n\) added on the ascent from the site of \(a\) strictly before reaching the ancestor containing the site of \(b\). In particular the jump across \(b\) is omitted. Let \(R^{(n)}_\delta(a,b)\) be the reflected count, of left siblings added from \(b\) before reaching \(a\).

\subsubsection{Moments and observation from the interior}\label{sub:F-7-1}

For each integer \(q\ge1\) and \(n(b-a)\ge2\), \[
 \mathbb E\!\left[(L^{(n)}_\delta(a,b))^q+
                  (R^{(n)}_\delta(a,b))^q\right]
                  \le C_q (b-a+2/n)^{q/2}.                        \tag{F.14}\label{eq:F14}
\] For the first count, choose \(k\) marked right jumps in their order on the path. Their description uses an initial child covering the first site, the \(k\) marked productions with their right sibling words, and \(k-1\) intervening contexts above the preceding marked parents. For the initial child, sum over its right extent up to \(n(b-a)+2\) and its possible words. This costs \(O(\sqrt{n(b-a)+2})\) by summing \(T\). For each intervening context sum over its right lengths in the same range, at the same cost by the fixed-length bound. Each marked sibling costs \(O(1/\sqrt{\delta n})\). All letter intervals used in this count are disjoint. The first extent, states and words determine all the marked steps and placements. In a given parse the marked jumps are at distinct positions, so the number of choices of \(k\) of them is bounded by the number of these descriptions on the line. This proves the bound \[
                 \left(C_7\sqrt{(b-a+2/n)/\delta}\right)^k
\] on the expected binomial moment of order \(k\) of the unnormalized count. Conversion to ordinary moments gives \eqref{eq:F14}, since the count is zero when \(\delta>b-a+2/n\). The reflected computation proves the other half.

The limiting counts are functions of the split array inside \([a,b]\). Define the closed set \[
 \mathcal R_{a,b}=\overline{\{a\}\cup
               \{s(a,t):a<t\le b,\ t\ \text{rational}\}} .
\] Its largest point is \(s(a,b)\). Write \(L_\delta(a,b)\) for \(\sqrt\delta\) times the number of gaps of length greater than \(\delta\) in this set between \(a\) and \(s(a,b)\). Define \(R_\delta\) by reflection. For every \(\delta\) outside a countable set, the two counts are the joint limits in distribution of the discrete counts together with all split coordinates.

Here is a verification. Couple the convergent arrays to have almost sure convergence at all rational pairs. The discrete closed set consists of the successive right end cuts on the ascent before reaching \(b\), starting just after the first site, rescaled by \(n\). Endpoints can be adjusted by \(O(1/n)\) in comparing them with \([a,b]\). Each \(s_n(a,t)\) under consideration eventually occurs among these cuts. Conversely a limit point \(u\) of such endpoints satisfies \(u\le s(a,b)<b\). For every rational \(u<t\le b\), the converging endpoints are eventually no later than \(s_n(a,t)\), hence \(u\le s(a,t)\le t\). Letting \(t\) decrease to \(u\) proves inclusion in \(\mathcal R_{a,b}\). This proves Hausdorff convergence. The discrete sets needed in this coupling are themselves determined by the splits for all the intervening sites, obtainable from rational coordinates at each \(n\). Gap counts converge at thresholds where no gap has exactly the threshold length, since there are finitely many gaps above any positive cutoff. The thresholds with positive probability of equality form a countable set, also after the union over rational intervals and systems. Call all other thresholds regular. The bounds \eqref{eq:F14} pass to the limits.

\subsubsection{Separating the two sides of a branch}\label{sub:F-7-2}

For \(a<b<c\) define \[
 P_\delta=L_\delta(a,c)-L_\delta(a,b),\qquad
 Q_\delta=R_\delta(a,c)-R_\delta(b,c).
\] Both differences are nonnegative. The first vanishes on \(\{s(a,c)<b\}\) and the second on \(\{s(a,c)>b\}\). Define \(U^{+,(n)}_\delta\) and \(U^{-,(n)}_\delta\) to count, with normalization \(\sqrt\delta\) and threshold \(\delta n\), respectively right and left siblings added from \(b\) while the parent still omits \emph{both} \(a,c\). Up to errors bounded by \(\sqrt\delta\), the corresponding expressions in terms of the finite counts are \[
                   L_\delta(b,c)-P_\delta,\qquad
                   R_\delta(a,b)-Q_\delta,                       \tag{F.15}\label{eq:F15}
\] where for this comparison every symbol on the right uses its finite-\(n\) version. For example when the ancestor of \(a,b\) is lower than that of \(a,c\), the path after the former and before the latter is common to the ascents from \(a\) and \(b\). Subtraction removes its right jumps. The step at the lower common ancestor can account for at most one discrepancy in each count. The other order follows by reflection.

\subsection{Comparing the two sides by interchanging siblings}\label{sub:F-8}

We claim that for a constant \(D\ge1\) depending only on the system and its law, and for every continuous function \(f\) of finitely many split coordinates of this one uniformly marked pair, with \(f\) taking values in \([0,1]\), \[
 \limsup_{\delta\downarrow0}\limsup_{n\to\infty}
 \left(\mathbb E[f(s_n)U^{+,(n)}_\delta]
              -D\,\mathbb E[f(s_n)U^{-,(n)}_{\delta/2}]\right)
 \le0 .                                                            \tag{F.16}\label{eq:F16}
\] The comparison holds also with \(+\) and \(-\) exchanged. The constant is independent of the test and of the rational triple \(a,b,c\). We will interchange a long child containing \(b\) with a shorter sibling. The following observation permits adding the exterior tests in Lemma~\ref{res:f3} after that interchange, even though a reflected threshold need not have a finite certificate.

\subsubsection{Keeping an exterior test}\label{sub:F-8-1}

For a bounded continuous function of finitely many split coordinates in the uniformly marked pair write \(F_n=f(s_n)\). For any fixed measurable event \(H\) in this marked probability space, \[
                \mathbb E[F_n\mathbf1_H]
                   -\mathbb E F_n\,\Pr(H)\longrightarrow0 .       \tag{F.17}\label{eq:F17}
\] To prove it, condition \(F_n\) on the raw line and the marked ordinary class. The conditional expectation differs from \(F_n\) by \(o(1)\) in mean by Lemma~\ref{res:f10}. For a fixed integer shift the translated statistic also differs by \(o(1)\) in mean, by the endpoint perturbation bound of Section~\ref{sub:F-2-1} and Lemma~\ref{res:f1} for a new representative. The same shift estimate therefore holds for the conditional statistic by stationarity. Replace \(\mathbf1_H\) by its conditional expectation on the line and marked class after replacing \(F_n\) by the conditional statistic. Average translates of the conditional indicator through any fixed number of shifts, at cost \(o(1)\). Let this number increase and apply ergodicity in the marked class extension. This proves \eqref{eq:F17}. No ergodicity of the pair extension is required.

Prescribe a fixed short filling at an active parent \(D_0\) with start at zero. Require success of the parent exterior and membership in the marked pair. The last requirement contributes exactly \(1/d\) on success. Thus, by \eqref{eq:F17}, the limiting distribution of any finite array of split coordinates on this conditioned line is the ordinary distribution in the uniform pair. This remains true if a further fixed exterior requirement of positive probability given success is imposed. In either experiment any ascent and any trees at that parent can be chosen, by agreement in the pair. This argument applies also to test sites with distinct real limiting coordinates, by approximation by fixed rationals and the endpoint-strip bound under the fixed short-word prescription. In particular all the limiting splits for distinct sites have no atom at any fixed location.

We need the following uniform version. Prescribe at \(D_0\) any tree of length at most \(C_8n\) with endpoints in a fixed compact scaled interval. Suppose the finitely many test sites are all at distance at least \(\gamma n\) from both endpoints, for fixed \(\gamma>0\). Use the prescribed tree with any measurable exterior ascent on success. Then conditioning additionally on \(G_{D_0,L}\), with a fixed \(L\) such that it has positive probability, changes the mean of the test by \(o(1)\) uniformly over the prescribed trees and placements.

Indeed collapse the parent to the fixed short filling and translate both exterior streams with their respective boundaries. Internal test pairs have prescribed splits. For a pair with one site inside, use a site of the short filling for that site after collapse. For a pair outside, translate the sites with the appropriate exteriors. All pairs requiring an exterior split still have separation bounded below by a positive multiple of \(n\), by the margin \(\gamma n\) and the distinct limiting positions of the original test sites. Their splits in the full tree are obtained from the splits in the collapsed line by translating according to the side of the short filling where the split lies. This rule is continuous in scaled coordinates away from the position of that filling, which has zero probability as a limiting split. If uniformity failed, pass to a subsequence on which placements relative to the test sites, scaled lengths, prescribed internal splits and the locations of the translated test sites converge. The short-filling assertion, with its endpoint perturbation bound, gives identical limiting means with and without the extra test. This proves the uniform version.

\subsubsection{The interchange}\label{sub:F-8-2}

We prove \eqref{eq:F16} in the displayed order. For a counted step the production has the form \(D_0\to A Y\), with the child \(A\) of length \(m\) covering the site of \(b\), and a right sibling \(Y\) of length \(h>\delta n\). Discard steps with \(m<\eta n\) or \(h>\kappa n\). Discard also those where the parent comes within \(\tau n\) of either exterior site \(a,c\), or where a test site is within \(3\kappa n+O(1)\) of either endpoint of \(A\). The positive constants here are fixed for now, with \(\kappa<\tau/3\) and \(\delta<\min(\kappa,\eta/2)\).

The first discard costs at most \[
 C_9\sqrt\delta\,T(\lceil\delta n\rceil)\sum_{m\le\eta n} m a_m
                             \le C_{10}\sqrt\eta .
\] Indeed at most \(m\) placements cover \(b\), and the two child words are on disjoint intervals. The second costs \(O_{a,c}(\sqrt{\delta/\kappa})\) by the same estimate with \(m\) bounded by the whole test interval length. For the remaining discards there are at most \(O_f((\tau+\kappa)n+1)\) placements at fixed \(m,h\). Summing with \(m\ge\eta n\) gives \(O_f((\tau+\kappa+1/n)/\sqrt\eta)\). Each parent and its children are active for large \(n\) after these restrictions.

At each remaining step replace the value of \(f\) by that from an old tree with the same parent, production and two child words, taking fixed choices of the two child trees and any fixed measurable successful exterior ascent. The old pair is unchanged. By Lemma~\ref{res:f1}, uniform continuity and the second moment in \eqref{eq:F14}, this costs \(o(1)\) after summing with the actual weights \(\sqrt\delta\) of the chosen parse's steps. The comparison here is still under the original count in one representative parse.

Enlarge the nonnegative sum to all placements satisfying the word and location conditions and having successful parent exterior in the marked pair. At fixed parameters their total unweighted expected count is bounded by \[
               C_{a,c}n\,T(\lceil\eta n\rceil) T(\lceil\delta n\rceil)
                              =O_{a,c,\eta,\delta}(1).
\] The retained test sites have distance at least \(\kappa n\) from the parent boundaries. At this stage apply the uniform version of Section~\ref{sub:F-8-1} to impose the parent tests \(G_{D_0,L}\) for a fixed sufficiently large \(L\). Indeed for each placement and two words the exterior of the parent is the fresh product law conditioned on success, and the pair mark costs \(1/d\). The additional tests thus cost at most the fixed factor \(\max_{D_0}\Pr(E_{D_0})/\Pr(G_{D_0,L})\) and an additive \(o(1)\) summed at fixed parameters.

For each of the finitely many productions use a fixed descent of form \eqref{eq:F2} with the slots interchanged, \[
                              D_0\Rightarrow^* u Y v A w_0 ,
                                                              \tag{F.18}\label{eq:F18}
\] with the ordinary guard in \(v\) at the start of \(A\). If the two old child words are \(x_A,x_Y\), replace their concatenation by \(u x_Y v x_A w_0\). Keep the entire central \(x_A\) at its old coordinates, translate the two outer streams separately with the respective edges of the new parent, and retain the old exterior ascent and the two chosen child trees. This is an attainable new parent with the same exterior tests, still omitting \(a,c\) for large \(n\) by the margins. Its two slot intervals give a record of \eqref{eq:F18} in a unique new pair.

The comparison of measures in this change uses only word probabilities. For a fixed record and old rule we recover the original placement and the two words. The exterior streams before and after the replacement have identical laws since the parent is of the same state. The ratio of stationary word probabilities from the old to the new line is \[
                                  \frac{1}{p(u)p(v)p(w_0)} .
\] The stationary initial vertex weight is the same, and both pair markings have weight \(1/d\). Summing first over the original placements, states and words, then integrating over the exterior streams, bounds the result by a constant times the sum over all the corresponding records on the new marked line. There is no count of tree shapes or intervening paths.

\subsubsection{Relating the new records to actual jumps}\label{sub:F-8-3}

By Lemma~\ref{res:f3} the seams of the new records have bounded multiplicity in any interval of width \(\delta n/2\), with a constant independent of the small parameters. Indeed the two slot lengths are at least \(\delta n\). In particular their total number for fixed \(\delta\) is \(O_{a,c}(1+1/\delta)\) on each marked line.

Except at probability \(o(1)\) as \(n\) increases with all parameters fixed, every record gives a left jump of size greater than \(\delta n/2\) in the chosen representative parse of its new pair, with right endpoint within \(\delta n/10\) of the seam. This jump occurs on the ascent from \(b\) before the parent meets either exterior site. To see it, choose a fixed grid of mesh below \(\delta/30\) in scaled coordinates. For each record take a grid site \(x\) in the left slot between \(0.7\delta n\) and \(0.8\delta n\) before the seam. In the parse displaying the record the split of \(x,b\) is within a fixed distance of that seam. The split of \(a,b\) is at or before the start of the parent and the split of \(x,c\) is at or after its end. Both are separated from the first split by a positive fraction of \(n\) for the fixed parameters. Apply Lemma~\ref{res:f1} on the finitely many grid tests. In the chosen representative the split of \(x,b\) still gives a left sibling containing \(x\), of the asserted size. Its parent cannot contain \(a\), since the split of \(a,b\) is strictly earlier, or \(c\), since the split of \(x,c\) is strictly later. This proves the assertion. Each actual jump receives at most a fixed number of records by the seam packing, and the exceptional probability incurs negligible expected loss at fixed \(\delta\) by the deterministic total bound.

It remains to replace the value of the test on the old displaying tree by the value on the new representative. We perform this comparison on the \emph{new} marked line. Each tested site on the old line has a counterpart in the retained portions of the new tree displaced by at most \(\kappa n+O(1)\). The pairs of counterpart sites have their splits displaced by at most the same amount from the old splits. In fact no test site was in the moved sibling or in the discarded endpoint zones. The other internal and external tree relations are retained. By the endpoint perturbation estimate of Section~\ref{sub:F-2-1}, with probability at least \(1-O_f(\sqrt\kappa)-o(1)\) every parse on the new line has its splits unchanged under all these displacements of the test sites. The test at the fixed new sites agrees up to \(o_P(1)\) between all parses of the new pair.

Outside the negligible assignment error, the new record count times \(\sqrt\delta\) is bounded by a fixed multiple of \(U^{-,(n)}_{\delta/2}\). This has a uniformly bounded second moment by \eqref{eq:F14}. Thus the exceptional probabilities in the last paragraph cost a quantity tending to zero by Cauchy--Schwarz as \(n\) increases and then \(\kappa\) decreases. On the remaining records use uniform continuity of \(f\). This order of estimates requires no moment bound on the enlarged old count of placements. The factor from changing the normalization \(\sqrt\delta\) to \(\sqrt{\delta/2}\) is fixed. Taking first the limit superior in \(n\), then letting \(\delta\downarrow0\), \(\kappa\downarrow0\), \(\tau\downarrow0\) and \(\eta\downarrow0\) proves \eqref{eq:F16}.

For the reverse inequality start with a large child on the right and a shorter left sibling. Use the insertion with the large child on the left and the short sibling on the right, still protecting the \emph{right slot} of the new parent by the ordinary guard in the intervening word. The exterior test and packing are unchanged. The grid site \(x\) is now in the short right slot. For the order \(a<b<x<c\) the comparisons are \(s_n(a,x)<s_n(b,x)<s_n(b,c)\). They show that the parent of this right jump from \(b\) in the new parse omits \(a,c\). All placement and perturbation bounds are the same, proving the comparison in the other direction.

\subsubsection{Positive means}\label{sub:F-8-4}

For a fixed \(c_0>0\) depending only on the system, every rational \(a<b\) and all sufficiently small regular \(\delta\), \[
       \mathbb E L_\delta(a,b)\ge c_0\sqrt{b-a},\qquad
       \mathbb E R_\delta(a,b)\ge c_0\sqrt{b-a}.                  \tag{F.19}\label{eq:F19}
\] Write \(\ell=b-a\). To get the first inequality choose a fixed insertion \eqref{eq:F2}, with the first slot to contain \(a\), and retain the same positive-probability parent tests. By the upper and lower tail bounds \eqref{eq:F1}, there are constants \(0<c_1<c_2<1/4\) such that the mass of first-slot words of size in \([c_1\ell n,c_2\ell n]\) is at least \(c_3/\sqrt{\ell n}\) for large \(n\). Indeed take \(c_1\) sufficiently small compared with \(c_2\) and subtract the upper tail at \(c_2\ell n\). Similarly the second-slot mass in \([3\delta n,C_{11}\delta n]\) is at least \(c_4/\sqrt{\delta n}\) for a fixed large \(C_{11}\). Take \(\delta\) small compared with \(\ell\). Put site \(a\) in the middle third of the first slot. The parent ends strictly before \(b\) with a macroscopic margin. Each such placement in the uniform pair has probability \(\pi(l_D)p(\text{parent word})\Pr(G_{D,L})/d\). The expected number of records is at least \(c_5\sqrt{\ell/\delta}\) by the number of placements.

Choose a grid site \(x\) in the second slot between \(1.5\delta n\) and \(2\delta n\) after its start. The split of \(a,x\) is near the seam. The split of \(a,b\) is at or beyond the right end of the parent, with a macroscopic separation from the first split for fixed \(\delta\). Thus the two comparisons use the same initial site \(a\). The same finite-grid comparison as in Section~\ref{sub:F-8-3} assigns each record to a right jump longer than \(\delta n\) from \(a\) before reaching \(b\), at negligible loss as \(n\) increases at fixed \(\delta\). Lemma~\ref{res:f3} bounds the multiplicity per jump. Multiply by \(\sqrt\delta\) and use \eqref{eq:F14} to pass to the limit, obtaining the first inequality. For the second, put the short slot first and site \(b\) in the long second slot, still with the ordinary guard at its start. This proves \eqref{eq:F19}.

\subsubsection{Superadditive quantities}\label{sub:F-8-5}

Choose \(\lambda>0\) so that \(\delta_i=\lambda 2^{-i}\) are regular for every positive integer \(i\). Take the Cesàro averages of \(L_{\delta_i},R_{\delta_i}\) for \(1\le i\le m\). By \eqref{eq:F14} a common subsequence in \(m\) converges weakly in \(L^2\) on the limiting array space at every rational interval and in every system. Write \(L(a,b),R(a,b)\) for the limits. They are functions of the internal split coordinates alone. More explicitly, one may take common convex combinations of tails converging strongly in \(L^2\) and almost surely at every such coordinate. For each finite initial vector the weak limit belongs to the norm closure of the convex hull of each tail, since this closed convex set is weakly closed. Approximate successive initial vectors with summable errors and use a diagonal sequence. Take the pointwise limit of these combinations, assigning zero if there is no finite limit. This defines a Borel function of the internal array using the same rule at all intervals. The construction commutes with translations of rational test intervals and with reflection, interchanging \(L,R\) in the latter case.

The two quantities are nonnegative and satisfy \[
 \mathbb E[L(a,b)^q+R(a,b)^q]\le C_q(b-a)^{q/2},\qquad
 \mathbb E L(a,b),\ \mathbb E R(a,b)\ \ge c_0\sqrt{b-a}           \tag{F.20}\label{eq:F20}
\] for every integer \(q\ge1\). This follows by convexity, Fatou's lemma and convergence of means, using \eqref{eq:F14} and \eqref{eq:F19}. Put \[
 \begin{aligned}
 P_* &= L(a,c)-L(a,b), & Q_* &= R(a,c)-R(b,c),\\
 U_* &= L(b,c)-P_*, & V_* &= R(a,b)-Q_* .
 \end{aligned}
\] The order assertions of Section~\ref{sub:F-7-2} give \(P_*,Q_*\ge0\), \(P_*Q_*=0\) and \(U_*,V_*\ge0\). Moreover \[
                           U_*\le D V_*,\qquad V_*\le D U_* .     \tag{F.21}\label{eq:F21}
\] Indeed use \eqref{eq:F15} in \eqref{eq:F16}, let \(n\) increase at fixed regular thresholds using the moment bounds, and average over the dyadic thresholds. The \(O(\sqrt\delta)\) errors vanish in the averages. Shifting such an average by one term changes it by \(o(1)\) in \(L^2\) by \eqref{eq:F14}. Pass to the weak limits. The resulting inequalities hold after multiplication by every nonnegative continuous cylinder test of the split array of the uniformly marked pair and integration. These tests determine the order of finite measures on the countable product of compact coordinate intervals. Since the limits are measurable from that same array, \eqref{eq:F21} follows almost surely. All almost sure assertions apply simultaneously to the finite list of pairs by uniform marking.

Define two scores on rational intervals by \[
              S_+(a,b)=R(a,b)-D L(a,b),\qquad
              S_-(a,b)=L(a,b)-D R(a,b).
\] Both are superadditive on adjacent intervals. In fact the gains on joining \([a,b]\) and \([b,c]\) are \(D U_*-V_*\) and \(D V_*-U_*\). We will also use the identities \[
       R(u,b)=R(a,b),\qquad L(a,v)=L(a,b)
          \quad\text{if }a<u<s(a,b)<v<b.                           \tag{F.22}\label{eq:F22}
\] To verify them at finite \(n\), moving the left site to \(u\) in the same left child of the separating ancestor leaves the ascent from \(b\) unchanged up to that ancestor. The other identity follows in reflection. The assertions pass first to the regular-threshold limits and then to the common combinations above, since the side of each rational point relative to a split is almost surely unambiguous. These conclusions hold for all rational choices simultaneously.

\subsection{Independent strings of cells}\label{sub:F-9}

We now use the family simultaneously. In physical order a system read backwards has the two counts interchanged, the two scores interchanged, and its bridge permutations inverted. Work in physical order in this section and the next. The limit arrays and the comparison statements are available in this order since rational coordinates are preserved by reflection, up to bounded rounding errors in the discrete positions.

\subsubsection{Individual and common visits}\label{sub:F-9-1}

Recall the two kinds of charts in the preceding appendix. In the reading direction of a system with \(P=0\), a visit is just a marker occurrence. Keep the permutation of the connected components of its incidence graph. In a system with \(P>0\) a visit is a product event \(\mathcal C=D_0\times E_0\) at the terminal vertex of its marker \(w\), with \(D_0\) the past cylinder ending in \(w\). The future test \(E_0\) specifies simultaneous prefix adherence at the prescribed tags using the known letters of \(w\). Here we keep the permutation of the individual tags, which induces a permutation on the matched groups. In either case the names at a visit are readable from each side with the fixed marker. All typical occurrences of \(w\) have the ordinary left naming, irrespective of the future test. In the cylinder case one may read the reflected name at the other edge of \(w\) and transport it through that fixed word using the future to obtain the appropriate description at the marker cut.

Call \(x\) a bridge for a visit event if that word between two visits has positive probability. In physical order the visit event is again a product of a past and a future test, exchanging the factors in a system read backwards. For every bridge the two inclusions of the preceding appendix hold in this order, \[
                              D_0 x\subseteq D_0,\qquad x E_0\subseteq E_0 ,
                                                                  \tag{F.23}\label{eq:F23}
\] up to null sets. Thus bridges concatenate and their permutations compose. An internal visit between actual endpoint visits is equivalent to a factorization of the word there into two bridges. Indeed an actual visit gives such words almost surely by countability, and the converse follows from \eqref{eq:F23} and the two exterior tests. All permutation and naming statements can be imposed simultaneously for the countably many admissible words.

In a mixed system a bridge acts by literal contacts from its earlier to its later tags in its own orientation. Between marker occurrences in any typical line, whether visits or not, transport of names in this orientation depends only on the past through the later cut. On an occurrence of a bridge with its markers it agrees with the specified permutation. This follows from universal liveness of the tags and propagation along the literal contacts. More generally any literal projected contact between two such tags forces the corresponding name transfer in every typical occurrence. In the cylinder case we need only the deterministic permutation of names. These properties explain why a finite word that can occur between visits will still be useful when placed on a new line.

For any one product visit event of probability \(\rho\) at vertex \(o\) and any list \(x_1,\ldots,x_m\) of its bridges, the probability that the words occur in succession at cut zero with all \(m+1\) visits is \[
                                \rho\prod_{i=1}^m p(x_i).         \tag{F.24}\label{eq:F24}
\] Indeed it suffices to require the initial past and last future tests by \eqref{eq:F23}, and all the bridges are closed at \(o\). This gives \eqref{eq:F24} by the Markov property at the specified vertices. Conditional on prescribed seam visits, the intervening words are therefore independent, each with the forward law restricted to bridges of its length. Also the two exterior streams are conditionally independent. At visits the successive first-return words are independent with probabilities \(p(x)\) on first-return bridges, by \eqref{eq:F24} and the factorization test, and their mean length is finite by the return theorem.

The group generated by bridge actions on the names of an individual chart acts transitively. Indeed the orbit of the marked name at any visit is invariant under moving to another visit, so marked class ergodicity and the uniform projection to names imply transitivity. The group walk at visits, using either the individual permutations or their actions on names, visits every element of the corresponding finite group with the uniform asymptotic frequency. To see this, every bridge factors into first-return bridges and inverses are positive powers in a finite group. Thus the walk with independent first-return increments is irreducible and has the uniform stationary distribution. The finite-chain ergodic theorem and the finite mean return length prove positive frequencies per unit raw length too. These assertions hold at every actual reference visit almost surely by countability. Changing the reference merely permutes the group values.

To choose a common event, take fixed positive offsets \(\delta_i\) for the individual visit cuts, placing the events successively with positive intersection by ergodicity of the raw shift. We may take the offsets sufficiently large to put all the marker letters after cut zero. Prescribe a finite word \(b_*\) from cut zero including these marker pieces at all offsets, retaining positive probability. The common event \(\mathcal J\) requiring this word and the shifted visits is a product \(D_*\times E_*\) at a fixed vertex \(o\). Indeed the prefix \(\sigma_i\) of \(b_*\) of length \(\delta_i\) supplies the extra letters needed in the past test of the \(i\)th event, leaving its future test on the shifted future. For a bridge \(x\) of the common event, let \(x_i\) be the word between the shifted visits. Then \[
                             x\sigma_i=\sigma_i x_i .
\] This holds even for overlapping copies of \(b_*\). Thus \(D_*x\subseteq D_*\) by \eqref{eq:F23} at the shifted visits. Also \(xb_*\) begins with \(b_*\) and the shifted future tests propagate by \eqref{eq:F23}, so \(xE_*\subseteq E_*\). The common event consequently satisfies \eqref{eq:F24}. Its \emph{register} is the tuple of the bridge permutations kept for the individual charts. It is determined by \(x\), since the shifted words are determined by \(x\) and the fixed prefixes. We do not require the register group to be a full product of the individual groups. If there are no full-parse systems use the event of being at any one fixed vertex, with trivial register.

\subsubsection{Limits conditional on seam visits}\label{sub:F-9-2}

Let \(\rho=\Pr(\mathcal J)>0\) and let \(d_0\) be the period of the reading graph. Round the scales \(n\) by a bounded amount to multiples of \(d_0\), which does not change any fixed split limit by the endpoint bound. The regular-threshold limits of the counts are still the same by their closed-set description in Section~\ref{sub:F-7-1}. Condition on common visits at the seams \(0,n,2n,\ldots,mn\) for a fixed \(m\). A string of \(n\) edges between consecutive seams will be called a cell. The probability of this conditioning tends to \[
                             \rho(d_0\rho)^m .
\] For visits given by cylinders this follows by mixing in each cyclic class. Approximate the actual events by cylinders retaining the prescribed cyclic class and then use a union bound over the fixed list.

Record each cell's register and, on every string of consecutive cells, the rational split coordinates within the string, labeled at its initial shifted visits. They can be estimated to \(o_P(1)\) per coordinate from the raw string with its prescribed marker pieces. Here is the independence argument giving that estimate. The last shifted visit, with the known permutation of the string, allows use of the estimator from its physical past in Lemma~\ref{res:f10}. The first shifted visit allows the estimator from its physical future. Both descriptions use the same name by the chart at each visit. The labels of the whole list agree up to \(o_P(1)\) in the corresponding splits, and the conditioning on finitely many visits costs only a bounded factor. A site at a seam may be moved a bounded distance into the string using the endpoint estimate. Any protruding marker letters or fixed prefixes at shifted visits are supplied by the prescribed finite words at the seams. One thus has two bounded estimators for the same split, each using the raw string and one exterior only. Given the string the exteriors are independent in this conditional law by \eqref{eq:F24}. The mean squared difference of the estimators bounds the expected conditional variance of either, so its conditional mean given the string suffices. The same argument for just one individual visit gives an estimator at that visit from the following finite test interval and the initial fixed marker in the system's own orientation. In that case condition on the initial product visit only. Given the interval, the remaining past and future are still independent. The name for the past estimator can be transported forward from the initial marker in the past numbering, and the future estimator uses the future description there.

By subsequences take joint limits of the string observations for every \(m\). Observations on strings with disjoint cell interiors are independent in the limit, including their permutations, by the raw estimators and \eqref{eq:F24}. Their laws are stationary under translation by cells and consistent between different \(m\). In detail, use the estimate for the string with its own seam visits. Additional finitely many outside visits change its error by at most a bounded factor, and leave the marginal law of its raw cells unchanged by \eqref{eq:F24}. On overlapping strings the observations agree after transport of the names, since at finite \(n\) all the relevant representatives in that name agree to vanishing scaled error. We use the same measurable functions of the internal split data for \(L,R\) as in Section~\ref{sub:F-8-5}. All their order relations, endpoint identities and superadditivity statements hold in these limits. For each fixed \(m\), the limiting array law of any specified name under the conditioning is dominated by a constant times the original uniform-pair limit. Indeed selection of a representative pair on the line costs at most \(d\), and the visits have probability bounded below for this \(m\). The domination passes to the limit by bounded continuous tests and hence to measurable functions. The common convex combinations in Section~\ref{sub:F-8-5} give the same count functions on translated intervals.

\subsubsection{The marginal law of a specified name}\label{sub:F-9-3}

For a specified initial name in a single system we claim more. The limiting split-array law on \([0,m]\) given the seams is exactly the unconditioned limiting marginal of the uniformly marked pair in that system. In particular \eqref{eq:F20} holds with constants \emph{independent of \(m\)} in the conditioned experiment.

On the stationary line with a uniform pair mark let \(T_0\) denote translation by one site. Take a bounded continuous statistic \(F_n\) of finitely many split coordinates of this pair. Then \(\|F_n\circ T_0^j-F_n\|_1\to0\) for each fixed \(j\) by the endpoint estimate and Lemma~\ref{res:f1}. This holds in either reading direction. Write \(J_*\) for the common raw visit indicator and \(A\) for the indicator of this visit with the marked pair having the prescribed initial name, with the fixed offset understood. Put \[
 D_n=\prod_{i=1}^m J_*\circ T_0^{in},\qquad
 q_*=(d_0\rho)^m,\qquad
 U_n=A(D_n-q_*).
\] We claim \[
        \mathbb E[F_n A D_n]-\mathbb E F_n\,\mathbb E A\,q_*
                         \longrightarrow0 .                        \tag{F.25}\label{eq:F25}
\]

By \eqref{eq:F17} it suffices to prove \(\mathbb E[F_n U_n]\to0\). For fixed integer \(j\ge0\) the expectation \(\mathbb E[U_n(U_n\circ T_0^j)]\) is zero unless \(d_0\mid j\), since both initial visits must be in the prescribed cyclic class. For \(d_0\mid j\) its limit is \[
 \mathbb E[A(A\circ T_0^j)]
      \left[\big(d_0\mathbb E[J_*(J_*\circ T_0^j)]\big)^m-q_*^2\right].
\] Indeed replace \(A(A\circ T_0^j)\) inside the expectation by its conditional mean given the raw line. This is a fixed bounded function supported on the prescribed class. The product \(D_n(D_n\circ T_0^j)\) uses \(m\) separated translates of \(J_*(J_*\circ T_0^j)\). Each of the two linear terms uses \(m\) separated translates of one visit test. Mixing within the cyclic class gives the formula, first on cylinders and then by bounded \(L^1\) approximation for each fixed \(j\). As \(j\) increases through multiples of \(d_0\) we have \(\mathbb E[J_*(J_*\circ T_0^j)]\to d_0\rho^2\), so the displayed limit tends to zero.

Expand the square of the mean of \(U_n\circ T_0^j\) over \(0\le j<k\). By stationarity and the preceding correlation limits, \[
 \lim_{k\to\infty}\limsup_n
 \left\|\frac1k\sum_{j=0}^{k-1}U_n\circ T_0^j\right\|_2=0.
\] For fixed \(k\) the shift estimate for \(F_n\) permits this averaging at cost \(o(1)\) in \(\mathbb E[F_n U_n]\). Cauchy--Schwarz proves \eqref{eq:F25}. At the initial visit the prescribed name of a uniform pair has constant conditional probability given the complete line, by Section~\ref{sub:F-6}. Thus the factors in \eqref{eq:F25} cancel on conditioning on the visits and this name. By agreement within a name, its limiting array has the claimed marginal law, including for the measurable functions giving the counts.

\subsection{Choosing the signs simultaneously}\label{sub:F-10}

In the limiting cell experiment call a string returning if its register permutation is the identity. Products of register values of positive probability form a finite group, since positive powers give inverses. For each such product one may choose a bounded-length correcting string with any required group action and positive probability. On its event we can require all the finitely many counts on that string to be bounded by a fixed constant, by restriction to a smaller positive event. The constants can be maximized over the group. Empty corrections are allowed.

\begin{lemma}\label{res:f11}

There are an integer \(l\ge1\), a positive-probability event of returning strings of \(l\) cells, and constants \(\zeta>0\), \(B_2<\infty\) such that for every initial name in every full-parse system one of the two fixed choices \(S_+,S_-\) is greater than \(\zeta\) on the event. Both counts of each name on the string are at most \(B_2\).

\end{lemma}

\begin{proof}

First fix one name. We claim that \(S_+\) for it is arbitrarily large on positive-probability sets of returning strings. Let \(B_m\) be the largest \(L\) on a single cell among the \(m\) cells, over all names. Its fourth moment is \(O(m)\) by summing the unit-length fourth moments. Thus by \eqref{eq:F20} and Section~\ref{sub:F-9-3}, \[
                 \mathbb E[R(0,m)-D B_m]
                       \ge c_0\sqrt m-O(m^{1/4})\longrightarrow\infty .
\] Hence the difference exceeds any prescribed constant on an event of positive probability for sufficiently large \(m\). Suppose the specified split \(s(0,m)\) belongs to the open cell \((j,j+1)\), as it does for some \(j\) almost surely. For the transported name there, \eqref{eq:F13} and \eqref{eq:F22} give \[
                         R(j,m)=R(0,m),\qquad L(j,m)=L(j,j+1).
\] These hold also at the first or last cell by the trivial endpoint interpretations. Thus the suffix beginning at \(j\) has arbitrarily large \(S_+\) with positive probability for \(m\) large. Restrict to fixed \(j\) and the two register actions of the prefix and suffix. The suffix event expressed in its own transported name then has positive marginal probability. Replace the old prefix by a bounded correction giving its action, and append another bounded correction restoring the identity. These prescriptions on the three disjoint strings have positive joint probability by Section~\ref{sub:F-9-2}. Their costs in the score are bounded by superadditivity and the bounded counts on the corrections. This proves the claim.

Suppose we already have a positive-probability event of returning blocks giving the previous choices a margin \(\zeta>0\), with both counts of \emph{all} names at most \(B\) on one block. Consider one new name with comparison constant \(D\). Set \(B_3=DB+1\). By the single-name result choose a returning string on which its \(S_+\) exceeds \(DB_3+1\) with positive probability. On a positive subevent bound the losses of every previous choice there by some \(K\). Choose an integer \(q\ge1\) with \(q\zeta>K+1\).

Take \(q\) consecutive blocks meeting the previous event. This has positive probability by independence. Two possibilities suffice.

\begin{itemize}
\tightlist
\item
  If \(L\) of the new name on their union is at least \(B_3\) with positive probability, fix the index of the block containing its split on a positive subevent. Keep the prefix ending with that block. By \eqref{eq:F13} and \eqref{eq:F22} this prefix keeps the whole \(L\), while its \(R\) equals that of its last block. Thus \(S_-\ge B_3-DB=1\) on the prefix. All earlier choices still have margin \(\zeta\) there by superadditivity. The resulting conditions on the prefix alone have positive marginal probability.
\item
  Otherwise the loss in \(S_+\) of the new name on the union is at most \(DB_3\) almost surely on this event. Append the chosen correcting string, independently. Superadditivity gives \(S_+>1\) for the new name and a margin greater than \(q\zeta-K\) for every previous choice.
\end{itemize}

All the blocks and corrections used here have identity register, so the names at their boundaries agree. After either step restrict to a positive subevent with bounded counts for all names, decreasing the common positive margin if necessary. This proves the lemma by finite induction.
\end{proof}

Call a name positive if its assigned score is \(S_+\), and negative otherwise. These are physical signs. On passing back to the reversed reading direction of a chart we interchange the signs there. No nonconstancy of signs has been assumed. Call a string of \(l\) cells a block. If there are no full-parse systems take \(l=1\) and the trivial event of all strings. Choose an integer \(H\ge4\) with \[
                            (H-2)\zeta>B_2
\] in the nontrivial case. On \(h\) successive blocks meeting the event, a segment of \(k\) whole blocks has the assigned score at least \(k\zeta\) for each name. For a positive name let \(j\) be the position of its split block in this segment, starting at one. The prefix ending with that block retains the split by \eqref{eq:F13}. Its \(R\) equals the \(R\) on the last block of the prefix by \eqref{eq:F22}. Thus \[
                    j\zeta\le S_+(\text{prefix})\le
                    R(\text{prefix})\le B_2 .
\] No prescribed seam is a split with positive probability.

For a negative name the same bound holds counting from the right. In particular on every segment of at least \(H-2\) blocks the positive split is strictly before the last block and the negative split strictly after the first. On longer segments the positive split is in the first \(H\) blocks and the negative split in the last \(H\). The names at block boundaries are the same by identity of the register.

For each fixed \(h\) these are finitely many strict inequalities on split coordinates, with register identities. The probability of all the block events under the limiting conditioned law is at least \(p_0^h\), where \(p_0>0\) is the probability in Lemma~\ref{res:f11}. Shrink the strict inequalities by small margins at arbitrarily small further loss for this fixed \(h\). Convergence of finite arrays and agreement of all full parses in a name transfer the inequalities back to the original stationary line, simultaneously for every parse. With the seam visits included this gives probability at least \[
                                  \exp(-C_{12}h)                  \tag{F.26}\label{eq:F26}
\] for all sufficiently large \(n\) at each fixed \(h\), with \(C_{12}\) independent of \(h\). We use the seam sites in physical order. The bounded individual chart offsets can be accommodated by the endpoint perturbation estimate. We may also require the corresponding inequalities for the same intervals in each chart's own order.

On this event an attainable interval contained in the block string after a spare first block has length less than \[
                                  M_0=Hln .
\] For suppose that it has at least this length and take a full parse displaying it. If its name is positive, choose the first block seam at or after its beginning and the first block seam at or after its end. The first site is inside the vertex and the other outside on its right. Their split is at or after the interval end, in the last block of the segment or at its right boundary, which is impossible. For a negative name use the last seam strictly before its beginning and the last seam strictly before its end. The split is then at or before the right boundary of the first block, again impossible. Both segments use at least \(H-2\) blocks. A site at the final seam is allowed since the event is on the entire line.

\subsection{A graph of words with bounded complete subtrees}\label{sub:F-11}

The event in \eqref{eq:F26} refers to attainable intervals. We first turn this into a finite test for complete words of arbitrary trees. We then add local tests that will allow us to recognize the signs on long emissions.

\subsubsection{Excluding large complete words}\label{sub:F-11-1}

For a full-parse system and an integer \(N\in[M_0,2M_0]\) a crossing is a parent whose two children have sizes \(j,k<N\) with \(j+k\ge N\). The sum of the products of the two child weights, over rules and the specified sizes and over the full-parse systems, is denoted by \(q_N\). At a fixed starting cut the probability of a crossing is at most \(q_N\). We can choose a common threshold with \(q_N\le C_{13}/N\). Indeed, choosing \(j\) the larger child, each pair contributes to at most \(k\) thresholds, so \[
 \sum_{N=M_0}^{2M_0} q_N
 \le C_{14}\sum_{\text{systems}}
       \sum_{M_0/2\le j\le2M_0}a_j\sum_{k\le2M_0} k a_k=O(1)
\] by \eqref{eq:F1}. Set \(N=M_0\) if this list is empty.

Fix a small \(\varepsilon>0\). For a hole of each possible active state the probability of an ascent of \(k_0\) steps without any exhausting ascent from the hole is below \(\varepsilon\) for sufficiently large fixed \(k_0\). Indeed the events of an ascent of that many steps decrease to success up to null sets by finite branching and exhaustion of all infinite ascents. At a crossing the parent is active for large \(n\). Let a small word have length less than a second fixed cutoff \(D_1\). Forbid the following two types of finite patterns.

\begin{itemize}
\tightlist
\item
  A crossing with \(k_0\) upward steps having small siblings.
\item
  A crossing with fewer than \(k_0\) such steps, after which on either side of the enlarged interval there are, going outwards, at most \(k_0\) consecutive small complete words followed by a complete word of length in \([D_1,N]\). The words in this extra list need not be related by any productions. On the left each word still has its original physical reading order.
\end{itemize}

The span is less than \(4N\) for large \(n\). At a specified crossing start, the probability of the first pattern with no exhausting ascent at the crossing is at most \(\varepsilon q_N\) by exterior independence given its word and endpoints. The second pattern costs at most \(C_{k_0}q_N\max T(D_1)\) by the disjoint-word estimate and finite total mass of complete words. Choose \(D_1\) after \(k_0\) to make this at most \(\varepsilon q_N\).

Avoidance of both patterns precludes all complete trees of size at least \(3N\). Keep the nodes of size at least \(N\) in such a tree. Its leaves in this reduced tree are the crossings. On the path from a crossing up to the first branch or the root there are fewer than \(k_0\) steps with a single retained child, all with small siblings. Otherwise either the first pattern occurs, or the first nonsmall sibling, of length below \(N\), gives the second pattern with empty extra list before it. If there is a branch take one with no branch below it. The two retained children are crossings enlarged by fewer than \(k_0\) small steps each. From the end of the left child, reading into the right child, at most \(k_0-1\) small words precede the right crossing. The first child of that crossing is either of length at least \(D_1\) or is one more small word followed by a word of length at least \(N-D_1>D_1\). This gives the second pattern. With no branch the tree has length below \(2N+k_0D_1<3N\).

In a system with no full parsing forbid every complete word with length in \([M_0,2M_0]\). In a window of \(O(n)\) letters this costs \(O(nT(M_0))=o(1)\) by Section~\ref{sub:F-1}, for any fixed window constant. By taking a minimal node of size at least \(M_0\), avoidance excludes all words at least that large.

Consequently, for a fixed number of whole blocks on the event \eqref{eq:F26}, in an interior window with spare boundary blocks we can exclude all the forbidden patterns at arbitrarily small further loss. In the full-parse systems an attainable crossing there is already impossible. The total new loss, summed over \(O(n)\) possible crossing starts, is at most a constant times \(\varepsilon\), plus \(o(1)\). We may choose \(\varepsilon\) after the prescribed number of blocks. On any text avoiding the patterns every complete word of any selected system has length at most \[
                                   Jn,\qquad J=6Hl .               \tag{F.27}\label{eq:F27}
\]

\subsubsection{Names and signs on long blocks}\label{sub:F-11-2}

Fix a multiple \(b\) of \(l\) greater than \(10J\) and a multiple \(b_0\) of \(l\) greater than \(100J+3b\). The vertices of the graph will read long blocks of length \(b_0 n\). Require each long block to be a common bridge with identity register. Its shifted individual words use the continuation by the fixed prefix of the next common block from Section~\ref{sub:F-9-1}, hence are determined by the word itself. In each system refer to its shifted long blocks in its own reading direction. These are individual bridges with identity register in that system. The prescribed letters of the boundary markers are supplied at their cuts.

An internal \emph{named cut} of an individual block is a factorization into two individual bridges. Its name is referred to the initial boundary by the inverse of the bridge permutation from that boundary. We call this the frame of the name. Equivalently the frame permutation sends initial names to the names at the internal cut. On a block between actual visits these cuts are exactly the internal visits, almost surely. On concatenating any of the chosen bridges, any two such cuts enclose a bridge. Indeed install the concatenation between actual visits using \eqref{eq:F23}. All the indicated cuts are then visits and their intervening words are bridges. In the mixed case the individual tag contacts thus implement every frame permutation on any typical occurrence of the finite text with its markers. The actual boundary visits themselves will not be needed in that occurrence. In the cylinder case this is the deterministic transport property.

We impose three further vertex tests, only for the full-parse systems.

\emph{Frequent names.} Choose \(\tau_n\downarrow0\) sufficiently slowly, with \(\tau_n n\to\infty\). Require that every interval of length \(\lceil\tau_n n\rceil\) in the individual long block contains a named cut with its marker wholly inside the interval. Also require every element of the individual group acting on names to occur as the frame permutation of an internal named cut. At actual visits these requirements cost \(o(1)\) on any fixed number of long blocks. In fact the empirical frequencies of the individual visits of all register values are positive by Section~\ref{sub:F-9-1}, independently of the reference visit. At any fixed positive relative interval size this holds simultaneously in a bounded scaled window by subtracting prefix counts in the ergodic theorem, or by taking a finite grid inside those intervals. A slow diagonal choice gives the stated sequence \(\tau_n\). All statements here concern the individual group even if the common register group projects onto a smaller group.

\emph{Left contacts in the mixed case.} When \(P>0\), forbid within the long block any unguarded left contact of length in \([30Jn,32Jn]\) admitting a path whose jumps in that projection have length at most \(Jn\). The probability of this test failing on a stationary block is \(o(1)\). Indeed the small-jump bound of the preceding appendix with eight marked jumps gives \(O(n^{-4})\) at a given start, since \(Jn\le30Jn/16\). A union bound over starts suffices.

Here is its consequence. Any active path whose left emission covers a whole long block, with jumps of size at most \(Jn\), gives a literal left contact from an internal named tag to a point of that path. The marker and contact can be taken inside the block. Start at the first path cut at or after distance \(20Jn\) into the block. Continue to the first cut reaching a further \(30Jn\). Both overshoots are at most \(Jn\). The last point then has an ordinary guard and projected continuation to it within this subprojection. Take an internal named cut with marker well before the subprojection and another well after it. All tags at the former cut have prefix extensions through the guard, by the literal contacts to the latter tags. At a typical occurrence one of these tags is in the class of the live guard point. By the guard it has a contact to that point, hence to the indicated path point. This conclusion is a finite contact on the prescribed letters and can be used with any continuation of the path.

\emph{A test of the sign.} Choose nominal seams \(s,s+bn\) well inside the long block, measured from its shifted initial boundary, with offsets multiples of \(ln\). Take them at distance at least \(2Jn\) from either end. In its chart direction a positive label has split between these sites within \(Hln\) of the first and a negative label within \(Hln\) of the last on the simultaneous event of Section~\ref{sub:F-10}, allowing a bounded rounding error. We give a finite test with the following consequence. In a fresh stationary line, for every fixed \(K_1\), with probability tending to one this implication holds simultaneously for \emph{all} compatible readings of long blocks in \([-K_1n,K_1n]\). For each whole individual long block with its needed markers and each full parse, there are sites \(c,c+bn\) in the block whose split is \[
 \begin{cases}
      <c+3Jn,&\text{if its framed name is positive},\\
      >c+(b-3J)n,&\text{if its framed name is negative}.
 \end{cases}                                                       \tag{F.28}\label{eq:F28}
\] Here a compatible reading just means that the displayed words and their fixed marker letters occur on the line. The implication does not require their initial and final cuts to be actual visits.

Fix at first a number of successive long blocks. Take a small fixed \(\lambda>0\) and use possible cuts \(s\le c\le s+\lambda n\). Except at cost \(O_b(\sqrt\lambda)+o(1)\) per nominal pair, the split between \(c,c+bn\) is unchanged for every such displacement in every parse by the endpoint perturbation bound. At a true individual visit \(c\), the single-visit estimator of Section~\ref{sub:F-9-2} for this pair uses only its fixed marker and the raw interval through the second site. Its error is \(o_P(n)\) in original cut units, simultaneously over the names and all the parses conditional on a visit. Denote the stationary probability of the individual visit by \(\rho_i\). Take a fixed finite cylinder approximating this visit indicator with probability of disagreement below \(\rho_i/40\).

Require at least \(\rho_i\lambda n/3\) internal named cuts in the indicated range which satisfy the cylinder and for which the estimated splits are within \(2Jn\) of the assigned ends for all names, using the known frame. This is a finite test. On the simultaneous event with the displacement estimate just described it costs \(o(1)\). Indeed the visits have density \(\rho_i\) there and the cylinder errors have upper density at most \(\rho_i/20\) with high probability. The expected number of true visits with any error exceeding \(Jn/2\) anywhere in a fixed bounded scaled window is \(o(n)\) by stationarity. The density estimates hold uniformly over subintervals of the given relative width by the ergodic theorem.

On a fresh stationary line these same error estimates imply that every compatible reading satisfying the finite test has among its tested cuts a true individual visit with all errors below \(Jn/2\). The observed name in every parse at that cut agrees with the prescribed frame by the finite bridge actions. Thus \eqref{eq:F28} follows. The use of densities on the fresh line avoids counting its possible readings.

\subsubsection{A graph with a uniform probability comparison}\label{sub:F-11-3}

Take the long blocks as vertices, joining \(u\) to \(v\) when both pass the stated tests and \(uv\) avoids the forbidden patterns of Section~\ref{sub:F-11-1}. All patterns have span below a long-block length, so they are absent on every path. Give an independent trial block the forward spelling law from \(o\) of length \(b_0n\). Only closed paths at \(o\) passing the tests are eligible vertices. There is a constant \(C_{15}\) such that, for each fixed \(a\ge2\), the tolerances in the tests can be chosen for that \(a\) so the probability that \(a\) independent trial blocks are a walk is at least \[
                              \exp(-C_{15}a)                      \tag{F.29}\label{eq:F29}
\] for all sufficiently large \(n\), with \(C_{15}\) independent of \(a\).

Use \eqref{eq:F26} for \(a b_0/l\) blocks with a fixed number of spare blocks at both ends. Choose \(\lambda\) small enough for this \(a\) that the displacement errors cost less than one tenth of the lower bound in \eqref{eq:F26}. Choose the crossing tolerances in Section~\ref{sub:F-11-1} for a comparably small loss. The remaining additional losses tend to zero for fixed \(a\). All requirements on the tested stretch now hold on an event of probability at least a fixed fraction of the bound in \eqref{eq:F26}. For a prescribed tuple of these returning long words the stationary probability of its spelling is \(\pi(o)\) times the product of the trial probabilities. This proves \eqref{eq:F29}, decreasing the bound by a fixed exponential factor in \(a\) if needed.

Fix \(a\) large enough that \(1/a!<e^{-C_{15}a}/2\) and \(c_6>0\) small enough that \((a-1)c_6<e^{-C_{15}a}/2\). This fixes the tolerances in the tests. Some nonempty induced subgraph has every vertex's outgoing neighbors of total trial mass at least \(c_6\). Otherwise include rejected words as isolated vertices and delete vertices successively whose remaining outgoing mass is below \(c_6\). In deletion order, the probability of strict decrease at every step of the independent sample is at most \(1/a!\) by exchangeability. The probability that some step is an edge weakly forward in the order is at most \((a-1)c_6\). This contradicts \eqref{eq:F29}.

Take a sink strongly connected component of the indicated subgraph and choose each next block proportionally to its retained trial weight. Expand it to a graph \(Y_n\) reading one edge of \(X\) at a time by spelling each block in order, with random transition to the next block at the seam. It has bounded complete words as in \eqref{eq:F27}. For the law on any arc of this graph we have \[
                   \Pr_{Y_n}(u)\le C_n e^{C_{16}|u|/n}p(u),       \tag{F.30}\label{eq:F30}
\] where \(C_{16}\) is independent of \(n\). This holds also with prescribed initial expanded vertex, at the cost of increasing \(C_n\). In fact whole subsequent blocks of the given word cost at most \(c_6^{-1}\) per block relative to their original forward probabilities. The two partial blocks and the first block under a prescribed start cost only a constant for fixed \(n\). For each alignment the whole block words are specified, so \eqref{eq:F30} includes the sum over all readings. A reflected arc in the stationary graph has the corresponding estimate with the backward weights up to a bounded endpoint ratio. At fixed \(n\), conditioning on a specified vertex of the reversed stationary graph can again be absorbed in \(C_n\).

\subsection{Witnesses on the two arms}\label{sub:F-12}

We now show that avoided-witness contexts have small mass even after the comparison \eqref{eq:F30}. For a full-parse system work in its own chart direction, and express signs in the frame of its individual long blocks. Successive long blocks have identity actions. A witness is required to include all marker letters and portions of blocks needed to read the indicated frames inside the observed emission. In particular we can require an extra long block of margin on either side of its central data.

\begin{itemize}
\tightlist
\item
  A \emph{right witness} is a complete right sibling in the descent, active and containing an internal marker of a named cut, with a projected left contact from the start of that sibling to a tag of negative framed name there.
\item
  For a cylinder chart use as \emph{left witness} a complete left sibling with the analogous property and a positive framed name, again using a projected left contact.
\item
  In a mixed chart the left witness is a contact from an internal named tag of positive framed name to a point of the descent within the same block, as in Section~\ref{sub:F-11-2}.
\end{itemize}

For a complete active sibling covering an internal marker, a contact from its start to a tag exists by all-source coverage, provided it starts before the certifying suffix. Use an internal marker with strict margins to ensure this. In every full parse containing the descent the sibling or the indicated path point is live and has the class of the parse. Propagation along the contact identifies the name of the parse at that marker. In the mixed left case the tag itself is live at every typical occurrence, which gives the same identification. Each witness is retained under extension of the path or change of an inner filling preserving its data.

\subsubsection{One observed arm}\label{sub:F-12-1}

Choose \(K_0=100 b_0\) and \(m=K_0 n\). For either observed arm, consider the stopped contexts of Lemma~\ref{res:f7} at \(m\) letters of that arm. Keep a context if its observed word is compatible with an arc in \(Y_n\) and it has some stopping realization avoiding its witness on that reading. We claim that the total original mass of the retained contexts is \(o(1)\) as \(n\) tends to infinity. The other arm is unrestricted.

For each retained context choose one such realization and reading. Install the short filling at zero and restrict the fresh outer exteriors to success. On the observed arm every jump has size at most \(Jn\) by \eqref{eq:F27}. The arm has length between \(K_0n\) and \((K_0+J)n\) and lies in a fixed bounded scaled window. In the installed parse, for any two sites at distance \(bn\) within the emission, the sites lie in different sibling words, since \(b>J\). On a left emission their split is the end of the earlier sibling. On a right emission it is the start of the later sibling. These statements follow by comparing the two steps of the descent at which those siblings occur. Thus the split lies within \(Jn\) of the earlier site on a left emission, and within \(Jn\) of the later site on a right emission.

By \eqref{eq:F28} and Lemma~\ref{res:f8}, except at mass \(o(1)\) on successful installations, the actual name in every interior long block on this reading is therefore positive on a left emission and negative on a right emission. Only whole blocks with their framing data inside the emission are used. The implication in \eqref{eq:F28} holds on the raw line for every compatible reading, so choosing a reading separately for each retained context is legitimate. In the mixed left case the second test of Section~\ref{sub:F-11-2} on such a block supplies the required contact and hence the witness.

For a right emission in either system, or a left emission in a cylinder system, we also need a long complete sibling. Stop first at observed length \(m_1=\lfloor m/2\rfloor\). The mass of initial pieces for which the crossing sibling is shorter than \(4\lceil\tau_n n\rceil\) is at most \[
 C_{17}\sum_{m_1-4\lceil\tau_n n\rceil\le k<m_1}
                   T(k+1)T(m_1-k)
                  =O(\sqrt{\tau_n}+n^{-1/2})
\] by \eqref{eq:F8}. The remaining piece stops at a positive remaining distance since the jump is at most \(Jn\), and so costs at most a fixed constant. Otherwise the sibling is active for large \(n\), lies well inside the arm, and contains a marker with the needed margins by the frequent-name test. Indeed a sibling of length at most \(Jn\) meets at most two individual long blocks. The contact from this sibling supplies the witness. We have proved that the successful installation mass of the retained contexts tends to zero. As each outer type has success probability bounded below independently of the context, the original mass tends to zero as claimed.

Repeat the stopping rule starting at the hole, stopping whenever another \(m\) letters have been reached in the observed arm. Every complete piece of an avoiding descent has observed length in \([m,m+Jn]\) and retains the avoidance property on the restricted reading. A witness for a piece would remain a witness in the longer descent. The last incomplete piece has observed length below \(m\) and finite total mass for fixed \(n\) by the fixed-length context estimate. For each sufficiently large fixed \(n\) this proves, with \(u\) on the observed arm and \(v\) on the opposite arm, \[
 \sum_{\substack{D,B,u,v\ \mathrm{retained}\\ |u|\ge t}}
           p(u)p(v)\exp(C_{16}|u|/n)=O_n(e^{-\alpha_n t})
               \quad(\alpha_n>0).                                  \tag{F.31}\label{eq:F31}
\] The sum counts a context once per pair of endpoint states if a compatible reading and an avoiding realization exist. The penalty per complete piece is at most \(e^{C_{16}(K_0+J)}\), absorbed by its \(o(1)\) mass. A partial piece has bounded penalty. At least \((t-m)/(m+Jn)\) complete pieces are needed. Each factor list reconstructs the two words, so one witnessing decomposition per context suffices. Applying \eqref{eq:F30} gives the same exponential conclusion when the observed words are weighted by their probabilities under \(Y_n\) instead of the penalized raw probabilities. This costs \(C_n\) only once, including all readings.

\subsubsection{Two observed arms}\label{sub:F-12-2}

With both arms in graph readings the two density penalties of \eqref{eq:F30} require an estimate in total length even for very unequal emissions. Fix one of the two witnesses and call its arm the tested arm. We show that the sum of \[
                       e^{C_{16}(|u|+|v|)/n}p(u)p(v)
\] over contexts of total length at least \(t\) admitting compatible readings of both arms and avoiding the tested witness is \(O_n(e^{-\alpha'_n t})\) for sufficiently large fixed \(n\) and some \(\alpha'_n>0\). This weighted formulation will also apply to a pair of disjoint arcs of one circle.

For \(0<\theta<1/2\) a piece stopping after first reaching \(n\) letters on one arm while consuming at most \(\delta n\) on the opposite arm costs in original weights at most \[
                 C_{18}\left(\sqrt\theta+
                             \sqrt{\frac{\delta+1/n}{\theta}}\right)
                       +o_n(1).                                  \tag{F.32}\label{eq:F32}
\] For preceding lengths \(k>(1-\theta)n\) use the endpoint range of \eqref{eq:F8}. Otherwise the last sibling has length at least \(\theta n\) and costs \(O(1/\sqrt{\theta n})\). Sum all the preceding contexts by the \emph{opposite} lengths up to \(\delta n\) at cost \(O(\sqrt{\delta n+1})\). This gives \eqref{eq:F32} with \(C_{18}\) independent of the small parameters.

Consider one piece from the hole stopping when either arm first reaches \(Kn\) for a fixed integer \(K>K_0+2J\). Its total length is at most \((2K+J)n\). If the tested arm has reached \(K_0n\), cut at its first reaching \(K_0n\). That initial piece costs \(o(1)\) by Section~\ref{sub:F-12-1}. Both remaining distances to \(Kn\) are positive at this cut, since the tested jump is at most \(Jn\) and the other arm has yet to reach \(Kn\). Bound the remainder by summing over which arm finishes first and using \eqref{eq:F8} for its indicated remaining distance. Thus the cost in original weights is \(o(1)\) for fixed \(K\).

Otherwise the untested arm reaches \(Kn\) and the tested arm uses fewer than \(K_0n\) letters. On the former cut repeatedly after an additional \(n\) letters while the remaining distance exceeds \((1+J)n\). Each such piece uses from \(n\) to \((1+J)n\) of the untested letters. There are at least \(K/(1+J)-1\) and at most \(K\) such pieces. The final stop at a positive remaining distance costs a fixed constant. At most \(K_0/\delta\) pieces can use more than \(\delta n\) letters of the tested arm. For these use the fixed uniform bound in \eqref{eq:F8}, and for the rest use \eqref{eq:F32}.

For precision, if \(c_*<1\) is a desired upper bound in \eqref{eq:F32} and \(C_*\ge1\) bounds \eqref{eq:F8}, the second case costs at most \[
  (K+1)2^K C_*^{\,1+\lceil K_0/\delta\rceil}
       c_*^{\,K/(1+J)-1-\lceil K_0/\delta\rceil}.
\] Choose \(c_*\) so small that \(2e^{2C_{16}}c_*^{1/(1+J)}<1\). Choose \(\theta\) and then \(\delta\) to achieve this bound in \eqref{eq:F32} for large \(n\). Next take \(K\) so large that the last display times \(e^{C_{16}(2K+J)}\) is below \(1/4\). Finally take \(n\) large to include the first case as well with total penalized mass below \(1/2\). Repeating this stopping rule, each complete piece costs below \(1/2\) including both penalties. The remaining piece has both lengths below \(Kn\) and finite cost at fixed \(n\). This proves exponential decay in total length. The upper bounds use only concatenation of arm words and summation over endpoint states, as in \eqref{eq:F31}.

For each system without full parsing the identical exponential conclusion holds for \emph{all} compatible two-arm descents, without any witnesses. Indeed its total context mass is finite by Section~\ref{sub:F-1}. Stop each piece upon first reaching combined length \(n\). By \eqref{eq:F27} each complete piece consumes at most \((1+J)n\) letters. The total original mass of contexts of length at least \(n\) is \(o(1)\), absorbing the fixed penalty \(e^{C_{16}(1+J)}\) for a complete piece. The last piece has finite cost. This proof needs only a finite first moment for the complete-word masses in that case.

\subsection{Passing to a common period}\label{sub:F-13}

Fix \(n\) sufficiently large for all the preceding estimates, increasing it as needed for the projection requirement below. In the expanded graph \(Y_n\) sample a closed walk of length \(r\) from a fixed long-block boundary, using its transition law conditioned to return to that vertex. Let \(r\) tend to infinity along multiples of the period of this finite irreducible chain. Conditioning on return costs a bounded factor for all sufficiently large such \(r\). All constants in this section may depend on the fixed \(n\).

For a nonnegative function of at most \(r\) transitions starting at any specified phase of the circle, its expectation in this experiment is at most \[
                   \frac{1}{\pi_{n,*} P_n^r(y,y)}
\] times its expectation for the stationary walk on \(Y_n\). Here \(\pi_{n,*}\) is the smallest stationary vertex probability, \(P_n\) is the transition matrix and \(y\) is the prescribed starting vertex. Rotate each closed walk to the start of the observation. This is injective for a specified phase, preserves the product of transition weights, and the stationary initial factor is at least \(\pi_{n,*}\). Sum and drop the closure and origin requirements. This also covers observations ending at a prescribed phase by taking a sufficiently large window ending there.

For two disjoint arcs rotate to the first, then condition successively at their initial vertices in physical order. This gives the product bound \eqref{eq:F30} with two exponential penalties and a fixed factor at the chosen \(n\). Reading an arc backwards in a reflected system changes the product by a bounded endpoint ratio.

\subsubsection{Two-arm descents}\label{sub:F-13-1}

With probability tending to one, on disjoint arcs of the sampled circle no context of total length in \[
                   [r/6,\ r/6+Jn+2]
\] has a realization missing either required witness in a full-parse system. In a system without full parsing there is no such realization at all. This follows by Section~\ref{sub:F-12-2} and a union bound over \(O(r^2)\) ordered pairs of starting phases. The estimates already sum over lengths and words. Requiring existence of an avoiding compatible reading before charging the raw pair of words only increases the bound. All the finitely many systems and directions can be tested at once.

This gives a deterministic conclusion on the chosen circle also for arms starting at arbitrary phases and permitted to overlap or wind around it. In a descent, the left cut moves forward and the right cut backwards. The clockwise separation from the left to the right cut decreases modulo \(r\) by each step length, between \(1\) and \(Jn\) by \eqref{eq:F27}. In a segment of total length at least \(2r\), choose a step boundary at separation within \(Jn\) of \(r/2\) during the first \(r+Jn\) letters of consumption. From there continue until the total additional consumption first reaches \(r/6\). For \(r\) large compared with \(Jn\) the two resulting arcs are disjoint and their combined length belongs to the indicated range. If a whole path lacked its witness this subpath would lack it as well. Thus sufficiently long descents on the two periodic arms have both witnesses, and are impossible in the systems without full parsing. A system assigning the same sign to every name also has no sufficiently long such descent, since one of the witnesses cannot occur.

When both signs are present, take an outer and a following inner long segment of the descent. Retain the left witness in the outer segment and the right witness in the inner one. They identify the names in any successful realization by Section~\ref{sub:F-12}. In the mixed case the outer witness reaches a point of the path by a left projected contact from the positive tag. Continue along the path to the step with the chosen right sibling, descend to that sibling and use its contact to the negative tag. This gives a literal projected contact from the positive to the negative tag. In descending to the right sibling the complete word of the left child enters the projection. If its inner filling is changed, the same path with the new child still gives the projected contact on the changed text. In particular no restrictions on a deeper hole filling are used. The all-occurrence property in Section~\ref{sub:F-9-1} forces the indicated transfer on every typical occurrence of that text with its two markers.

\subsubsection{One-arm sums}\label{sub:F-13-2}

For a specified phase and arm sum over contexts first reaching observed length \(\lfloor r/6\rfloor\) with no corresponding witness there, weighting only the opposite word by its original probability. On the circle each such observation has length at most \(r/6+Jn\). Its expected sum under the closed-walk experiment is exponentially small in \(r\) by \eqref{eq:F31} and the arc comparison on a window of length \(\lfloor r/6\rfloor+Jn\). By Markov's inequality and a union bound over \(O(r)\) phases and the finite choices of system and arm, with probability tending to one all these sums are exponentially small in \(r\). Choose one sufficiently long circle satisfying this and Section~\ref{sub:F-13-1} simultaneously.

On that fixed circle repeatedly stop any avoiding ascent upon reaching another \(\lfloor r/6\rfloor\) observed letters. Each complete piece has uniformly small total opposite weight, say below \(1/2\), by the preceding test for all phases and endpoint states. An incomplete last piece has bounded total opposite weight at this fixed \(r\) by the fixed-word context estimate of Section~\ref{sub:F-1} at each of the finitely many observed lengths. The product bound by decomposition, as in Section~\ref{sub:F-12}, now gives exponential decay in the total observed length. This applies at arbitrary initial phases. A descent observed from its outer cut with a prescribed length also has a prescribed inner phase. Reversing the order of cuts in the decomposition makes no change to the word weights.

\subsubsection{Designated cuts and rotations}\label{sub:F-13-3}

Write \(z\) for the sampled closed walk in \(X\). In each system the circle shifted to the individual boundaries is a concatenation of identity bridges. Choose one of these boundaries as designated cut once per turn. In the mixed case every element \(g\) of the individual group on names occurs as the frame permutation of an internal cut in a long block, by Section~\ref{sub:F-11-2}. Use a cut with that frame as another choice of origin. By \eqref{eq:F23} the full turn from this cut is itself a bridge, with permutation conjugate to the identity, and its positive set is \(gI\) if the positive set at the original boundary is \(I\). As the group is transitive and \(I\) is proper, every given name is negative at some choice. This uses the same word \(w\) as marker. No changes in the physical arms or in their sign tests are made by these rotations.

To express the witnesses at designated cuts, allow one whole period and the fixed marker length as margins at either end of the observed emissions. For two-arm statements first omit bounded initial and final segments so that both arms have these margins. The bounds on pure sibling lengths and on consecutive steps using only one arm make the total omitted length bounded at this fixed period. For a left identified name use an earlier designated cut on that emission, and for a right one a later designated cut. The intervening words are bridges with the known frame actions. In the mixed case the corresponding literal contacts between individual tags extend the direct contact of Section~\ref{sub:F-13-1} to the designated cuts. The same construction permits any of the designated rotations separately on either side.

For the one-arm estimate remove an initial and a final piece of observed length between the required margin and that margin plus \(Jn\), by first crossing the margin from each end. A witness of the remaining piece can be expressed at a designated cut in the full emission. The pieces removed have finite total opposite weight by the fixed-word estimate summed over their bounded lengths. Thus the one-arm sum with designated cuts is still exponentially decreasing, after adjusting the constants. All pieces of evidence used are inside the observed arm for a single witness or inside the two arms and the indicated subpaths for a two-arm witness.

In the one-arm estimate the ascent may start at a lower state. Before its first active parent it uses only a bounded number of lower steps with bounded siblings, followed by at most one step into the component. If this step consumes a sibling on the observed arm, the sibling has bounded length by \eqref{eq:F27}. On the other arm this step may consume an arbitrarily long sibling, but the sum of its weights is finite by the complete-word bound. Thus the initial pieces have bounded observed lengths and bounded total opposite weight. Sum the active estimate after each such piece using the resulting phase and state. The same reasoning applies if there are no active steps at all, since then the observed length is bounded. In particular, for an ascent from one site one may count the whole opposite word from the cut at that site. There is no need to locate its first active parent by a stopping rule.

\subsubsection{Projection and the second walk}\label{sub:F-13-4}

Finally, from each vertex of \(X\) there are two paths of some common length \(T_0\) whose ultimate projected words differ, each of probability at least \(\epsilon_0>0\). Reach the two given closed walks at their common vertex and extend the resulting pairs to a common length over the finite list of initial vertices. Consequently the forward probability from any vertex of any prescribed projected word of length \(t\) is at most \[
                            (1-\epsilon_0)^{\lfloor t/T_0\rfloor},
\] by conditioning at successive blocks of length \(T_0\). Choose \(n\) in \eqref{eq:F30} large enough that this exponential decay dominates \(e^{C_{16}t/n}\). Summing \eqref{eq:F30} over the raw words with that projection, and allowing the finite factor for closure, shows that no single projected word has probability one among the long closed walks at the chosen boundary. Hence another closed walk \(z'\) of length \(r\) at that boundary with different projection exists. Every concatenation of \(z,z'\) is a reading of \(Y_n\), so satisfies \eqref{eq:F27}. This completes the proof of Theorem~\ref{res:signed}. \qed

\section{Preserving the order of branching components}\label{app:G}

This appendix treats the finite graph step. It uses the signs and contacts on a single closed walk supplied by the preceding probabilistic argument. Neither a bound on the number of parses of a word nor a sign assumption on any other component of the grammar is used.

\subsection{Precise data for the graph step}\label{sub:G-1}

A finite directed graph \(X\) is strongly connected. Its edges are letters, each with an ultimate single-letter projection. At some vertex there are two closed walks of equal length with different ultimate words. A finite Chomsky grammar on paths has both endpoints in every variable. Its variables are productive and every nonempty dependency return emits a positive number of letters on each side. Write a descent as \[
                       A\Rightarrow^* u B v .
\] Its left and right arms are \(u,v\) in physical order. Every step emits one complete sibling on one arm. A uniform bound on the number of consecutive steps moving on only one arm follows immediately by repetition of a variable. All the conclusions below can be required on a finite list of such ambient grammars.

Select finitely many branching components with finite languages strictly below them. Include their lower variables when testing lengths of complete words. Let \(z\) be one nonempty closed path of \(X\). For every selected component all complete words on the periodic line \(z^\infty\) have bounded length. The bounds here refer to factors, including those crossing a period boundary, and the two phases of different arms can be arbitrary.

The following data are required \emph{separately} for each selected component. Interchanging left and right and reversing the entire graph and grammar for a component is permitted. Its resulting direction will be called its reading direction. We state the data in that direction.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the simplest case all descents in the component with both emissions on the periodic line have bounded total length. In this case no further data are needed.
\item
  In the other cases we have a finite list of names at a marker \(w\). Marker cuts are at the ends of occurrences. Between ordered marker cuts there is transport of the names by a permutation, depending on the past up to the second cut. The permutations compose at consecutive cuts. Statements for arbitrary pasts mean almost surely for the positive stationary Markov law of \(X\), including after prescribing any admissible finite text. We use only countably many prescriptions. Every full parse has a name at each marker, transported accordingly, and on a typical line every name is represented by some full parse. Every fixed complete tree rooted in the selected component can occur in such a parse on a typical extension of its word. In fact it suffices that the success probability of such an extension be positive. We do not prescribe exteriors for this last assertion.
\item
  There are designated marker cuts on the periodic line, one per turn, with identity transport between successive cuts. At them there is a nonempty proper subset \(I\) of positive names, the other names being negative. We use fixed periodic margins to supply marker letters. A finite change of origin to other internal named cuts is possible by a fixed permutation along the periodic text. For the case of past-dependent transport we require a finite set of such choices, with the positive sets the corresponding images of \(I\), so that each name is negative in some choice. The alternative cuts have the \emph{same marker} \(w\). A rotation to another choice still has identity between its successive cuts.
\item
  A sufficiently long descent with both arms on the periodic line has a positive witness on the left and a negative witness on the right. These are finite subpaths with their sibling data and marked locations in the specified emissions. They identify the sign and name at those locations in any full parse containing the descent. In the case of past-dependent transport we also require that, in \emph{any} completion of the indicated descent, the intervening text forces the transfer of the identified positive name to the identified negative name on all typical lines containing this text with the witness markers. We call this a direct contact. The witnesses can be retained on a fixed outer portion while a completion at a deeper hole changes. Use periodic margins inside the arms to express the witnesses at designated cuts. The same assertions apply with any of the rotations on either side. Designated cuts and the marker and witness data used are internal to the observed portions. When necessary take a subpath after removing a bounded margin at the ends, possible by the bounded pure sibling sizes and the bound on one-sided stretches.
\item
  For a system with deterministic transport on every interval between framed markers, the preceding data suffice. For a system with past-dependent transport we require also the following estimate. On either arm, for a prescribed periodic phase and length \(t\), the sum of opposite word probabilities over descents emitting these \(t\) periodic letters and avoiding the corresponding witness there is \(\le C\exp(-ct)\) with \(c>0\). The expected witness identifies a positive name on a left arm, a negative name on a right arm, in any actual full parse containing it. Count a pair of words and endpoint variables only once if an avoiding realization exists. Use the product of transition probabilities of the opposite word. Either time direction can be used with a constant factor by stationarity and the finitely many vertices. At each bounded observed length the unrestricted sum is finite by finite complete word mass and the step bound on a stationary arm. A witness in a subpath remains one in a longer descent retaining its sibling data.
\end{enumerate}

For the deterministic case item 4's alignment of the two names in an actual parse suffices. For past-dependent data the direct contact comes from ordinary projected descents between the live tags of the two markers. Its constraint on \emph{all} pasts is important. We do not assume deterministic transport of negative names through arbitrary texts.

\begin{proposition}[Simultaneous restriction]\label{res:restriction}

With these data one can pass to a finite strongly connected graph \(Y\) projecting edge by edge to \(X\), retaining two equal-length closed walks at a common vertex with different ultimate projections, with the following properties.

\begin{itemize}
\tightlist
\item
  Each selected language has bounded word lengths on \(Y\).
\item
  In the grammar lifted by decorating both endpoints and retaining all productive triples, any two distinct comparable branching components project into different old components.
\end{itemize}

\end{proposition}

Comparability here means that one component is reachable from the other by ordinary dependency steps. There is no bound on the number of incomparable components above one old component. The proof occupies the rest of this appendix.

\subsection{A finite middle between periodic tails}\label{sub:G-2}

Consider first one system with past-dependent transport. In its reading direction write \(P,Q\) for two of the allowed rotations at designated marker cuts and \(x\) for an arbitrary path between the two cut vertices. Include enough turns on the right in \(x\) to supply the terminal marker. Extra turns do not change any name there. Write \(I_P,I_Q\) for the two positive sets.

For a constant \(C\) and \(m\ge C(1+|x|)\), the transport through \(x\) after \(m\) copies of \(P\) has a deterministic restriction \[
                         F_P(x): I_P\longrightarrow \{1,\dots,r\}
                         \tag{G.1}\label{eq:G1}
\] independent of the earlier past. Here \(r\) is the number of names. For the moment require \(x\) to begin and end at occurrences of \(w\), so that every alternative right test rotation can follow it at the terminal marker. To prove \eqref{eq:G1}, consider the prescribed text \[
                              P^m x Q^m
\] with fresh Markov exteriors. Suppose that the same full parse has positive name \(i\) on the left repetitions and negative name \(j\) on the right. With probability tending to one as \(m\) increases, \emph{every} such parse has a complete subtree in this text enclosing the middle with a long descent on the two tails. Its witnesses give a direct contact \(i\mapsto j\), referred to the two boundaries by identity on the periodic turns.

Here is the argument, with its dependence on \(x\). A complete subtree entirely inside the text, of size greater than \(C_1(1+|x|)\), has a sufficiently long enclosing descent. Mark the letters of \(x\) and the adjacent letter of each tail. Retain the paths to all marked letters present in the subtree. There are at most twice the number of marks plus one maximal chains of steps with one retained child. Siblings beside these chains are pure and have bounded size. A long enough chain emits on both tails and encloses the whole middle, since a chain emitting on one side only has boundedly many steps. This proves the assertion. One can require any fixed extra length of enclosing descent by increasing the bound.

In the absence of this large subtree in the given parse, take the least common ancestor of the first and last letters of the prescribed text. Before the split step the ascent from the first letter emits on its right all letters through the split except the first one, with opposite emissions immediately in the fresh past. The ascent from the last letter emits on its left from the split to just before that letter, with opposite emissions immediately in the fresh future. If the split is at or beyond the end of the first periodic part, the first ascent reads at least \[
                           m|P|-1-C_1(1+|x|)
\] letters in that part before a right sibling would overrun it. The subtracted quantity allows for that sibling, which is wholly in the prescribed text. Such a path must avoid the negative witness on its right. For an earlier split, the other ascent similarly reads at least \(m|Q|-1-C_1(1+|x|)\) letters on the left and avoids its positive witness. Fixed margins can be discarded at bounded cost.

Here the ascent can start at a leaf below the selected component, as in Section~\ref{sub:F-13-3}. The part strictly below the first state in the component has bounded length. The step entering the component can add a sibling on the observed periodic portion of bounded size, or an arbitrarily long sibling on the fresh side. In the latter case sum over its words using the finite total complete-word mass at its label. If it would overrun the observed portion it was already omitted from the lower bound. Thus removing the initial part costs only a bounded observed length and a constant factor in opposite weight. There are finitely many resulting states and phases. Item 5, summed over possible lengths, bounds the probability of existence of either path by \[
                              C_2 e^{-c_2 m+C_3(1+|x|)} .
\] This is a union bound on \emph{words}, valid for all the parses together. Endpoints of the opposite words are fixed at the boundary of the prescribed text in the ascent formulation, so the fresh Markov bound costs only a constant. This proves the assertion about direct contacts.

Use the same earlier past in experiments for all right rotations, and fresh right futures. For large enough \(C\) the estimates have simultaneous success with positive probability. The actual transport through \(x\) is the same in all these experiments since it depends only on the past. The name reached by each \(i\in I_P\) is negative at some tested rotation. In that experiment a full parse with initial name \(i\) exists, hence the direct contact forces exactly this image on every typical past with this left padding. If an extra margin is needed at the first marker include it by an extra turn of \(P\). More left copies also work by using the last required ones. The conclusion for a fixed input applies to almost every past through \(x\). Indeed any positive-measure exceptional set of those pasts would remain of positive measure on prescribing the finite right continuation used to force that image, contrary to the direct contact. Intersect over the countably many finite prescriptions. This proves \eqref{eq:G1}.

Call a pair \(i\mapsto j=F_P(x)i\) with \(i\in I_P\), \(j\notin I_Q\) a violation. There is an important strengthening. \emph{For each violation} there exist finite trees on \(P^\infty x Q^\infty\) with arbitrarily long enclosing descents bearing those particular exterior names. Indeed, after \eqref{eq:G1} take \(m\) arbitrarily large in the same argument and first demand any fixed extra length. Within the enclosing descent keep a fixed outer witness and a deeper hole containing the middle. They can be surrounded by as much pure text as is needed by lengthening the requested descent. In any replacement at this hole keeping its type and the two phases, the contact of the retained witness still forces the same pair on the new middle. Conversely unbounded trees imply a violation by the same marked-letter argument and \eqref{eq:G1}. For this direction use a long enough enclosing descent, so that the contact can be compared with \eqref{eq:G1} after supplying sufficiently many left turns. No placement of a particular complete tree on a specified random exterior is required for this comparison.

In the deterministic case require the permutation across \(x\) to preserve the positive set in the two frames. This ensures bounded complete trees by item 4, since an arbitrarily long enclosing descent in a typical realization would have opposite signs. We impose this permutation test even if fewer tests might suffice. The case of bounded pure descents puts no condition on \(x\), since the same skeleton gives bounded trees for each \(x\).

An arbitrary portion between two specified phases of \(z\) is called \emph{safe} if it passes all these tests. Thus in the past-dependent case it must satisfy \(F_P(x)I_P=I_Q\) after referring the two tails to the usual designated cuts. Supply bounded periodic ends to align the cuts, using the component's reading direction throughout. Extra whole turns have no effect. This is a test of the two-tailed text with its phases. A safe middle gives bounded trees in that text for every system. The empty portion at a single phase is safe. The following observations will be used without changing any cut names.

\begin{itemize}
\tightlist
\item
  Any finite list of safe middles can be placed with sufficiently long pure gaps. Between designated cuts before and after each middle the positive sets are transported bijectively, with deterministic action on the positive inputs once the preceding pure run in the reading direction is long enough. On the intervening pure portions the action is identity. Thus combined middles separated this way are safe. To verify this for the combined test supply as many exterior turns as needed at its initial end. Only the prescribed preceding run is needed at each interior test.
\item
  All complete words on these separated texts have bounded length independent of further increases of the gaps. Take a common bound for single middles on their tails and for pure words. A minimal larger subtree has at most twice this bound and cannot meet two middles if their separation exceeds that length.
\end{itemize}

For the second observation one can take the bound on one safe middle to be \(C(1+|x|)\). A longer enclosing chain would admit a repeated state and pure phases, with positive increments on both tails by the return hypothesis, and could be repeated without bound. These statements apply also to factors of the indicated texts.

\subsection{Separated readings and reversing a comparison}\label{sub:G-3}

Use any fixed graph made from a finite list of safe middles separated by long enough pure gaps as in Section~\ref{sub:G-2}. A convenient finite presentation has a clock capped at the required gap \(n\). Outside a middle one advances along the cycle of phases of \(z\) and increments the clock. At saturation one may also take a private path reading any listed middle at its indicated phases and resetting the clock to zero on exit. Only nonempty middles are listed as private paths. For an empty portion at a single phase one can simply follow the pure continuation without resetting the clock. If the core of a splice has length zero and changes phase, keep a nonempty part of the adjacent pure padding as ordinary letters in the middle and adjust its exterior phase. We allow this bounded cost in the fixed connections. The private paths distinguish different descriptions of the same word. Require at least one full pure turn in any gap. Keep the component of the pure orbit. Each eligible private path begins and ends in this component since one can follow the pure continuation back. All compatible separated texts can be read. Every nonempty closed walk is either pure or, on repetition, has separated middles.

In each system put designated cuts at its prescribed phase in long pure gaps, leaving enough margin for all markers. We use the following observation in both directions. On an interval of such a reading from one designated cut to another, the transfer takes the prescribed positive set onto the next positive set on \emph{every typical history}, provided the initial cut leaves enough pure text before the first middle in the tested direction. Indeed, the required padding of Section~\ref{sub:G-2} is inside the interval at every middle. On a pure interval use identity across whole turns. Each individual system can shift the testing cuts boundedly to its own frames, keeping the required margins.

Here is the form of reversal needed in Section~\ref{sub:G-8}. Fix two points \(\alpha,\beta\) of the lifted grammar over variables in the same old component, a descent \(Y_0\) from \(\beta\) to \(\alpha\) in this lift and returns to the two points. We will use returns at the same points with arbitrarily long pure gaps at their ends, in the following precise sense. On each arm in physical order the return word has a fixed initial piece \(p\) up to a gap and a fixed terminal piece \(s\) following a gap. The runs of pure text immediately after \(p\) and immediately before \(s\) can be made arbitrarily long simultaneously, with their boundary phases fixed. The two runs may be separated by taking enough repetitions of a return. These readings, including joins of returns at the same point, are lawful in the fixed graph.

For example, at a cut \(a|b\) internal to a middle the end pieces are \(p=b,\ s=a\). At a cut a fixed distance before a middle, with a growing gap on the other side, \(p\) includes the offset and the middle, while \(s\) is empty. Use the reflected description for a cut close to a middle on its other side. If both adjacent distances grow then \(p=s=\epsilon\) at a fixed pure phase. In Sections~\ref{sub:G-5}--\ref{sub:G-7} we obtain exactly such returns by using representatives with larger and larger spacings. On passing back to the fixed graph the endpoint states there are the same. In the interior of a private path keep the prescribed description and position. At a pure cut the phase and the capped clock are fixed once all distances tending to infinity exceed the fixed spacing.

Choose any old reverse descent \(X_0\) from the projection of \(\alpha\) to that of \(\beta\). In physical order on either arm let \[
                         s_{\rm source}\,(X_0)_{\rm arm}\,p_{\rm target}
                         \tag{G.2}\label{eq:G2}
\] be the middle to test between the two indicated pure gaps. The source on the left is the endpoint at \(\alpha\) and the target that at \(\beta\). The roles are exchanged on the right. We claim that one can replace \(X_0\) by a fixed old reverse descent for which \emph{both} middles \eqref{eq:G2} are safe.

Process the finite list of tests, one pair (system, physical arm) at a time. Use the current \(X_0\), retaining the conclusions of all preceding tests. Form the old descent \[
    R_{\alpha,1}\,X_0\,R_{\beta,1}\,Y_0\,
    R_{\alpha,2}\,X_0\,R_{\beta,2}\,Y_0\,\cdots\,
    Y_0\,R_{\alpha,l}\,X_0\,R_{\beta,l}
\] in chronological order. The \(R\)'s are independently chosen returns of the preceding kind. On either arm, in the direction of any test, the copies of \(X_0\) still alternate with the copies of \(Y_0\). Bracket each copy of \eqref{eq:G2} by designated cuts in the gaps just outside it, at fixed distances from it. On the other side of these cuts leave arbitrarily long pure runs for use both as padding and in the intervening readings. Between successive brackets there is a lawful reading, since \(Y_0\) and the returns have their prescribed endpoints in the lift. Thus the intervening readings transfer positives bijectively. At every bracket require enough preceding padding for all the previously obtained tests on its own middle.

For the current test choose the returns in reverse of its reading order. Before the first cut of each bracket supply enough pure turns for \eqref{eq:G1} for the interval from this cut to the last cut of \emph{any} bracket at or after this one, including its own. All tested lengths are already fixed at this choice. In fact only a fixed end piece of the preceding return and the fixed margin enter the tests starting there. The rest is farther along the tested arm. For deterministic transport there is no dependence on the preceding padding.

Take a typical occurrence of this finite text. Pull the positive sets at the cuts back to a common starting cut by the actual permutations. The value at the end of each bracket equals that at the beginning of the next. With more brackets than possible subsets, two of the successive boundary values coincide. This gives a nonempty run of brackets with equal outer values. By the padding just chosen and \eqref{eq:G1}, the interval through them passes the current test on pure tails. Keep the corresponding consecutive copies of \(X_0\) together with everything between them in chronological order. They form another reverse descent. The two returns outside this run are omitted. Precisely their required end pieces reappear in \eqref{eq:G2} for the new descent. All earlier tests are preserved, since each old bracket passes them and the intervening readings transfer positives bijectively, with ample padding at every internal join. The first padding in the new test is supplied afresh on the exterior tail. This proves the claim by finite induction.

The same one-arm argument supplies a safe insertion containing any prescribed closed excursion at a pure phase. In this use take the excursion as \(X_0\), take \(Y_0\) empty, and separate copies by whole turns of the pure cycle, which can be arbitrarily long. A closed excursion of length divisible by \(|z|\) differing in ultimate projection from the pure continuation exists. Access the two distinct equal-length projected walks and return to the phase by common paths, then take equal powers to get divisibility. At least one choice differs from the pure continuation. Every composite insertion made from it by the construction still differs, since all starting phases agree. Allowing this safe middle, padded with sufficiently many pure turns, gives two equal-length closed walks with distinct ultimate words. Both start at the insertion phase with saturated clock. The added pure turns restore the clock to saturation, and the other walk follows the pure continuation throughout.

\subsection{Safe words with several long periodic portions}\label{sub:G-4}

We will need safe words which can contain a bounded number of very long periodic portions. These are internal to a middle in the graph of Section~\ref{sub:G-3}, and are different from the pure gaps between middles. We specify exactly the finite lists to be used.

Fix a positive integer \(r_0\) to be chosen in Section~\ref{sub:G-8}, and integers \(K,L\) with \(L>2K\). A middle has at most \(L\) tokens. Each token is an ordinary single letter or a nonempty periodic portion with specified initial and final phases on \(z\). Only tokens among the first \(K\) or last \(K\) positions can be periodic portions. Their lengths are measured in letters. All letters including periodic ones may also be paid for singly.

There are \(M\) main intervals of permissible lengths \([A_d,B_d]\), \(1\le d\le M\), ordered from large to small, and an auxiliary interval \([a(K),B_*]\). We choose in the order \[
 K,\quad a(K),\quad L,\quad B_*,\quad A_M,B_M,\ \ldots,\ A_1,B_1,\quad n .
\] Take \(B_*\) sufficiently large, each \(A_d\) arbitrarily large compared to \(1+L+B_*+\sum_{e>d} B_e\) and each \(B_d\) arbitrarily large compared to \(A_d\). The gap bound \(n\) is chosen last for the actual finite list. In particular no ratio bound on lengths in \emph{one} interval is required. Only the lower bound \(a(K)\) of the auxiliary interval must be fixed before \(L\).

Assign each periodic token to exactly one of the two ends so that it is within the \(K\) positions at that end. In case of overlap the division is part of the description. All tokens assigned to the left must precede all those assigned to the right in physical order. For each end of a middle, list its assigned periodic tokens in order \emph{inward from that end}. Retain this information in the finite descriptions below. Require the following.

\begin{itemize}
\tightlist
\item
  Each list uses at most \(r_0\) different main intervals. Their indices are nondecreasing within this list. The two lists use disjoint main intervals. A main interval occurs at most twice. If twice, its two tokens are consecutive in the list and the ordinary word between them is safe on the corresponding pure tails.
\item
  One auxiliary token is permitted per list, only immediately before its last main token in this inward order, and then that last main interval is used only once.
\item
  The whole middle must be safe, with its exterior phases specified. Keep all words satisfying these conditions and respecting the old path endpoints. All choices, including the tokenization, are retained in the presentation of Section~\ref{sub:G-3}.
\end{itemize}

\begin{lemma}[Lengths of periodic portions]\label{res:lengths}

There is a common modulus \(q\) divisible by \(|z|\), independent of \(K,L,M\), such that the safety tests are unchanged by changes of the indicated lengths preserving residues modulo \(q\) and staying within these sufficiently separated intervals. Only the relative order of the used main intervals matters. We can also use the statement with no auxiliary tokens, at most \(2r_0\) main intervals with the same multiplicity and intervening safety conditions, and \(D\) ordinary letters in arbitrary positions. Then the required separation at each successive main interval is a sufficiently large constant times \(1+D\) plus the total maximum length at smaller scales, with the same constant factor on this sum. This version does not require a boundary position rule.

\end{lemma}

For deterministic transport, giving every periodic portion enough internal turns, a change by whole turns inserts or deletes identity transfers with the same boundary markers and periodic end fragments. The test is unchanged. The other simple case has no test. Consider a past-dependent system. Unsafety means unbounded complete trees by Section~\ref{sub:G-2}.

Take such a tree with a repeatable enclosing descent in the exterior tails. Retain that descent outside a hole containing the entire middle. One can take a repeat by choosing two occurrences with the same variable and two pure phases. It emits positively on both arms. It will suffice to produce, at that hole, a new tree with exactly the changed middle between portions of the same exterior tails. Their available lengths inside the hole may change. The retained descent will still repeat.

Mark in the hole all ordinary letters and the first and last letters of each periodic portion including each exterior portion present. The skeleton of paths to the marks has \(O(1+L)\) chains with just one retained child. Along each such chain, all nonempty emissions on a given side are within one of the unmarked interiors of the periodic portions. A long chain emits on both sides and these portions are distinct since the hole at its inner end contains a mark. Its arm lengths are comparable up to constant multiplicative and additive bounds. These facts follow from the bounded number of unilateral steps and bounded pure sibling sizes. They apply to all subchains.

No long chain can pair two main portions in the same interval. The intervening ordinary word was required to be safe, and a long enough chain would pump in the two surrounding tails, preserving both phases. In particular this uses only the local safety test on the \emph{actual} intervening ordinary word. The bound on such a chain is independent of that word, by repetition among finitely many variable and phase triples.

Here are details about an auxiliary token, say \(S\) in the initial list, followed inward by the last main portion \(T\) in that list. The number of chains emitting into \(S\) is \(O(1+K)\), independently of \(L\). To see this, a subtree starting in \(S\) cannot end in the ordinary middle section after \(T\) before reaching the opposite list. Otherwise it contains all of \(T\) and at most \(L+B_*\) other letters. Mark these other letters and the two extremes of \(T\). All chains emitting inside \(T\) are unilateral, since their holes include marks and no mark is strictly inside its unmarked interior. This contradicts the lower bound for \(|T|\). A subtree from \(S\) to an auxiliary token of the other list is also impossible. It contains both adjacent main portions in full, belonging to different main intervals, so the same argument for the larger one applies by separation.

A chain emitting on the right in \(S\) lies on the ascent from the first letter of \(S\) while its right edge remains in \(S\), since its retained child contains a mark to the left. Only \(O(1+K)\) marks can have been acquired on this part of the ascent, counting the exterior by its two ends. For left emissions use the ascent from the last letter of \(S\) while the left edge remains in \(S\). All ordinary letters in the central section outside the two \(K\)-token ends can be acquired in at most one branching step, by the prohibition on an endpoint there. Only \(O(1+K)\) other marks occur. This proves the claimed count, and reflection treats the other list. Two auxiliary portions cannot be paired, by the same two-main-portion prohibition.

For each remaining chain retain the endpoint variables and the two phases at both ends. Use the finite directed graph of variables and phase pairs, with a step for each possible pure sibling at the appropriate phase. Weights are pairs of emitted lengths. The graph is fixed because the pure sibling sizes are bounded. We only need one representation of the current weight by a set of the form \[
                 b+\sum_\gamma\mathbb N\, v_\gamma,
                 \qquad \mathbb N=\{0,1,\ldots\},
\] with every weight in this set attainable between the same endpoints and all the vectors from fixed finite lists.

Indeed, retain the first visit to each vertex of the path and its final endpoint. Between consecutive retained visits erase simple cycles until the path there is simple, allowing length zero. For a graph with \(v\) vertices the shortened path has at most \(v^2\) steps and still visits every original vertex. Take its weight as \(b\). Take as \(v_\gamma\) the weights of the distinct simple cycles erased, so the original multiplicities give the old weight. Any nonnegative multiplicities can now be used by inserting each cycle at its base vertex on the shortened path. Both entries of a cycle weight are positive by the return hypothesis and are multiples of \(|z|\) by phase preservation. The choices on separate chains are independent since endpoint types and phases are fixed.

Number the \emph{used} internal scales \(1,\ldots,h\) from largest to smallest, taking the auxiliary scale last if present. Thus \(h\le 2r_0+1\). The exterior has number zero. Let \(B\ge2\) be divisible by all positive generator coordinates and by \(|z|\), in all systems. Take \(q=B^{2r_0+1}\). Work from the smallest internal scale to the largest. At a portion of number \(d\) use only generators leading to a strictly larger scale or an exterior. Its outstanding length change is a multiple of \(B^d\). Indeed each correction in groups of \(B^e/s\) copies of a generator with coordinate \(s\) at a smaller portion of number \(e>d\) sent a multiple of \(B^{e-1}\) to its other end.

One can always perform the correction in these groups, maintaining nonnegative multiplicities. Here are quantitative details. Write \(H_d\) for the sum of old and new lengths at strictly smaller scales. The original mass on usable generators is at least the old length minus \(C(1+L+H_d)\), since bounded portions of chains, marks, bases and rounding down to full groups cost \(O(1+L)\), and the mass paired with smaller scales is bounded by a fixed multiple of their lengths. Each individual chain has a bounded generator list and all group sizes are bounded. Incoming changes from smaller scales have total absolute size at most \(C' H_d\), by induction using the bounded coordinate ratios and bounded number of portions. They did not alter the usable generators here. Both the old and new lengths exceed these losses with a full group to spare, by the stipulated separation. Thus at least one group type is available for any increase and enough groups are available for a decrease. At an auxiliary portion there is no smaller scale and the loss is \(O(1+K)\) by its chain count. This only requires \(a(K)\) sufficiently large in terms of \(K\). In the version with no auxiliary tokens replace \(L\) by \(D\) throughout.

The resulting tree has the desired lengths and still admits the exterior return. We have proved preservation of unsafety in either direction, proving the length lemma. In applying the lemma to two different separated ranges one may also pass through a common larger tuple of lengths of the same residues. Raise sizes one scale at a time from largest to smallest to reach that tuple. At each change the range consisting of both values at the changing scale still has the required separation from the fixed smaller and larger lengths. Choose the common tuple with each coordinate high enough for both original ranges and for the subsequent increases below it.

\subsection{The cuts in a putative counterexample}\label{sub:G-5}

Take \(r_0\) sufficiently large for the finite colorings in Section~\ref{sub:G-8}, which depend only on the original lists of names. For any \(K\), all sufficiently large \(L\), any \(M\ge r_0\), an eligible family of length intervals of Section~\ref{sub:G-4} and sufficiently large \(n\), use the graph of Section~\ref{sub:G-3} with \emph{all} the permitted middles of Section~\ref{sub:G-4}. It is finite. The excursion of Section~\ref{sub:G-3} can be paid entirely in single letters, so the projection condition holds. By Section~\ref{sub:G-2} the selected languages have bounded word lengths. If the proposition fails there are always two distinct comparable branching components of a lifted ambient grammar above the same old component. Track these two components, ordered by the direction of reachability, for arbitrarily large spacings \(n\) with the other parameters fixed. The grammar itself can be fixed on subsequences.

We explain carefully the use of loop words at cuts. Select a point with a nonempty return in each of the two components. Both arms of this return can be read cyclically. In physical order a cut internal to a middle \(ab\) splits it as \(a|b\), so that a period of the arm begins in \(b\) and ends in \(a\). We may take many repetitions, so there is a full separating gap before the next join and after the preceding one. A cut outside a middle has a phase, and two distances to the nearest middles on the two sides. At fixed parameters other than \(n\), pass to a subsequence on which its finite distances each remain constant or tend to infinity, counting a missing middle as infinitely far. At least one side tends to infinity. We call a cut far when both do. At a cut close on one side, include the fixed adjacent neutral letters in that side when a literal word is needed. The other side supplies an arbitrarily large separation. Internal cuts at fixed parameters can be kept identical on a subsequence, including the full middle and physical split lengths. On the final spacing sequence also fix the entire adjacent middle at any bounded exterior distance, including distance zero. These are finite choices at the given tuple. Equality of such adjacent middles at different numerical tuples is not needed.

Two return contexts at the \emph{same old variable}, possibly from different graphs, may be concatenated as old grammar descents. On the left arm the order is chronological, on the right it is reversed. At an internal join we must check that the mixed middle \(a b'\) is allowed. At exterior joins one must match the phase and keep adequate separation. All other middles and gaps stay unchanged. For a join to an actual point of the target graph retain several unchanged outside copies of its own return. These restore the exact endpoint states. A whole gap of at least \(n\) neutral letters forces the saturated clock at the known phase, after which a specified private middle and all positions are read as in the old copies. For a pure periodic arm the original clock is saturated. The same reasoning in physical order applies on both arms, one from parent to child and the other from child to parent. A filling at the target of a descent proves productivity throughout. We will always use such joins in both directions. Intermediate carriers need only be old contexts with prescribed arm words. When an endpoint itself is to be a new lifted point, its supporting loop and filling will be available on the target graph.

For exterior cuts where one distance tends to infinity but happens to be smaller than the target spacing, first join a return from the \emph{same sequence} at much larger spacing. Its diverging distances exceed the target spacing. At a mixed join using a bounded side from the new return and a diverging side from the old, the two lengths sum to at least the required spacing by legality of the old self join, since the bounded distance is unchanged. If both sides diverge, the new one already suffices. We may thereafter take the diverging distances of all intermediate and final representatives larger than any given spacing.

For a cut within a middle let \(d\) be the smaller number of tokens on its two sides. A divided token counts on both sides. Put \(d=0\) at boundaries and exterior cuts. These numbers are well defined at the vertices of the private paths. For the threshold \(K\), each branching component either has a point with \emph{both} endpoint values \(\le K\), or one with both \(>K\). Indeed otherwise one endpoint at each point has value \(\le K\) and the other \(>K\). A dependency step changes only one endpoint. Thus the side of the smaller endpoint is fixed throughout the component. At a branching production the right endpoint of the left child is the left endpoint of the right child, an impossibility. Call a component short in the first alternative, and long when it has no such point. For short components retain a point as in the first alternative.

We give a choice rule for long components. It is also used, at a \emph{fixed earlier parameter choice}, on behalf of a short component in Section~\ref{sub:G-7}. The chosen return on each arm will either have a far cut or permit a variation in an interior complete sibling. The variation increases one or two external gaps in a fixed positive ratio, by whole turns along an arithmetic progression, leaving all middles, step choices of the main descent, and the opposite arm unchanged. The two arms can be varied independently, in different siblings.

To see this, mark all letters of middles in the word of any one sibling and, if needed, the first and last letters of each intervening or exterior pure piece. If \(b\) letters were in middles there are \(O(1+b)\) marks. Either the word has length \(\le C(1+b)\) or such a variation is possible. Indeed, an unmarked subtree of sufficiently great height has a repeated variable with the same two pure phases along a descent, giving a pump within one gap. Otherwise all wholly unmarked subtrees are bounded and a long one-child chain of the marked skeleton gives the repeat with two pure phases, pumping one or two gaps. To be precise, after stepping over a marked boundary every nonempty emission on one side of such a chain lies in the same pure piece, and both arms move within a bounded number of steps. The repeated part can be chosen inside the pure pieces. If the whole sibling is pure use the first argument. The constant is independent of the sizes of middles. The repeated variable is tested in the old grammar, with the two pure phases. Returning to the exact clock value is unnecessary inside the increased gap, since that gap leads to a reset before the next middle. Take sufficiently many copies of the return so the changed gaps are well inside the repeated arm. Any variation in a return at any point of the component can be used on a return from any other point, by following connecting paths and using those copies.

Let \(D\) bound the physical length of a middle at the current parameters. If an arm has no variation in the component, every moving step on that arm has length \(\le C(1+D)\), once \(n>2C(1+D)\) with \(C\) enlarged if needed. A sibling meeting \(b'\ge2\) middles would contain \(b'-1\) whole gaps, contradicting the preceding bound. This proves the assertion also for steps on connecting paths within the component, since they lie on returns.

Pass to a subsequence fixing which arms have variations. If both do, choose a point with both values \(>K\) in the long case, or any point in the fixed earlier component in the other case. With one bounded-jump arm choose a cut far in that arm, by following a repeated loop through the middle of a separating gap, or using a pure arm. With two such arms a point far on both is available along a subsequence. Otherwise on all returns each point has at least one cut within a fixed distance \(R\) of a middle. Follow a repeated loop while one side traverses the middle third of a growing gap, using an arbitrarily long stretch for a pure side. The other side must stay within \(R\) of one middle since its jumps are bounded. Its total motion is at most \(2R+D\), impossible since the number of consecutive unilateral steps is uniformly bounded. These choices can use the readings of the repeated loops themselves to measure exterior distances. For the case with one bounded-jump arm keep enough copies around the chosen point when adding the variation on the other arm.

In particular in a long component each of the two chosen cuts is far or divides a middle into two parts each with more than \(K\) tokens. Such a division cannot split a periodic token. For a fixed earlier component used in the short case no such restriction on near cuts is needed.

\subsection{Preparing room at the ends of a middle}\label{sub:G-6}

For a fixed \(K\) we will choose the other parameters and, in each of the two counterexample components, pass within the component to a point with the following properties.

\begin{itemize}
\tightlist
\item
  On each arm the cut is far or the variation of Section~\ref{sub:G-5} is available. A nonfar cut either divides a permitted middle into two parts with more than \(K\) tokens on each side, or lies in fixed bounded material payable entirely in single letters with at least \(K\) letters of unused budget. In the latter case include any fixed neutral offset in this allowance.
\item
  In the former case at least \(r_0\) main intervals \emph{larger} than all those used in the representatives are available for new periodic portions.
\item
  All movements to these points work in both directions, for target spacings \(n\) arbitrarily large on the retained sequence. The representatives can use arbitrarily higher spacings, keeping all fixed near ends exactly and making both distances at far ends as large as needed.
\end{itemize}

Here and in Section~\ref{sub:G-7} the term representative means the original point, return and filling of one of the configurations selected at the quoted parameters, now read in the target graph. We allow a whole smaller graph to be read in the target whenever every middle fits and the smaller graph uses at least the target spacing. A well-defined reading can be obtained by mapping each private path to its chosen description in the target, retaining the offset and capping the old clock at \(n\). In particular the point at the far end of a movement is productive and has the desired return. The movement uses literal concatenations of old return contexts as in Section~\ref{sub:G-5}. This does not assert that intermediate splices respect the old graph presentations.

Here is the parameter argument. Fix \(K,L,M\). On spacing sequences as in Section~\ref{sub:G-5} record at each chosen point its old type and the two cuts. At internal cuts record the \emph{entire} split token lists of the middle, with phases, levels and residues of lengths modulo \(q\). At a divided periodic token keep both partial residues, which part is larger (ties resolved once), and for an auxiliary token both partial lengths truncated at \(a(K)\). At exterior cuts record the phase and which distances are bounded or diverging. Keep the short or long alternatives, orientations of the chosen short sides, variation flags and the old type information of both components. At fixed length intervals we first fix exact internal split lengths and bounded exterior distances along a sequence in \(n\). With absolute lengths and distances forgotten as just indicated, all the remaining data range over a finite set.

\emph{One Ramsey choice at fixed \(K,L,M\).} Put \(m=2M+1\). Use a sequence of integers growing fast enough that every increasing \(m\)-tuple is eligible for \[
                       B_*, A_M,B_M,\ldots,A_1,B_1.
\] Each tuple carries the finite record just described and some integer statistics. For each divided main token at level \(d\), use each of its partial lengths \(s\), bounded by \(B_d\), and \(\min(s,A_d)\), bounded by \(A_d\). For a divided auxiliary token use its partial lengths bounded by \(B_*\). Use zero in unused positions of the record.

Color any \(2m\)-set by the records at all its \(m\)-subsets and the comparisons \(<,=,>\) of corresponding statistics between all pairs of those subsets, indexed by positions. These colors are finite in number. By infinite Ramsey take an infinite homogeneous subsequence. Thus the record is constant, and each comparison depends only on the order and intersections of the two tuples. To see this for a union of fewer than \(2m\) entries, add unused entries at its right. No agreement of entire grammar paths is being assumed.

Take a statistic bounded by an entry \(a\). With the prefix through \(a\) fixed, compare completions on disjoint successive tails. A strict comparison would give infinitely many strictly monotone integers between \(0\) and \(a\). Hence the values agree. Even interlaced completions agree by comparison with one common later tail. Thus the statistic depends only on the prefix through its bound. With the earlier entries fixed it is nondecreasing in its last argument, since a strict decrease could be repeated indefinitely. For an exact partial length also compare disjoint successive pairs \((A_d,B_d)\) with the smaller-scale parameters fixed. The values are either always equal or strictly increase along every sequence of such pairs, by the same homogeneity and impossibility of infinite descent. In the latter case they tend to infinity. All of this holds on the same subsequence.

Within wide target intervals reserve narrower ones \[
              A_d\ll A'_d\ll B'_d\ll B_d,\qquad B_*'\ll B_* ,
\] all from the thinned sequence. We may pass from the wide counterexample to the representatives at these narrower parameters in both directions. First use the preliminary change to higher spacing at the same parameters from Section~\ref{sub:G-5}. Then in order \(d=1,\ldots,M\) decrease \(B_d\) to \(B'_d\), then increase \(A_d\) to \(A'_d\). Finally decrease \(B_*\) to \(B_*'\). Use new representatives at every step, all with very high spacing. At each join the abstract token list, including residues, is unchanged. Each undivided token keeps one of the two donor lengths. The divided token takes one part from each representative.

\begin{itemize}
\tightlist
\item
  On decreasing an upper bound, both parts at that scale are nonincreasing separately, so either mixed sum lies between the old and new totals.
\item
  On increasing \(A_d\) the new parts are at least the earlier ones truncated at \(A_d\). Either mixed sum is therefore at least \(A_d\) and at most \(2B'_d<B_d\).
\item
  For any smaller scale still to be processed the values agree exactly by the dependence on the initial tuple. At a scale already narrowed the common larger side gives at least \(A'_d/2>A_d\) in the mixed sum, while the upper bound is again \(2B'_d\).
\end{itemize}

Thus every mixed middle is allowed by Section~\ref{sub:G-4}. Exterior cuts use Section~\ref{sub:G-5}. Repeating the returns sufficiently many times separates all the joins. All the old words and chosen points of a configuration at narrower parameters are readable at the wider ones. This proves the required movements to narrower representatives.

For countably many pairs \((L,M)\) at fixed \(K\), enumerate the eligible pairs and make these thinnings successively on nested infinite sets. Only finitely many configurations will be needed together with each final target. A tuple chosen on a later set is available for each earlier configuration. No claim about an infinite intersection is needed.

For a fixed \(L\) pass to an unbounded sequence of \(M\)'s fixing all the finite configurations after forgetting numerical band indices but retaining their order and coincidences. There are boundedly many distinct indices named by the middles at the chosen cuts. Take the numbers of unused indices before, between and after the named ones nondecreasing along a subsequence. Such a subsequence exists for any fixed finite list of nonnegative integer sequences. Thus an earlier list of \(M'\) indices order embeds in a later list of \(M\), matching the named indices exactly. Take the narrow numerical parameters of those target indices, and the same narrow auxiliary upper bound, for the earlier list. We can pass to the earlier representatives in either direction. Internal joins have the identical finite descriptions. A divided main token fits by the larger-side estimate and an auxiliary token by the common truncated lengths and upper narrowing. More explicitly two parts with unchanged truncations either sum as before or one is at least \(a(K)\), and the upper bound is \(2B_*'<B_*\).

For a long component move this entire earlier index list towards the end of smaller physical lengths. First move its last index one vacant position at a time to the last position, then its penultimate one, and so on, until all \(M'\) positions are the last \(M'\) of the target. Each time take another representative at the new narrow tuple. At a joined internal cut the periodic tokens are wholly on their respective sides and the two ends use disjoint main indices. All occurrences of any moving index in the middle are therefore on a single side. The mixed list still has each index at one position of the same relative order, preserving same-index comparisons and admissibility by Section~\ref{sub:G-4}. Auxiliary lengths on each side stay within bounds. The argument works simultaneously for both arms in both orders of joining. With \(M\ge M'+r_0\) this leaves the desired \(r_0\) larger intervals unused. The smaller graph with the final tuple is readable in the target graph. This settles the long case.

\subsection{Reducing the short case to a fixed physical bound}\label{sub:G-7}

On an unbounded sequence of \(L\)'s retain only the finite descriptions of the \emph{short sides} of the cuts in short components. A short side has at most \(K\) tokens at this fixed \(K\). Keep its exterior phase even if its material is all ordinary letters. For a divided token retain both partial residues, the larger-side flag and both auxiliary truncations when applicable. Again retain the relative order and all coincidences of the main indices, the old types and the exterior flags. Keep these data identical along a subsequence, having first made the choices in \(M\) of Section~\ref{sub:G-6} for each \(L\). To see that the required index embeddings are still available, take, for each \(L\), the suprema over the retained \(M\)'s of the numbers of unused indices in the gaps around and between these short-side indices, including the two outside gaps. They are suprema of nondecreasing sequences. Pass to a subsequence of \(L\) making the finitely many suprema nondecreasing in \(\mathbb N\cup\{\infty\}\). For any fixed earlier \(L^0,M^0\) on these sequences and any later \(L\) one can now take \(M\) sufficiently large to accommodate its entire list of indices, matching the positions named on short sides. We may simultaneously make all the earlier choices precede the target in the enumeration for the nested thinnings.

Move from the narrow target to the representatives at \(L^0,M^0\) using as their numerical parameters the indicated narrow target intervals. When a prefix is short the mixed middle has exactly the abstract token list of the representative contributing the suffix, and conversely. The ordinary letters agree literally on the common short side. At a divided token use the estimates of Section~\ref{sub:G-6}, including the larger-side and the truncated auxiliary tests. The whole list fits \(L\) and the end position rules, since it agrees with one original list. Exterior cuts again use Section~\ref{sub:G-5}. This gives both movements.

There remains a length issue. Although the token count in the earlier graph is bounded by \(L^0\), its physical lengths may still depend on \(L\). We now pass to an \emph{entirely fixed} earlier tuple. Fix a tuple \(P^0\) at \(L^0,M^0\) from its thinned set, before choosing the later \(L\). It can be taken sufficiently late that the numerical lower bounds of Section~\ref{sub:G-4} hold. In the cases of constant partial lengths in the quadruple thinning of Section~\ref{sub:G-6}, equality holds for disjoint later pairs with the same lower parameters. All decisions below are made at \(L^0,M^0\). Write \(P^1\) for the tuple embedded in the narrow target, and call its intervals live and the intervals of \(P^0\) fixed. Take the target \(L\) much larger than the \emph{whole physical size} of any earlier middle at \(P^0\), including a further \(K\) letters of slack. For example, the crude bound \(L^0(1+B_*^0+\max_d B_d^0)\) covers the earlier physical lengths. Add the fixed bounded exterior distances in the choices of representatives at this tuple. The target \(B_*\) exceeds all lengths of \(P^0\).

First change the auxiliary upper bound to the one at \(P^0\). Then replace the main intervals by their fixed values \emph{from smallest physical scale to largest}, using an earlier representative at each resulting tuple. These hybrid tuples occur in the thinned set of the earlier pair, since the new larger lengths are after all fixed lengths and taken from a nested set. For every divided main token at the changing level, all lower numerical parameters are now the prescribed fixed ones. Choose the target narrow pair so late after the target lower endpoint that every growing partial length in the quadruple thinning is at least this lower endpoint. This is possible independently of later parameters by Section~\ref{sub:G-6}. We choose broad and narrow endpoints in increasing order with as much room as needed. For a finite list of embeddings the conditions can be met together.

At a join, if the divided main token is at a level already fixed its lengths agree exactly. If it is at a larger live level its mixed length still fits the wide target by Section~\ref{sub:G-6}. At the level being changed, the part from the live side is either equal to its fixed value or at least the target lower bound, by the preceding choice. In the first case regard the assembled token as fixed, and in the second case as live. The upper bound follows from the narrow upper bound plus a fixed length. For the initial change of the auxiliary endpoint use monotonicity and the common truncations. In all cases the abstract lists at the earlier budget are identical before any payments as single letters. They are safe by Section~\ref{sub:G-4} at \emph{that earlier budget}, using for the changing level the broad range from its fixed lower endpoint to its target upper endpoint. All smaller scales then have the fixed bounds and all larger ones are live and sufficiently separated. The initial change of auxiliary endpoint uses the same reasoning with the other intervals still live. Unchanged middles elsewhere in the returns satisfy the same assertions.

It remains to fit these safe physical words into the target presentation. For each list in inward order, the fixed tokens after the last live main token, including any auxiliary in that part, can be paid for singly. If an auxiliary token occurs just before a last live main token, keep it auxiliary. There is just one other possibility in which a fixed token precedes a live one. A pair at the changing level can have its first token fixed and second live. Then this second token is the last live main token in that list and is unique at its level among the retained main tokens. Keep the first as the auxiliary token. Its length exceeds \(a(K)\) and is below the target \(B_*\). No old auxiliary could have been between the pair, nor immediately before its first member since the old auxiliary had to precede a unique last main token. Old auxiliaries farther inward have been paid for singly. Thus no retained token is pushed past its \(K\)-position bound. All ordinary costs and token costs together fit the target budget by the choice of \(L\). The physical word and its safety have not changed by these payments.

At the fixed tuple we can pay every earlier middle in ordinary letters. Use now the representative rule in Section~\ref{sub:G-5} on this fixed earlier component, moving within that component from the short point to the new representative. The whole earlier graph is readable in the target. The new near ends, including bounded offsets, are fixed physical data along a spacing subsequence and their cost can be included in the choice of \(L\). The alternative of a far cut or a variation in Section~\ref{sub:G-5} is available on each arm. All choices concerning the fixed tuple, including this subsequence, may be made before choosing \(L\).

This proves all the assertions at the start of Section~\ref{sub:G-6}. More precisely, for fixed \(K\) choose the earlier data for the short cases first. Then take \(L\) sufficiently large. At this \(L\) choose the smaller index list of Section~\ref{sub:G-6} for the long cases and finally take \(M\) sufficiently large for all the embeddings and spare intervals. Pick wide and narrow tuples and their successive hybrids as described. Bounds on interval ratios and unused length requirements on the wide tuple can be prescribed arbitrarily large in advance. For any operational spacing \(n\) on the final counterexample sequence, every movement uses intervening representatives at spacings as large as necessary \emph{after} \(n\) is specified. In particular it can end at a representative in its own retained sequence of arbitrarily large spacings, and the reverse movement can start from that exact representative. All the joins occur inside different copies of sufficiently repeated returns and retain the endpoint states as in Section~\ref{sub:G-5}.

\subsection{Two successive choices of equal subsets}\label{sub:G-8}

We now match two stages. A stage consists of a choice of parameters through the numerical intervals in Sections~\ref{sub:G-4}--\ref{sub:G-7} and the resulting two representatives, each available at arbitrarily large spacings. The representatives of the two components will have to be moved \emph{between} stages in both directions. The issue is that different tests on one arm can read it in opposite directions. The first selection arranges all increasing tests, leaving many stages. A change of lengths then allows the decreasing tests to be checked without undoing any of the earlier ones.

\subsubsection{Choosing the stages}\label{sub:G-8-1}

With the name sets fixed, set \[
 d=\left(\prod_s \binom{r_s}{|I_s|}\right)^8,
 \qquad r_0=d^2+1 .
\] Here \(s\) ranges over the systems with signs and \(r_s\) is the number of names in \(s\). The exponent allows two representatives, two arms and two movements. We use this \(r_0\) already in Section~\ref{sub:G-4}.

Construct stages successively with increasing \(K\). At each stage fix one operational spacing on the sequence of counterexamples. Take representatives at sufficiently high spacings. On the operational graph there is a forward descent from one representative to the other. Indeed, go back to the original comparison point, follow the assumed comparison and then move to the second representative, using Sections~\ref{sub:G-6}--\ref{sub:G-7}. The returns at arbitrarily high spacings, with diverging margins large enough, supply the hypothesis of Section~\ref{sub:G-3} at these same points in the operational graph. Fix the old reverse descent there with the two safe middles \eqref{eq:G2}.

For each representative also choose a \emph{fixed} return with spacing sufficiently large as specified below. Take enough repetitions to put the variation of Section~\ref{sub:G-5} on every nonfar arm well inside this return, separated from either end by whole gaps. It lengthens one gap or two gaps in fixed positive ratio without changing the rest of this arm or the opposite arm. The word between the two affected gaps, if there are two, is safe on the corresponding pure tails. It is a lawful reading from one gap to the other and Section~\ref{sub:G-2} applies. On a far arm keep the word fixed. Take all variation parameters in multiples of the common modulus \(q\).

In choosing \(K\) at the next stage include, with room to spare, the sum of the \emph{physical} lengths of earlier fixed returns, earlier largest middles, reverse connections including their near end pieces, and fixed margins for the finitely many tests. Include also \[
                     2r_0\sum_{\text{earlier stages }h}\sum_e B_e^{(h)}
\] for costs of earlier variations already fitted to earlier intervals. The superscript denotes the stage. The separations and ratios of interval bounds at the new stage can accommodate all earlier variation progressions by Section~\ref{sub:G-7}. Choose separations large enough for \eqref{eq:G1} as well as for the length lemma. In particular each larger scale is to dominate \(1+L+B_*\) plus the sum of the smaller upper bounds with multiplicities, by as large a fixed factor as required.

For the fixed returns of this new stage, the pure runs next to their fixed initial and terminal pieces are to dominate \[
                 1+K+D+2r_0\sum_{e=1}^M B_e
\] by the factor needed for \eqref{eq:G1}, allowing fixed marker margins. Here \(D\) bounds the physical lengths of the fixed near pieces at this stage, including the fixed offsets. This is possible since the bound is known before choosing the fixed returns and does \emph{not} involve the total length of either return. The operational spacing can be taken large enough first for all the within-stage tests. Once the returns have been fixed, all these finite costs are available in choosing the next \(K\).

Retain \(r_0\) stages with the same old types at the corresponding representatives, the same far alternatives on their arms and the same phases at far cuts. There are only finitely many such data, independently of \(K\). For each representative there are two trials. In one trial concatenate the fixed returns in increasing chronological order of the stage indices, in the other in decreasing order. They are old descents at a common old variable. The two trials may use different variations. In physical order the two arms have opposite orders of the stages.

\subsubsection{Cuts on an arm}\label{sub:G-8-2}

On each arm call the word of a fixed return a slot. In the notation for this arm \emph{list the slots in increasing stage order}, reversing its entire physical order for this description if necessary. Thus each (system, arm) test in each trial reads either in increasing or in decreasing order. On a nonfar arm take two cuts in slot \(k\) in the indicated list order.

\begin{itemize}
\tightlist
\item
  The entrance \(N_k\) is near the beginning of the first natural gap following the initial piece of the slot. It leaves a long pure run \emph{after} the cut.
\item
  The exit \(V_k\) is near the end of the last varied gap in the slot. It leaves a long pure run \emph{before} the cut.
\end{itemize}

Use fixed distances from the indicated gap ends. The cuts can be moved by bounded amounts on the pure text to give each system its own frames. Supply all marker margins. The initial piece is the one at this end in list order. In particular on a reversed arm it comes from the physical terminal piece. Both the word before \(N_k\) and the word after \(V_k\) in this slot are fixed. The text from \(N_k\) to \(V_k\) transfers positive sets bijectively on arbitrary typical histories in either reading direction. It is a lawful reading with ample initial padding in each direction. This remains true after all the length increases below.

For \(i<j\) write \(x_{ij}\) for the interval from \(V_i\) to \(N_j\), including every strictly intermediate slot in full. A decreasing test reads this interval in reverse list order. The cuts, intervals and tests are indexed also by the representative, arm and trial. The two trials will use the same two representatives at each of the selected stages.

\subsubsection{Increasing tests}\label{sub:G-8-3}

After fixing the \(r_0\) slots choose the trial lengths, largest at the smallest index. Start at the largest index and work backwards. At each index make the affected gaps dominate the sum of all the unvaried costs and all the smaller varied lengths, by the factors required in Section~\ref{sub:G-4} and \eqref{eq:G1}. Two affected gaps in one slot use one common range of sizes. In particular the pure run before \(V_i\) supplies \eqref{eq:G1} for every \(x_{ij}\), since the remaining text of slot \(i\) has fixed length.

For each increasing test take a typical history of its finite text. Pull the positive subsets at all its displayed cuts back to the first cut using the actual permutations. The pulled-back values at \(N_k,V_k\) coincide. Assign to the stage \(k\) the tuple of these values for all increasing tests in both trials. There are at most \(d\) tuples. At least \(d+1\) stages therefore have one common tuple. Each interval \(x_{ij}\) between these retained stages passes all its increasing tests on pure tails by \eqref{eq:G1}. This conclusion concerns the interval including \emph{all} intervening slots, regardless of their tuples.

\subsubsection{Changing the lengths}\label{sub:G-8-4}

For each consecutive pair of retained stages \(i<j\) choose new variations of \emph{every slot from \(i\) through \(j-1\), including \(i\)}, from their original progressions. Fit them into separate reserved main intervals of stage \(j\), with the largest assigned to \(i\), in decreasing size order. There are at most \(r_0\) slots to fit and that many larger intervals reserved by Section~\ref{sub:G-6} in the long case. In the short case the near piece of \(j\) can be paid for in single letters, so these same larger intervals are available. For a pair of affected lengths \(u+st,v+s't\) with \(s,s'>0\), the first nonnegative multiple \(t\) of \(q\) making both at least the assigned lower bound puts both below the upper bound. This follows from the choice of width and the size of the lower bound relative to the earlier fixed costs and step sizes. The case of one length is identical. The choices can be made independently on the two nonfar arms.

For this consecutive pair the new \(x_{ij}\) still passes every increasing test. To see this use the length lemma of Section~\ref{sub:G-4} with \emph{only} the newly varied portions in strictly intermediate slots regarded as periodic tokens. Treat the initial piece of \(j\), including any old periodic tokens, as ordinary letters. The reserved intervals dominate its entire physical length. Indeed in the long case all its old periodic terms are from smaller intervals or the auxiliary interval, and in the short case its whole length is covered by \(L_j\). The earlier unvaried costs were included in \(K_j\). Thus the separations of Section~\ref{sub:G-4} hold for these words. The relative order and residues are unchanged from the trial. If a slot contributes two varied portions the intervening ordinary word is safe as checked above. The length lemma applies to the subfamily of increasing tests, since its proof applies to each system separately.

Although varying slot \(i\) did not change \(x_{ij}\), its new padding before \(V_i\) is essential. It suffices for \eqref{eq:G1} through the new \(x_{ij}\) by the larger interval assigned to \(i\). Consequently all the consecutive increasing tests now hold in the concatenated text, on every typical history. They compose between \emph{any} two retained stages using the lawful transfers from \(N_k\) to \(V_k\) in intermediate retained slots. To check a whole resulting interval on pure tails, supply enough initial padding for that interval and for the first constituent test. A later change to a variation at \(j\) in the next consecutive pair never affects the initial piece up to \(N_j\).

\subsubsection{Decreasing tests}\label{sub:G-8-5}

In this new text the natural run after \(N_j\) suffices for \eqref{eq:G1} in the decreasing direction through \(x_{ij}\) for \emph{every} earlier retained \(i\). To verify this, the unvaried costs of earlier slots and all variations fitted to intervals of stages strictly before \(j\) were included in \(K_j\). The remaining variations use at most \(2r_0\) lengths fitted to intervals of stage \(j\). Of slot \(j\) itself only its fixed initial piece and a fixed margin enter \(x_{ij}\). These are exactly the quantities provided for in choosing the natural runs of \(j\).

Pull the positive subsets back in the decreasing readings, taking typical histories for this new text. In each retained slot the values at its two cuts coincide. Of the \(d+1\) retained stages two, say \(i<j\), have the same tuple in all decreasing tests. Thus every \(x_{ij}\) of these stages passes its decreasing tests by \eqref{eq:G1}. It already passes all its increasing tests. Hence the resulting intervals are safe in all systems.

On a far arm the seams join at a common pure phase, with ample margins for all individual tests. Any intervening string of fixed slots is safe between pure tails by composition. These arms need no variations or colors.

\subsection{The reverse descent on the later graph}\label{sub:G-9}

Take the two stages \(i<j\) obtained in Section~\ref{sub:G-8}. Use the graph of stage \(j\) at an arbitrarily large operational spacing \(n\) in its sequence. Use the two representatives at each of \(i,j\) at still higher spacings. Make all diverging margins as large as needed for this \(n\). The stage-\(i\) representatives with their fillings and returns read in this graph, since each of their middles can be paid for literally in the stage-\(j\) list. The stage-\(j\) representatives are given by Sections~\ref{sub:G-6}--\ref{sub:G-7}.

To move between representatives of one old type, use the corresponding trial of Section~\ref{sub:G-8}. Place the fixed slots \(i,\ldots,j-1\) between returns at the two high-spacing representatives in the chosen chronological order. Take the variations obtained in Section~\ref{sub:G-8} except that \emph{in slot \(i\) itself} make every affected gap longer than \(n\) with ample margins. This last increase does not change \(x_{ij}\) on either nonfar arm. In increasing list order, its first cut lies near the end of the last affected gap of \(i\), at a fixed distance from that end. Similarly the replacement of slot \(j\) by the high-spacing return leaves its initial piece and the position in the next gap unchanged. All changes are made in complete siblings, independently on the two arms.

On a nonfar arm strip the exterior pure padding from \(x_{ij}\), retaining its phases. This gives a safe middle between two genuine external gaps. To see that it is permitted in the target graph, let \(b\) be the retained stage immediately preceding \(j\). The only variations to record as new periodic tokens inside \(x_{ij}\) are those belonging to slots \(b,\ldots,j-1\) and actually inside that interval. All earlier variations were fitted to earlier upper bounds. They and all other earlier material, together with the number of new tokens and fixed margins, fit within \(K_j\) by the choice in Section~\ref{sub:G-8}. In list order the new tokens run inward from the initial end, using successively smaller physical scales. Any pair at the same scale has the prescribed safe intervening ordinary text.

The piece supplied by \(j\) in the long case is the suffix of its cut middle in list order. It retains only the tokens at the other end, since more than \(K_j\) tokens were discarded and no periodic token was split. Its remaining indices are all below the new ones in physical scale. The whole mixed middle therefore fits the budget \(L_j\) and the two end rules. For a short representative the piece at \(j\), including any fixed offset, already had at least \(K_j\) unused letters in Section~\ref{sub:G-7}. It can be paid for literally. The argument with reversed list order just exchanges the two ends. Empty splices are handled by the convention of Section~\ref{sub:G-3} with the fixed allowance for margins.

At the stage-\(i\) end, the seam of the high-spacing return with its fixed slot matches literally. Up to the first affected gap it gives a lawful reading at the fixed operational spacing of \(i\). From the last true exterior gap before that seam to this affected gap, the intervening middle is safe by Section~\ref{sub:G-2}. Its cost after stripping exterior padding is bounded by the fixed data of \(i\). The same holds between the two affected gaps, if there are two. All these bounded costs fit the stage-\(j\) list in single letters. A far arm uses simply the safe string of fixed slots between its two far margins, also paid for literally. The two directions of movement use the same high-spacing representatives. Unchanged outer copies of their returns restore their exact endpoint states as in Section~\ref{sub:G-5}.

Finally use the old reverse descent fixed at stage \(i\) between its two high-spacing representatives. Both its middles \eqref{eq:G2}, including the two near end pieces, are safe by Section~\ref{sub:G-3}. Their fixed costs were included in \(K_j\). The high-spacing returns supply true exterior gaps on both sides, and unchanged copies again restore the required endpoint states. A filling at the target ensures productivity along each constructed descent. Composing this reverse connection with the two transfers and the movements of Sections~\ref{sub:G-6}--\ref{sub:G-7} gives the missing reverse path between the original comparison points of stage \(j\). This contradicts their strict comparison. The proposition follows. \qed

\subsection{Order of choices in the proof}\label{sub:G-10}

Here is a summary of the quantifiers in Sections~\ref{sub:G-4}--\ref{sub:G-9}. A \emph{configuration} in this summary consists of a counterexample pair, with the points and returns chosen in Section~\ref{sub:G-5}. The negation of the proposition supplies a configuration at \emph{every} sufficiently large spacing for any of the allowed finite lists. A configuration at a smaller list need have no connection in the old grammar with a configuration at a larger list until the types have been matched.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  With the signed period and the grammar fixed, choose \(r_0\) for the two successive selections of Section~\ref{sub:G-8}, then the modulus \(q\). In particular neither depends on the number \(M\) of main intervals. At most \(2r_0+1\) scales occur in the length calculation for a single word.
\item
  At a given stage choose \(K\) larger than the finite costs retained from all preceding stages. Choose \(a(K)\) next. Consider all the pairs \((L,M)\) used in Sections~\ref{sub:G-6}--\ref{sub:G-7} and all eligible numerical tuples for each, before fixing the target tuple of this stage. For \emph{each} tuple extract a sequence of operational spacings tending to infinity. Bounded distances on one of these sequences are fixed numbers for that tuple. They need not be uniformly bounded across tuples.
\item
  Apply the thinnings in Section~\ref{sub:G-6} and the subsequence choices in Section~\ref{sub:G-7}. For short components first choose the old budgets \(L^0,M^0\) and one fixed numerical tuple there. On that tuple take the extra subsequence and representatives of Section~\ref{sub:G-5}. Now \(L\) can cover all their near ends and the maximum physical size of a middle at the fixed tuple, with room to spare. For long components choose \(M'\) at the chosen \(L\). Choose \(M\) sufficiently large for all index embeddings and the \(r_0\) vacant larger intervals. The two components can use different earlier graphs. Only their common target graph matters.
\item
  Choose the target intervals, including the narrow ones, by increasing numerical size. The dependence established by thinning is used when choosing the narrow pair \emph{after} the wide lower bound at that scale. Comparisons for a growing divided length involve only one pair and the earlier fixed lower parameters. The upper bound of the wide range is still free. It can accommodate the mixed lengths and any prescribed finite ratios and step sizes from earlier stages.
\item
  The movements of Sections~\ref{sub:G-6}--\ref{sub:G-7} are available along the target spacing sequence. Choose one operational spacing, then higher fixed spacings for the representatives. In particular their natural gaps can dominate the quantities specified in Section~\ref{sub:G-8}, including the upper endpoints of this stage's intervals. Use Section~\ref{sub:G-3} to obtain a fixed reverse connection. Retain the fixed returns, their variation progressions, and all costs needed for the next \(K\). Also retain sequences of representatives with arbitrarily large spacing. Their entire words are not part of those costs.
\item
  After choosing the stages and the \(r_0\) positions in the two trials, choose the large variations for the increasing tests. Retain stages with one tuple. For consecutive retained stages refit the variations to the later stage's reserved intervals. The finite costs for these choices were known in advance, since the actual progressions are from \emph{earlier} stages. The natural gaps now suffice for the decreasing tests, which give a common pair \(i<j\).
\item
  Finally take an operational spacing \(n\) at stage \(j\). Take the representatives of both stages at still higher spacings, and the variations in the fixed slot of \(i\) large enough to exceed \(n\). None of these three increases is charged to the middle budget at \(j\). They supply exterior pure gaps. The two movements and the reverse connection use the very same high-spacing representatives.
\end{enumerate}

In particular, the proof never has to increase the budget of a middle after choosing the operational spacing of its graph.

\subsection{The last simultaneous restriction}\label{sub:G-11}

\begin{proof}[Proof of Proposition~\ref{res:remove}\textup{(I)}]
Take the list in Proposition~\ref{res:remove}\textup{(I)}. Work in the current graph, choosing any strictly positive Markov transition probabilities and the resulting stationary law. Projection to the initial alphabet is letter by letter. The grammar has endpoints and positive emissions on both arms of every nonempty return, by Sections~\ref{sub:M-1}--\ref{sub:M-2}. Every selected component has an incomplete return in this very grammar and all its proper lower languages are finite. The hypotheses in Appendix~\ref{app:E} are therefore the ones available in each of these systems.

Apply Theorem~\ref{res:signed} \emph{once to the entire list}. This supplies the hypotheses of Proposition~\ref{res:restriction}, as follows.

\begin{itemize}
\tightlist
\item
  The same word \(z\) works for every system, including those read in the reverse direction. Each system has bounded complete lengths on the periodic line. When its descents there are bounded as well, no names are required.
\item
  Otherwise items 1 and 2 in Theorem~\ref{res:signed} supply the finite list of names, their transport, and the designated positive subset. The exteriors used for installing a complete tree can be chosen from the positive-probability success set for that tree.
\item
  For deterministic transport only the actual parse assertion in item 3 is needed for the two witnesses. In the other case items 3 and 4 give the direct contact through a changed filling and the alternative origins. Item 5 gives both one-arm estimates. At bounded observed lengths, the unrestricted opposite weights are finite by the bound on unilateral chains and the finite total mass of complete words, as shown in Appendix~\ref{app:E}.
\end{itemize}

The resulting graph of Appendix~\ref{app:G} keeps two distinct equal-length projected words, removes all selected components as possible images of branching components, and preserves strict comparisons of branching components.
\end{proof}

\section{The proof in Lean}\label{app:H}

The proof in the ancillary files uses Lean 4.24.0 and Mathlib v4.24.0.
It has the same conclusion as the argument above. Some of the
intermediate results differ, particularly in Appendix~\ref{app:F}. We explain these
differences so that a reader can locate the corresponding arguments in the
formalization. Declaration names below often omit the prefix
\texttt{PrimitiveWord} and some intervening namespaces.

The comments in the code retain the numbering used during
formalization. Chapter~1 there covers Sections~\ref{sec:blocks}
and~\ref{sec:argument} and Appendix~\ref{app:A}.
Chapters~2 through~7 correspond to Appendices~\ref{app:B}--\ref{app:G},
with the same section numbers inside each appendix.
The numbered lemmas and proposition in Chapter~6, in order, are
\ref{res:f1}--\ref{res:f4}, \ref{res:f5}--\ref{res:f6},
\ref{res:f7}--\ref{res:f8}, \ref{res:f9}, \ref{res:f10}
and~\ref{res:f11}. Chapter~8 corresponds to
Section~\ref{sub:G-11} and this appendix.

\subsection{Statements and grammar conventions}
The language of a grammar in the formalization is defined by derivations
from one start symbol using a finite list of productions. Only finitely
many nonterminal names occur in a grammar, so they can be coded by natural
numbers. The theorem \texttt{Bridge.contextFree\_iff} proves the equivalence
of this convention and Mathlib's \texttt{Language.IsContextFree} in both
directions. The theorem \texttt{Bridge.primitive\_iff} compares the word
predicates. The definition of a proper power requires a nonempty base.
The alternative definition of primitivity, in which the base is
unrestricted, separately requires the word to be nonempty.

A pair of distinct equal-length blocks has type \texttt{Blocks}. Its
predicate \texttt{Plus} is generated by the two blocks and closed under
concatenation. The theorem \texttt{avoidance} supplies a refined pair with
empty intersection directly. The corollary
\texttt{Bridge.avoidance\_language} in \texttt{TargetCheck.lean} expresses the
conclusion for a Mathlib language \(L\), allowing the empty word in \(L\).
In the same file \texttt{Bridge.two\_block\_avoidance} takes \(u,v\)
directly. It uses only Mathlib notions in its statement, writing the
positive closure of \(K\) as \(KK^*\).
In \texttt{PrimitiveBridge/Solution.lean}, the theorem
\texttt{Bridge.primitive\_not\_contextFree} takes any two distinct letters.
The theorem \texttt{Bridge.primitive\_words\_not\_cf} states the two-letter
case, using lists of Booleans and the concatenation of a list of \(k\)
copies of the candidate root. This is also the formulation used for
\href{https://lefttosolve.com/p/primitive-words-not-cf}{the binary problem
in Left to Solve}.

\subsection{The graph argument and the stationary law}
The normalization preserves the language on nonempty words. For the
insertion of Appendix~\ref{app:B}, \texttt{Insert.insertion} fixes both endpoint
controls. The construction places prescribed words in tiles covering all
relative phases, replacing the random choice of the outer code.
The theorem \texttt{constructions\_of\_persistent} uses the bounded-speed
version \texttt{Insert.fast} and the restrictions
\texttt{Network.pruneLinear} and \texttt{Network.pruneComplete}.

For Proposition~\ref{res:remove}\textup{(I)} the formal argument can restrict attention to graphs
retained by a minimization. The theorem
\texttt{Network.persistent\_graph} minimizes the number of cyclic components
over refinements preserving strict comparisons and incompleteness on
cyclic components. A further such refinement that is injective on cyclic
components must cover all the old cyclic components. The contact chain
gives stabilization and finite word mass
(\texttt{Found.System.chain\_stable} and \texttt{chain\_mass}). If full
parsing has probability less than one, the first-moment estimate gives a
period \(z\) such that every descent in the component with both arms on
\(z^\infty\) has total length at most \(3|z|\)
(\texttt{Circle.Rare.cycle}). The orbit restriction of Appendix~\ref{app:C} would
contradict the minimization. Thus all selected components admit almost
sure full parsing (\texttt{Found.full\_on\_persistent}).
The theorem \texttt{Found.family\_models} chooses their charts and reading
directions.

\subsection{Information and prediction}
The formal proof of the split estimates bypasses the conditional
information bound~\eqref{eq:F6} and the change of density in Section~\ref{sub:F-5-3}.
It compares empirical mark counts on dyadic bins with positive reference
weights computed from the visible side. For \(x\ge0\), \(y>0\), with
\(0\log 0=0\), the inequality used is
\[
  x(\log x-\log y)-x+y \ \ge\ (\sqrt{x}-\sqrt{y})^2.
\]
The loss in divergence when bins are merged controls discrepancies for
unions of finer bins. See \texttt{splitDiv.hellinger},
\texttt{SplitBin.telescope\_loss} and \texttt{Survey.Accepted.compare}.
The theorem \texttt{SplitTrial.fit} selects one filling and position
before comparing exteriors. The theorem
\texttt{Found.System.simultaneous\_common} gives the estimates of~\eqref{eq:F9}
in both directions, for countably many prepared branching systems on common
scales \(r_i\to\infty\) with \(q\,16^i\mid r_i\) for prescribed \(q>0\).
The result on named splits is \texttt{Models.lemma\_ten}.

\subsection{Finite grids and simultaneous choices}
Finite grids take the place of limiting random closed sets. For either
sibling count \(N_t\) at threshold \(t\) on \([an,bn]\), put
\(k=n/4^d\). A grid of mesh \(n/16^d\) approximates
\[
              \frac{2^{-d}}{k}\sum_{t=k}^{2k-1}N_t
\]
with error at most \(2^{-d}(b-a)\) on aligned scales
(\texttt{Clock.Law.bias}). Sibling exchange compares losses at successive
depths (\texttt{Models.exchange}). Averaging over \(j\le d<2j\) leaves
only boundary terms from a shift of depth. To select successive windows
one tests against the positive part of the preceding sum of deficits.
For the positive part of the average of \(m\) windows this gives a
second moment of order \(O(1/m)\) (\texttt{Clock.Deficit.select}).
For each fixed list of windows the text scale \(n\) tends to infinity
first. In this iterated limit, with probability tending to one, adjacent
scores sum to at most the joined score plus one
(\texttt{Clock.series\_debt}). Rounding \(s\) to \(\lfloor s\rfloor-1\)
then gives exact superadditivity.

The initial name is transported to each subinterval's start
(\texttt{Course.carry\_tag}). Conditional on the scheduled seam visits,
the finite text tests factor exactly (\texttt{Seam.Test.cond\_series}).
Two one-sided estimates and a majority decision for each text control the
observation error. The marginal calculation is
\texttt{Seam.Projection.marginal}. After a diagonal choice and passage to
an ultrafilter, \texttt{Seam.Ledger.Valid.period} yields localization with
identity action on names and probability at least \(p^q\), with signs and
\(p>0\) independent of the repetition count \(q\). This gives
\texttt{Found.Trial.starts}.

\subsection{The common period and the last restriction}
The two-arm estimate has to absorb an exponential factor in the number
of blocks crossed. The formal proof cuts a context when the untested arm
first reaches length \(n\) and discounts the tested length \(t\) by
\(H^{-\lfloor t/(\lfloor n/D\rfloor+1)\rfloor}\).
The short-length estimate together with the discount at large lengths
bounds the total weight per complete piece by \(1/2\).
The final incomplete piece has a separate uniform bound
(\texttt{tilt\_stop\_remainder}). At a tested stop \(t=O(n)\),
so removing the discount costs a constant. A uniform estimate with
squared penalties and vanishing unpenalized mass give contraction with
both penalties. Repeating the stops gives exponential summability
(\texttt{singleEstimate} and \texttt{doubleEstimate}).
The theorem \texttt{Found.Trial.produces} supplies one physical period.

In the mixed case of Appendix~\ref{app:G} the one-arm estimate is used through
summability of opposite weights over contexts avoiding the witness.
Given a negative name, attach a fixed bridge from each candidate image to
that name. Direct contact forces the image of each positive name after
sufficient left padding (\texttt{Paired.challenge} and
\texttt{Challenge.deterministic}). This replaces the use of several
rotated origins. The general transport can still depend on the past.
The theorem \texttt{Trial.from\_period} combines the individual tests.
Finally \texttt{persistent\_removal} gives the removal used in the
minimization.

\subsection{Reproducing the checks}\label{reproduce}

The source archive contains the Lean files in \texttt{anc/}.
The two packages \texttt{formal} and \texttt{bridge} must remain side by
side. The table \texttt{modules.tsv} locates each original module in a
grouped source file. Within a grouped file the section name begins with
\texttt{File} followed by the last part of the original module name.
The files \texttt{lean-toolchain} and \texttt{lake-manifest.json} pin the
Lean release and the dependencies. Install Git, elan, \texttt{curl} and a version of
\texttt{tar} with gzip support. Run the
following commands from the directory containing \texttt{main.tex}.

\begingroup\small
\begin{verbatim}
cd anc/bridge
lake build PrimitiveBridge.Solution
lake env lean -j1 -t0 -s 131072 TargetCheck.lean
lake env lean -j1 -t0 -s 131072 Verify.lean
lake env lean -j1 -t0 -s 131072 --run Replay.lean
\end{verbatim}
\endgroup

The first build needs access to the pinned dependencies and GitHub
release assets. It may take
several hours. The first check applies the theorem to an independently
written binary language definition. The second checks the axiom
dependencies of all declarations in the imported project modules.
The third uses Lean's kernel again, starting from the external imports
and replaying the project's logical declarations in module order.
Compiler-generated executable companions ending in
\texttt{\_unsafe\_rec} are omitted from the new environment.
The final theorems depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The replay uses the
same kernel implementation as the build. The checks establish the formal
theorems. They do not certify every intermediate assertion in the
different exposition of Appendix~\ref{app:F}.

\end{document}